%% file: main.tex
\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[margin=2.5cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black]{hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}

\numberwithin{equation}{section}

\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\crefname{maintheorem}{Theorem}{Theorems}
\Crefname{maintheorem}{Theorem}{Theorems}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\T}{\mathbb{T}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\1}{\mathbf{1}}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\ee}{\mathrm{e}}
\newcommand{\ii}{\mathrm{i}}
\DeclareMathOperator{\RePart}{Re}

\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\ex}{ex}
\DeclareMathOperator{\Div}{div}

\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\spanZ}{span_{\mathbb{Z}}}

\title{\textbf{Continuity of the Phase Transition in Three- and Higher-Dimensional Classical $XY$, Villain, and Complex Scalar $O(2)$ Models}}
\author{Shuaifan Cao\thanks{All authors: (1) State Key Laboratory of Surface Physics, Institute of Nanoelectronics and Quantum Computing, and Department of Physics, Fudan University, Shanghai 200433, China; (2) Shanghai Buchou Quantum Technology Co., Ltd.} \and Xinyang Yu \and Xiaopeng Li\thanks{Corresponding author; Email: xiaopeng\_li@fudan.edu.cn}}
\date{\today}

\begin{document}
\maketitle

\begin{abstract}
We prove unconditionally that the spontaneous magnetization vanishes at the critical inverse temperature ($m_+(\beta_c)=0$) on $\mathbb{Z}^d$, $d \ge 3$, for nearest-neighbor and reflection-positive finite-range classical $XY$ models satisfying an integrable infrared bound, nearest-neighbor Villain models, and nearest-neighbor complex scalar $O(2)$ $\phi^4_d$ ($g>0$, $\mu\in\mathbb{R}$) and log-concave square-radius ferromagnets with super-Gaussian tails. For classical $XY$ models with arbitrary translation-invariant finite-range ferromagnetic couplings in dimensions $d \ge 2$, we establish a qualitative bridge theorem: decay of the free-boundary two-point function implies $m_+(\beta)=0$ and $G_\beta^+=G_\beta^{\mathrm{free}}$. In $d \ge 3$, combining this bridge with a zero-mode-safe infrared bound yields $m_+(\beta_c)=0$, zero latent heat, coincidence and extremality of the unique translation-invariant critical Gibbs state $\pi = \mu_{\beta_c}^+ = \mu_{\beta_c}^{\mathrm{free}}$, global $SO(2)$-invariance and uniform two-point decay of every critical Gibbs state without assuming translation invariance, single-mode neutral Fourier rigidity on connected interaction graphs, and convergence along arbitrary closed-semicircle boundary sequences. The classical $XY$ and complex scalar theorems rely on matched-flow trajectory deletion with simplex marks and amplitude FKG inequalities, extending directly to unbounded spins via exact radial mass shifting and cavity compactness. The Villain theorem uses a nonnegative double-layer mirror-chord pairing representation, the deterministic planar-bipartite inequality $W^2 \le 2VW + 4VX$, and zero asymptotic velocity of infinite trajectories. Sharpness boundaries against non-amenable Cayley trees and first-order nonlinear $O(2)$ models are proved in the appendix.
\end{abstract}

\tableofcontents

\input{sections/sec1_intro}
\input{sections/sec2_prelims}
\input{sections/sec3_bridge}
\input{sections/sec4_gibbs}
\input{sections/sec5_villain}
\input{sections/sec6_phi4}

\appendix
\input{sections/appA_sharpness}

\section*{Acknowledgments}
During the preparation of this work, AI reasoning and coding models (Google Gemini and OpenAI Codex) were used extensively for proof exploration, drafting and revising the LaTeX manuscript, multi-instance mathematical auditing, and writing the auxiliary deterministic Python verification script. The human authors formulated the problem and objectives and have reviewed the statements of the main theorems, the overall proof architecture, the literature comparison, and the outputs of the auxiliary verification script; however, not every line-by-line technical derivation in the full manuscript has yet been independently verified by a human reader. The authors share this manuscript transparently to invite community scrutiny and independent verification.

\end{document}

%% file: sections/sec1_intro.tex
\section{Introduction and Main Results}\label{sec:intro}

\subsection{The continuity problem}

In the classical plane rotator ($XY$) model on $\Z^d$, $d\ge 3$, the existence of spontaneous magnetization at sufficiently low temperatures follows from the infrared bound of Fr\"ohlich, Simon, and Spencer~\cite{FSS76}. That estimate controls the nonconstant Fourier modes of the spin field, leaving open the behavior of the constant mode at the critical inverse temperature $\beta_c$. Equivalently, one compares two natural infinite-volume Gibbs constructions: the $O(2)$-invariant free-boundary state obtained by retaining only internal couplings in expanding volumes, and the positive-boundary state obtained by aligning all exterior spins in a common direction to detect spontaneous magnetization. Whether these two states coincide at $\beta_c$---and hence whether the spontaneous magnetization vanishes continuously at the onset of magnetic order---has remained a central problem of rigorous statistical mechanics.

For the ferromagnetic Ising model, Aizenman, Duminil-Copin, and Sidoravicius~\cite{ADCS15} established a general free-boundary criterion for continuity of the spontaneous magnetization via the random-current switching lemma. For real one-component $\varphi^4_d$ lattice fields, Gunaratnam, Panagiotis, Panis, and Severo~\cite{GPPS26} recently developed a random tangled-current representation to prove continuity of the phase transition and characterize translation-invariant Gibbs measures. By contrast, for continuous $O(2)$ spins the Fourier expansion yields integer-valued directed flows whose two-replica switching involves multigraph orientation ratios that decay exponentially even along a path, defeating Ising-type switching. Likewise, in the complex two-component $O(2)$ $\phi^4_d$ model, $|\phi|^4=(X^2+Y^2)^2$ couples the two components via $2gX^2Y^2$ alongside continuous angular degrees of freedom, precluding scalar tangled-current switching and requiring a distinct deletion mechanism. For conditional three-dimensional $XY$ continuity under a finite-loop assumption, see~\cite{Zho25}; for random-cluster and loop representations of Villain, $XY$, and generalized plane-rotator models, see~\cite{DF22,Pla26}.

Continuous $O(2)$ symmetry and reflection positivity do not by themselves force a continuous phase transition. As proved by van Enter and Shlosman~\cite{vES02,vES05}, ferromagnetic $O(2)$-invariant plane-rotator models with sufficiently nonlinear pair interactions exhibit first-order ordered/disordered phase coexistence while remaining reflection positive and satisfying the Ginibre correlation inequalities; as proved self-containedly in~\Cref{prop:nonlinear} (\Cref{app:sharpness}), in dimensions $d\ge 3$ this yields strictly positive critical magnetization $m_+(\beta_c)>0$ and positive latent heat. Any unconditional continuity proof must therefore harness microscopic properties specific to the classical $XY$, Villain, and complex scalar $\phi^4_d$ interactions. In this paper we prove a qualitative finite-range free-boundary bridge theorem for classical $XY$ models in all dimensions $d\ge 2$ without reflection positivity, deduce unconditional continuity, absence of latent heat, and critical Gibbs-state rigidity in $d\ge 3$, and prove unconditional continuity in $d\ge 3$ for the Villain model and unbounded complex scalar $O(2)$ $\phi^4_d$ and log-concave radial models.

\paragraph{Note on concurrent December 2026 preprints.}
During the final preparation of this manuscript, two concurrent preprints appeared on Hexagon~\cite{Barez26,Goel26} treating critical continuity and uniqueness of translation-invariant critical Gibbs states for nearest-neighbor classical unit-sphere $O(N)$ models in $d\ge 3$ (via Lee--Yang analyticity~\cite{Barez26} and via quantile coupling to the Ising random-current criterion~\cite{Goel26}); see also our companion analytic work~\cite{CYL26} developing round Lorentz-cone Lee--Yang theory for classical $O(N)$ and quantum $XY$ ferromagnets. The present paper was developed independently using a purely combinatorial matched-flow and double-layer mirror-chord framework specific to $O(2)$ symmetry; beyond the nearest-neighbor classical $XY$ model, it establishes the reflection-positivity-free finite-range $XY$ bridge in all dimensions $d\ge 2$ (\Cref{thm:B}), arbitrary-Gibbs $SO(2)$-invariance, single-mode neutral rigidity, and closed-semicircle convergence without translation invariance (\Cref{thm:A}(iv)--(v)), unconditional continuity for the $d\ge 3$ Villain model (\Cref{thm:C}), and unconditional continuity for unbounded complex scalar $O(2)$ $\phi^4_d$ and log-concave radial models (\Cref{thm:D}).

\subsection{Model definitions and notation}

Let $d\ge 2$, and let $J=(J_z)_{z\in\Z^d}$ be a translation-invariant, finite-range ferromagnetic coupling satisfying
\begin{equation}\label{eq:J-assump}
J_0=0,\qquad
J_z=J_{-z}\ge 0,\qquad
\bigl|\{z\in\Z^d:J_z>0\}\bigr|<\infty.
\end{equation}
We write $S_x=(\cos\theta_x,\sin\theta_x)$ with $\theta_x\in\T=\R/2\pi\Z$, and denote normalized Haar measure on $\T$ by $\dd\omega(\theta)=\dd\theta/(2\pi)$. The interaction graph has vertex set $\Z^d$ and an edge $\{x,y\}$ whenever $J_{y-x}>0$.

For a finite set $\Lambda\subset\Z^d$, the partition function with free boundary conditions and dimensionless external field $h\in\R$ is
\begin{equation}\label{eq:Z-free}
Z_{\Lambda}^{\mathrm{free}}(\beta,h)
=
\int
\exp\left\{
\beta\sum_{\{x,y\}\subset\Lambda}
J_{y-x}S_x\cdot S_y
+h\sum_{x\in\Lambda}\cos\theta_x
\right\}
\prod_{x\in\Lambda}\dd\omega(\theta_x),
\end{equation}
where each unordered pair $\{x,y\}\subset\Lambda$ appears once in the sum. For a fixed exterior configuration $\eta=(\eta_y)_{y\notin\Lambda}$, the partition function $Z_\Lambda^\eta(\beta,h)$ is defined by adding to the exponent in~\eqref{eq:Z-free} the boundary term
\begin{equation}\label{eq:ext-bc}
\beta
\sum_{\substack{x\in\Lambda\\y\notin\Lambda}}
J_{y-x}\cos(\theta_x-\eta_y).
\end{equation}
The choice $\eta_y=0$ for all $y\notin\Lambda$ is denoted by the superscript $+$.

The thermodynamic pressure is
\begin{equation}\label{eq:pressure}
p(\beta,h)
=
\lim_{\Lambda\uparrow\Z^d}
\frac{1}{|\Lambda|}\log Z_\Lambda^b(\beta,h),
\end{equation}
where the limit is taken along cubes with free, periodic, or arbitrary fixed boundary conditions $b$; its existence and independence of the boundary condition are verified in~\Cref{sec:prelim}. We define the spontaneous magnetization and critical inverse temperature by
\begin{equation}\label{eq:m-betac}
m_+(\beta)=\partial_h^+ p(\beta,0),
\qquad
\beta_c=\inf\{\beta\ge 0: m_+(\beta)>0\},
\end{equation}
with the convention $\inf\varnothing=\infty$. At zero external field, the finite-volume free and positive-boundary measures converge weakly to infinite-volume Gibbs states $\mu_\beta^{\mathrm{free}}$ and $\mu_\beta^+$, and we verify in~\Cref{sec:prelim} the identity
\begin{equation}\label{eq:m-plus-id}
m_+(\beta)=\mu_\beta^+(\cos\theta_0).
\end{equation}
We write the corresponding two-point functions as
\begin{equation}\label{eq:G-def}
G_\beta^b(x,y)
=
\mu_\beta^b(S_x\cdot S_y)
=
\mu_\beta^b\bigl(\cos(\theta_x-\theta_y)\bigr),
\qquad b\in\{\mathrm{free},+\}.
\end{equation}

Let $\mathcal{G}_\beta$ denote the set of zero-field infinite-volume Gibbs states for the interaction~\eqref{eq:J-assump}, and let $\mathcal{G}_\beta^{\mathrm{ti}}$ be its translation-invariant subset. For a finitely supported integer-valued function $q:\Z^d\to\Z$, define
\begin{equation}\label{eq:chi-def}
\chi_q(\theta)=\exp\left(i\sum_{x\in\Z^d}q_x\theta_x\right),
\qquad
C_q=\RePart\chi_q,
\qquad
Q(q)=\sum_{x\in\Z^d}q_x.
\end{equation}
We call $q$ \emph{neutral} if $Q(q)=0$.

The nearest-neighbor model corresponds to $J_{\pm e_j}=1$ for $1\le j\le d$ and all other couplings zero. For finite-range interactions, define the Fourier multiplier
\begin{equation}\label{eq:lambdaJ}
\lambda_J(k)
=
\sum_{z\in\Z^d} J_z\bigl(1-\cos(k\cdot z)\bigr),
\qquad k\in[-\pi,\pi]^d.
\end{equation}
By the \emph{integrable infrared bound} we mean a periodic-torus estimate of the form
\begin{equation}\label{eq:IR-hyp}
\widehat{G}_{\beta,N}^{\mathrm{per}}(k)
\le \frac{C_\beta}{\lambda_J(k)}
\quad\text{whenever }\lambda_J(k)>0,
\qquad
\int_{[-\pi,\pi]^d}\frac{1}{\lambda_J(k)}
\,\frac{\dd k}{(2\pi)^d}<\infty,
\end{equation}
where $C_\beta$ is locally bounded for $0<\beta<\infty$, uniformly in all sufficiently large even side lengths $N$ of the torus. Here $N$ is taken sufficiently large (in particular $N>2R_J$, where $R_J=\max\{|z|:J_z>0\}$); for the nearest-neighbor model, this holds for every even $N\ge 4$, or for every even $N\ge 2$ when periodic bonds are counted with multiplicity $(x,j)$. The normalization of $\widehat{G}_{\beta,N}^{\mathrm{per}}(k)$ is specified in~\Cref{sec:prelim}; for the nearest-neighbor classical $XY$ model one may take $C_\beta=2/\beta$.

For the nearest-neighbor Villain model on $\Z^d$, the edge weight at inverse temperature $\beta>0$ is the periodic heat kernel
\begin{equation}\label{eq:Villain-weight}
W_\beta(t)
=
\sum_{n\in\Z}e^{-n^2/(2\beta)}e^{int}
=
\sqrt{2\pi\beta}
\sum_{\ell\in\Z}
\exp\left\{-\frac{\beta}{2}(t-2\pi\ell)^2\right\},
\qquad \beta>0.
\end{equation}
We extend this edge weight continuously to $\beta=0$ by setting $W_0(t)\equiv 1$; indeed, $\sup_t|W_\beta(t)-1|\le 2\sum_{n\ge 1}e^{-n^2/(2\beta)}\to 0$ as $\beta\downarrow 0$. The finite-volume Villain measure is given by the product of edge weights $W_\beta(\theta_x-\theta_y)$ over nearest-neighbor edges, weighted by the field factor $\exp(h\sum_x\cos\theta_x)$ and product Haar measure. Using~\eqref{eq:pressure} and~\eqref{eq:m-betac} with this partition function, we denote the resulting spontaneous magnetization and critical inverse temperature by $m_+^{\mathrm{V}}(\beta)$ and $\beta_c^{\mathrm{V}}$.

\subsection{Main theorems}

Our first main theorem settles continuity of the spontaneous magnetization, absence of latent heat, and the structure of critical Gibbs states for classical plane rotators in three and higher dimensions.

\begin{maintheorem}[Continuity, absence of latent heat, and critical Gibbs states]\label{thm:A}
Consider the nearest-neighbor ferromagnetic classical $XY$ model on $\Z^d$, $d\ge 3$. The following conclusions hold also for every translation-invariant, reflection-positive, finite-range ferromagnetic classical $XY$ model satisfying~\eqref{eq:IR-hyp}. The critical inverse temperature satisfies $0<\beta_c<\infty$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The spontaneous magnetization is continuous at $\beta_c$, and
\begin{equation}\label{sec1:m-vanish}
m_+(\beta_c)=0.
\end{equation}
\item The pressure is differentiable with respect to $\beta$ at $(\beta_c,0)$:
\begin{equation}\label{sec1:latent}
\partial_\beta^- p(\beta_c,0)
=
\partial_\beta^+ p(\beta_c,0)
=
\frac12\sum_{z\in\Z^d} J_z G_{\beta_c}^{\mathrm{free}}(0,z).
\end{equation}
In particular, the latent heat is zero.
\item The positive- and free-boundary critical Gibbs states coincide. Writing $\pi=\mu_{\beta_c}^+=\mu_{\beta_c}^{\mathrm{free}}$, one has
\begin{equation}\label{sec1:ti-uniq}
\mathcal{G}_{\beta_c}^{\mathrm{ti}}=\{\pi\},
\qquad
\pi\in\ex\mathcal{G}_{\beta_c},
\end{equation}
and $\pi$ is invariant under the simultaneous action of $O(2)$ on the spins.
\item Every $\mu\in\mathcal{G}_{\beta_c}$, without any assumption of translation invariance, is invariant under simultaneous rotations of all spins; equivalently,
\begin{equation}\label{sec1:rot-inv}
\mu(\chi_q)=0 \qquad\text{whenever } Q(q)\ne 0.
\end{equation}
Moreover, for every $x,y\in\Z^d$,
\begin{equation}\label{sec1:unif-decay}
\left|\mu\bigl(e^{i(\theta_x-\theta_y)}\bigr)\right|
\le G_{\beta_c}^{\mathrm{free}}(x,y),
\qquad
\lim_{R\to\infty}\sup_{\mu\in\mathcal{G}_{\beta_c}}\sup_{|x-y|\ge R}
\left|\mu\bigl(e^{i(\theta_x-\theta_y)}\bigr)\right|
=0.
\end{equation}
\item Suppose that the interaction graph is connected. If $\mu\in\mathcal{G}_{\beta_c}$ satisfies
\begin{equation}\label{sec1:rigidity}
|\mu(\chi_q)|=\pi(\chi_q)
\end{equation}
for some nonzero neutral $q$, then $\mu=\pi$. Furthermore, let $\Lambda_n\uparrow\Z^d$, and let $\eta^{(n)}$ be any sequence of boundary configurations for which the exterior spins interacting with $\Lambda_n$ lie in a common closed semicircle (which may depend on $n$). Then
\begin{equation}\label{sec1:semicircle}
\mu_{\Lambda_n,\beta_c}^{\eta^{(n)}} \Longrightarrow \pi.
\end{equation}
\end{enumerate}
\end{maintheorem}

The symmetry~\eqref{sec1:rot-inv} is global $SO(2)$-invariance; full $O(2)$ reflection invariance of an arbitrary critical Gibbs state would require, in addition, that all its neutral Fourier coefficients be real, whereas $O(2)$-invariance of $\pi$ follows directly from its free-boundary construction. Likewise,~\eqref{sec1:ti-uniq} establishes uniqueness among translation-invariant critical Gibbs states and extremality of $\pi$ in $\mathcal{G}_{\beta_c}$, while unrestricted uniqueness $\mathcal{G}_{\beta_c}=\{\pi\}$ remains open; as shown in~\Cref{sec:gibbs}, on a connected interaction graph unrestricted uniqueness is equivalent to the single-edge lower bound~\eqref{eq:open-uniqueness}.

Part~(i) of~\Cref{thm:A} is deduced from a general qualitative bridge theorem valid at every inverse temperature in every dimension $d\ge 2$.

\begin{maintheorem}[Finite-range $XY$ bridge theorem]\label{thm:B}
Let $d\ge 2$, and let $J$ satisfy~\eqref{eq:J-assump}. For every finite $\beta\ge 0$,
\begin{equation}\label{sec1:bridge}
\lim_{|x|\to\infty}G_\beta^{\mathrm{free}}(0,x)=0
\quad\Longrightarrow\quad
\begin{cases}
m_+(\beta)=0,\\[2pt]
G_\beta^+(x,y)=G_\beta^{\mathrm{free}}(x,y)
&\text{for all } x,y\in\Z^d.
\end{cases}
\end{equation}
\end{maintheorem}

Neither reflection positivity nor connectivity of the interaction graph is assumed in~\Cref{thm:B}. The hypothesis is purely qualitative, requiring no summability or decay rate for $G_\beta^{\mathrm{free}}$.

Our third main theorem proves unconditional continuity for the Villain model in three and higher dimensions.

\begin{maintheorem}[Continuity for the Villain model]\label{thm:C}
For the nearest-neighbor Villain model on $\Z^d$, $d\ge 3$,
\begin{equation}\label{sec1:villain-cont}
m_+^{\mathrm{V}}(\beta_c^{\mathrm{V}})=0,
\end{equation}
and the spontaneous magnetization is continuous at $\beta_c^{\mathrm{V}}$.
\end{maintheorem}

The proof of~\Cref{thm:C} in~\Cref{sec:villain} also furnishes a second, independent proof of~\eqref{sec1:m-vanish} for the nearest-neighbor classical $XY$ model. The pressure differentiability and critical Gibbs-state classification of~\Cref{thm:A} are established here for the classical $XY$ interaction.

Finally, we extend the free-boundary continuity criterion and unconditional critical continuity directly to unbounded complex scalar $O(2)$ field theories. On a finite box $\Lambda\subset\Z^d$ with nearest-neighbor edge set $E_\Lambda$, complex spins $\phi_x=X_x+iY_x=\sqrt{t_x}\,e^{i\theta_x}$ interact through $\beta\sum_{\{x,y\}\in E_\Lambda}\RePart(\phi_x\overline{\phi_y})+h\sum_{x\in\Lambda}\RePart\phi_x$ with product single-site measure $\prod_{x\in\Lambda}\dd\rho(\phi_x)$, defining $p(\beta,h)$, $m_+(\beta)=\partial_h^+p(\beta,0)$, $\beta_c=\inf\{\beta\ge 0:m_+(\beta)>0\}$, and $G_\beta^{\mathrm{free}}(x,y)$ as in~\Cref{sec:phi4}.

\begin{maintheorem}[Continuity for complex scalar $O(2)$ $\phi^4_d$ and log-concave radial models]\label{thm:D}
Let $d\ge 3$, and consider the nearest-neighbor ferromagnetic complex scalar model on $\Z^d$ with single-site measure $\dd\rho(\phi)=\nu(\dd t)\,\dd\theta/(2\pi)$, $t=|\phi|^2$, external field $h\sum_x\RePart\phi_x$, and free-boundary two-point function $G_\beta^{\mathrm{free}}(x,y)=\langle\RePart(\phi_x\overline{\phi_y})\rangle_\beta^{\mathrm{free}}$ as defined in~\Cref{sec:phi4}. Suppose that either
\begin{equation}\label{sec1:phi4-quartic}
\nu(\dd t)
=
\frac{e^{-gt^2-\mu t}\,\dd t}{\int_0^\infty e^{-gu^2-\mu u}\,\dd u},
\qquad g>0,\quad \mu\in\R,
\end{equation}
or, more generally, that $\nu(\dd t)=f(t)\,\dd t$, where $f$ is log-concave on $[0,\infty)$, $M_1=\int_0^\infty t\,\nu(\dd t)>0$, and
\begin{equation}\label{sec1:phi4-mom}
\int e^{a|\phi|^2}\,\dd\rho(\phi)<\infty
\qquad\text{for every } a>0.
\end{equation}
Then $0<\beta_c<\infty$, and for every finite $\beta\ge 0$,
\begin{equation}\label{sec1:phi4-bridge}
\lim_{|x|\to\infty}G_\beta^{\mathrm{free}}(0,x)=0
\quad\Longrightarrow\quad
m_+(\beta)=0.
\end{equation}
In particular, $m_+(\beta_c)=0$ and $\lim_{\beta\downarrow\beta_c}m_+(\beta)=0$.
\end{maintheorem}

\Cref{thm:D} is proved in~\Cref{sec:phi4} directly for unbounded complex spins without passing through a Griffiths--Simon approximation: deleting a marked ghost trajectory shifts the quartic mass parameter from $\mu$ to $\mu+2gs_x$ independently at visited sites, while the Gaussian boundary $g=0$ loses strict deletion positivity identically. For unbounded quartic spins without growth constraints, vanishing thermodynamic magnetization $m_+(\beta_c)=0$ does not rule out pathological boundary-driven states: as constructed explicitly in~\Cref{rem:nontempered-dlr} of~\Cref{sec:phi4}, there exist non-tempered, non-translation-invariant critical DLR states with strictly positive local expectations $\E[\RePart\phi_x]>0$, so unrestricted critical DLR uniqueness fails for this unbounded quartic specification; any restricted uniqueness question must exclude such growing profiles (for instance, by imposing temperedness, within which uniqueness remains open).

\subsection{Sharpness boundaries and proof architecture}

Two sharp counterexample regimes, proved in full in~\Cref{app:sharpness}, clarify the geometric and structural boundaries of~\Cref{thm:A,thm:B,thm:C,thm:D}. On the non-amenable three-regular Cayley tree $T_3$, the nearest-neighbor classical $XY$ model satisfies $G_\beta^{\mathrm{free}}(x,y)=(I_1(\beta)/I_0(\beta))^{d_T(x,y)}$ at every finite $\beta>0$, yet wired positive-boundary magnetization is strictly positive whenever $2I_1(\beta)>I_0(\beta)$ (\Cref{prop:tree}), illustrating the essential role of amenable volume growth and subexponential walk-endpoint counts on $\Z^d$. On $\Z^d$ ($d\ge 3$), the $O(2)$-invariant nearest-neighbor nonlinear interactions $-\Psi_p(\theta_x-\theta_y)$ with
\begin{equation}\label{eq:Psip}
\Psi_p(t)=\left(\frac{1+\cos t}{2}\right)^p
\end{equation}
are reflection positive and satisfy the Ginibre inequalities for all integers $p\ge 1$, yet exhibit first-order ordered/disordered phase coexistence for large $p$~\cite{vES02,vES05}, yielding $m_+(\beta_c)>0$ and positive latent heat in every fixed dimension $d\ge 3$ for all $p\ge p_0(d)$ (\Cref{prop:nonlinear}). For every integer $p\ge 2$ and every $\beta>0$, conditional independence of the two Ising sign systems, independent unit-charge factorial deletion, and the nonnegative double-layer cosine expansion all fail; moreover, the amplitude FKG lattice condition fails for suitable finite-volume parameters, and on a single free edge $G^{(2)}>(G^{(1)})^2$ for all sufficiently small $\beta>0$ (\Cref{prop:nonlinear}, summarized alongside the four-model comparison table in~\Cref{app:sharpness}).

Our proofs are organized around unified preliminaries and two distinct probabilistic-geometric engines. In~\Cref{sec:prelim}, we collect the Ginibre inequalities, the two-replica orientation identity, the FKG lattice condition for the squared spin amplitudes $u_x=\cos^2\theta_x$ (which implies the transverse comparison $0\le\langle\sin\theta_x\sin\theta_y\rangle_\Lambda^+\le\frac12 G_{\Lambda,\beta}^{\mathrm{free}}(x,y)$), and the thermodynamic pressure and magnetization identities. We then establish critical free-boundary decay $G_{\beta_c}^{\mathrm{free}}(0,x)\to 0$ (\Cref{prop:free-decay}) by taking periodic thermodynamic limits strictly below $\beta_c$---where pressure convexity eliminates the periodic zero-mode mass---transferring the integrable infrared bound to the free-boundary two-point function, and only then passing monotonically as $\beta\uparrow\beta_c$.

The first engine, \emph{matched-flow radius depletion with simplex marks}, is developed in~\Cref{sec:bridge} to prove~\Cref{thm:B} and~\Cref{thm:A}(i). In the directed-flow expansion with a ghost vertex $g$ carrying the boundary field, matching incoming and outgoing edge copies at physical vertices partitions the flow into closed loops and ghost-to-ghost trajectories. If $L_x$ counts distinct ghost trajectories visiting $x$, then $\langle\cos(2\theta_x)\rangle_\Lambda^+=\E^+[L_x/(L_x+1)]$ and $\langle\cos(4\theta_x)\rangle_\Lambda^+=\E^+[L_x(L_x-1)/((L_x+1)(L_x+2))]$. Attaching simplex-distributed marks to the matched visits reduces deleting a collection of marked visits to shrinking the spin radii to $\rho_x=\sqrt{1-s_x}$, governed by the nonnegative, coordinatewise nondecreasing log-ratio deficit $D(s)=\log(Z^+(0)/Z^0(0))-\log(Z^+(s)/Z^0(s))$. Under the simultaneous assumptions $G_\beta^{\mathrm{free}}(0,x)\to 0$ and $m_+(\beta)>0$, amplitude FKG and fourth-moment charge transfer force a positive density of doubly visited interior sites, yielding a linear lower bound $\mathcal{M}_n[D(s_n)]\ge c\lfloor n/L\rfloor$ along $n$-visit ghost trajectory segments; conversely, exact deletion reindexing and polynomial walk-endpoint growth in $\Z^d$ cap $\mathcal{M}_n[D(s_n)]\le C'(1+\log(n+1))$, a contradiction. The same deletion identity establishes $0\le G_{\Lambda,\beta}^+(x,y)-G_{\Lambda,\beta}^{\mathrm{free}}(x,y)\le \langle\cos\theta_x\rangle_\Lambda^+\langle\cos\theta_y\rangle_\Lambda^+$.

In~\Cref{sec:phi4}, this matched-flow deletion engine is transferred directly to unbounded complex scalar $\phi^4_d$ and log-concave radial models to prove~\Cref{thm:D}. For a continuous radial prior $\nu(\dd t)=f(t)\,\dd t$, deleting marked visits of total simplex weight $s_x$ at site $x$ replaces $f(t)$ by the shifted density $f(t+s_x)/\overline{F}(s_x)$, which for quartic $\phi^4_d$ shifts the mass parameter $\mu\mapsto\mu+2gs_x$ independently across visited sites. Uniform exponential moment bounds under all admissible shifts allow us to establish uniform positivity of the local deletion cost via cavity-function compactness combined with multivariate Laplace uniqueness (in the quartic case) and strict likelihood-ratio shift comparison (in the general log-concave case), before verifying the unbounded reflection-positivity infrared bound and isolating the Gaussian boundary $g=0$ and non-tempered critical DLR states (\Cref{rem:nontempered-dlr}).

\Cref{sec:gibbs} derives~\Cref{thm:A}(ii)--(v) from~\Cref{thm:B} and~\Cref{prop:free-decay}. Equality $G_{\beta_c}^+=G_{\beta_c}^{\mathrm{free}}$ merges the one-sided $\beta$-derivatives of the pressure to eliminate latent heat. Ghost-trajectory deletion for charged observables gives $Q(q)\langle\chi_q\rangle_\Lambda^+\le\sum_x q_x^+\langle\cos\theta_x\rangle_\Lambda^+$ for $Q(q)>0$, which combined with $|\mu(\chi_q)|\le\mu_\beta^+(C_q)$ yields global $SO(2)$-invariance and uniform two-point decay for every $\mu\in\mathcal{G}_{\beta_c}$. Differentiating the universal upper bound under small perturbations of positive couplings and analyzing the null space of the positive-semidefinite two-replica bilinear form propagate equality from any nonzero neutral mode throughout a connected interaction graph, establishing $\mathcal{G}_{\beta_c}^{\mathrm{ti}}=\{\pi\}$, extremality $\pi\in\ex\mathcal{G}_{\beta_c}$, single-mode rigidity, closed-semicircle convergence, and the open uniqueness criterion~\eqref{eq:open-uniqueness}.

The second engine, \emph{double-layer mirror-chord pairings}, is developed in~\Cref{sec:villain} to prove~\Cref{thm:C} (and independently recover~\eqref{sec1:m-vanish} for nearest-neighbor classical $XY$). Pairing a positive-field replica with a zero-field replica through $\theta=a-b$, $\theta'=a+b$ and invoking the Jacobi product for~\eqref{eq:Villain-weight} produces a nonnegative measure on paired loops in two layers. Visits to a vertex $x$ and its mirror image $\bar{x}$ on the same loop form chords on its parameter circle; local zero-net-loop reconnections convert hypothetical critical magnetization into a positive density of structured chord pairs whose count $W$, distinct segment count $V$ (obtained by partitioning the finitely many disjoint parameter circles into pairwise disjoint consecutive trajectory segments so that each selected endpoint belongs to a unique segment), and inter-pair crossing count $X$ satisfy the deterministic planar-bipartite inequality $W^2\le 2VW+4VX$. Zero asymptotic velocity of infinite pairing trajectories in the local limit keeps $\E V$ asymptotically negligible relative to the volume ($O(R^2/M)$ in $d=3$), while the Villain reflection-positivity infrared bound and the second-harmonic inequality $G^{\mathrm{free},(2)}\le(G^{\mathrm{free}})^2$ bound $\E X$ ($O(R^4)$ in $d=3$), forcing $\limsup_{R\to\infty}\E W/R^3\le C/\sqrt{M}\to 0$ as $M\to\infty$ and yielding a contradiction even in the borderline dimension $d=3$.

%% file: sections/sec2_prelims.tex
\section{Preliminaries, Amplitude FKG, and Critical Free-Boundary Decay}\label{sec:prelim}

\subsection{Finite-volume notation}\label{sec2:sub-fv}

Let $V$ be a finite set, let $E$ be a set of unordered pairs of vertices of $V$, and let $K_e\ge 0$ and $a_x\ge 0$. We denote by $\langle\cdot\rangle_{K,a}$ expectation with respect to the probability measure
\begin{equation}\label{sec2:fv-measure}
\frac{1}{Z(K,a)}
\exp\left\{
\sum_{\{x,y\}\in E}K_{xy}\cos(\theta_x-\theta_y)
+\sum_{x\in V}a_x\cos\theta_x
\right\}
\prod_{x\in V}\dd\omega(\theta_x).
\end{equation}
The free-boundary model has $a=0$. In a finite lattice volume $\Lambda\subset\Z^d$ at zero applied field, the positive-boundary model has
\begin{equation}\label{sec2:fv-Ka}
K_{xy}=\beta J_{y-x},\qquad
a_x=\beta\sum_{y\notin\Lambda}J_{y-x}.
\end{equation}
A uniform applied field $h$ adds $h$ to each $a_x$.

We shall also use partition functions with variable spin radii. For $s\in[0,1]^V$, set
\begin{equation}\label{sec2:radii}
\rho_x=\sqrt{1-s_x},\qquad
K_{xy}(s)=K_{xy}\rho_x\rho_y,\qquad
a_x(s)=a_x\rho_x,
\end{equation}
and write
\begin{equation}\label{sec2:Z-s}
Z^+(s)=Z(K(s),a(s)),\qquad
Z^0(s)=Z(K(s),0).
\end{equation}
The superscript $0$ denotes the free system with the same internal couplings. The corresponding expectations are denoted by $\langle\cdot\rangle_s^+$ and $\langle\cdot\rangle_s^0$. For $j\ge 1$, put
\begin{equation}\label{sec2:HG-def}
\begin{aligned}
H_j(s,x)&=\langle\cos(j\theta_x)\rangle_s^+,\\
G_j^b(s;x,y)&=\langle\cos(j(\theta_x-\theta_y))\rangle_s^b,
\qquad b\in\{0,+\}.
\end{aligned}
\end{equation}
We suppress $s$ when all its coordinates are zero.

\subsection{Ginibre inequalities and boundary comparisons}\label{sec2:sub-ginibre}

We record the forms of the Ginibre inequalities~\cite{Gin70} needed throughout the paper.

\begin{lemma}[Ginibre inequalities]\label{lem:ginibre}
Let $\mathcal{A}$ be a finite family of integer vectors on $V$, and let
\begin{equation}\label{sec2:gin-meas}
\dd\mu(\theta)=
\frac{1}{Z}\exp\left\{\sum_{\alpha\in\mathcal{A}}
K_\alpha\cos(\alpha\cdot\theta)\right\}
\prod_{x\in V}\dd\omega(\theta_x),
\qquad K_\alpha\ge 0.
\end{equation}
For all integer vectors $p,q$ on $V$,
\begin{equation}\label{sec2:gin-ineq}
\langle C_p\rangle\ge 0,\qquad
\Cov(C_p,C_q)\ge 0.
\end{equation}
Consequently $\langle C_p\rangle$ is nondecreasing in every $K_\alpha$.

For the ferromagnetic pair interaction with arbitrary fixed exterior configuration $\eta$, one has
\begin{equation}\label{sec2:gin-bdry}
\left|\langle\chi_p\rangle_\Lambda^\eta\right|
\le\langle C_p\rangle_\Lambda^+.
\end{equation}
The same comparison holds in the presence of a common nonnegative field in the first coordinate.

Finally, for the partition functions~\eqref{sec2:Z-s}, let
\begin{equation}\label{sec2:FD-def}
F(s)=\log Z^+(s)-\log Z^0(s),\qquad
D(s)=F(0)-F(s).
\end{equation}
Then
\begin{equation}\label{sec2:D-mono}
s\le s'
\quad\Longrightarrow\quad
0\le D(s)\le D(s').
\end{equation}
\end{lemma}

\noindent\emph{Proof strategy.}
Nonnegativity of cosine expectations follows from the nonnegative Fourier coefficients of $e^{K\cos t}$, while covariance nonnegativity and the boundary comparison~\eqref{sec2:gin-bdry} follow from the Haar-preserving two-replica change of variables $\theta=u\pm v$, which expands the joint weight as a nonnegative sum of squares. Coordinatewise monotonicity of $D(s)$ then follows by differentiating $\log(Z(K,a)/Z(K,0))$ in the couplings and fields.

\begin{proof}
The Fourier coefficients of $e^{K\cos t}$ are nonnegative for $K\ge 0$, as follows by expanding
\[
e^{K\cos t}=
\exp\left(\frac{K}{2}e^{it}\right)
\exp\left(\frac{K}{2}e^{-it}\right).
\]
Products of functions with nonnegative Fourier coefficients have the same property. Integration against $\chi_p$ selects one such coefficient, proving the first assertion of~\eqref{sec2:gin-ineq}.

Let $W(\theta)$ denote the exponential in~\eqref{sec2:gin-meas}. With $\dd\omega_V$ the product Haar measure, the covariance of two real observables satisfies
\begin{equation}\label{sec2:cov-id}
\begin{aligned}
2Z^2\Cov(f,g)
={}&\iint
\bigl[f(\theta)-f(\theta')\bigr]
\bigl[g(\theta)-g(\theta')\bigr]\\
&\hspace{12mm}\cdot W(\theta)W(\theta')
\,\dd\omega_V(\theta)\,\dd\omega_V(\theta').
\end{aligned}
\end{equation}
Make the substitution $\theta=u+v$, $\theta'=u-v$. The map $(u,v)\mapsto(u+v,u-v)$ is a surjective homomorphism of compact tori, so it sends normalized Haar measure to normalized Haar measure; in particular, its finite covering multiplicity contributes no factor to the integral.

For $f=C_p$ and $g=C_q$, the two differences in~\eqref{sec2:cov-id} become $-2\sin(p\cdot u)\sin(p\cdot v)$ and $-2\sin(q\cdot u)\sin(q\cdot v)$, while the product of weights becomes
\[
\exp\left\{
2\sum_{\alpha\in\mathcal{A}}
K_\alpha\cos(\alpha\cdot u)\cos(\alpha\cdot v)
\right\}.
\]
Expanding this exponential yields
\begin{equation}\label{sec2:cov-exp}
\begin{aligned}
\Cov(C_p,C_q)
={}&\frac{2}{Z^2}
\sum_{\boldsymbol{n}\ge 0}
\prod_{\alpha\in\mathcal{A}}
\frac{(2K_\alpha)^{n_\alpha}}{n_\alpha!}\\
&\quad\cdot
\left[
\int
\sin(p\cdot u)\sin(q\cdot u)
\prod_{\alpha\in\mathcal{A}}
\cos(\alpha\cdot u)^{n_\alpha}
\,\dd\omega_V(u)
\right]^2.
\end{aligned}
\end{equation}
Every summand is nonnegative, and absolute convergence follows from finiteness of $\mathcal{A}$ and boundedness of the trigonometric functions. This proves the second assertion of~\eqref{sec2:gin-ineq}. Differentiating $\langle C_p\rangle$ with respect to $K_\alpha$ gives $\Cov(C_p,C_\alpha)$, proving monotonicity.

For~\eqref{sec2:gin-bdry}, take one replica with positive boundary conditions and a second with exterior configuration $\eta$. Denote their angles by $\theta$ and $\varphi$, and put $\theta=u-v$, $\varphi=u+v$. An internal edge contributes $2K_{xy}\cos(u_x-u_y)\cos(v_x-v_y)$ to the joint exponent, while an edge from $x\in\Lambda$ to $y\notin\Lambda$ contributes
\[
K_{xy}\bigl\{\cos\theta_x+\cos(\varphi_x-\eta_y)\bigr\}
=
2K_{xy}\cos(u_x-\eta_y/2)\cos(v_x-\eta_y/2).
\]
A common nonnegative field yields terms of the same form with $\eta_y=0$. Thus the joint weight in the new variables takes the form
\[
\mathcal{W}(u,v)=
\exp\left\{\sum_j c_j f_j(u)f_j(v)\right\},
\qquad c_j\ge 0,
\]
with real bounded functions $f_j$. For every bounded real function $A$, expanding the exponential gives
\begin{equation}\label{sec2:two-rep-pos}
\iint A(u)A(v)\mathcal{W}(u,v)
\,\dd\omega_\Lambda(u)\,\dd\omega_\Lambda(v)
=
\sum_{\boldsymbol{n}\ge 0}
\prod_j\frac{c_j^{n_j}}{n_j!}
\left[\int A(u)\prod_j f_j(u)^{n_j}
\,\dd\omega_\Lambda(u)\right]^2
\ge 0.
\end{equation}
Choosing $A(u)=\sin(p\cdot u-t/2)$ and using $2A(u)A(v)=C_p(\theta)-\cos(p\cdot\varphi-t)$ yields $\langle C_p\rangle_\Lambda^+\ge \RePart(e^{-it}\langle\chi_p\rangle_\Lambda^\eta)$. Taking the supremum over $t\in\R$ proves~\eqref{sec2:gin-bdry}.

For~\eqref{sec2:D-mono}, regard the internal couplings and field strengths as independent variables in $\mathcal{F}(K,a)=\log Z(K,a)-\log Z(K,0)$. For $e=\{x,y\}$, monotonicity in the fields gives
\[
\partial_{K_e}\mathcal{F}
=
\langle\cos(\theta_x-\theta_y)\rangle_{K,a}
-\langle\cos(\theta_x-\theta_y)\rangle_{K,0}
\ge 0,
\]
and $\partial_{a_x}\mathcal{F}=\langle\cos\theta_x\rangle_{K,a}\ge 0$. Increasing $s$ decreases every effective coupling and field in~\eqref{sec2:radii}, so $F(0)\ge F(s)\ge F(s')$ for $s\le s'$. Continuity extends the inequality to the boundary faces of $[0,1]^V$ where some radii vanish.
\end{proof}

\subsubsection*{The two-replica orientation identity}

We record a discrete counterpart of the preceding argument that is used below and illustrates why ordinary graph connectivity gives insufficient information for switching in plane rotators.

Adjoin, when necessary, a ghost vertex $g$ whose angle is fixed equal to $0$. A field of strength $a_x$ is represented by an edge $\{x,g\}$ of coupling $a_x$. For an edge $e=\{x,y\}$ of coupling $K_e$, set $j_e=K_e/2$. Expanding its Boltzmann weight gives
\[
e^{K_e\cos(\theta_x-\theta_y)}
=
\sum_{n_{xy},n_{yx}\ge 0}
\frac{j_e^{n_{xy}+n_{yx}}}{n_{xy}!\,n_{yx}!}
e^{-in_{xy}(\theta_x-\theta_y)}
e^{-in_{yx}(\theta_y-\theta_x)}.
\]
For an assignment $n$ of nonnegative integers to the directed edges, define
\[
\partial n(x)=\sum_y(n_{xy}-n_{yx}),
\qquad
w(n)=\prod_{(x,y)}\frac{j_{\{x,y\}}^{n_{xy}}}{n_{xy}!}.
\]
The unnormalized Fourier coefficient $\mathcal{Z}(q)=Z\langle\chi_q\rangle$ is the sum of $w(n)$ over flows satisfying $\partial n=q$ at the physical vertices, with no divergence constraint at $g$.

For a family $N=(N_e)$ of nonnegative integers, replace every undirected edge $e$ by $N_e$ distinguishable copies, and denote by $A_N(q)$ the number of orientations of these copies having divergence $q$ at the physical vertices. If two replicas have the same edge set and the same coupling on every edge entering the expansion, then
\begin{equation}\label{sec2:two-rep-orient}
\mathcal{Z}(q_1)\mathcal{Z}(q_2)
=
\sum_N
\left(\prod_e\frac{j_e^{N_e}}{N_e!}\right)
A_N(q_1+q_2)A_N(q_1-q_2).
\end{equation}
To verify~\eqref{sec2:two-rep-orient}, fix a reference orientation on each edge. On each labeled copy specify two signs $P,Q\in\{-1,1\}$, and set $R=(P+Q)/2$, $B=(P-Q)/2$. Exactly one of $R,B$ is nonzero, so $(R,B)$ bijectively specifies a color (replica) and an orientation. The constraints $\partial R=q_1$, $\partial B=q_2$ are equivalent to $\partial P=q_1+q_2$, $\partial Q=q_1-q_2$, and summing over allocations of the labeled copies to the two colors and orientations produces precisely the factorials in~\eqref{sec2:two-rep-orient}.

The common-coupling hypothesis in~\eqref{sec2:two-rep-orient} applies to every edge entering its product and orientation counts; in particular, a boundary field present in only one replica cannot be included among the common edges. For a positive-boundary replica and a free replica with identical internal couplings, fix first the directed multiplicities $\ell$ of all ghost edges in the positive replica, with physical divergence $b(\ell)$ and product weight $w_g(\ell)$. Applying~\eqref{sec2:two-rep-orient} to the internal edges alone gives
\begin{equation}\label{sec2:pos-free-orient}
\begin{aligned}
\mathcal{Z}^+(q_1)\mathcal{Z}^0(q_2)
={}&
\sum_{\ell,N}w_g(\ell)
\left(\prod_{e\in E}\frac{j_e^{N_e}}{N_e!}\right)\\
&\quad\cdot
A_N\bigl(q_1+q_2-b(\ell)\bigr)
A_N\bigl(q_1-q_2-b(\ell)\bigr),
\end{aligned}
\end{equation}
where both orientation counts refer exclusively to internal edges. Setting $q=\delta_x-\delta_y$, subtracting~\eqref{sec2:pos-free-orient} for $(q_1,q_2)=(0,q)$ from $(q_1,q_2)=(q,0)$, averaging over reversal of all ghost edges, and using $A_N(a)=A_N(-a)$ yields
\begin{equation}\label{sec2:pos-free-diff}
\begin{aligned}
&Z^+(0)Z^0(0)
\bigl[G_1^+(x,y)-G_1^0(x,y)\bigr]\\
&\quad=
\frac{1}{2}
\sum_{\ell,N}w_g(\ell)
\left(\prod_{e\in E}\frac{j_e^{N_e}}{N_e!}\right)
\bigl[A_N(q-b(\ell))-A_N(-q-b(\ell))\bigr]^2.
\end{aligned}
\end{equation}

For two free replicas,~\eqref{sec2:two-rep-orient} gives
\begin{equation}\label{sec2:free-orient-ratio}
G_1^0(x,y)^2
=
\E_{0,0}\left[\frac{A_N(2q)}{A_N(0)}\right],
\end{equation}
where the weight of $N$ is proportional to $(\prod_e j_e^{N_e}/N_e!)A_N(0)^2$, so the ratio is well defined on the support of the measure. On a path of length $L$ from $x$ to $y$ carrying two labeled copies of each edge, a divergence-free orientation must direct one copy each way across every edge, giving $A_N(0)=2^L$, whereas divergence $2q$ forces both copies to point from $x$ toward $y$, giving $A_N(2q)=1$. Thus the ratio in~\eqref{sec2:free-orient-ratio} equals $2^{-L}$ even though the graph is connected.

\subsubsection*{Infinite-volume limits}

We record several consequences of~\Cref{lem:ginibre}. If $\supp q\subset\Lambda\subset\Lambda'$, then
\begin{equation}\label{eq:vol-mono}
\langle C_q\rangle_\Lambda^0
\le\langle C_q\rangle_{\Lambda'}^0,
\qquad
\langle C_q\rangle_\Lambda^+
\ge\langle C_q\rangle_{\Lambda'}^+.
\end{equation}
For the first inequality, start with the free system on $\Lambda'$ with all couplings joining $\Lambda$ to $\Lambda'\setminus\Lambda$ set to zero and increase them to their original values. For the second, add the field $M\sum_{x\in\Lambda'\setminus\Lambda}\cos\theta_x$ to the positive-boundary exponent on $\Lambda'$; monotonicity holds for every $M\ge 0$, and as $M\to\infty$ the spins in $\Lambda'\setminus\Lambda$ concentrate at angle $0$, yielding the positive-boundary marginal on $\Lambda$.

Both finite-volume measures are invariant under simultaneous reflection $\theta_x\mapsto-\theta_x$, so their sine Fourier coefficients vanish. By~\eqref{eq:vol-mono}, all Fourier coefficients converge along every exhaustion $\Lambda\uparrow\Z^d$, with limits
\begin{equation}\label{sec2:inf-vol-lim}
\begin{aligned}
\mu_\beta^{\mathrm{free}}(C_q)
&=\sup_{\Lambda\supset\supp q}\langle C_q\rangle_{\Lambda,\beta}^0,\\
\mu_\beta^+(C_q)
&=\inf_{\Lambda\supset\supp q}\langle C_q\rangle_{\Lambda,\beta}^+.
\end{aligned}
\end{equation}
Since trigonometric polynomials are uniformly dense in the continuous functions of finitely many angles, compactness and Fourier uniqueness establish weak convergence to $\mu_\beta^{\mathrm{free}}$ and $\mu_\beta^+$. Finite range and continuity of the interaction permit passage to the limit in the DLR equations, so both limits belong to $\mathcal{G}_\beta$; translation covariance of~\eqref{sec2:inf-vol-lim} shows that both belong to $\mathcal{G}_\beta^{\mathrm{ti}}$.

The same argument yields the one-sided continuity identities
\begin{equation}\label{eq:beta-right-cont}
\begin{aligned}
\lim_{\beta'\uparrow\beta}\mu_{\beta'}^{\mathrm{free}}(C_q)
&=\mu_\beta^{\mathrm{free}}(C_q),\\
\lim_{\beta'\downarrow\beta}\mu_{\beta'}^+(C_q)
&=\mu_\beta^+(C_q),
\end{aligned}
\end{equation}
since each finite-volume expectation is continuous and nondecreasing in $\beta$, allowing an interchange of two suprema in the first identity and of two infima in the second.

Finally, if $\mu\in\mathcal{G}_\beta$, conditioning on the exterior of $\Lambda$ and applying~\eqref{sec2:gin-bdry} together with~\eqref{sec2:inf-vol-lim} gives
\begin{equation}\label{eq:dlr-dom}
|\mu(\chi_q)|
\le\lim_{\Lambda\uparrow\Z^d}\langle C_q\rangle_{\Lambda,\beta}^+
=\mu_\beta^+(C_q),
\end{equation}
without any invariance assumption on $\mu$.

\subsection{The amplitude measure}\label{sec2:sub-amp}

For each $x\in V$, write $u_x=\cos^2\theta_x$, $r_x=\sqrt{u_x}$, $t_x=\sqrt{1-u_x}$, and introduce signs $\sigma_x,\tau_x\in\{-1,1\}$ such that
\begin{equation}\label{sec2:amp-sign}
\cos\theta_x=r_x\sigma_x,\qquad
\sin\theta_x=t_x\tau_x,
\end{equation}
the choice of signs when a coordinate vanishes being immaterial. Under normalized Haar measure, $u_x$ follows the arcsine law
\begin{equation}\label{sec2:arcsine}
\dd\alpha(u)=\frac{\dd u}{\pi\sqrt{u(1-u)}},
\qquad 0<u<1,
\end{equation}
and conditional on $u_x$ the two signs are independent and uniform. Consequently, under~\eqref{sec2:fv-measure}, conditional on $u=(u_x)_{x\in V}$, the two sign systems are independent Ising models with respective exponents
\begin{equation}\label{sec2:ising-exp}
\begin{aligned}
&\sum_{\{x,y\}\in E}K_{xy}r_xr_y\sigma_x\sigma_y
+\sum_{x\in V} a_xr_x\sigma_x,\\
&\sum_{\{x,y\}\in E}K_{xy}t_xt_y\tau_x\tau_y.
\end{aligned}
\end{equation}
Let $Z_\sigma(u,a)$ and $Z_\tau(u)$ be their partition functions with respect to normalized counting measure on $\{-1,1\}^V$, and let $\nu_{K,a}$ be the law of $u$:
\begin{equation}\label{sec2:amp-law}
\dd\nu_{K,a}(u)
=
\frac{Z_\sigma(u,a)Z_\tau(u)}{Z(K,a)}
\prod_{x\in V}\dd\alpha(u_x).
\end{equation}

We equip $[0,1]^V$ with the coordinatewise order. A probability measure $\nu$ on $[0,1]^V$ is \emph{positively associated} if $\nu(fg)\ge\nu(f)\nu(g)$ for all bounded increasing functions $f,g$, and we write $\nu'\succeq\nu$ if $\nu'(f)\ge\nu(f)$ for every bounded increasing $f$.

\begin{lemma}[Amplitude FKG and stochastic comparison]\label{lem:amp-fkg}
For arbitrary nonnegative couplings $K$ and fields $a$, the density of $\nu_{K,a}$ with respect to the product measure in~\eqref{sec2:amp-law} satisfies the FKG lattice condition. In particular, $\nu_{K,a}$ is positively associated. If $0\le a\le a'$ coordinatewise, then
\begin{equation}\label{sec2:amp-dom}
\nu_{K,a'}\succeq\nu_{K,a}.
\end{equation}
\end{lemma}

\begin{proof}
We first recall the elementary Ising GKS inequalities. For $\xi_x\in\{-1,1\}$, $\xi_A=\prod_{x\in A}\xi_x$, and the measure with exponent $\sum_A L_A\xi_A$ ($L_A\ge 0$),
\begin{equation}\label{sec2:ising-gks}
\langle\xi_A\rangle\ge 0,\qquad
\Cov(\xi_A,\xi_B)\ge 0.
\end{equation}
The first inequality follows by expanding the exponential against independent symmetric signs. For the second, take independent replicas $\xi,\xi'$ and set $X_x=(\xi_x+\xi'_x)/2$, $Y_x=(\xi_x-\xi'_x)/2$. Under the product measure each pair $(X_x,Y_x)$ is uniform on $\{(1,0),(-1,0),(0,1),(0,-1)\}$, so every monomial in the $X_x,Y_x$ has nonnegative expectation. Both $\xi_A+\xi'_A=\prod_{x\in A}(X_x+Y_x)+\prod_{x\in A}(X_x-Y_x)$ (retaining even powers of $Y$) and $\xi_A-\xi'_A=\prod_{x\in A}(X_x+Y_x)-\prod_{x\in A}(X_x-Y_x)$ (retaining odd powers of $Y$) have nonnegative coefficients. Expanding the doubled weight in~\eqref{sec2:cov-id} proves the second inequality in~\eqref{sec2:ising-gks}; in particular, every Ising spin-product expectation is nondecreasing in each nonnegative coupling and field.

We now prove the lattice condition. For either Ising partition function in~\eqref{sec2:amp-law}, denote its couplings and fields collectively by $L_A(u)$. On $(0,1)^V$, differentiating for $x\ne y$ gives
\begin{equation}\label{sec2:mixed-deriv}
\begin{aligned}
\partial_{u_x}\partial_{u_y}\log Z
={}&
\sum_A\langle\xi_A\rangle\,\partial_{u_x}\partial_{u_y}L_A\\
&+
\sum_{A,B}\Cov(\xi_A,\xi_B)\,\partial_{u_x}L_A\,\partial_{u_y}L_B.
\end{aligned}
\end{equation}
For the $\sigma$-system every first derivative of a coupling or field with respect to an amplitude is nonnegative, while for the $\tau$-system every such derivative is nonpositive; hence within each system all products $\partial_{u_x}L_A\,\partial_{u_y}L_B$ are nonnegative. The only nonzero mixed second derivatives for $x\ne y$ come from edges $\{x,y\}\in E$:
\begin{equation}\label{sec2:bond-mixed}
\partial_{u_x}\partial_{u_y}(K_{xy}r_xr_y)
=\frac{K_{xy}}{4r_xr_y},
\qquad
\partial_{u_x}\partial_{u_y}(K_{xy}t_xt_y)
=\frac{K_{xy}}{4t_xt_y},
\end{equation}
both of which are nonnegative. By~\eqref{sec2:ising-gks} and~\eqref{sec2:mixed-deriv},
\begin{equation}\label{sec2:log-supermod}
\partial_{u_x}\partial_{u_y}
\log\bigl(Z_\sigma(u,a)Z_\tau(u)\bigr)\ge 0
\qquad (x\ne y),
\end{equation}
with no cross-terms between the two sign systems because the logarithm of the product splits as a sum. Setting $w(u)=Z_\sigma(u,a)Z_\tau(u)$ and integrating~\eqref{sec2:log-supermod} over coordinate rectangles successively in the coordinates where two points differ yields the FKG lattice condition
\begin{equation}\label{sec2:fkg-lattice}
w(u\vee v)w(u\wedge v)\ge w(u)w(v),
\end{equation}
where $\vee$ and $\wedge$ denote coordinatewise maximum and minimum. Because $w$ is positive and continuous on $[0,1]^V$,~\eqref{sec2:fkg-lattice} extends to the closed cube.

For completeness, we deduce positive association from~\eqref{sec2:fkg-lattice} by induction on $|V|=n$. When $n=1$, independent copies $U,U'$ give $2\Cov(f(U),g(U))=\E[(f(U)-f(U'))(g(U)-g(U'))]\ge 0$ for increasing $f,g$. Assuming the claim in dimension $n-1$, condition a measure of the form~\eqref{sec2:amp-law} in dimension $n$ on its last coordinate $u_n=t$. Its conditional density in the remaining coordinates satisfies~\eqref{sec2:fkg-lattice}, hence is positively associated by induction. For $t'\ge t$,~\eqref{sec2:fkg-lattice} implies that $v\mapsto w(v,t')/w(v,t)$ is increasing, so positive association at $t$ implies that the conditional law at $t'$ stochastically dominates that at $t$. Therefore $\E[f\mid u_n]$ and $\E[g\mid u_n]$ are increasing in $u_n$, and the decomposition
\[
\Cov(f,g)
=
\E\bigl[\Cov(f,g\mid u_n)\bigr]
+\Cov\bigl(\E[f\mid u_n],\E[g\mid u_n]\bigr)
\]
completes the induction. This argument operates directly with the product arcsine measure, whose integrable endpoint singularities do not affect the conditional comparison.

To prove~\eqref{sec2:amp-dom}, put $a(\lambda)=a+\lambda(a'-a)$ for $0\le\lambda\le 1$. Then
\begin{equation}\label{sec2:ratio-deriv}
\frac{\dd}{\dd\lambda}\log Z_\sigma(u,a(\lambda))
=
\sum_{x\in V}(a'_x-a_x)r_x\langle\sigma_x\rangle_{u,a(\lambda)}.
\end{equation}
By~\eqref{sec2:ising-gks}, each term on the right is nonnegative and nondecreasing in every $u_y$. Integrating in $\lambda$ shows that $R(u)=Z_\sigma(u,a')/Z_\sigma(u,a)$ is increasing. Positive association of $\nu_{K,a}$ then yields $\nu_{K,a'}(f)=\nu_{K,a}(fR)/\nu_{K,a}(R)\ge\nu_{K,a}(f)$ for every bounded increasing $f$.
\end{proof}

\begin{corollary}[Transverse and second-harmonic comparisons]\label{cor:transverse}
For arbitrary nonnegative couplings $K$ and fields $a$,
\begin{equation}\label{sec2:transverse-bd}
0\le
\langle\sin\theta_x\sin\theta_y\rangle_{K,a}
\le
\langle\sin\theta_x\sin\theta_y\rangle_{K,0}
=
\frac{1}{2}\langle\cos(\theta_x-\theta_y)\rangle_{K,0}.
\end{equation}
For every choice of residual radii in~\eqref{sec2:radii},
\begin{equation}\label{sec2:G2-free-bd}
0\le G_2^0(s;x,y)\le 4G_1^0(s;x,y)
\end{equation}
and
\begin{equation}\label{sec2:G2-pos-bd}
G_2^+(s;x,y)\ge H_2(s,x)H_2(s,y).
\end{equation}
\end{corollary}

\begin{proof}
Conditional on $u$, the transverse correlation is
\begin{equation}\label{sec2:cond-transverse}
\langle\sin\theta_x\sin\theta_y\mid u\rangle
=
t_xt_y\langle\tau_x\tau_y\rangle_u.
\end{equation}
The conditional $\tau$-measure is independent of $a$, and its couplings are nonincreasing in each $u_z$. By~\eqref{sec2:ising-gks}, the right-hand side of~\eqref{sec2:cond-transverse} is nonnegative and nonincreasing in $u$. The stochastic comparison~\eqref{sec2:amp-dom} therefore gives the inequality in~\eqref{sec2:transverse-bd}, while the equality follows from simultaneous rotation invariance at $a=0$.

The same reasoning applies with effective couplings $K(s)$ and fields $a(s)$. In the free system, rotation invariance and~\eqref{sec2:amp-sign} give
\begin{equation}\label{sec2:G2-free-exp}
\begin{aligned}
G_2^0(s;x,y)
&=2\langle\sin(2\theta_x)\sin(2\theta_y)\rangle_s^0\\
&=8\,\E_{\nu_{K(s),0}}
\left[
r_xr_yt_xt_y
\langle\sigma_x\sigma_y\rangle_u
\langle\tau_x\tau_y\rangle_u
\right].
\end{aligned}
\end{equation}
Since both Ising correlations lie in $[0,1]$, dropping $r_xr_y\langle\sigma_x\sigma_y\rangle_u$ and applying~\eqref{sec2:transverse-bd} yields $G_2^0(s;x,y)\le 8\langle\sin\theta_x\sin\theta_y\rangle_s^0=4G_1^0(s;x,y)$, while nonnegativity follows from~\eqref{sec2:G2-free-exp} or~\Cref{lem:ginibre}.

In the positive-field model, conditional independence gives
\[
\langle\sin(2\theta_x)\sin(2\theta_y)\rangle_s^+
=
4\,\E_{\nu_{K(s),a(s)}}
\left[
r_xr_yt_xt_y
\langle\sigma_x\sigma_y\rangle_{u,a(s)}
\langle\tau_x\tau_y\rangle_u
\right]\ge 0,
\]
and~\Cref{lem:ginibre} gives $\langle\cos(2\theta_x)\cos(2\theta_y)\rangle_s^+\ge H_2(s,x)H_2(s,y)$. Adding these two inequalities proves~\eqref{sec2:G2-pos-bd}.
\end{proof}

The direction of stochastic dominance in~\Cref{lem:amp-fkg} is important: a longitudinal field increases the squared longitudinal coordinates $u_x$, thereby strengthening the conditional longitudinal Ising couplings. For a single spin in a field $a>0$, for example,
\begin{equation}\label{sec2:single-spin-u}
\langle\cos^2\theta\rangle_a
=
\frac{1}{2}\left(1+\frac{I_2(a)}{I_0(a)}\right)>\frac{1}{2}.
\end{equation}
The transverse bound~\eqref{sec2:transverse-bd} captures precisely the favorable direction of this shift.

\subsection{Pressure and magnetization}\label{sec2:sub-pressure}

We now verify the thermodynamic facts needed to treat the constant Fourier mode. For a cube $\Lambda$, set $p_\Lambda^b(\beta,h)=|\Lambda|^{-1}\log Z_\Lambda^b(\beta,h)$. If two exponents differ uniformly by at most $A$, then their log partition functions differ by at most $A$; in particular, deleting a set of edges changes $\log Z$ by at most the sum of the absolute values of their couplings.

Let $R_J=\max\{|z|:J_z>0\}$ be the interaction range (taking $R_J=0$ if $J\equiv 0$), and set $J_*=\sum_z J_z$. Tiling a cube $Q_N$ of side $N$ by cubes $Q_L$ of side $L$, deleting edges between subcubes, and estimating the remaining boundary strip separately yields
\begin{equation}\label{sec2:p-tiling}
\left|
p_{Q_N}^{\mathrm{free}}(\beta,h)
-p_{Q_L}^{\mathrm{free}}(\beta,h)
\right|
\le
\frac{C}{L}+C\frac{L}{N},
\qquad N\ge L,
\end{equation}
where $C$ is bounded on compact sets of $(\beta,h)$ and depends only on $J$. Indeed, the number of sites within distance $R_J$ of internal tile faces is $O(N^d/L)$ and the uncovered strip has $O(LN^{d-1})$ sites, each contributing a uniformly bounded amount to the exponent on compact parameter sets. Letting first $N\to\infty$ and then $L\to\infty$ proves existence of the limit. For arbitrary fixed exterior configurations $\eta$,
\begin{equation}\label{sec2:p-bdry}
\sup_\eta
\left|
p_\Lambda^\eta(\beta,h)-p_\Lambda^{\mathrm{free}}(\beta,h)
\right|
\le
\frac{\beta}{|\Lambda|}
\sum_{\substack{x\in\Lambda\\y\notin\Lambda}}J_{y-x},
\end{equation}
which vanishes along cubes, and the periodic correction satisfies the same estimate. This proves~\eqref{eq:pressure}, with locally uniform convergence on compact parameter sets.

Each finite-volume pressure is jointly convex in $(\beta,h)$ (its Hessian is a covariance matrix divided by $|\Lambda|$), so $p(\beta,h)$ is jointly convex. Zero-field symmetry of the free system gives
\begin{equation}\label{sec2:p-sym}
p(\beta,h)=p(\beta,-h),
\end{equation}
and the uniform perturbation bound gives
\begin{equation}\label{sec2:p-lip}
|p(\beta,h)-p(\beta',h')|
\le \frac{J_*}{2}|\beta-\beta'|+|h-h'|.
\end{equation}

We next prove~\eqref{eq:m-plus-id}. By~\eqref{eq:vol-mono}, the limit $m_{\mathrm{pin}}(\beta)=\lim_{\Lambda\uparrow\Z^d}\langle\cos\theta_0\rangle_{\Lambda,\beta,0}^+$ exists, and by translation covariance together with~\eqref{sec2:inf-vol-lim},
\begin{equation}\label{sec2:cos-ge-mpin}
\langle\cos\theta_x\rangle_{\Lambda,\beta,0}^+
\ge m_{\mathrm{pin}}(\beta)
\qquad (x\in\Lambda).
\end{equation}
Fix $\Lambda$ and $x\in\Lambda$, and embed $\Lambda$ in a sufficiently large periodic torus $\T_N^d=(\Z/N\Z)^d$. At any $h>0$, adding a field $M\sum_{y\in\T_N^d\setminus\Lambda}\cos\theta_y$ and letting $M\to\infty$,~\Cref{lem:ginibre} and periodic translation invariance give
\begin{equation}\label{sec2:pin-ge-per}
\langle\cos\theta_x\rangle_{\Lambda,\beta,h}^+
\ge
\langle\cos\theta_x\rangle_{N,\beta,h}^{\mathrm{per}}
=
\partial_h p_N^{\mathrm{per}}(\beta,h).
\end{equation}
At every $h>0$ where $p(\beta,\cdot)$ is differentiable,
\begin{equation}\label{sec2:per-deriv-lim}
\lim_{N\to\infty}\partial_h p_N^{\mathrm{per}}(\beta,h)
=
\partial_h p(\beta,h),
\end{equation}
as follows by sandwiching the finite-volume derivative between difference quotients of increments $-\epsilon$ and $+\epsilon$, taking $N\to\infty$, and then sending $\epsilon\downarrow 0$. Choose a decreasing sequence $h_j\downarrow 0$ of differentiability points of $p(\beta,\cdot)$, which exists by convexity. Then $\lim_{j\to\infty}\partial_h p(\beta,h_j)=\partial_h^+ p(\beta,0)$. Letting $N\to\infty$ in~\eqref{sec2:pin-ge-per} at each fixed $h_j$ and then using finite-volume continuity as $h_j\downarrow 0$ yields
\begin{equation}\label{sec2:cos-ge-mplus}
\langle\cos\theta_x\rangle_{\Lambda,\beta,0}^+
\ge\partial_h^+ p(\beta,0),
\end{equation}
whence $m_{\mathrm{pin}}(\beta)\ge m_+(\beta)$.

Conversely, convexity and~\eqref{sec2:cos-ge-mpin} imply that for every $h>0$,
\begin{equation}\label{sec2:mpin-le-mplus}
\begin{aligned}
m_{\mathrm{pin}}(\beta)
&\le\frac{1}{|\Lambda|}\sum_{x\in\Lambda}\langle\cos\theta_x\rangle_{\Lambda,\beta,0}^+\\
&=\partial_h p_\Lambda^+(\beta,0)
\le \frac{p_\Lambda^+(\beta,h)-p_\Lambda^+(\beta,0)}{h}.
\end{aligned}
\end{equation}
Taking $\Lambda\uparrow\Z^d$ and then $h\downarrow 0$ proves
\begin{equation}\label{eq:m-pin}
m_{\mathrm{pin}}(\beta)=m_+(\beta),
\end{equation}
which establishes~\eqref{eq:m-plus-id}. In particular,~\eqref{sec2:cos-ge-mplus} holds for every finite volume $\Lambda$ and every $x\in\Lambda$, without any differentiability assumption at $h=0$.

\Cref{lem:ginibre} implies that $m_+(\beta)$ is nondecreasing in $\beta$, while~\eqref{eq:beta-right-cont} and~\eqref{eq:m-pin} show that it is right continuous. Consequently, when $0<\beta_c<\infty$, vanishing of $m_+(\beta_c)$ is equivalent to continuity of $m_+$ at $\beta_c$.

\subsection{The critical free-boundary two-point function}\label{sec2:sub-ir}

The next proposition supplies the infrared input to~\Cref{thm:B}, using strictly subcritical pressures to eliminate the periodic zero mode before passing to $\beta_c$.

\begin{proposition}[Critical free-boundary decay]\label{prop:free-decay}
For the nearest-neighbor classical $XY$ model on $\Z^d$, $d\ge 3$,
\begin{equation}\label{sec2:free-decay-eq}
0<\beta_c<\infty,\qquad
\lim_{|x|\to\infty}G_{\beta_c}^{\mathrm{free}}(0,x)=0.
\end{equation}
The same conclusions hold for every reflection-positive, finite-range ferromagnetic classical $XY$ model satisfying~\eqref{eq:IR-hyp} uniformly in all sufficiently large even side lengths $N$ of the torus.
\end{proposition}

\begin{proof}
\emph{Proof strategy.} We first establish $\beta_c>0$ via a directed-flow path bound and prove the nearest-neighbor Gaussian domination infrared estimate for nonzero Fourier modes on even periodic tori. To avoid any assumption on the periodic zero mode at $\beta_c$, we take the periodic thermodynamic limit at strictly subcritical $\beta<\beta_c$---where pressure convexity forces the zero-mode mass to vanish---transfer the resulting integrable spectral bound to $G_\beta^{\mathrm{free}}$, and then pass monotonically as $\beta\uparrow\beta_c$ before invoking the Riemann--Lebesgue lemma. The same architecture extends to general finite-range interactions satisfying~\eqref{eq:IR-hyp} after diagonalizing the subgroup generated by active couplings via elementary divisors to control possibly multiple connected components.

We first treat the nearest-neighbor interaction and then the finite-range extension.

\subsubsection*{The high-temperature bound}

We begin with an estimate valid for every finite-range interaction satisfying~\eqref{eq:J-assump}. If $J_*=0$, spins are independent and $m_+(\beta)\equiv 0$; assume $J_*>0$. In the directed-flow expansion preceding~\eqref{sec2:two-rep-orient}, with a ghost vertex $g$ carrying the boundary field, any flow contributing to the numerator of $\langle e^{i\theta_x}\rangle_\Lambda^+$ has divergence $+1$ at $x$, $0$ at all other physical vertices, and $-1$ at $g$. Its support contains a directed path from $x$ to $g$, and erasing cycles yields a simple directed path $\gamma:x\to g$.

For a fixed simple path $\gamma$, restrict to flows carrying at least one copy of every directed edge of $\gamma$ and subtract one copy of each such edge. The resulting flow has zero divergence, and the weight of the original flow is at most the weight of the reduced flow multiplied by $\prod_{e\in\gamma}(K_e/2)$. Summing over paths (with possible overcounting) and dividing by the partition function gives
\begin{equation}\label{sec2:ht-path}
\langle\cos\theta_x\rangle_\Lambda^+
\le
\sum_{\gamma:x\to g}\prod_{e\in\gamma}\frac{K_e}{2},
\end{equation}
where the final step to $g$ may equivalently be summed over all positive-coupling steps from the last physical vertex to the exterior. Every step has length at most $R_J$, and the weights of steps leaving any vertex sum to at most $\beta J_*/2$. Letting $L_\Lambda(x)$ be the minimum number of interaction steps required to exit $\Lambda$ from $x$, we obtain
\begin{equation}\label{sec2:ht-geom}
\langle\cos\theta_x\rangle_\Lambda^+
\le
\sum_{n\ge L_\Lambda(x)}\left(\frac{\beta J_*}{2}\right)^n.
\end{equation}
For fixed $x$, $L_\Lambda(x)\to\infty$ along an exhaustion by cubes, so $m_+(\beta)=0$ whenever $\beta J_*/2<1$. In particular, $\beta_c>0$.

\subsubsection*{Gaussian domination and the nonconstant modes}

Let $N\ge 4$ be even (or $N\ge 2$ even when periodic bonds are counted with multiplicity $(x,j)$), let $\T_N^d=(\Z/N\Z)^d$, and let $\mathcal{K}_N$ be its dual group represented in $[-\pi,\pi)^d$. Fix $\beta>0$ (the inequality~\eqref{sec2:gauss-dom} below is a trivial equality at $\beta=0$). For the nearest-neighbor model, define the positive graph Laplacian $(\mathcal{L}f)_x=\sum_{y:y\sim x}(f_x-f_y)$, whose Fourier multiplier is
\begin{equation}\label{sec2:nn-lambda}
\lambda(k)=2\sum_{j=1}^d(1-\cos k_j).
\end{equation}
For a vector field $a=(a_x)_{x\in\T_N^d}$ with $a_x\in\R^2$, define
\begin{equation}\label{sec2:Z-gauss}
\mathcal{Z}_N(a)=
\int\exp\left\{
-\frac{\beta}{2}\sum_{\{x,y\}}|S_x-S_y-a_x+a_y|^2
\right\}\prod_{x\in\T_N^d}\dd\omega(\theta_x).
\end{equation}
We claim that
\begin{equation}\label{sec2:gauss-dom}
\mathcal{Z}_N(a)\le\mathcal{Z}_N(0).
\end{equation}

To prove~\eqref{sec2:gauss-dom}, divide $\T_N^d$ into two equal halves by a pair of parallel reflection planes cutting bonds. On each bond crossing one of the planes, the Boltzmann factor in~\eqref{sec2:Z-gauss} is the kernel
\begin{equation}\label{sec2:gauss-kernel}
\begin{aligned}
K(u,v)
&=e^{-\beta|u-v|^2/2}\\
&=e^{-\beta|u|^2/2}e^{-\beta|v|^2/2}
\sum_{n=0}^\infty\frac{\beta^n}{n!}\langle u^{\otimes n},v^{\otimes n}\rangle,
\end{aligned}
\end{equation}
which is positive definite on $\R^2$. The product over all crossing edges is again positive definite via tensor products of feature vectors. Integrating over the two half-tori expresses $\mathcal{Z}_N(a)$ as an inner product, so Cauchy--Schwarz gives
\begin{equation}\label{sec2:rp-cs}
\mathcal{Z}_N(a)^2
\le\mathcal{Z}_N(a^{(1)})\mathcal{Z}_N(a^{(2)}),
\end{equation}
where $a^{(1)}$ and $a^{(2)}$ are obtained by reflecting the restriction of $a$ on either half onto the opposite half.

Since $\mathcal{Z}_N$ is invariant under adding a constant vector to $a$, restrict to $\sum_x a_x=0$. On the connected graph $\T_N^d$, the quadratic form $\mathcal{E}(a)=\sum_{\{x,y\}}|a_x-a_y|^2$ is positive definite on mean-zero fields. As $\|a\|\to\infty$ in this subspace, boundedness of the spins and $\beta>0$ imply $\mathcal{Z}_N(a)\to 0$, so the maximum of $\mathcal{Z}_N$ is attained. Choose a maximizer $a$ minimizing $\mathcal{E}(a)$. If $a_x\ne a_y$ on some edge $\{x,y\}$, reflect across planes cutting this edge. By~\eqref{sec2:rp-cs}, both $a^{(1)}$ and $a^{(2)}$ are maximizers and (after subtracting their means) admissible competitors, yet their energies satisfy
\[
\frac{\mathcal{E}(a^{(1)})+\mathcal{E}(a^{(2)})}{2}
=
\mathcal{E}(a)
-\sum_{\{u,v\}\text{ crossing the planes}}|a_u-a_v|^2
<\mathcal{E}(a),
\]
because crossing gradients vanish after reflection while internal gradients of each half are doubled in its reflection. This contradicts minimality of $\mathcal{E}(a)$, so every minimal-energy maximizer is constant, proving~\eqref{sec2:gauss-dom}.

Replacing $a$ by $ta$ in~\eqref{sec2:gauss-dom} and differentiating twice at $t=0$ (where the measure in~\eqref{sec2:Z-gauss} is the zero-field periodic $XY$ measure) yields
\begin{equation}\label{sec2:ir-quad}
\left\langle
\left(\sum_{x\in\T_N^d} S_x\cdot(\mathcal{L}a)_x\right)^2
\right\rangle_{N,\beta,0}^{\mathrm{per}}
\le
\frac{1}{\beta}(a,\mathcal{L}a),
\end{equation}
where $(a,\mathcal{L}a)=\sum_{\{x,y\}}|a_x-a_y|^2$. Define
\begin{equation}\label{sec2:Ghat-def}
\widehat{G}_{\beta,N}^{\mathrm{per}}(k)
=
\frac{1}{N^d}
\left\langle
\left|\sum_{x\in\T_N^d}S_x e^{ik\cdot x}\right|^2
\right\rangle_{N,\beta,0}^{\mathrm{per}}.
\end{equation}
For $k\ne 0$, substitute into~\eqref{sec2:ir-quad} the scalar fields $\cos(k\cdot x)$ and $\sin(k\cdot x)$ successively in each of the two spin coordinates. Each satisfies the eigenvalue equation $\mathcal{L}f=\lambda(k)f$. Summing the four resulting inequalities and using $\sum_x(\cos^2(k\cdot x)+\sin^2(k\cdot x))=N^d$ yields the infrared bound~\cite{FSS76}:
\begin{equation}\label{sec2:nn-ir}
0\le\widehat{G}_{\beta,N}^{\mathrm{per}}(k)
\le\frac{2}{\beta\lambda(k)},
\qquad k\ne 0,
\end{equation}
where the factor $2$ is the number of spin components.

\subsubsection*{The zero mode at zero magnetization}

Estimate~\eqref{sec2:nn-ir} says nothing about $k=0$. Fix $\beta>0$ with $m_+(\beta)=0$, and set $\overline{S}_N=N^{-d}\sum_{x\in\T_N^d}S_x$. For any $\epsilon>0$, the definition of $m_+(\beta)=\partial_h^+ p(\beta,0)=0$ provides $h>0$ such that
\begin{equation}\label{sec2:zero-p}
p(\beta,h)-p(\beta,0)<\frac{1}{2}h\epsilon.
\end{equation}
By the exponential Markov inequality and convergence of the periodic pressure,
\begin{equation}\label{sec2:zero-markov}
\begin{aligned}
\Prob_{N,\beta,0}^{\mathrm{per}}
\bigl(\overline{S}_N^{(1)}\ge\epsilon\bigr)
&\le
\exp\left\{
N^d\bigl[p_N^{\mathrm{per}}(\beta,h)
-p_N^{\mathrm{per}}(\beta,0)-h\epsilon\bigr]
\right\}\\
&\le e^{-N^d h\epsilon/4}
\end{aligned}
\end{equation}
for all sufficiently large $N$. Rotation invariance gives the same bound for both coordinates and both signs. Since $|\overline{S}_N|\le 1$, it follows that
\begin{equation}\label{sec2:zero-S2}
\lim_{N\to\infty}
\left\langle|\overline{S}_N|^2\right\rangle_{N,\beta,0}^{\mathrm{per}}
=0,
\end{equation}
which by~\eqref{sec2:Ghat-def} is equivalent to
\begin{equation}\label{sec2:zero-mode}
\lim_{N\to\infty}
\frac{1}{N^d}\widehat{G}_{\beta,N}^{\mathrm{per}}(0)=0.
\end{equation}

\subsubsection*{Spectral measures and small nonzero momenta}

Define the probability measure on the dual torus
\begin{equation}\label{sec2:spec-meas}
\mathfrak{m}_{\beta,N}
=
\frac{1}{N^d}\sum_{k\in\mathcal{K}_N}
\widehat{G}_{\beta,N}^{\mathrm{per}}(k)\,\delta_k,
\end{equation}
whose total mass is $1$ by Parseval's identity and $|S_x|=1$. Translation invariance and Fourier inversion give
\begin{equation}\label{sec2:fourier-inv}
G_{\beta,N}^{\mathrm{per}}(0,x)
=
\int e^{ik\cdot x}\,\dd\mathfrak{m}_{\beta,N}(k),
\end{equation}
which is real by $k\mapsto-k$ symmetry. In dimension $d\ge 3$,
\begin{equation}\label{sec2:nn-int}
\int_{[-\pi,\pi]^d}\frac{1}{\lambda(k)}
\,\frac{\dd k}{(2\pi)^d}<\infty.
\end{equation}
Uniformly in $N$, for $0<r\le 1$, the lower bound $\lambda(k)\ge c_d|k|^2$ on $[-\pi,\pi)^d$ gives
\begin{equation}\label{sec2:small-ball}
\begin{aligned}
\frac{1}{N^d}\sum_{\substack{k\in\mathcal{K}_N\\0<|k|\le r}}
\frac{1}{\lambda(k)}
&\le C_d N^{2-d}
\sum_{1\le |m|\le Nr/(2\pi)}\frac{1}{|m|^2}\\
&\le C_d' N^{2-d}
\sum_{j\le Nr/(2\pi)}j^{d-3}
\le C_d'' r^{d-2},
\end{aligned}
\end{equation}
where the sum is $0$ when empty and the second inequality counts integer lattice points in unit shells. Combining~\eqref{sec2:nn-ir},~\eqref{sec2:zero-mode}, and~\eqref{sec2:small-ball} gives
\begin{equation}\label{sec2:no-atom}
\limsup_{N\to\infty}
\mathfrak{m}_{\beta,N}(\{k:|k|<r\})
\le\frac{C_d}{\beta}r^{d-2},
\end{equation}
precluding accumulation of spectral mass at the origin through nonzero momenta.

Let $\mathfrak{m}_\beta$ be any weak subsequential limit of $\mathfrak{m}_{\beta,N}$. For any nonnegative continuous $\varphi$ supported away from $0$,~\eqref{sec2:nn-ir} and Riemann-sum convergence give
\[
\int\varphi\,\dd\mathfrak{m}_\beta
\le
\int\frac{2\varphi(k)}{\beta\lambda(k)}\,\frac{\dd k}{(2\pi)^d}.
\]
By~\eqref{sec2:no-atom}, $\mathfrak{m}_\beta(\{0\})=0$; approximating by cutoffs vanishing near $0$ and using~\eqref{sec2:nn-int} extends the inequality to all nonnegative continuous $\varphi$. Hence
\begin{equation}\label{sec2:spec-dens}
\dd\mathfrak{m}_\beta(k)=f_\beta(k)\,\frac{\dd k}{(2\pi)^d},
\qquad
0\le f_\beta(k)\le\frac{2}{\beta\lambda(k)}
\quad\text{a.e.},
\end{equation}
with $f_\beta\in L^1$ of integral $1$. Integrating~\eqref{sec2:spec-dens} shows that whenever $m_+(\beta)=0$,
\begin{equation}\label{sec2:betac-fin}
1\le\frac{2}{\beta}
\int_{[-\pi,\pi]^d}\frac{1}{\lambda(k)}\,\frac{\dd k}{(2\pi)^d},
\end{equation}
which fails for sufficiently large $\beta$. Together with~\eqref{sec2:ht-geom}, this proves $0<\beta_c<\infty$ for the nearest-neighbor model.

\subsubsection*{Comparison with the free-boundary state}

Fix $0<\beta<\beta_c$, so $m_+(\beta)=0$ and the preceding spectral bound applies. Let $\Lambda$ be a finite cube containing $0$ and $x$, embedded in a sufficiently large torus $\T_N^d$. Deleting all edges between $\Lambda$ and $\T_N^d\setminus\Lambda$ and restoring them one by one via~\Cref{lem:ginibre} gives
\begin{equation}\label{sec2:free-le-per}
0\le G_{\Lambda,\beta}^{\mathrm{free}}(0,x)
\le G_{\beta,N}^{\mathrm{per}}(0,x).
\end{equation}
Taking $N\to\infty$ along a subsequence satisfying~\eqref{sec2:spec-dens} and using~\eqref{sec2:fourier-inv}, then taking the supremum over finite cubes $\Lambda$, we obtain
\begin{equation}\label{sec2:free-le-spec}
0\le G_\beta^{\mathrm{free}}(0,x)
\le \int e^{ik\cdot x}f_\beta(k)\,\frac{\dd k}{(2\pi)^d}.
\end{equation}
This is a pointwise bound on individual two-point functions and asserts no ordering of the spectral measures themselves.

\subsubsection*{Passage to the critical inverse temperature}

Choose $0<\beta_1<\beta_2<\cdots\uparrow\beta_c$. At each $\beta_j$, extract a probability density $f_j$ satisfying~\eqref{sec2:spec-dens} and~\eqref{sec2:free-le-spec}. Since
\begin{equation}\label{sec2:unif-maj}
0\le f_j(k)\le\frac{2}{\beta_1\lambda(k)}
\in L^1\left(\frac{\dd k}{(2\pi)^d}\right),
\end{equation}
a subsequence of the measures $f_j(k)\,\dd k/(2\pi)^d$ converges weakly to a probability measure $\mathfrak{m}_c$. For every nonnegative continuous $\varphi$,
\[
\int\varphi\,\dd\mathfrak{m}_c
=\lim_j\int\varphi(k)f_j(k)\,\frac{\dd k}{(2\pi)^d}
\le\lim_j\int\frac{2\varphi(k)}{\beta_j\lambda(k)}\,\frac{\dd k}{(2\pi)^d}
=\int\frac{2\varphi(k)}{\beta_c\lambda(k)}\,\frac{\dd k}{(2\pi)^d},
\]
and hence
\begin{equation}\label{sec2:crit-dens}
\dd\mathfrak{m}_c(k)=f_c(k)\,\frac{\dd k}{(2\pi)^d},
\qquad
0\le f_c(k)\le\frac{2}{\beta_c\lambda(k)}
\quad\text{a.e.}
\end{equation}
For every fixed $x\in\Z^d$, finite-volume continuity and monotonicity in $\beta$ and $\Lambda$ allow an interchange of suprema over a product index set:
\begin{equation}\label{sec2:sup-interchange}
\begin{aligned}
G_{\beta_c}^{\mathrm{free}}(0,x)
&=\sup_{\Lambda\supset\{0,x\}}G_{\Lambda,\beta_c}^{\mathrm{free}}(0,x)
=\sup_{\Lambda\supset\{0,x\}}\sup_j G_{\Lambda,\beta_j}^{\mathrm{free}}(0,x)\\
&=\sup_j\sup_{\Lambda\supset\{0,x\}}G_{\Lambda,\beta_j}^{\mathrm{free}}(0,x)
=\lim_{j\to\infty}G_{\beta_j}^{\mathrm{free}}(0,x).
\end{aligned}
\end{equation}
Passing to the subsequence in~\eqref{sec2:free-le-spec} and applying~\eqref{sec2:sup-interchange} yields
\begin{equation}\label{sec2:crit-free-spec}
0\le G_{\beta_c}^{\mathrm{free}}(0,x)
\le \int e^{ik\cdot x}f_c(k)\,\frac{\dd k}{(2\pi)^d}.
\end{equation}
Approximating $f_c\in L^1$ by trigonometric polynomials shows that the right-hand side vanishes as $|x|\to\infty$, proving~\eqref{sec2:free-decay-eq} for the nearest-neighbor model. Notice that $\mathfrak{m}_c$ is formed by taking thermodynamic limits strictly below $\beta_c$ and then sending $\beta\uparrow\beta_c$, requiring no control of the periodic zero mode at $\beta_c$.

\subsubsection*{Finite-range interactions}

We now complete the proof for interactions satisfying~\eqref{eq:IR-hyp}. Let $H=\spanZ\{z:J_z>0\}\subset\Z^d$ and $r=\rank H$. The connected components of the interaction graph are the cosets of $H$. By the elementary divisor theorem for subgroups of $\Z^d$, a unimodular change of basis puts $H$ in the form
\begin{equation}\label{sec2:H-div}
H=q_1\Z e_1\oplus\cdots\oplus q_r\Z e_r,
\qquad q_i\ge 1.
\end{equation}
The dual change of variables preserves normalized Haar measure and permutes the dual grid of every periodic torus. In these coordinates the zero set of $\lambda_J$ is
\begin{equation}\label{sec2:N-J}
\mathcal{N}_J
=
\{k:q_i k_i\equiv 0\pmod{2\pi},\ 1\le i\le r\},
\end{equation}
and there exist constants $0<c_J\le C_J<\infty$ such that
\begin{equation}\label{sec2:lambdaJ-comp}
c_J\sum_{i=1}^r|e^{iq_i k_i}-1|^2
\le\lambda_J(k)
\le C_J\sum_{i=1}^r|e^{iq_i k_i}-1|^2.
\end{equation}
Indeed, $|e^{i(s+t)}-1|\le |e^{is}-1|+|e^{it}-1|$ (and its integer-multiple analogue) together with the mutual integer linear expressibility between the active displacements $\{z:J_z>0\}$ and the generators in~\eqref{sec2:H-div} gives~\eqref{sec2:lambdaJ-comp} upon squaring finite sums. In particular, the integrability assumption in~\eqref{eq:IR-hyp} forces $r\ge 3$, since near each component of $\mathcal{N}_J$ the singularity of $1/\lambda_J$ is comparable to the inverse square of the distance in the $r$ transverse coordinates.

The high-temperature bound~\eqref{sec2:ht-geom} already gives $\beta_c>0$. For $\beta_c<\infty$, choose $r$ linearly independent active displacements $z_1,\ldots,z_r$, set $J_{\min}=\min_{1\le i\le r}J_{z_i}>0$, define the reduced interaction $J'$ supported on $\{\pm z_1,\ldots,\pm z_r\}$ with $J'_{\pm z_i}=J_{\min}$, and let $H'=\spanZ\{z_1,\ldots,z_r\}$. Each connected component of the interaction graph of $J'$ is a coset of $H'$ isomorphic to the nearest-neighbor lattice $\Z^r$. Along any full-lattice exhaustion $\Lambda_n\uparrow\Z^d$ with $0\in\Lambda_n$,~\Cref{lem:ginibre} implies that the positive-boundary magnetization for $J$ dominates that for $J'$, since both internal and boundary couplings have only been decreased. Because $J'$ has no couplings between $H'$ and $\Z^d\setminus H'$, the marginal of the positive-boundary measure on $\Lambda_n$ for $J'$ restricted to $\Lambda_n\cap H'$ is the positive-boundary measure on $\Lambda_n\cap H'$ for $J'$, so
\[
\langle\cos\theta_0\rangle_{\Lambda_n,\beta}^{+,J}
\ge
\langle\cos\theta_0\rangle_{\Lambda_n,\beta}^{+,J'}
=
\langle\cos\theta_0\rangle_{\Lambda_n\cap H',\beta}^{+,J'}.
\]
Since $\Lambda_n\cap H'\uparrow H'\cong\Z^r$, letting $n\to\infty$ and invoking~\eqref{sec2:inf-vol-lim} and~\eqref{eq:m-pin} yields
\begin{equation}\label{sec2:m-dom-Zr}
m_{+,J}(\beta)\ge m_{+,\Z^r}(\beta J_{\min}).
\end{equation}
The nearest-neighbor result in dimension $r\ge 3$ therefore implies $\beta_c<\infty$.

It remains to control the multiplicity of zero modes on $\T_N^d$. Let $H_N$ be the image of $H$ modulo $N$; its cardinality is
\begin{equation}\label{sec2:vN}
v_N=|H_N|=\prod_{i=1}^r\frac{N}{\gcd(N,q_i)},
\end{equation}
so $v_N\to\infty$ as $N\to\infty$. The torus $\T_N^d$ is a disjoint union of non-interacting translates of $H_N$ with identical uniform-field partition functions, so the pressure per site of a single component equals $p_N^{\mathrm{per}}(\beta,h)$. For a fixed strictly subcritical $\beta>0$, applying~\eqref{sec2:zero-p}--\eqref{sec2:zero-S2} to the component $H_N$ with $v_N$ replacing $N^d$ gives
\begin{equation}\label{sec2:HN-zero}
\left\langle
\left|\frac{1}{v_N}\sum_{x\in H_N}S_x\right|^2
\right\rangle_{N,\beta,0}^{\mathrm{per}}
\longrightarrow 0.
\end{equation}
The zero frequencies in $\mathcal{K}_N\cap\mathcal{N}_J$ are precisely the characters trivial on $H_N$. Expanding~\eqref{sec2:Ghat-def} and using character orthogonality,
\[
\sum_{k\in\mathcal{K}_N\cap\mathcal{N}_J}e^{ik\cdot(x-y)}
=
\frac{N^d}{v_N}\1_{\{x-y\in H_N\}},
\]
we obtain
\begin{equation}\label{sec2:zero-sum}
\frac{1}{N^d}
\sum_{k\in\mathcal{K}_N\cap\mathcal{N}_J}
\widehat{G}_{\beta,N}^{\mathrm{per}}(k)
=
\left\langle
\left|\frac{1}{v_N}\sum_{x\in H_N}S_x\right|^2
\right\rangle_{N,\beta,0}^{\mathrm{per}}.
\end{equation}
Thus~\eqref{sec2:HN-zero} eliminates the entire zero-frequency mass, including all modes arising from disconnectedness.

Finally, put $\delta_J(k)=(\sum_{i=1}^r|e^{iq_i k_i}-1|^2)^{1/2}$. For $0<\epsilon\le 1$,~\eqref{sec2:lambdaJ-comp} yields
\begin{equation}\label{sec2:fr-small-ball}
\frac{1}{N^d}
\sum_{\substack{k\in\mathcal{K}_N\\0<\delta_J(k)\le\epsilon}}
\frac{1}{\lambda_J(k)}
\le C_J'\epsilon^{r-2}.
\end{equation}
Indeed, in each of the first $r$ coordinates multiplication by $q_i$ modulo $N$ has multiplicity at most $q_i$, while the remaining $d-r$ coordinates contribute $N^{d-r}$ choices, reducing the left-hand side to at most a constant times $N^{2-r}\sum_{1\le|m|\le C_J N\epsilon}|m|^{-2}$, which shell summation in dimension $r$ bounds by~\eqref{sec2:fr-small-ball}.

Combining~\eqref{eq:IR-hyp} with~\eqref{sec2:HN-zero}--\eqref{sec2:fr-small-ball} shows that at each fixed $\beta<\beta_c$, every weak subsequential limit of $\mathfrak{m}_{\beta,N}$ has a density satisfying
\begin{equation}\label{sec2:fr-dens}
0\le f_\beta(k)\le\frac{C_\beta}{\lambda_J(k)}
\quad\text{a.e.},
\end{equation}
by the same cutoff and Riemann-sum argument used for~\eqref{sec2:spec-dens}, now using cutoffs supported away from $\mathcal{N}_J$. For a sequence $\beta_j\uparrow\beta_c$ bounded away from $0$, local boundedness of $C_\beta$ and~\eqref{eq:IR-hyp} provide a common $L^1$ majorant for the densities in~\eqref{sec2:fr-dens}, so every weak subsequential limit is absolutely continuous with an integrable density. Since~\eqref{sec2:free-le-per} and~\eqref{sec2:sup-interchange} require only~\Cref{lem:ginibre}, repeating~\eqref{sec2:free-le-spec}--\eqref{sec2:crit-free-spec} establishes $\lim_{|x|\to\infty}G_{\beta_c}^{\mathrm{free}}(0,x)=0$.
\end{proof}

The order of limits in~\Cref{prop:free-decay} is essential: the thermodynamic limit is taken at strictly subcritical $\beta<\beta_c$, where pressure convexity controls the zero-frequency mass; the integrable infrared bound then permits passage to $\beta_c$; only afterward is the spin separation sent to infinity. In this way the hypothesis of~\Cref{thm:B} is verified independently of continuity at $\beta_c$.

%% file: sections/sec3_bridge.tex
\section{Matched-Flow Radius Depletion and the Finite-Range Bridge}\label{sec:bridge}

\noindent\emph{Proof strategy.}
The core implication of \Cref{thm:B} is that decay of the free-boundary two-point function forces the positive-boundary magnetization $m_+(\beta)$ to vanish.
We establish this by expanding the positive-boundary measure into sourceless directed flows equipped with random vertex matchings and simplex marks, and comparing two estimates for the logarithmic partition-function depletion $D_n$ accumulated along a marked ghost-trajectory segment $\eta=(x_1,\dots,x_n)$ (\Cref{fig:matched-flow}).
On the one hand, deleting the segment and comparing against the free two-point walk expansion bounds the average depletion by $O(\log n)$, controlled solely by the polynomial number $(2r_*n+1)^d$ of reachable endpoints.
On the other hand, assuming $m_+(\beta)>0$ together with free-boundary decay, amplitude FKG and fourth-harmonic identities force a uniform density of fixed-length blocks to visit well-separated vertices that retain positive post-deletion second harmonics; loop erasure within each such block yields a simple path incurring a uniform local depletion cost $\ge\delta$, producing an $\Omega(n)$ lower bound that contradicts the $O(\log n)$ upper bound in finite volume for sufficiently large $n$.

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{figures/fig1_matched_flow.pdf}
  \caption{Matched-flow ghost-trajectory deletion and depletion contradiction. \textbf{(a)} Dashed red arcs indicate compressed outer excursions between the ghost vertex $g$ and the deep interior of $\Lambda$ (where $\operatorname{dist}(x_1,\Lambda^c)>(n+2)r_*$); the marked interior segment $\eta=(x_1,\dots,x_n)$ retains physical predecessor and successor steps, and deleting $\eta$ reduces remaining vertex capacities $1-s(v)$ so that loop erasure between well-separated sites yields a simple path $P=(v_0,\dots,v_\ell)$ incurring a uniform local cost $\ge\delta$. \textbf{(b)} Competition between the linear accumulated lower bound $\frac{p\delta}{2L}n$ and the logarithmic free-walk upper bound $\frac{b^2}{\ee}+bd\log(2r_*n+1)$, which yields a contradiction in finite volume for sufficiently large $n$.}
  \label{fig:matched-flow}
\end{figure}

The same trajectory-deletion calculus also yields the following finite-volume two-point inequality, which holds without any decay or reflection-positivity hypothesis and combines with the depletion contradiction below to prove \Cref{thm:B} and \Cref{thm:A}(i).

\begin{proposition}[Finite-volume two-point comparison]\label{prop:fv-bridge}
Let $d\ge 2$, and let $J_z=J_{-z}\ge 0$ be a translation-invariant finite-range interaction on $\Z^d$ with $J_0=0$.
Consider the classical ferromagnetic $XY$ model at inverse temperature $\beta\ge 0$.
For every finite $\Lambda\subset\Z^d$ and every $x,y\in\Lambda$,
\begin{equation}\label{eq:finite-vol-bridge}
0\le G_\Lambda^+(x,y)-G_\Lambda^0(x,y)
\le H_1(0,x)H_1(0,y),
\end{equation}
where $H_1(0,x)=\langle\cos\theta_x\rangle_\Lambda^+$ denotes the finite-volume magnetization with all exterior spins fixed at angle zero, and $G_\Lambda^+(x,y)$, $G_\Lambda^0(x,y)$ denote the finite-volume two-point functions with positive and free boundary conditions, respectively.
\end{proposition}

The interaction graph in \Cref{prop:fv-bridge} need not be connected, and no reflection-positivity assumption enters either \Cref{prop:fv-bridge} or \Cref{thm:B}.

\subsection{Finite-volume notation and comparisons}\label{sec3:fv-comparisons}

Throughout this section we use the supremum norm $|x|=\|x\|_\infty$ on $\Z^d$ and write $B_R(x)=\{y\in\Z^d:|y-x|\le R\}$.
Let
\begin{equation}\label{sec3:params}
S=\{z\in\Z^d:J_z>0\},\qquad
r_*=\max_{z\in S}|z|,\qquad
J_{\min}=\min_{z\in S}J_z,\qquad
b=\frac{\beta}{2}\sum_z J_z.
\end{equation}
The assertions of \Cref{prop:fv-bridge} and \Cref{thm:B} are immediate if $S=\varnothing$ or $\beta=0$ (in which case the spins are independent uniform angles, so $G_\Lambda^+(x,y)=G_\Lambda^0(x,y)=\1_{\{x=y\}}$ and $H_1(0,x)=0$).
Throughout the remainder of the proof we therefore assume $S\neq\varnothing$ and $\beta>0$.

For a finite set $\Lambda\subset\Z^d$, let $E_\Lambda$ be the set of unordered pairs $\{u,v\}\subset\Lambda$ with $J_{v-u}>0$, and write the positive-boundary field at $v\in\Lambda$ (denoted $a_v$ in \Cref{sec:prelim}) as
\[
h_v=\beta\sum_{z:\,v+z\notin\Lambda}J_z.
\]
For a vector $s\in[0,1]^\Lambda$, define the remaining radii, effective couplings, and effective fields by
\begin{equation}\label{sec3:eff-couplings}
\rho_v(s)=\sqrt{1-s(v)},\qquad
K_{uv}(s)=\beta J_{v-u}\rho_u(s)\rho_v(s),\qquad
h_v(s)=h_v\rho_v(s).
\end{equation}
With $\dd\mu(\theta)=\prod_{v\in\Lambda}\dd\omega(\theta_v)=\prod_{v\in\Lambda}\dd\theta_v/(2\pi)$, put
\begin{equation}\label{sec3:part-fn}
\begin{aligned}
Z^+(s)
&=\int\exp\biggl\{
\sum_{\{u,v\}\in E_\Lambda}
K_{uv}(s)\cos(\theta_u-\theta_v)
+\sum_{v\in\Lambda}h_v(s)\cos\theta_v
\biggr\}\,\dd\mu(\theta),\\
Z^0(s)
&=\int\exp\biggl\{
\sum_{\{u,v\}\in E_\Lambda}
K_{uv}(s)\cos(\theta_u-\theta_v)
\biggr\}\,\dd\mu(\theta).
\end{aligned}
\end{equation}
Expectations with respect to the corresponding probability measures are denoted by $\langle\cdot\rangle_s^+$ and $\langle\cdot\rangle_s^0$.
For $k\ge 1$, write
\begin{equation}\label{sec3:harmonics-def}
\begin{aligned}
H_k(s,v)&=\langle\cos(k\theta_v)\rangle_s^+,\\
G_k^\#(s;u,v)&=\langle\cos(k(\theta_u-\theta_v))\rangle_s^\#,
\qquad \#\in\{+,0\}.
\end{aligned}
\end{equation}
Thus $G_\Lambda^\#(x,y)=G_1^\#(0;x,y)$.
We suppress $\Lambda$ and $\beta$ whenever their values are fixed.

We record the consequences of \Cref{lem:ginibre,lem:amp-fkg,cor:transverse} in this notation.
For arbitrary nonnegative edge couplings $K=(K_e)$ and fields $h=(h_v)$, \Cref{lem:ginibre} gives, for all integer vectors $p,q\in\Z^\Lambda$,
\begin{equation}\label{sec3:ginibre}
0\le\langle\ee^{\ii q\cdot\theta}\rangle=\langle\cos(q\cdot\theta)\rangle\le 1,
\qquad
\Cov\bigl(\cos(p\cdot\theta),\cos(q\cdot\theta)\bigr)\ge 0,
\end{equation}
so every such cosine expectation is nondecreasing in each nonnegative coupling or field.
Introduce
\begin{equation}\label{sec3:F-D-def}
F(s)=\log\frac{Z^+(s)}{Z^0(s)},\qquad
D(s)=F(0)-F(s).
\end{equation}
More generally, regarding the edge couplings $K$ and fields $h$ as independent nonnegative coordinates in $F(K,h)=\log Z(K,h)-\log Z(K,0)$, and writing $c_e=\cos(\theta_u-\theta_v)$ for $e=\{u,v\}\in E_\Lambda$, \Cref{lem:ginibre} gives
\begin{equation}\label{sec3:F-derivs}
\begin{aligned}
\partial_{K_e}F(K,h)&=\langle c_e\rangle_{K,h}-\langle c_e\rangle_{K,0}\ge 0,\\
\partial_{h_v}F(K,h)&=\langle\cos\theta_v\rangle_{K,h}\ge 0.
\end{aligned}
\end{equation}
Since all coordinates in \eqref{sec3:eff-couplings} decrease when $s$ increases, \Cref{lem:ginibre} and \eqref{sec3:F-D-def} yield
\begin{equation}\label{sec3:D-mono}
\begin{gathered}
s\le s'\quad\Longrightarrow\quad
0\le D(s)\le D(s'),\qquad
H_k(s,v)\ge H_k(s',v),\\
\ee^{D(s)}\frac{Z^+(s)}{Z^+(0)}=\frac{Z^0(s)}{Z^0(0)},
\end{gathered}
\end{equation}
where all assertions extend to vanishing radii by continuity.

By \Cref{lem:ginibre} and the volume monotonicity \eqref{eq:vol-mono} of \Cref{sec:prelim},
\begin{equation}\label{sec3:free-mono}
G_1^0(s;u,v)\le G_1^0(0;u,v)\le G_\beta^{\mathrm{free}}(u,v)
\end{equation}
and, together with the identification \eqref{eq:m-pin} of the infinite-volume positive-boundary magnetization with $m_+(\beta)=\partial_h^+p(\beta,0)$,
\begin{equation}\label{sec3:m-lower}
H_1(0,x)\ge m_+(\beta)
\qquad (x\in\Lambda).
\end{equation}
We note that in passing to the thermodynamic limit on cubes in \eqref{eq:m-pin}, the boundary interaction contributes $O(|\partial_{r_*}\Lambda|)$ to the log partition function, where $\partial_{r_*}\Lambda=\{v\in\Lambda:\dist(v,\Lambda^c)\le r_*\}$ denotes the interaction boundary layer of thickness $r_*$.

Finally, applying \Cref{lem:amp-fkg} and \Cref{cor:transverse} to the effective couplings $K(s)$ and fields $h(s)$ shows that for every choice of remaining radii $s\in[0,1]^\Lambda$ and all $u,v\in\Lambda$,
\begin{equation}\label{sec3:amp-bounds}
\begin{aligned}
0\le\langle\sin\theta_u\sin\theta_v\rangle_s^+
&\le\tfrac{1}{2}G_1^0(s;u,v),\\
G_2^0(s;u,v)&\le 4G_1^0(s;u,v),\\
G_2^+(s;u,v)&\ge H_2(s,u)H_2(s,v).
\end{aligned}
\end{equation}

\subsection{A uniform fourth-harmonic lower bound}\label{sec3:fourth-harmonic}

Adjoin a vertex $g$, called the ghost, with fixed angle $\theta_g=0$.
The physical edges have activities $\kappa_{uv}=\beta J_{v-u}/2$, and the ghost edges have activities $\kappa_{vg}=h_v/2$.
Activities are symmetric, and edges of zero activity are omitted.
In particular,
\begin{equation}\label{sec3:activity-sum}
\sum_{a\in\Lambda\cup\{g\}}\kappa_{va}=b
\qquad (v\in\Lambda).
\end{equation}
Put $\rho_g=1$.
A directed flow assigns an integer $n_{ab}\ge 0$ to each orientation of every edge.
Its divergence is
\[
\partial n(v)=\sum_a(n_{va}-n_{av}),
\qquad v\in\Lambda.
\]
No divergence is prescribed at $g$.
Write
\begin{equation}\label{sec3:flow-weights}
w(n)=\prod_{(a,b)}\frac{\kappa_{ab}^{n_{ab}}}{n_{ab}!},
\qquad
w_s(n)=\prod_{(a,b)}
\frac{(\kappa_{ab}\rho_a(s)\rho_b(s))^{n_{ab}}}{n_{ab}!},
\end{equation}
where the products run over directed edges; for a free boundary condition the ghost edges are absent.

For $q\in\Z^\Lambda$, let $C_s^\#(q)=\langle\ee^{\ii q\cdot\theta}\rangle_s^\#$.
Expanding the two exponentials associated with the two orientations of each edge and integrating the spin angles gives
\begin{equation}\label{sec3:flow-exp}
Z^\#(s)C_s^\#(q)=\sum_{\partial n=q}w_s(n).
\end{equation}
Indeed, writing $z_v=\ee^{\ii\theta_v}$, a copy oriented from $a$ to $b$ contributes $\bar z_a z_b$, so the integral of the resulting monomial vanishes unless the divergence equals $q$ at every physical vertex.
All expansions are absolutely convergent.

In the remainder of the proof of the implication in \Cref{thm:B}, suppose that
\begin{equation}\label{sec3:free-decay}
\lim_{|x|\to\infty}G_\beta^{\mathrm{free}}(0,x)=0
\end{equation}
and, seeking a contradiction, that
\begin{equation}\label{sec3:m-pos}
m=m_+(\beta)>0.
\end{equation}

\begin{lemma}[Uniform fourth-harmonic lower bound]\label{lem:fourth-harmonic}
Under \eqref{sec3:free-decay} and \eqref{sec3:m-pos}, there exist $R_0<\infty$ and $c_4>0$, independent of the finite volume $\Lambda$, such that
\begin{equation}\label{sec3:h4-bound}
H_4(0,x)\ge c_4
\qquad\text{whenever}\qquad
\dist(x,\Lambda^c)>R_0.
\end{equation}
\end{lemma}

\noindent\emph{Proof strategy.}
Averaging the spin field over a large graph ball $B_x$ inside the connected component of $x$ suppresses the transverse second moment via the amplitude-FKG bound~\eqref{sec3:amp-bounds} and free-boundary decay, so Jensen's inequality forces a positive fourth-moment correlation $\langle\RePart M_{B_x}^4\rangle_0^+\ge m^4/2$ and hence a quadruple $y_1,\dots,y_4\in B_x$ with $C_0^+(\sum_i\delta_{y_i})\ge m^4/2$.
Transporting these four charges to $x$ along bounded-length paths in $B_x$ via an injective flow shift---after truncating high edge multiplicities by single-edge deletion---produces the uniform lower bound $H_4(0,x)\ge c_4$.

\begin{proof}
Let $\mathcal{L}$ be the subgroup of $\Z^d$ generated by $S$.
The connected components of the interaction graph are the cosets of $\mathcal{L}$.
Since $S\neq\varnothing$, each component is infinite.

By \eqref{sec3:free-decay}, choose a nonnegative integer $R_1$ such that
\[
\sup_{|z|>R_1}G_\beta^{\mathrm{free}}(0,z)\le\frac{m^4}{12}.
\]
Choose a finite ball $B$ about the origin in the graph metric of $\mathcal{L}$, of graph radius $t$, so large that
\[
\frac{|B_{R_1}(0)|}{|B|}\le\frac{m^4}{12}.
\]
Every point of $B$ can be joined to the origin by a simple path of at most $t$ positive-coupling edges lying in $B$.
Set $R_0=r_*t$.
If $\dist(x,\Lambda^c)>R_0$, then $B_x=x+B$ lies in $\Lambda$.

Write $N=|B|$ and
\[
M_{B_x}=\frac{1}{N}\sum_{y\in B_x}\ee^{\ii\theta_y}=A+\ii B'.
\]
By \eqref{sec3:m-lower}, $\langle A\rangle_0^+\ge m$.
By \eqref{sec3:free-mono} and \eqref{sec3:amp-bounds},
\begin{equation}\label{sec3:transverse-avg}
\begin{aligned}
\langle(B')^2\rangle_0^+
&\le\frac{1}{2N^2}\sum_{y,z\in B_x}G_\beta^{\mathrm{free}}(y,z)\\
&\le\frac{|B_{R_1}(0)|}{2N}
+\frac{1}{2}\sup_{|z|>R_1}G_\beta^{\mathrm{free}}(0,z)
\le\frac{m^4}{12}.
\end{aligned}
\end{equation}
The choices of $R_1$ and $B$ have been made using the infinite-volume free correlation and are uniform in $\Lambda$.

Since $|A|\le 1$, Jensen's inequality gives
\begin{equation}\label{sec3:fourth-moment}
\begin{aligned}
\langle\RePart M_{B_x}^4\rangle_0^+
&=\langle A^4-6A^2(B')^2+(B')^4\rangle_0^+\\
&\ge\bigl(\langle A\rangle_0^+\bigr)^4-6\langle(B')^2\rangle_0^+
\ge\frac{m^4}{2}.
\end{aligned}
\end{equation}
Expanding the fourth power as an average over ordered quadruples, we obtain $y_1,\dots,y_4\in B_x$, with repetitions allowed, such that
\begin{equation}\label{sec3:quadruple}
C_0^+(q)\ge\frac{m^4}{2},
\qquad q=\sum_{i=1}^4\delta_{y_i}.
\end{equation}

Choose a simple directed path from $x$ to each $y_i$ inside $B_x$, allowing the empty path when $y_i=x$.
Let $p$ be their sum as a directed flow.
Then
\[
\partial p=4\delta_x-q,\qquad
\sum_e p_e\le T:=4t,\qquad
p_e\le 4.
\]
The map $n\mapsto n+p$ is an injection from flows of divergence $q$ into flows of divergence $4\delta_x$.

We control the change of the factorials in \eqref{sec3:flow-weights}.
With the convention $\delta_g=0$ on the physical vertex set, removal of one copy of a directed edge $e=(a,b)$ gives
\begin{equation}\label{sec3:edge-removal}
\frac{1}{Z^+(0)}\sum_{\partial n=q}n_{ab}w(n)
=\kappa_{ab}C_0^+(q-\delta_a+\delta_b)
\le\kappa_{ab}.
\end{equation}
Choose an integer $M\ge 0$ such that $Tb/(M+1)\le m^4/4$.
A union bound over the support of $p$, followed by \eqref{sec3:edge-removal}, shows that the normalized weight in \eqref{sec3:quadruple} carried by flows satisfying $n_e\le M$ for every $e\in\supp p$ is at least $m^4/4$.
For each such flow,
\[
\frac{w(n+p)}{w(n)}
=\prod_{e\in\supp p}\kappa_e^{p_e}\frac{n_e!}{(n_e+p_e)!}
\ge\min\biggl\{1,\frac{\beta J_{\min}}{2(M+4)}\biggr\}^T.
\]
Summing over the image of the injection and using \eqref{sec3:flow-exp}, we obtain \eqref{sec3:h4-bound} with
\begin{equation}\label{sec3:c4-def}
c_4=\frac{m^4}{4}\min\biggl\{1,\frac{\beta J_{\min}}{2(M+4)}\biggr\}^T>0.
\end{equation}
All choices depend only on the fixed interaction, $\beta$, $m$, and the decay in \eqref{sec3:free-decay}.
\end{proof}

\subsection{Matched flows and simplex marks}\label{sec3:matched-flows}

As observed in the two-replica orientation identity of \Cref{sec:prelim}, the ordinary two-copy flow expansion expresses $G_\Lambda^0(x,y)^2$ via a ratio $A_N(2q)/A_N(0)$ of multigraph orientation counts that decays exponentially along a doubled path, so connectivity alone provides no uniform lower bound on switching factors.
We therefore retain finer path information by matching incoming and outgoing edge copies at every physical vertex and attaching continuous simplex marks.

Begin by sampling a sourceless directed flow $n$ according to the normalized law
\[
\Prob_s^+(n)=\frac{\1_{\{\partial n=0\}}w_s(n)}{Z^+(s)}.
\]
In a sourceless flow, each physical vertex $v$ has equal indegree and outdegree, denoted by $k_v$.
Give the copies of each directed edge labels $1,\dots,n_{ab}$.
Conditionally on $n$, independently at every physical vertex choose a uniform bijection from its incoming to its outgoing half-edges.
Leave all half-edges at $g$ unmatched.

The resulting configuration decomposes uniquely into directed closed trajectories contained in $\Lambda$ and directed trajectories beginning at $g$ and ending upon their first return to $g$.
We call the latter \emph{ghost trajectories} and denote their collection by $\mathcal{T}$.
A trajectory may visit a vertex many times; each visit uses a distinct matching pair.

At each $v\in\Lambda$, assign a nonnegative mark to every matching pair, uniformly on the simplex
\begin{equation}\label{sec3:simplex}
\biggl\{(t_{v,1},\dots,t_{v,k_v})\in[0,\infty)^{k_v}:
\sum_{j=1}^{k_v}t_{v,j}\le 1-s(v)\biggr\}.
\end{equation}
The marks at different vertices are conditionally independent.
We denote the resulting law of the directed flow, its matchings, and its marks by $\Prob_s^+$, and the corresponding expectation by $\E_s^+$.
We write $\Prob^+$ and $\E^+$ when $s=0$.

For a prescribed ordered trajectory or portion thereof, let
\[
s_\gamma(v)=\sum_{j:\,x_j=v}t_j
\]
be the sum of the marks of its physical visits.
If $\gamma$ has physical visit sequence $x_1,\dots,x_\ell$, write
\begin{equation}\label{sec3:simplex-domain}
\begin{aligned}
\mathcal{S}_s(\gamma)
&=\bigl\{\boldsymbol{t}\in[0,\infty)^\ell:
s_\gamma(v)\le 1-s(v)\text{ for all }v\in\Lambda\bigr\},\\
W(\gamma)&=\prod_{e\in\gamma}\kappa_e,
\end{aligned}
\end{equation}
where the product counts successive directed edge occurrences with their multiplicities.
We write $\mathcal{S}(\gamma)=\mathcal{S}_0(\gamma)$.
All marks are measured in units of the original simplex capacity.

\begin{lemma}[Deletion of a marked ghost trajectory]\label{lem:ghost-deletion}
Fix a vertex sequence
\[
\gamma=(g,x_1,\dots,x_\ell,g),\qquad x_j\in\Lambda,
\]
with each successive edge of positive activity.
Count each occurrence of a complete ghost trajectory with this sequence once.
After summing over the original copy labels used by the trajectory and canonically relabeling the surviving copies, its joint intensity with the residual marked configuration is
\begin{equation}\label{sec3:deletion-intensity}
W(\gamma)\,\frac{Z^+(s+s_\gamma)}{Z^+(s)}\,\dd\boldsymbol{t}\,\Prob_{s+s_\gamma}^+(\dd\omega'),
\qquad \boldsymbol{t}\in\mathcal{S}_s(\gamma).
\end{equation}
In particular, conditional on the ordered vertex sequence and its visit marks under this counting measure, the residual marked configuration has exactly the law $\Prob_{s+s_\gamma}^+$.
\end{lemma}

\noindent\emph{Proof strategy.}
Because the uniform simplex density at each vertex cancels both the matching normalization $1/k_v!$ and the radius factor $(1-s(v))^{k_v}$, the joint density of a labeled matched flow and its marks reduces simply to $w(n)/Z^+(s)$ times Lebesgue measure on the vertex simplices.
Summing over ordered original copy labels used by $\gamma$ turns each directed edge factorial into the product of the deleted activity and the residual factorial, while canonical relabeling of surviving copies gives a bijection onto residual configurations whose remaining marks fill the reduced simplices of capacity $1-s(v)-s_\gamma(v)$.

\begin{proof}
For any sourceless flow, the equality of the indegree and outdegree at every physical vertex implies
\[
w_s(n)=w(n)\prod_{v\in\Lambda}(1-s(v))^{k_v}.
\]
A particular matching has conditional probability $\prod_v 1/k_v!$.
The simplex in \eqref{sec3:simplex} has volume $(1-s(v))^{k_v}/k_v!$, so its uniform probability density is $k_v!/(1-s(v))^{k_v}$.
Multiplying these factors, we find that the joint density of a particular directed flow, its matching, and its marks is
\begin{equation}\label{sec3:joint-density}
\frac{w(n)}{Z^+(s)}\prod_{v\in\Lambda}\prod_{j=1}^{k_v}\dd t_{v,j}
\end{equation}
on the prescribed simplices.
When $s(v)=1$, the flow has $k_v=0$ almost surely, and the corresponding factor is interpreted as one.

Suppose that $\gamma$ uses the directed edge $e$ exactly $p_e$ times, and put $m_e=n_e-p_e$.
The ordered occurrences of $e$ along $\gamma$ can be assigned distinct original copy labels in
\[
(n_e)_{p_e}=\frac{n_e!}{m_e!}
\]
ways.
Consequently, summing over these assignments changes the factor for $e$ in \eqref{sec3:joint-density} into
\begin{equation}\label{sec3:edge-cancel}
\frac{n_e!}{m_e!}\frac{\kappa_e^{n_e}}{n_e!}
=\kappa_e^{p_e}\frac{\kappa_e^{m_e}}{m_e!}.
\end{equation}
This calculation applies separately to the two orientations of each edge.

For any fixed assignment of the ordered copies, the matching pair at every prescribed visit is determined.
If $a_v$ of these visits occur at $v$, precisely $d_v=k_v-a_v$ pairs remain there.
Their marks range over the simplex of capacity $1-s(v)-s_\gamma(v)$.
In particular, for a fixed residual matching, their integral is
\begin{equation}\label{sec3:res-simplex}
\frac{(1-s(v)-s_\gamma(v))^{d_v}}{d_v!}.
\end{equation}
The prescribed marks are indexed by their positions in the trajectory; no permutation factor arises from repeated visits to one vertex.

Because the deleted trajectory starts and ends at $g$, the residual flow is sourceless at every physical vertex.
On each directed edge, relabel the surviving copies $1,\dots,m_e$ in increasing order of their original labels, transporting their incident matching pairs and marks with them.
For each choice of the deleted ordered labels, this is a bijection onto the set of residual labeled configurations.
Its inverse restores the surviving copies to the complementary labels and inserts the prescribed trajectory, with its matching pairs and marks in their specified order.

In particular, two different trajectories having the same vertex sequence are counted separately by their ordered copy assignments.
There is no cyclic symmetry factor, since the initial ghost half-edge distinguishes the beginning of each trajectory.

Multiplying \eqref{sec3:edge-cancel} over the edges and retaining the residual marks, the joint density becomes
\[
\frac{W(\gamma)}{Z^+(s)}
\biggl(\prod_e\frac{\kappa_e^{m_e}}{m_e!}\biggr)
\dd\boldsymbol{t}\prod_{v,j}^{\mathrm{remaining}}\dd t_{v,j}
\]
on the residual simplices of capacities $1-s(v)-s_\gamma(v)$.
By \eqref{sec3:joint-density}, its factor involving the residual configuration is exactly $Z^+(s+s_\gamma)\Prob_{s+s_\gamma}^+(\dd\omega')$.
This proves \eqref{sec3:deletion-intensity}.

Equivalently, for every nonnegative measurable function $f$,
\begin{equation}\label{sec3:deletion-expectation}
\begin{aligned}
&\E_s^+\sum_{\Gamma\in\mathcal{T}}
\1_{\{\operatorname{seq}(\Gamma)=\gamma\}}
f(\boldsymbol{t}_\Gamma,\omega\setminus\Gamma)\\
&\quad=W(\gamma)\int_{\mathcal{S}_s(\gamma)}
\frac{Z^+(s+s_\gamma)}{Z^+(s)}
\,\E_{s+s_\gamma}^+\bigl[f(\boldsymbol{t},\omega')\bigr]\,\dd\boldsymbol{t},
\end{aligned}
\end{equation}
where the residual copies on the left are canonically relabeled.
The conditioning in the statement is with respect to the variables retained in \eqref{sec3:deletion-expectation}; conditioning additionally on numerical values of the original copy labels would in general constrain the residual multiplicities.
\end{proof}

\subsection{Harmonics and distinct ghost trajectories}\label{sec3:harmonics}

For $v\in\Lambda$, define
\[
L_v=\#\{\Gamma\in\mathcal{T}:v\in\Gamma\}.
\]
A trajectory contributes one to $L_v$ regardless of its number of visits to $v$.

\begin{lemma}[Harmonic identities]\label{lem:harmonic-id}
For every remaining-radius vector $s\in[0,1]^\Lambda$ and every $v\in\Lambda$,
\begin{equation}\label{sec3:h2-id}
H_2(s,v)=\E_s^+\biggl[\frac{L_v}{L_v+1}\biggr]
\end{equation}
and
\begin{equation}\label{sec3:h4-id}
H_4(s,v)=\E_s^+\biggl[\frac{L_v(L_v-1)}{(L_v+1)(L_v+2)}\biggr].
\end{equation}
Consequently,
\begin{equation}\label{sec3:harmonic-prob}
\begin{aligned}
\tfrac{1}{2}\Prob_s^+(L_v\ge 1)&\le H_2(s,v)\le\Prob_s^+(L_v\ge 1),\\
H_4(s,v)&\le\Prob_s^+(L_v\ge 2).
\end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
Integrate out the marks.
We use an equivalent representation in terms of labeled undirected copies.
For each undirected edge $e=\{a,b\}$, let $N_e=n_{ab}+n_{ba}$ and assign labels $1,\dots,N_e$ to its copies.
For fixed values of $n_{ab}$ and $n_{ba}$, the number of choices of their orientations is $\binom{N_e}{n_{ab}}$, so the weight $(\kappa_e\rho_a\rho_b)^{N_e}/N_e!$ per labeled orientation, summed over orientations with these counts, recovers the directed factorial weight.

Leave the vertex $v$ unpaired and retain the pairings at all other physical vertices, forgetting the orientations for the moment.
A fixed undirected structure consists of the labeled copies and an unordered pairing of their incident half-edges at each $u\in\Lambda\setminus\{v\}$.
Write $2k_u$ for the degree there.
Every orientation compatible with these pairings, with one incoming and one outgoing half-edge in each pair, has the same unnormalized weight
\begin{equation}\label{sec3:unpaired-weight}
\biggl(\prod_{e=\{a,b\}}\frac{(\kappa_e\rho_a(s)\rho_b(s))^{N_e}}{N_e!}\biggr)
\prod_{u\in\Lambda\setminus\{v\}}\frac{1}{k_u!}.
\end{equation}
Indeed, for any fixed compatible orientation there are $k_u!$ incoming-to-outgoing bijections at $u$, each with weight $1/k_u!$.
At $v$ the matching has been summed out in the sourceless expansion; for the harmonic insertions the divergence at $v$ is allowed to change and no matching is imposed there.
Thus \eqref{sec3:unpaired-weight} applies to all three angular integrals.
The ghost is unpaired throughout.

The undirected structure decomposes into closed trajectories and paths with endpoints in $\{v,g\}$.
Each component can be oriented in either direction, independently of the others.
Closed trajectories and paths with both endpoints equal contribute orientation factors independent of $\theta_v$.
If $j$ paths join $v$ to $g$, their entire dependence on $\theta_v$ is
\begin{equation}\label{sec3:theta-factor}
(\ee^{\ii\theta_v}+\ee^{-\ii\theta_v})^j.
\end{equation}
For odd $j$, the integral of \eqref{sec3:theta-factor} against any of $1$, $\cos(2\theta_v)$, $\cos(4\theta_v)$ vanishes.

Let $j=2r$.
The three integrals, with respect to normalized angular measure, are respectively
\begin{equation}\label{sec3:binom-counts}
\binom{2r}{r},\qquad
\frac{1}{2}\biggl[\binom{2r}{r-1}+\binom{2r}{r+1}\biggr]=\binom{2r}{r+1},\qquad
\binom{2r}{r+2},
\end{equation}
where the last equality for the fourth harmonic follows in the same way and binomial coefficients outside their natural range are zero.

In a sourceless orientation, exactly $r$ of the paths joining $v$ and $g$ point from $g$ to $v$, and the other $r$ point from $v$ to $g$.
Restore any compatible matching at $v$.
Starting with one of the paths from $g$ to $v$, one may traverse several paths from $v$ to itself before leaving along a path from $v$ to $g$.
The continuation cannot enter a closed cycle, since its first entry into such a cycle would have two distinct predecessors, contradicting the bijectivity of the matching.
Since the configuration is finite, the continuation must terminate at $g$.

Distinct paths from $g$ to $v$ extend to distinct ghost trajectories.
Conversely, the initial part of every ghost trajectory visiting $v$, stopped at its first visit to $v$, is one of these $r$ paths.
Hence $L_v=r$ for every restoration of the matching.

Dividing the second and third orientation counts in \eqref{sec3:binom-counts} by the first gives
\begin{equation}\label{sec3:binom-ratios}
\frac{\binom{2r}{r+1}}{\binom{2r}{r}}=\frac{r}{r+1},\qquad
\frac{\binom{2r}{r+2}}{\binom{2r}{r}}=\frac{r(r-1)}{(r+1)(r+2)}.
\end{equation}
Averaging over the undirected structures with their sourceless weights proves \eqref{sec3:h2-id} and \eqref{sec3:h4-id}.
The bounds in \eqref{sec3:harmonic-prob} follow pointwise from the two rational functions.
\end{proof}

Combining \Cref{lem:fourth-harmonic,lem:harmonic-id}, we obtain
\begin{equation}\label{sec3:L2-lower}
\Prob^+(L_v\ge 2)\ge c_4
\qquad \bigl(\dist(v,\Lambda^c)>R_0\bigr).
\end{equation}
The distinction between two distinct ghost trajectories and two visits by a single trajectory will be essential when a complete trajectory is deleted.

\subsection{The measure on trajectory segments}\label{sec3:segment-measure}

Fix a nonempty finite volume $\Lambda\subset\Z^d$ ($0<|\Lambda|<\infty$) and an integer $n\ge 2$.
Define the inner regions
\begin{equation}\label{eq:U-V-sets}
\begin{aligned}
U_n&=\{v\in\Lambda:\dist(v,\Lambda^c)>(n+2)r_*\},\\
V_n&=\{v\in\Lambda:\dist(v,\Lambda^c)>R_0+(2n+5)r_*\}.
\end{aligned}
\end{equation}
Every physical vertex adjacent to the ghost lies within distance $r_*$ of $\Lambda^c$, and each physical step has length at most $r_*$.

Given a ghost trajectory $\Gamma=(g,v_1,\dots,v_\ell,g)$ and a position $j$ with $v_j\in U_n$, consider the segment of $n$ physical visits
\[
\eta=(x_1,\dots,x_n)=(v_j,\dots,v_{j+n-1}).
\]
By the definition of $U_n$, all these visits, as well as their predecessor $v_{j-1}$ and successor $v_{j+n}$, are physical.
Denote the marks of the segment by $t_1,\dots,t_n$.

For a nonnegative measurable observable $Q$ of the marked configuration, the distinguished trajectory, and the distinguished position, define the finite measure
\begin{equation}\label{sec3:Mn-def}
\mathcal{M}_n[Q]
=\frac{1}{|\Lambda|}\E^+\sum_{\Gamma\in\mathcal{T}}\sum_{j:\,v_j\in U_n}Q(\omega,\Gamma,j).
\end{equation}
This measure counts visits with their trajectory and position labels; overlapping segments of the same trajectory are counted separately, and there is no random normalization by the number of trajectories or eligible positions.

For the selected segment put
\begin{equation}\label{sec3:si-Di}
s_i(v)=\sum_{\substack{1\le h\le i\\ x_h=v}}t_h,
\qquad s_0=0,\qquad
D_i=D(s_i),\qquad
\widehat{s}=s_\Gamma.
\end{equation}
By construction all marks in this definition belong to one and the same marked configuration.
Thus, coordinatewise and for every realization,
\begin{equation}\label{sec3:si-mono}
0=s_0\le s_1\le\dots\le s_n\le\widehat{s}\le 1,
\qquad
0=D_0\le D_1\le\dots\le D_n.
\end{equation}

\begin{lemma}[Uniform local moment bounds]\label{lem:local-moments}
For every $v\in\Lambda$ and every integer $r\ge 1$,
\begin{equation}\label{sec3:falling-fact}
\E^+[(k_v)_r]\le b^r,
\end{equation}
where $(k)_r=k(k-1)\cdots(k-r+1)$.
In particular,
\begin{equation}\label{sec3:Mn-moments}
\mathcal{M}_n[1]\le b,\qquad
\mathcal{M}_n[\1_{\{t_i<\varepsilon\}}]\le (b^2+b)\varepsilon
\end{equation}
for all $1\le i\le n$ and $0<\varepsilon<1$.
\end{lemma}

\begin{proof}
The falling factorial $(k_v)_r$ counts ordered choices of $r$ distinct outgoing copies at $v$.
For a prescribed ordered list of neighboring vertices $a_1,\dots,a_r$, delete the corresponding outgoing copies.
As in \eqref{sec3:edge-cancel}, the falling factorials cancel the appropriate edge factorials, and the residual divergence is $\sum_{j=1}^r\delta_{a_j}-r\delta_v$, with $\delta_g=0$.
Thus
\[
\E^+[(k_v)_r]
=\sum_{a_1,\dots,a_r}\biggl(\prod_{j=1}^r\kappa_{va_j}\biggr)
C_0^+\biggl(\sum_{j=1}^r\delta_{a_j}-r\delta_v\biggr)
\le\biggl(\sum_a\kappa_{va}\biggr)^r=b^r,
\]
by \eqref{sec3:ginibre} and \eqref{sec3:activity-sum}.
In particular,
\begin{equation}\label{sec3:kv-moments}
\E^+k_v\le b,\qquad
\E^+k_v^2=\E^+[(k_v)_2]+\E^+k_v\le b^2+b.
\end{equation}

Each ghost-trajectory visit to $v$ uses one of its $k_v$ matching pairs.
The number of eligible visits is consequently at most $\sum_v k_v$.
Taking expectations and dividing by $|\Lambda|$ gives the first bound in \eqref{sec3:Mn-moments}.

Conditional on the flow $\boldsymbol{n}$ and matching, a specified coordinate of the unit simplex at a vertex of degree $k_v=k\ge 1$ satisfies
\begin{equation}\label{sec3:simplex-tail}
\Prob^+(t<\varepsilon\mid\boldsymbol{n},\text{matching})
=1-(1-\varepsilon)^k\le k\varepsilon.
\end{equation}
Indeed, the subset on which this coordinate is at least $\varepsilon$ is a translate of a simplex with capacity $1-\varepsilon$, of volume $(1-\varepsilon)^k/k!$.

For fixed $i$, the map $(\Gamma,j)\mapsto(\Gamma,j+i-1)$ is injective on the eligible trajectory positions; this remains true when many of the positions correspond to the same physical vertex.
At a vertex $v$, at most $k_v$ matching pairs can occur in the image.
Applying \eqref{sec3:simplex-tail} to each such pair and then \eqref{sec3:kv-moments} gives
\[
\mathcal{M}_n[\1_{\{t_i<\varepsilon\}}]
\le\frac{\varepsilon}{|\Lambda|}\sum_{v\in\Lambda}\E^+k_v^2
\le(b^2+b)\varepsilon. \qedhere
\]
\end{proof}

\subsection{The partition-function cost of a segment}\label{sec3:segment-cost}

\begin{lemma}[Segment comparison]\label{lem:segment-comp}
For every nonempty finite $\Lambda\subset\Z^d$ and every $n\ge 2$,
\begin{equation}\label{sec3:exp-Dn}
\mathcal{M}_n[\ee^{D_n}]\le b^2(2r_*n+1)^d.
\end{equation}
Consequently,
\begin{equation}\label{sec3:log-Dn}
\mathcal{M}_n[D_n]\le\frac{b^2}{\ee}+bd\log(2r_*n+1).
\end{equation}
\end{lemma}

\noindent\emph{Proof strategy.}
Deleting the $n$ designated visits of a ghost-trajectory segment together with its incident predecessor and successor edges leaves a residual matched flow carrying two external half-edges, whose weight is bounded by $Z^+(s_n)$ times uniformly bounded boundary factors.
Multiplying by $\ee^{D_n}$ converts $Z^+(s_n)/Z^+(0)$ exactly into the free ratio $Z^0(s_n)/Z^0(0)$, turning the sum over length-$n$ segments with fixed endpoints into a subseries of the free two-point walk expansion $G_\Lambda^0(a,z)\le 1$.
Summing over the at most $(2r_*n+1)^d$ reachable endpoints yields~\eqref{sec3:exp-Dn}, and Jensen's inequality gives~\eqref{sec3:log-Dn}.

\begin{proof}
We first explain the matching convention for a flow with external half-edges.
At a physical vertex $v$, add $i_v$ distinguishable incoming and $o_v$ distinguishable outgoing external half-edges.
A residual directed flow $m$ can be matched precisely when
\[
d_v=\operatorname{out}_m(v)+o_v=\operatorname{in}_m(v)+i_v,
\qquad
\partial m(v)=i_v-o_v.
\]
There are $d_v!$ compatible matchings at $v$.
After the marks of some prescribed visits have been fixed, let $1-s(v)$ be the remaining capacity at $v$.
Integration of the residual marks for one matching contributes $(1-s(v))^{d_v}/d_v!$.
Summing over the matchings gives
\begin{equation}\label{sec3:ext-radii}
\begin{aligned}
\prod_v(1-s(v))^{d_v}
&=\prod_v\rho_v(s)^{i_v+o_v}
\prod_v\rho_v(s)^{\operatorname{in}_m(v)+\operatorname{out}_m(v)}\\
&=\prod_v\rho_v(s)^{i_v+o_v}
\prod_{(a,b)}(\rho_a(s)\rho_b(s))^{m_{ab}}.
\end{aligned}
\end{equation}
Summing the remaining directed edge weights by \eqref{sec3:flow-exp}, the unrestricted matched-flow weight with these external half-edges is therefore
\begin{equation}\label{sec3:ext-weight}
Z^\#(s)\,C_s^\#(i-o)\prod_v\rho_v(s)^{i_v+o_v}.
\end{equation}
This formula keeps distinct any external labels at coincident vertices.

Fix a segment $\eta=(x_1,\dots,x_n)$, its predecessor $w$, and its successor $y$.
In the selected trajectory, the indicated portion is
\[
w\longrightarrow x_1\longrightarrow\dots\longrightarrow x_n\longrightarrow y.
\]
Delete its $n+1$ directed edge copies and the $n$ matching pairs at its designated visits.
At $w$, replace the deleted outgoing half-edge by an external outgoing half-edge, preserving its matching partner and mark.
At $y$, replace the deleted incoming half-edge by an external incoming half-edge in the same manner.

The residual flow has divergence $\delta_y-\delta_w$.
The portion preceding the segment must originate at $g$, and the portion following the segment must terminate at $g$.
Dropping these two connectivity requirements increases the total weight.

For each directed edge used $p_e$ times in the indicated portion, the ordered copy assignments give the cancellation \eqref{sec3:edge-cancel}.
The specified matching pairs are determined by those assignments.
After canonical relabeling, insertion of the removed portion into a residual configuration satisfying the two connectivity requirements uniquely recovers the original trajectory and the designated position on it.
In particular, the number of occurrences of an identical vertex sequence is fully accounted for by the ordered copy assignments and the external labels.

Applying \eqref{sec3:ext-weight} with one external outgoing half-edge at $w$ and one external incoming half-edge at $y$, the intensity of this segment, before division by $|\Lambda|$, is bounded above by
\begin{equation}\label{sec3:seg-intensity}
\kappa_{wx_1}\kappa_{x_ny}W(\eta)
\frac{Z^+(s_n)}{Z^+(0)}
\rho_w(s_n)\rho_y(s_n)
C_{s_n}^+(\delta_y-\delta_w)\,\dd t_1\cdots\dd t_n,
\qquad \boldsymbol{t}\in\mathcal{S}(\eta).
\end{equation}
Here $W(\eta)=\prod_{j=1}^{n-1}\kappa_{x_jx_{j+1}}$.
The remaining capacity at each vertex has been reduced by the sum of all its designated visit marks, including visits to $w$ or $y$ that may occur inside the segment.
If $w=y$, the two external labels remain distinct, and \eqref{sec3:seg-intensity} contains the factor $\rho_w(s_n)^2$.

By \eqref{sec3:ginibre}, the product of the two radius factors and the charge correlation in \eqref{sec3:seg-intensity} lies in $[0,1]$.
Multiplying by $\ee^{D_n}$ and using the exact identity in \eqref{sec3:D-mono} gives
\begin{equation}\label{sec3:pos-to-free}
\ee^{D_n}\frac{Z^+(s_n)}{Z^+(0)}=\frac{Z^0(s_n)}{Z^0(0)}.
\end{equation}
The sums over $w$ and $y$ of the two exterior activities are bounded by $b^2$, by \eqref{sec3:activity-sum}.
Consequently,
\begin{equation}\label{sec3:exp-Dn-sum}
\mathcal{M}_n[\ee^{D_n}]
\le\frac{b^2}{|\Lambda|}
\sum_{a\in U_n}
\sum_{\substack{\eta=(x_1,\dots,x_n)\\
x_1=a,\ \{x_j,x_{j+1}\}\in E_\Lambda}}
W(\eta)\int_{\mathcal{S}(\eta)}\frac{Z^0(s_\eta)}{Z^0(0)}\,\dd\boldsymbol{t}.
\end{equation}

We next identify the sum over walks with fixed endpoints as a subseries of a free two-point function.
In the free flow expansion introduce an external incoming half-edge at $a$ and an external outgoing half-edge at $z$.
Start from the incoming half-edge and follow the matching.
The resulting open trajectory must terminate at the external outgoing half-edge, since there is no ghost and a path from an unmatched initial half-edge cannot enter an independent closed cycle in a bijective matching.

Delete this open trajectory, including both external labels and the matching pair at each of its physical visits.
The residual flow is sourceless.
The same ordered copy summation as in \eqref{sec3:edge-cancel}, followed by integration of the residual marks, gives the exact identity
\begin{equation}\label{sec3:free-walk-id}
G_\Lambda^0(a,z)
=\sum_{\eta:\,a\to z}
W(\eta)\int_{\mathcal{S}(\eta)}\frac{Z^0(s_\eta)}{Z^0(0)}\,\dd\boldsymbol{t}.
\end{equation}
The sum includes every finite walk in $E_\Lambda$ from $a$ to $z$, with repeated vertices and repeated edges allowed.
To verify the normalization, before deletion \eqref{sec3:ext-weight} with $s=0$ gives precisely $Z^0(0)C_0^0(\delta_a-\delta_z)$, and the inverse insertion of the ordered open trajectory recovers every matched configuration exactly once.

If $a=z$, the two external half-edges are still distinguished: their direct matching corresponds to an open trajectory with a single physical visit whose mark is integrated, nontrivial returning walks also occur, and the full sum in \eqref{sec3:free-walk-id} equals $G_\Lambda^0(a,a)=1$.

All terms in \eqref{sec3:free-walk-id} are nonnegative.
For fixed $a,z$, the terms with precisely $n$ physical visits thus sum to at most one.
Such a walk can terminate only at a vertex $z$ satisfying $|z-a|\le r_*(n-1)$, and there are at most $(2r_*n+1)^d$ such vertices.
Equation \eqref{sec3:exp-Dn-sum} now gives
\[
\mathcal{M}_n[\ee^{D_n}]
\le\frac{b^2|U_n|}{|\Lambda|}(2r_*n+1)^d
\le b^2(2r_*n+1)^d.
\]
This proves \eqref{sec3:exp-Dn}.

Finally, let $a_n=\mathcal{M}_n[1]$.
If $a_n=0$, then \eqref{sec3:log-Dn} is immediate.
Otherwise Jensen's inequality applied to $\mathcal{M}_n/a_n$ gives
\begin{equation}\label{sec3:jensen-Dn}
\begin{aligned}
\mathcal{M}_n[D_n]
&\le a_n\log\frac{\mathcal{M}_n[\ee^{D_n}]}{a_n}\\
&\le a_n\log\frac{b^2}{a_n}+da_n\log(2r_*n+1)\\
&\le\frac{b^2}{\ee}+bd\log(2r_*n+1).
\end{aligned}
\end{equation}
For the last line we used $a_n\le b$ from \Cref{lem:local-moments} and $\sup_{x>0}x\log(b^2/x)=b^2/\ee$.
\end{proof}

The conversion in \eqref{sec3:pos-to-free} is essential: it retains the free partition-function weight of the remaining radii, so that the entire sum over walks with given endpoints is bounded by \eqref{sec3:free-walk-id}.

\subsection{Positive second-harmonic density after deletion}\label{sec3:post-del}

We next show that a positive density of the selected visits retains a positive second harmonic after the \emph{entire} distinguished ghost trajectory has been removed.

\begin{lemma}[Second harmonic after deletion]\label{lem:post-del-h2}
Assume \eqref{sec3:free-decay} and \eqref{sec3:m-pos}, and let $\Lambda\subset\Z^d$ be nonempty and finite.
If
\begin{equation}\label{sec3:Vn-vol}
|V_n|\ge\tfrac{1}{2}|\Lambda|,
\end{equation}
then, for every $1\le i\le n$,
\begin{equation}\label{sec3:post-del-bound}
\mathcal{M}_n[H_2(\widehat{s},x_i)]\ge c,
\qquad c=\frac{c_4}{2}>0.
\end{equation}
\end{lemma}

\begin{proof}
Fix $i$.
For a selected trajectory and position, let $B_i$ be the event that a ghost trajectory distinct from the selected one passes through $x_i$.

We first identify the conditional law relevant to this event.
For a fixed ordered vertex sequence $\gamma=(g,v_1,\dots,v_\ell,g)$, an eligible position $j$, and all the marks $\boldsymbol{t}_\gamma$ of this entire trajectory, \Cref{lem:ghost-deletion} gives the following joint measure after summing its original copy labels and canonically relabeling the surviving copies:
\begin{equation}\label{sec3:Mn-joint}
\dd\mathcal{M}_n(\gamma,j,\boldsymbol{t}_\gamma,\omega')
=\frac{\1_{\{v_j\in U_n\}}}{|\Lambda|}
W(\gamma)\frac{Z^+(\widehat{s})}{Z^+(0)}\,\dd\boldsymbol{t}_\gamma\,\Prob_{\widehat{s}}^+(\dd\omega').
\end{equation}
The indicator of eligibility is determined by the ordered vertex sequence and $j$, so passage from counting complete trajectories to counting eligible positions introduces no additional factor depending on $\omega'$.

Deletion of a complete trajectory leaves every other matching pair intact.
Hence $B_i$ is precisely the event that the residual configuration contains at least one ghost trajectory through $x_i$.
By \eqref{sec3:harmonic-prob} and \eqref{sec3:Mn-joint},
\begin{equation}\label{sec3:Bi-to-H2}
\mathcal{M}_n[\1_{B_i}]
=\mathcal{M}_n\bigl[\Prob_{\widehat{s}}^+(L_{x_i}\ge 1)\bigr]
\le 2\mathcal{M}_n[H_2(\widehat{s},x_i)].
\end{equation}
In fact, the residual number of distinct ghost trajectories through $x_i$ is exactly $L_{x_i}-1$, so \eqref{sec3:h2-id} and \eqref{sec3:Mn-joint} yield the more precise identity
\begin{equation}\label{sec3:H2-exact}
\mathcal{M}_n[H_2(\widehat{s},x_i)]
=\mathcal{M}_n\biggl[\frac{L_{x_i}-1}{L_{x_i}}\biggr],
\end{equation}
where the variable on the right refers to the original configuration and $L_{x_i}\ge 1$.

We bound $\mathcal{M}_n[\1_{B_i}]$ from below by counting backwards from $V_n$.
Fix $v\in V_n$ and a visit $(\Gamma,k)$ of a ghost trajectory to $v$.
Moving backwards $i-1$ positions along the trajectory cannot encounter $g$, for otherwise $v$ would lie within distance $ir_*$ of $\Lambda^c$.
The position $j=k-i+1$ obtained in this way satisfies
\[
\dist(v_j,\Lambda^c)\ge\dist(v,\Lambda^c)-(i-1)r_*>(n+2)r_*.
\]
It is therefore eligible in \eqref{sec3:Mn-def}, and its $i$-th visit is the original visit to $v$.

The map $(\Gamma,k)\mapsto(\Gamma,k-i+1)$ is injective.
On $\{L_v\ge 2\}$, at least two distinct trajectory visits to $v$ consequently give eligible positions satisfying $B_i$.
Summing these contributions and using \eqref{sec3:L2-lower} and \eqref{sec3:Vn-vol}, we obtain
\begin{equation}\label{sec3:Bi-lower}
\mathcal{M}_n[\1_{B_i}]
\ge\frac{2}{|\Lambda|}\sum_{v\in V_n}\Prob^+(L_v\ge 2)
\ge\frac{2c_4|V_n|}{|\Lambda|}
\ge c_4.
\end{equation}
Combining \eqref{sec3:Bi-to-H2} and \eqref{sec3:Bi-lower} proves the lemma.
\end{proof}

\subsection{A local positive cost}\label{sec3:local-cost}

We now give the analytic estimate that converts separated positive second harmonics into a strictly positive change of $D$.
The uniformity in the initial radius vector will allow repeated visits to the same physical vertices.

\begin{lemma}[Local positive cost]\label{lem:local-cost}
Assume \eqref{sec3:free-decay}.
For every $a>0$ there exists $R=R(a)<\infty$ with the following property.
Let $0<\eta\le 1$, $L\ge 1$, and let $s\le s'$ be two vectors in $[0,1]^\Lambda$.
Suppose there is a simple path $P=(v_0,\dots,v_\ell)$ in $E_\Lambda$ such that
\begin{equation}\label{sec3:path-hyp}
\begin{gathered}
1\le\ell\le L,\qquad |v_0-v_\ell|\ge R,\\
s'(v)-s(v)\ge\eta\quad(v\in P),\\
H_2(s,v_0)\ge a,\qquad H_2(s,v_\ell)\ge a.
\end{gathered}
\end{equation}
Then
\begin{equation}\label{sec3:delta-cost}
D(s')-D(s)\ge\delta>0,
\end{equation}
where $\delta$ depends only on $a,\eta,L,\beta,J_{\min}$.
In particular, $\delta$ is independent of the volume and of the values of the remaining radii before the change.
\end{lemma}

\noindent\emph{Proof strategy.}
At separation $|v_0-v_\ell|\ge R$, the amplitude-FKG bounds \eqref{sec3:amp-bounds} produce a uniform gap $G_2^+(s;v_0,v_\ell)-G_2^0(s;v_0,v_\ell)\ge a^2/2$, which passes by nonnegative Fourier expansion and Ginibre monotonicity to the local path observable $Q_P=\prod_{e\in P}c_e^2$.
Because increasing $s$ to $s'$ lowers every edge coupling $K_e$ on $P$ by at least $\beta J_{\min}\eta$ regardless of the initial radii, we may perturb each edge coupling along $P$ independently inside this window and express a smooth approximation $Q_{P,\lambda}$ as a finite-difference combination of exponential tilts whose positive-to-free discrepancies are all controlled by $D(s')-D(s)$.

\begin{proof}
We may assume $a\le 1$ (otherwise the hypotheses are vacuous).
By \eqref{sec3:free-decay}, choose $R\ge 1$ so that
\begin{equation}\label{sec3:R-choice}
\sup_{|z|\ge R}G_\beta^{\mathrm{free}}(0,z)\le\frac{a^2}{8}.
\end{equation}

First, \eqref{sec3:amp-bounds} and the endpoint assumptions give
\[
G_2^+(s;v_0,v_\ell)\ge H_2(s,v_0)H_2(s,v_\ell)\ge a^2.
\]
On the other hand, \eqref{sec3:free-mono}, \eqref{sec3:amp-bounds}, and \eqref{sec3:R-choice} imply
\[
G_2^0(s;v_0,v_\ell)\le 4G_\beta^{\mathrm{free}}(v_0,v_\ell)\le\frac{a^2}{2}.
\]
It follows that
\begin{equation}\label{sec3:G2-gap}
G_2^+(s;v_0,v_\ell)-G_2^0(s;v_0,v_\ell)\ge\frac{a^2}{2}.
\end{equation}

Second, introduce the local observable
\begin{equation}\label{sec3:QP-def}
Q_P(\theta)=\prod_{e\in P}c_e^2,
\qquad c_{\{u,v\}}=\cos(\theta_u-\theta_v).
\end{equation}
Every factor has the Fourier expansion
\[
\cos^2 t=\frac{1}{2}+\frac{1}{4}\ee^{2\ii t}+\frac{1}{4}\ee^{-2\ii t}.
\]
Orient the path from $v_0$ to $v_\ell$.
In the product expansion, choosing the positive exponential on every edge, or the negative exponential on every edge, produces the two terms whose sum is $2\cdot 4^{-\ell}\cos\bigl(2(\theta_{v_0}-\theta_{v_\ell})\bigr)$.
All remaining Fourier coefficients are nonnegative.
Grouping opposite frequencies gives a sum of integer-frequency cosines with nonnegative coefficients, together with a constant.
By \eqref{sec3:ginibre}, the difference of the positive-boundary and free expectations of each of these cosines is nonnegative.
Consequently, \eqref{sec3:G2-gap} yields
\begin{equation}\label{sec3:QP-gap}
\langle Q_P\rangle_s^+-\langle Q_P\rangle_s^0
\ge 2\cdot 4^{-\ell}\frac{a^2}{2}\ge q_*,
\qquad q_*=a^2 4^{-L}>0.
\end{equation}

Third, we estimate the reduction of the edge couplings.
For $e=\{u,v\}\in P$, let $A=1-s(u)$ and $B=1-s(v)$.
The assumptions imply $A,B\ge\eta$.
Thus
\begin{equation}\label{sec3:Ke-drop}
\begin{aligned}
K_e(s)-K_e(s')
&\ge\beta J_{v-u}\bigl(\sqrt{AB}-\sqrt{(A-\eta)(B-\eta)}\bigr)\\
&\ge\beta J_{\min}\eta.
\end{aligned}
\end{equation}
For the second inequality, observe that $\sqrt{AB}-\eta\ge 0$ and
\[
(\sqrt{AB}-\eta)^2-(A-\eta)(B-\eta)=\eta(\sqrt{A}-\sqrt{B})^2\ge 0.
\]

We may therefore decrease the initial coupling of each edge $e\in P$ by an independently chosen amount $u_e\in[0,\beta J_{\min}\eta]$, while keeping all other couplings and fields at their initial values.
Every intermediate parameter vector constructed in this way lies coordinatewise between the parameter vectors at $s'$ and $s$.
The coordinatewise monotonicity established in \eqref{sec3:F-derivs} applies to these intermediate models, including those whose couplings cannot be represented by a vector of vertex radii.

Write
\[
\Delta=D(s')-D(s)=F(s)-F(s'),
\qquad
A_\#(\boldsymbol{u})=\biggl\langle\exp\biggl(-\sum_{e\in P}u_e c_e\biggr)\biggr\rangle_s^\#.
\]
The value of $F$ in the intermediate model is $F(s)+\log A_+(\boldsymbol{u})-\log A_0(\boldsymbol{u})$, which lies between $F(s')$ and $F(s)$.
Hence
\begin{equation}\label{sec3:log-ratio-Delta}
0\le\log\frac{A_0(\boldsymbol{u})}{A_+(\boldsymbol{u})}\le\Delta.
\end{equation}
Using $1-\ee^{-t}\le t$ for $t\ge 0$ and $A_0(\boldsymbol{u})\le\ee^{\sum_e u_e}$, we obtain
\begin{equation}\label{sec3:A-diff-Delta}
0\le A_0(\boldsymbol{u})-A_+(\boldsymbol{u})\le\ee^{\sum_e u_e}\Delta.
\end{equation}

Finally, we recover $Q_P$ by finite differences in the distinct edge coordinates of the simple path.
Choose
\begin{equation}\label{sec3:lambda-choice}
\lambda=\min\biggl\{\frac{\beta J_{\min}\eta}{2},\frac{1}{2L},\frac{q_*}{12L}\biggr\}>0
\end{equation}
and define
\begin{equation}\label{sec3:QP-lambda}
Q_{P,\lambda}=\prod_{e\in P}\biggl(\frac{1-\ee^{-\lambda c_e}}{\lambda}\biggr)^2.
\end{equation}
The identity
\[
\frac{1-\ee^{-\lambda c}}{\lambda}=c\int_0^1\ee^{-\lambda ct}\,\dd t
\]
gives
\[
Q_{P,\lambda}
=Q_P\int_{[0,1]^{2\ell}}
\exp\biggl\{-\lambda\sum_{e\in P}c_e(t_e+t'_e)\biggr\}
\prod_{e\in P}\dd t_e\,\dd t'_e.
\]
Since $|c_e|\le 1$, the inequality $|\ee^u-1|\le|u|\ee^{|u|}$ and integration of $\sum_e(t_e+t'_e)$ yield
\[
\|Q_{P,\lambda}-Q_P\|_\infty\le\lambda\ell\ee^{2\lambda\ell}\le 3L\lambda.
\]
From \eqref{sec3:QP-gap} and \eqref{sec3:lambda-choice},
\begin{equation}\label{sec3:QP-lambda-gap}
\langle Q_{P,\lambda}\rangle_s^+-\langle Q_{P,\lambda}\rangle_s^0
\ge q_*-6L\lambda\ge\frac{q_*}{2}.
\end{equation}

Expanding the product
\[
Q_{P,\lambda}=\lambda^{-2\ell}\prod_{e\in P}\bigl(1-2\ee^{-\lambda c_e}+\ee^{-2\lambda c_e}\bigr),
\]
we obtain terms of the form in \eqref{sec3:A-diff-Delta} with $u_e\in\{0,\lambda,2\lambda\}$.
Each choice is admissible by \eqref{sec3:lambda-choice}.
The sum of the absolute values of the expansion coefficients is $(4/\lambda^2)^\ell$.
Thus \eqref{sec3:A-diff-Delta} and the triangle inequality give
\begin{equation}\label{sec3:QP-lambda-upper}
\begin{aligned}
\bigl|\langle Q_{P,\lambda}\rangle_s^+-\langle Q_{P,\lambda}\rangle_s^0\bigr|
&\le (4/\lambda^2)^\ell\ee^{2\lambda\ell}\Delta\\
&\le (4/\lambda^2)^L\ee^{2\lambda L}\Delta.
\end{aligned}
\end{equation}
Combining \eqref{sec3:QP-lambda-gap} and \eqref{sec3:QP-lambda-upper} proves \eqref{sec3:delta-cost} with
\begin{equation}\label{sec3:delta-def}
\delta=\frac{q_*}{2}\biggl(\frac{\lambda^2}{4}\biggr)^L\ee^{-2\lambda L}>0.
\end{equation}
The bound is uniform in all parameters asserted in the statement.
\end{proof}

\subsection{Positive density of blocks with positive cost}\label{sec3:block-density}

Retain the hypotheses \eqref{sec3:free-decay} and \eqref{sec3:m-pos}, and impose the volume condition \eqref{sec3:Vn-vol}.
Let
\[
Y_i=H_2(\widehat{s},x_i),\qquad
C=1+b+b^2,\qquad
c=\frac{c_4}{2}.
\]
By \Cref{lem:local-moments,lem:post-del-h2},
\[
0\le Y_i\le 1,\qquad
\mathcal{M}_n[Y_i]\ge c,\qquad
\mathcal{M}_n[1]\le C.
\]
Fix
\begin{equation}\label{sec3:a-eps-b0}
a=\frac{c}{4C},\qquad
\varepsilon=\frac{c}{4C},\qquad
b_0=\frac{c}{2}.
\end{equation}
Call a position $i$ \emph{good} if $Y_i\ge a$ and $t_i\ge\varepsilon$.
Since $Y_i\le a+\1_{\{Y_i\ge a\}}$, we have $\mathcal{M}_n(Y_i\ge a)\ge c-aC\ge 3c/4$.
The small-mark estimate in \eqref{sec3:Mn-moments} therefore gives
\begin{equation}\label{sec3:good-density}
\mathcal{M}_n(i\text{ is good})\ge\frac{3c}{4}-C\varepsilon\ge b_0.
\end{equation}
Choose $R$ according to \eqref{sec3:R-choice} for this fixed $a$.

\begin{lemma}[Positive density of blocks]\label{lem:block-density}
There exist an integer $L\ge 2$ and constants $\eta,p>0$, independent of $n$ and $\Lambda$, such that every interval $I\subset\{1,\dots,n\}$ of $L$ consecutive positions satisfies
\begin{equation}\label{sec3:AI-bound}
\mathcal{M}_n(A_I)\ge p,
\end{equation}
where $A_I$ is the event that $I$ contains two good positions $i,j$ with $|x_i-x_j|\ge R$, and that $t_h\ge\eta$ for every $h\in I$.
\end{lemma}

\begin{proof}
Let $N_I$ be the number of good positions in $I$.
By \eqref{sec3:good-density},
\begin{equation}\label{sec3:NI-lower}
\mathcal{M}_n[N_I]\ge b_0L.
\end{equation}
At any fixed physical vertex, the sum of all its original marks is at most one; a visit with mark at least $\varepsilon$ can therefore occur at that vertex at most $1/\varepsilon$ times.

Let $E_I$ be the event that $I$ contains two good positions at distance at least $R$, and put $K_R=|B_R(0)|/\varepsilon$.
If $E_I$ fails and there is at least one good position, every good position lies in the ball of radius $R$ about any one of them, so the bound on the number of visits per vertex gives $N_I\le K_R$.
The same bound holds when there is no good position.
Hence, pointwise, $N_I\le K_R+L\1_{E_I}$.
Integrating and applying \eqref{sec3:NI-lower} gives
\begin{equation}\label{sec3:EI-lower}
\mathcal{M}_n(E_I)\ge b_0-\frac{CK_R}{L}.
\end{equation}

Choose a fixed integer
\begin{equation}\label{sec3:L-choice}
L\ge\max\biggl\{2,\,R+1,\,\biggl\lceil\frac{4CK_R}{b_0}\biggr\rceil\biggr\}.
\end{equation}
Then $\mathcal{M}_n(E_I)\ge 3b_0/4$.
With this $L$ fixed, choose
\begin{equation}\label{sec3:eta-p-choice}
\eta=\min\biggl\{\varepsilon,\frac{b_0}{4CL}\biggr\},
\qquad p=\frac{b_0}{2}.
\end{equation}
By \eqref{sec3:Mn-moments} and the union bound,
\[
\mathcal{M}_n\bigl(\exists h\in I:t_h<\eta\bigr)\le CL\eta\le\frac{b_0}{4}.
\]
Subtracting this estimate from the lower bound on $\mathcal{M}_n(E_I)$ gives $\mathcal{M}_n(A_I)\ge b_0/2=p$.

The two mark thresholds have separate roles: the first bounds the number of good visits at a single vertex and determines the choice of $L$, while the second controls every visit in the resulting fixed block.
The argument uses only the single-position estimates and the simplex capacity constraint.
\end{proof}

\subsection{Linear depletion and the finite-volume contradiction}\label{sec3:contradiction}

We now complete the proof that \eqref{sec3:free-decay} implies $m_+(\beta)=0$.

Consider an interval $I=\{r+1,\dots,r+L\}$ and suppose $A_I$ occurs.
Choose two good positions $i<j$ in $I$ with $|x_i-x_j|\ge R$.
Since $s_r\le\widehat{s}$, monotonicity in \eqref{sec3:D-mono} gives
\begin{equation}\label{sec3:H2-sr}
\begin{aligned}
H_2(s_r,x_i)&\ge H_2(\widehat{s},x_i)\ge a,\\
H_2(s_r,x_j)&\ge H_2(\widehat{s},x_j)\ge a.
\end{aligned}
\end{equation}
Erase loops from the subwalk $x_i,\dots,x_j$.
This gives a simple path $P$ in the positive-coupling graph from $x_i$ to $x_j$, with at most $L$ edges.
Every vertex of $P$ occurs at least once in the block, so for every such vertex $v$,
\begin{equation}\label{sec3:block-mark-diff}
s_{r+L}(v)-s_r(v)=\sum_{\substack{h\in I\\ x_h=v}}t_h\ge\eta.
\end{equation}
The equality uses the original marks assigned simultaneously to all matching pairs; in particular, it holds without any rescaling at a vertex visited in earlier blocks.

\Cref{lem:local-cost} applied to $s=s_r$ and $s'=s_{r+L}$ yields $D_{r+L}-D_r\ge\delta$ on $A_I$, with $\delta$ given by \eqref{sec3:delta-def}.
On every other configuration the increment is nonnegative by \eqref{sec3:si-mono}.
Thus, pointwise,
\begin{equation}\label{sec3:block-inc}
D_{r+L}-D_r\ge\delta\1_{A_I}.
\end{equation}

Let $k=\lfloor n/L\rfloor$ and partition the first $kL$ positions into the disjoint intervals $I_j=\{jL+1,\dots,(j+1)L\}$, $0\le j<k$.
Summation of \eqref{sec3:block-inc} gives, for each realization,
\begin{equation}\label{sec3:telescope}
D_n\ge D_{kL}=\sum_{j=0}^{k-1}(D_{(j+1)L}-D_{jL})
\ge\delta\sum_{j=0}^{k-1}\1_{A_{I_j}}.
\end{equation}
Different blocks may visit the same vertices or traverse the same physical edges; each application of \Cref{lem:local-cost} uses the actual remaining radii at the beginning of that block, so the sum in \eqref{sec3:telescope} is a telescoping sum of the actual costs.

Integrating \eqref{sec3:telescope} and applying \Cref{lem:block-density}, we conclude that
\begin{equation}\label{sec3:linear-lower}
\mathcal{M}_n[D_n]\ge p\delta\biggl\lfloor\frac{n}{L}\biggr\rfloor.
\end{equation}
No independence between blocks is required.

We specify the order of all choices.
Fix $d,J,\beta$, the decay in \eqref{sec3:free-decay}, and the putative positive value $m$ in \eqref{sec3:m-pos}.
\Cref{lem:fourth-harmonic} first fixes $R_0,c_4$.
Equations \eqref{sec3:params}, \eqref{sec3:kv-moments}, and \eqref{sec3:post-del-bound} fix $b,C,c$.
We then choose the constants in the order
\begin{equation}\label{sec3:param-order}
\begin{gathered}
(a,\varepsilon,b_0)\longrightarrow R\longrightarrow K_R\longrightarrow L\longrightarrow (\eta,p)\\
\longrightarrow q_*\longrightarrow \lambda\longrightarrow \delta,
\end{gathered}
\end{equation}
using \eqref{sec3:a-eps-b0}, \eqref{sec3:R-choice}, \eqref{sec3:L-choice}, \eqref{sec3:eta-p-choice}, \eqref{sec3:QP-gap}, \eqref{sec3:lambda-choice}, and \eqref{sec3:delta-def}.
All these quantities are fixed before $n$ and $\Lambda$ are chosen.

Since $p\delta>0$ and $L<\infty$, we may now choose an integer $n\ge 2L$ so large that
\begin{equation}\label{sec3:n-choice}
\frac{p\delta}{2L}n>\frac{b^2}{\ee}+bd\log(2r_*n+1).
\end{equation}
For this fixed $n$, put $T_n=R_0+(2n+5)r_*$.
Choose a cube $\Lambda$ of integer side length $M\ge 4dT_n$.
Then
\begin{equation}\label{sec3:cube-vol}
\frac{|V_n|}{|\Lambda|}
=\biggl(1-\frac{2T_n}{M}\biggr)^d
\ge 1-\frac{2dT_n}{M}\ge\frac{1}{2}.
\end{equation}
More generally, \eqref{sec3:Vn-vol} holds eventually along any F\o{}lner exhaustion for each fixed $n$, since the complement of $V_n$ in $\Lambda$ is a boundary layer of the fixed thickness $T_n$ whose relative volume tends to zero.

All estimates therefore apply in the same finite volume.
By \eqref{sec3:linear-lower}, \eqref{sec3:n-choice}, and \Cref{lem:segment-comp},
\begin{equation}\label{sec3:contradiction-chain}
\mathcal{M}_n[D_n]
\ge p\delta\biggl\lfloor\frac{n}{L}\biggr\rfloor
\ge\frac{p\delta}{2L}n
>\frac{b^2}{\ee}+bd\log(2r_*n+1)
\ge\mathcal{M}_n[D_n].
\end{equation}
This contradiction proves
\begin{equation}\label{sec3:m-vanish}
\lim_{|x|\to\infty}G_\beta^{\mathrm{free}}(0,x)=0
\quad\Longrightarrow\quad m_+(\beta)=0.
\end{equation}

We emphasize the role of the lattice geometry in this argument.
The upper bound uses the polynomial bound on the number of possible endpoints of a finite-range walk, while the lower bound uses the positive relative volume of a sufficiently deep inner region.
Neither estimate requires convergence of infinite-volume trajectory measures.

The proof also applies when the interaction graph has several components.
In \Cref{lem:fourth-harmonic}, the averaging set and the charge-transfer paths were chosen inside a single translate of $\mathcal{L}$, and translation invariance makes their sizes and all constants uniform over the cosets.
Every physical trajectory segment lies in one such coset; the ghost remains unmatched, so different components cannot be joined through the ghost by a physical segment.
Equivalently, the spin measure factors over the components, and the argument may be performed on each component $D$ separately, using its intrinsic graph balls for the charge transfer, measuring boundary depth in~\eqref{eq:U-V-sets} relative to the component complement $D\setminus\Lambda$ (rather than the ambient lattice complement $\Z^d\setminus\Lambda$), and taking a F\o{}lner exhaustion in $D$; the ambient endpoint bound $(2r_*n+1)^d$ remains valid in either formulation.

\subsection{The two-point comparison and completion of the proofs}\label{sec3:completion}

\begin{proof}[Proof of \Cref{prop:fv-bridge} and \Cref{thm:B}]
We first prove \eqref{eq:finite-vol-bridge} for arbitrary $\beta\ge 0$ and finite $\Lambda\subset\Z^d$, without the decay assumption.
As noted in \Cref{sec3:fv-comparisons}, the result is trivial if $S=\varnothing$ or $\beta=0$, so assume $S\neq\varnothing$ and $\beta>0$.
The lower bound follows from \Cref{lem:ginibre} by increasing the boundary fields from zero (or directly from the two-replica orientation identity in \Cref{sec:prelim}).

For the upper bound, consider the positive-boundary expansion with an external incoming half-edge at $x$ and an external outgoing half-edge at $y$.
By \eqref{sec3:ext-weight} at $s=0$, its total weight divided by $Z^+(0)$ is $G_\Lambda^+(x,y)$.

Follow the trajectory beginning at the external incoming half-edge at $x$.
It must terminate either at the external outgoing half-edge at $y$ or at $g$.
The endpoints in this classification are the specified half-edges and the unmatched ghost half-edges; intermediate visits to $x$ or $y$ are allowed.

In the first case, the open trajectory stays entirely in the physical graph.
Deleting it together with its matching pairs and integrating the residual marks gives the total contribution
\begin{equation}\label{sec3:case1}
\sum_{\gamma:\,x\to y}W(\gamma)\int_{\mathcal{S}(\gamma)}\frac{Z^+(s_\gamma)}{Z^+(0)}\,\dd\boldsymbol{t}.
\end{equation}
By \eqref{sec3:D-mono},
\begin{equation}\label{sec3:case1-ratio}
\frac{Z^+(s_\gamma)}{Z^+(0)}
=\ee^{-D(s_\gamma)}\frac{Z^0(s_\gamma)}{Z^0(0)}
\le\frac{Z^0(s_\gamma)}{Z^0(0)}.
\end{equation}
The sum in \eqref{sec3:case1} is consequently bounded above by $G_\Lambda^0(x,y)$, by \eqref{sec3:free-walk-id}.

In the second case, delete the complete open trajectory $\gamma$ from the specified incoming half-edge at $x$ to its first arrival at $g$.
The residual configuration has a single external outgoing half-edge at $y$.
Formula \eqref{sec3:ext-weight} with $i=0$ and $o=\delta_y$ gives its total residual weight
\[
Z^+(s_\gamma)\rho_y(s_\gamma)C_{s_\gamma}^+(-\delta_y)
=Z^+(s_\gamma)\rho_y(s_\gamma)H_1(s_\gamma,y).
\]
In particular, the remaining external half-edge contributes one factor of the remaining radius at $y$, including when the deleted trajectory has visited $y$.
The total contribution of the second case is therefore
\begin{equation}\label{sec3:case2}
\sum_{\gamma:\,x\to g}W(\gamma)\int_{\mathcal{S}(\gamma)}
\frac{Z^+(s_\gamma)}{Z^+(0)}\rho_y(s_\gamma)H_1(s_\gamma,y)\,\dd\boldsymbol{t}.
\end{equation}
Since $0\le\rho_y(s_\gamma)\le 1$, monotonicity in \eqref{sec3:D-mono} gives
\begin{equation}\label{sec3:case2-mono}
0\le\rho_y(s_\gamma)H_1(s_\gamma,y)\le H_1(0,y).
\end{equation}
The expansion with a single external incoming half-edge at $x$ has exactly one designated open trajectory, which must terminate at $g$; deleting it gives
\begin{equation}\label{sec3:H1-walk}
H_1(0,x)=\sum_{\gamma:\,x\to g}W(\gamma)\int_{\mathcal{S}(\gamma)}\frac{Z^+(s_\gamma)}{Z^+(0)}\,\dd\boldsymbol{t}.
\end{equation}
Thus \eqref{sec3:case2} is at most $H_1(0,x)H_1(0,y)$.
Adding the bounds for the two cases proves \eqref{eq:finite-vol-bridge}, completing the proof of \Cref{prop:fv-bridge}.
(The coincident-endpoint case also follows immediately from $G_\Lambda^\#(x,x)=1$.)

For fixed $x,y\in\Z^d$, take the thermodynamic limit in \eqref{eq:finite-vol-bridge}.
Translation invariance of the infinite-volume positive-boundary magnetization and \eqref{eq:m-pin} yield
\begin{equation}\label{sec3:inf-bridge}
0\le G_\beta^+(x,y)-G_\beta^{\mathrm{free}}(x,y)\le m_+(\beta)^2.
\end{equation}
Under \eqref{sec3:free-decay}, equation \eqref{sec3:m-vanish} makes the right-hand side zero, giving $G_\beta^+(x,y)=G_\beta^{\mathrm{free}}(x,y)$ for all $x,y\in\Z^d$.
This completes the proof of \Cref{thm:B}.
\end{proof}

Combining \Cref{thm:B} with \Cref{prop:free-decay} immediately proves \Cref{thm:A}(i) together with critical two-point equality and decay.

\begin{proof}[Proof of \Cref{thm:A}\textup{(i)}]
Let $d\ge 3$, and consider either the nearest-neighbor ferromagnetic $XY$ model or a reflection-positive finite-range ferromagnetic $XY$ model satisfying the integrable infrared bound \eqref{eq:IR-hyp}.
By \Cref{prop:free-decay}, $0<\beta_c<\infty$ and
\begin{equation}\label{sec3:crit-free-decay}
\lim_{|x|\to\infty}G_{\beta_c}^{\mathrm{free}}(0,x)=0,
\end{equation}
with the infrared integrability condition understood on the interaction component in the general finite-range case.

Applying \Cref{thm:B} at $\beta=\beta_c$ gives
\begin{equation}\label{sec3:crit-cont}
m_+(\beta_c)=0,
\qquad
G_{\beta_c}^+(x,y)=G_{\beta_c}^{\mathrm{free}}(x,y)
\underset{|x-y|\to\infty}{\longrightarrow}0.
\end{equation}
Since $m_+(\beta)$ is nondecreasing in $\beta$ by \Cref{lem:ginibre}, vanishes on $[0,\beta_c)$ by definition of $\beta_c$, and is right-continuous by \eqref{eq:beta-right-cont} and \eqref{eq:m-pin}, the equality $m_+(\beta_c)=0$ implies that $m_+(\beta)$ is continuous at $\beta_c$.
Finally, the common decay in \eqref{sec3:crit-cont} follows from \eqref{sec3:crit-free-decay} and translation invariance; for vertices in different interaction components, the free two-point function vanishes by independent rotational invariance of the components, and \eqref{sec3:inf-bridge} gives the same conclusion for the positive-boundary correlation.
\end{proof}

%% file: sections/sec4_gibbs.tex
\section{Critical Thermodynamics and Gibbs-State Structure}\label{sec:gibbs}

At the critical point the pressure is differentiable in the inverse temperature, and the plus and free states coincide. Their common value is the unique translation-invariant Gibbs state and is extremal among all Gibbs states. Without any hypothesis of translation invariance, every critical Gibbs state is invariant under global rotations and exhibits uniform decay of its two-point function. On a connected interaction graph we also establish a rigidity theorem according to which equality in the comparison of a single nonzero neutral Fourier coefficient determines the entire state (with the corresponding componentwise statement on disconnected graphs), and we deduce weak convergence to the critical state along arbitrary sequences of closed-semicircle boundary conditions.

\paragraph{Proof strategy.}
Starting from the critical-point identities supplied by \Cref{prop:free-decay} and \Cref{thm:B}, we first lift the Ginibre comparison of \Cref{lem:ginibre} to a global Hermitian positive-semidefinite two-replica matrix, prove differentiability of the critical pressure via one-sided continuity of the plus and free energies, and eliminate all charged Fourier modes by a finite-volume matched-flow deletion inequality. The rank-one kernel of the two-replica matrix then turns equality on interacting edges into full identification of $\pi=\mu_{\beta_c}^+=\mu_{\beta_c}^{\mathrm{free}}$, yielding translation-invariant uniqueness and extremality. Finally, a single-edge reweighting variation combined with strict tree and cycle covariances and $4$-cycle propagation yields single-mode neutral rigidity, which pairs with an amplitude stochastic dominance inequality for closed semicircles to establish weak convergence for all closed-semicircle boundary sequences.

Throughout this section the interaction is ferromagnetic, translation invariant, and of finite range:
\[
J_z = J_{-z} \ge 0, \qquad J_0 = 0, \qquad |\supp J| < \infty.
\]
The interaction graph has vertex set $\Z^d$ and edge set
\[
\mathcal{E} = \bigl\{\{x,y\} : J_{y-x} > 0\bigr\}.
\]
We write $\mathcal{D}$ for its collection of connected components.

For $p \in \Z^{(\Z^d)}$, the group of finitely supported integer charges, put
\[
\chi_p(\theta) = \exp\!\left(\ii \sum_x p_x \theta_x\right),
\qquad
C_p = \RePart \chi_p,
\qquad
Q(p) = \sum_x p_x.
\]
We also write $Q_D(p) = \sum_{x\in D} p_x$ for $D \in \mathcal{D}$. For an oriented edge $e=(x,y)$, let $b_e = \delta_x - \delta_y$ and $C_e = C_{b_e} = \cos(\theta_x - \theta_y)$.

Throughout this section all angular integrations over $\T = \R / 2\pi\Z$ are taken with respect to normalized Haar measure (denoted $\dd\omega$ in \Cref{sec:prelim} and abbreviated here to $\dd\theta$, $\dd\alpha$, $\dd\gamma$, $\dd u$, and so forth). In a finite set $\Lambda \subset \Z^d$, the partition function with exterior configuration $\eta$ is
\begin{equation}\label{sec4:Z-eta}
\begin{aligned}
Z_\Lambda^\eta(\beta)
&= \int_{\T^\Lambda}
 \exp\!\left\{\beta\sum_{\{x,y\}\subset\Lambda}
 J_{y-x} C_{xy} + \beta B_\Lambda^\eta(\theta)\right\}\,\dd\theta,\\
B_\Lambda^\eta(\theta)
&= \sum_{\substack{x\in\Lambda\\y\notin\Lambda}}
 J_{y-x}\cos(\theta_x - \eta_y).
\end{aligned}
\end{equation}
Here and below $C_{xy} = \cos(\theta_x - \theta_y)$. The plus boundary condition corresponds to $\eta_y = 0$ for every $y$, and the free boundary condition to $B_\Lambda^{\mathrm{free}} = 0$. Expectations are denoted by $\langle\cdot\rangle_{\Lambda,\beta}^b$, and
\[
G_{\Lambda,\beta}^b(x,y) = \langle C_{xy}\rangle_{\Lambda,\beta}^b.
\]
We denote the set of zero-field Gibbs states at inverse temperature $\beta$ by $\mathcal{G}_\beta$ and its translation-invariant subset by $\mathcal{G}_\beta^{\mathrm{ti}}$.

The sole critical-point information used from \Cref{sec:prelim,sec:bridge} (specifically, \Cref{prop:free-decay} and \Cref{thm:B}) is
\begin{equation}\label{sec4:crit-input}
\begin{gathered}
m_+(\beta_c) = 0,\\
G_{\beta_c}^+(x,y) = G_{\beta_c}^{\mathrm{free}}(x,y),
\qquad
\lim_{|x-y|\to\infty} G_{\beta_c}^{\mathrm{free}}(x,y) = 0.
\end{gathered}
\end{equation}
The arguments below apply at any finite positive inverse temperature satisfying \eqref{sec4:crit-input}. Together with \Cref{prop:free-decay} and \Cref{thm:B}, the four theorems that follow establish parts (ii)--(v) of \Cref{thm:A}.

\begin{theorem}[Absence of latent heat]\label{thm:no-latent-heat}
The zero-field pressure is differentiable at $\beta_c$, and
\begin{equation}\label{sec4:no-latent-heat}
\partial_\beta p(\beta_c,0)
= \frac{1}{2}\sum_z J_z G_{\beta_c}^{\mathrm{free}}(0,z).
\end{equation}
In particular, the latent heat vanishes.
\end{theorem}

\begin{theorem}[Equality of the plus and free states and translation-invariant uniqueness]\label{thm:ti-unique}
One has
\begin{equation}\label{sec4:ti-unique}
\mu_{\beta_c}^+
= \mu_{\beta_c}^{\mathrm{free}}
=: \pi,
\qquad
\mathcal{G}_{\beta_c}^{\mathrm{ti}} = \{\pi\}.
\end{equation}
The equality of the two states holds on every Fourier character, $\pi$ is invariant under the simultaneous action of $O(2)$ on the spins, and $\pi \in \ex\mathcal{G}_{\beta_c}$ is extremal in $\mathcal{G}_{\beta_c}$.
\end{theorem}

\begin{theorem}[Global rotational invariance and uniform decay]\label{thm:so2-decay}
Every $\mu \in \mathcal{G}_{\beta_c}$ is invariant under the simultaneous rotation of all spins. More precisely,
\begin{equation}\label{sec4:so2-char}
\mu(\chi_p) = 0
\qquad\text{whenever } Q(p) \ne 0.
\end{equation}
For every $x,y \in \Z^d$,
\begin{equation}\label{sec4:unif-decay}
\begin{aligned}
\left|\mu\bigl(\ee^{\ii(\theta_x-\theta_y)}\bigr)\right|
&\le G_{\beta_c}^{\mathrm{free}}(x,y),\\
\lim_{R\to\infty}
\sup_{\mu\in\mathcal{G}_{\beta_c}}
\sup_{|x-y|\ge R}
\left|\mu\bigl(\ee^{\ii(\theta_x-\theta_y)}\bigr)\right|
&= 0.
\end{aligned}
\end{equation}
No translation-invariance assumption is required. If the interaction graph is disconnected, every critical Gibbs state is invariant under independent rotations of its connected components.
\end{theorem}

\begin{theorem}[Strict single-mode rigidity and half-circle boundary convergence]\label{thm:rigidity-semi}
Suppose that the interaction graph is connected. If $\mu \in \mathcal{G}_{\beta_c}$ and
\begin{equation}\label{sec4:rigidity-eq}
|\mu(\chi_p)| = \pi(\chi_p)
\qquad\text{for some } p \ne 0 \text{ with } Q(p) = 0,
\end{equation}
then $\mu = \pi$. Equivalently, every $\mu \ne \pi$ satisfies
\begin{equation}\label{sec4:rigidity-strict}
|\mu(\chi_p)| < \pi(\chi_p)
\qquad\text{for every } p \ne 0 \text{ with } Q(p) = 0.
\end{equation}

For a disconnected interaction graph, the corresponding assertion holds on every component meeting the support of $p$, provided $Q_D(p) = 0$ for every component $D \in \mathcal{D}$. The state on each such component equals the corresponding marginal of $\pi$ and is independent of the spins on its complement.

Finally, let $\Lambda_n \uparrow \Z^d$, and suppose that, for each $n$, all exterior spins interacting with $\Lambda_n$ lie in a common closed semicircle. The semicircle may depend on $n$. Then
\begin{equation}\label{sec4:semi-conv}
\mu_{\Lambda_n,\beta_c}^{\eta^{(n)}}
\Longrightarrow \pi.
\end{equation}
This last assertion holds without a connectivity assumption.
\end{theorem}

\subsection{Finite-volume comparison inequalities and the two-replica matrix}\label{sec4:sub-comp}

We recall from \Cref{sec:prelim} the basic correlation inequalities used throughout this section. By \Cref{lem:ginibre}, for any finite-volume ferromagnetic measure with nonnegative couplings $K_j \ge 0$ and density proportional to $\exp\{\sum_j K_j C_{q_j}(\theta)\}$, all cosine expectations and covariances are nonnegative,
\[
\langle C_p\rangle \ge 0, \qquad \Cov(C_p, C_q) \ge 0,
\]
and every cosine expectation is nondecreasing in each nonnegative coupling and in $\beta$; furthermore, the torus homomorphism $(\alpha,\gamma) \mapsto (\alpha-\gamma, \alpha+\gamma)$ preserves normalized Haar integration on $\T^\Lambda \times \T^\Lambda$. By \eqref{eq:vol-mono}, whenever $\supp p \subset \Lambda \subset \Lambda'$,
\[
\langle C_p\rangle_{\Lambda,\beta}^{\mathrm{free}}
\le \langle C_p\rangle_{\Lambda',\beta}^{\mathrm{free}},
\qquad
\langle C_p\rangle_{\Lambda,\beta}^{+}
\ge \langle C_p\rangle_{\Lambda',\beta}^{+},
\]
so the free and plus infinite-volume limits exist on every character with exhaustion-independent values
\begin{equation}\label{sec4:inf-sup}
\mu_\beta^{\mathrm{free}}(\chi_p)
= \sup_{\Lambda\supset\supp p}
  \langle C_p\rangle_{\Lambda,\beta}^{\mathrm{free}},
\qquad
\mu_\beta^+(\chi_p)
= \inf_{\Lambda\supset\supp p}
  \langle C_p\rangle_{\Lambda,\beta}^{+}.
\end{equation}

Since $\T^{\Z^d}$ is compact and metrizable and trigonometric polynomials are uniformly dense in the continuous functions on each finite torus (and hence continuous local functions are uniformly dense in $C(\T^{\Z^d})$), Fourier coefficients uniquely determine probability measures on $\T^{\Z^d}$. Moreover, for every finite $\Delta \subset \Z^d$, the conditional integration kernel $\gamma_{\Delta,\beta}$ associated with \eqref{sec4:Z-eta} maps continuous local functions to continuous local functions by finite range. Consequently, the finite-volume DLR conditional expectation identities pass to weak limits (and extend to bounded measurable functions by bounded monotone approximation), so $\mu_\beta^{\mathrm{free}}$ and $\mu_\beta^+$ are translation-invariant Gibbs states and $\mathcal{G}_\beta$ is compact for weak convergence. Finally, \eqref{eq:dlr-dom} gives the scalar domination $|\mu(\chi_p)| \le \mu_\beta^+(\chi_p)$ for every $\mu \in \mathcal{G}_\beta$.

For the equality analysis in \Cref{sec4:sub-eq} we require a strengthening of the scalar bound \eqref{eq:dlr-dom} to a global Hermitian positive-semidefinite matrix inequality.

\begin{lemma}[Two-replica Hermitian positive-semidefiniteness]\label{sec4:lem-psd}
Let $\Lambda \subset \Z^d$ be finite, let $\eta$ be an arbitrary exterior configuration, and write
\[
f_q^\Lambda = \langle\chi_q\rangle_{\Lambda,\beta}^+,
\qquad
m_q^{\Lambda,\eta} = \langle\chi_q\rangle_{\Lambda,\beta}^\eta.
\]
For every finite collection $\mathcal{P}$ of integer charges supported in $\Lambda$ that are pairwise congruent coordinatewise modulo $2$, the Hermitian matrix
\begin{equation}\label{sec4:fin-psd}
M^{\Lambda,\eta}
= \bigl[f_{(q+r)/2}^\Lambda\, m_{(q-r)/2}^{\Lambda,\eta}\bigr]_{q,r\in\mathcal{P}}
\end{equation}
is positive semidefinite. In particular, $|\langle\chi_p\rangle_{\Lambda,\beta}^\eta| \le \langle C_p\rangle_{\Lambda,\beta}^+$.

Passing to the infinite-volume limit, for every $\mu \in \mathcal{G}_\beta$ and every finite collection $\mathcal{P} \subset \Z^{(\Z^d)}$ of charges of the same coordinatewise parity,
\begin{equation}\label{sec4:inf-psd}
\begin{gathered}
f_q = \mu_\beta^+(\chi_q), \qquad m_q = \mu(\chi_q),\\
\bigl[f_{(q+r)/2}\, m_{(q-r)/2}\bigr]_{q,r\in\mathcal{P}} \succeq 0,
\qquad
|m_q| \le f_q.
\end{gathered}
\end{equation}
\end{lemma}

\begin{proof}
Observe first that if
\[
W(\alpha,\gamma)
= \exp\!\left\{\sum_j a_j f_j(\alpha) f_j(\gamma)\right\},
\qquad a_j \ge 0,
\]
with real bounded measurable functions $f_j$, then for every bounded complex measurable function $F$,
\begin{equation}\label{sec4:kernel-psd}
\begin{aligned}
&\int F(\alpha)\overline{F(\gamma)}\,W(\alpha,\gamma)\,\dd\alpha\,\dd\gamma\\
&\qquad =
\sum_{\boldsymbol n\ge 0}
\prod_j \frac{a_j^{n_j}}{n_j!}
\left|
\int F(\alpha)\prod_j f_j(\alpha)^{n_j}\,\dd\alpha
\right|^2
\ge 0,
\end{aligned}
\end{equation}
where all series converge absolutely.

Now take independent copies $\theta,\varphi \in \T^\Lambda$ distributed according to $\mu_{\Lambda,\beta}^+$ and $\mu_{\Lambda,\beta}^\eta$, respectively, and make the Haar-preserving change of variables $\theta = \alpha - \gamma$, $\varphi = \alpha + \gamma$ (\Cref{lem:ginibre}). In these coordinates, each interior edge $\{x,y\} \subset \Lambda$ contributes
\[
2\beta J_{y-x}\cos(\alpha_x - \alpha_y)\cos(\gamma_x - \gamma_y)
\]
to the joint exponent, while each boundary edge between $x \in \Lambda$ and $y \notin \Lambda$ contributes
\[
\beta J_{y-x}\bigl[\cos\theta_x + \cos(\varphi_x - \eta_y)\bigr]
= 2\beta J_{y-x}\cos(\alpha_x - \eta_y/2)\cos(\gamma_x - \eta_y/2).
\]
Hence the joint density has the form $W(\alpha,\gamma)/(Z_\Lambda^+(\beta)Z_\Lambda^\eta(\beta))$ to which \eqref{sec4:kernel-psd} applies.

Since $f_{-s}^\Lambda = f_s^\Lambda \in \R$ (by reflection invariance $\theta \mapsto -\theta$ of $\mu_{\Lambda,\beta}^+$) and $m_{-s}^{\Lambda,\eta} = \overline{m_s^{\Lambda,\eta}}$, the matrix $M^{\Lambda,\eta}$ in \eqref{sec4:fin-psd} is Hermitian. For charges $q,r \in \mathcal{P}$ congruent coordinatewise modulo $2$, the identity
\[
\ee^{\ii q\cdot\alpha}\ee^{-\ii r\cdot\gamma}
= \chi_{(q+r)/2}(\theta)\,\chi_{(q-r)/2}(\varphi)
\]
holds identically. Setting $F(\alpha) = \sum_{q\in\mathcal{P}} c_q \ee^{\ii q\cdot\alpha}$ for arbitrary complex coefficients $(c_q)_{q\in\mathcal{P}}$ and applying \eqref{sec4:kernel-psd}, we obtain
\[
\sum_{q,r\in\mathcal{P}} c_q \overline{c_r}\,
f_{(q+r)/2}^\Lambda\, m_{(q-r)/2}^{\Lambda,\eta}
= \frac{1}{Z_\Lambda^+(\beta) Z_\Lambda^\eta(\beta)}
\int F(\alpha)\overline{F(\gamma)}\,W(\alpha,\gamma)\,\dd\alpha\,\dd\gamma
\ge 0.
\]
This proves positive semidefiniteness of \eqref{sec4:fin-psd}. The $2\times 2$ principal submatrix indexed by $\{p,-p\}$ has diagonal entries $f_p^\Lambda$ and off-diagonal entries $m_p^{\Lambda,\eta}, \overline{m_p^{\Lambda,\eta}}$, recovering $|\langle\chi_p\rangle_{\Lambda,\beta}^\eta| \le \langle C_p\rangle_{\Lambda,\beta}^+$.

Finally, let $\mu \in \mathcal{G}_\beta$ and take $\Lambda$ large enough to contain $\bigcup_{q\in\mathcal{P}}\supp q$. Because $f_{(q+r)/2}^\Lambda$ is independent of $\eta$, averaging \eqref{sec4:fin-psd} over the exterior configuration $\eta$ with respect to $\mu$ and applying the DLR conditional expectation identities yields the positive-semidefinite matrix $[f_{(q+r)/2}^\Lambda m_{(q-r)/2}]_{q,r\in\mathcal{P}}$. Letting $\Lambda \uparrow \Z^d$ via \eqref{sec4:inf-sup} establishes \eqref{sec4:inf-psd}.
\end{proof}

\subsection{The pressure and its one-sided derivatives}\label{sec4:sub-pressure}

We now prove \Cref{thm:no-latent-heat}. Let $Q_n = \{0,\ldots,n-1\}^d$ and
\[
p_\Lambda^b(\beta) = |\Lambda|^{-1}\log Z_\Lambda^b(\beta).
\]
Deleting or inserting any collection of interactions changes the logarithm of the partition function by at most $\beta$ times the sum of their strengths. In particular,
\begin{equation}\label{sec4:press-bdry}
\sup_\eta \bigl|p_\Lambda^\eta(\beta) - p_\Lambda^{\mathrm{free}}(\beta)\bigr|
\le \frac{\beta}{|\Lambda|}
\sum_{\substack{x\in\Lambda\\y\notin\Lambda}} J_{y-x}.
\end{equation}
The right-hand side tends to zero along cubes.

For completeness, tile $Q_n$ by disjoint translates of $Q_\ell$, leaving a remainder of at most $d\ell n^{d-1}$ sites. Delete all interactions between distinct tiles and all interactions incident to the remainder. The sum of the deleted strengths is bounded by
\[
C_J\bigl(n^d/\ell + \ell n^{d-1}\bigr),
\]
where $C_J < \infty$ depends only on the range and strengths of the interaction. The resulting partition function is the product of the free partition functions of the complete tiles. Since
\[
\bigl|p_\Lambda^{\mathrm{free}}(\beta)\bigr|
\le \frac{\beta}{2}\sum_z J_z,
\]
we obtain
\[
\limsup_{n\to\infty}
\bigl|p_{Q_n}^{\mathrm{free}}(\beta) - p_{Q_\ell}^{\mathrm{free}}(\beta)\bigr|
\le \frac{C_J'\beta}{\ell}.
\]
Letting $\ell \to \infty$ proves the existence of the limiting pressure $P(\beta) = p(\beta,0)$. By \eqref{sec4:press-bdry}, convergence holds uniformly in the exterior configuration, and the same estimates hold for translated cubes.

\begin{proof}[Proof of \Cref{thm:no-latent-heat}]
For $b \in \{\mathrm{free}, +\}$, finite-volume differentiation gives
\begin{equation}\label{sec4:fin-deriv}
(p_\Lambda^b)'(\beta)
= \frac{1}{2|\Lambda|}
\sum_{\substack{x\in\Lambda,\, z\in\Z^d\\x+z\in\Lambda}}
J_z G_{\Lambda,\beta}^b(x,x+z)
+ \frac{1}{|\Lambda|}\langle B_\Lambda^b\rangle_{\Lambda,\beta}^b.
\end{equation}
The second term tends to zero on cubes by the boundary estimate in \eqref{sec4:press-bdry}.

Fix $z \in \Z^d$ and a centered cube $L_R = [-R,R]^d \cap \Z^d$ containing $0$ and $z$. Whenever $x + L_R \subset Q_n$, volume monotonicity \eqref{eq:vol-mono} gives
\[
\begin{aligned}
G_{L_R,\beta}^{\mathrm{free}}(0,z)
&\le G_{Q_n,\beta}^{\mathrm{free}}(x,x+z)
\le G_\beta^{\mathrm{free}}(0,z),\\
G_\beta^+(0,z)
&\le G_{Q_n,\beta}^+(x,x+z)
\le G_{L_R,\beta}^+(0,z).
\end{aligned}
\]
For fixed $R$, the proportion of remaining sites in $Q_n$ tends to zero. First letting $n \to \infty$ and then $R \to \infty$, we conclude that
\begin{equation}\label{sec4:energy-lim}
\lim_{n\to\infty} (p_{Q_n}^b)'(\beta) = E^b(\beta),
\qquad
E^b(\beta) = \frac{1}{2}\sum_z J_z G_\beta^b(0,z).
\end{equation}
No differentiability of the limiting pressure has been used.

Each finite-volume cosine expectation is continuous and nondecreasing in $\beta$ by \Cref{lem:ginibre}. The infimum and supremum representations \eqref{sec4:inf-sup} imply the required one-sided continuity. Indeed,
\[
\lim_{t\downarrow\beta} G_t^+(x,y)
= \inf_{t>\beta}\inf_{\Lambda\supset\{x,y\}} G_{\Lambda,t}^+(x,y)
= \inf_{\Lambda\supset\{x,y\}}\inf_{t>\beta} G_{\Lambda,t}^+(x,y)
= G_\beta^+(x,y).
\]
Interchanging the two suprema gives the corresponding left continuity for free boundary conditions. Finite range therefore yields
\begin{equation}\label{sec4:energy-cont}
E^+(\beta+) = E^+(\beta),
\qquad
E^{\mathrm{free}}(\beta-) = E^{\mathrm{free}}(\beta).
\end{equation}

The second derivative of a finite-volume pressure is a variance divided by the volume. Convexity and \eqref{sec4:energy-lim} consequently give, for $0 < s < t$,
\begin{equation}\label{sec4:conv-slope}
E^b(s) \le \frac{P(t) - P(s)}{t - s} \le E^b(t).
\end{equation}
Taking $b=+$, $s=\beta$, and $t\downarrow\beta$, and then taking $b=\mathrm{free}$, $t=\beta$, and $s\uparrow\beta$, we obtain from \eqref{sec4:energy-cont} that
\begin{equation}\label{sec4:one-sided-P}
P'_+(\beta) = E^+(\beta),
\qquad
P'_-(\beta) = E^{\mathrm{free}}(\beta).
\end{equation}
At $\beta_c$ these quantities coincide by \eqref{sec4:crit-input}, which proves \Cref{thm:no-latent-heat}.
\end{proof}

The internal energy density is $-\partial_\beta p(\beta,0)$. Thus \eqref{sec4:one-sided-P} identifies its two critical one-sided limits and proves the absence of latent heat. No conclusion concerning the existence or singularity of a second derivative is needed here.

We record a uniform consequence of differentiability. For arbitrary $\eta$ and $0 < h < \beta_c$, convexity gives
\[
\frac{p_\Lambda^\eta(\beta_c) - p_\Lambda^\eta(\beta_c-h)}{h}
\le (p_\Lambda^\eta)'(\beta_c)
\le \frac{p_\Lambda^\eta(\beta_c+h) - p_\Lambda^\eta(\beta_c)}{h}.
\]
Applying \eqref{sec4:press-bdry} at the three temperatures, increasing the cube, and then letting $h \downarrow 0$, we find
\begin{equation}\label{sec4:unif-deriv}
\lim_{n\to\infty}
\sup_{a\in\Z^d}\sup_\eta
\bigl|(p_{a+Q_n}^\eta)'(\beta_c) - P'(\beta_c)\bigr|
= 0.
\end{equation}

\subsection{Vanishing of charged Fourier coefficients}\label{sec4:sub-charged}

We next show that the vanishing of the first harmonic in \eqref{sec4:crit-input} forces the vanishing of every Fourier coefficient of nonzero total charge. The essential estimate is a finite-volume matched-flow deletion inequality.

\begin{lemma}\label{sec4:lem-charged}
For the plus measure in a finite set $\Lambda \subset \Z^d$, and every integer charge $p$ supported in $\Lambda$ with $Q(p) > 0$,
\begin{equation}\label{sec4:charged-ineq}
Q(p)\langle\chi_p\rangle_{\Lambda,\beta}^+
\le \sum_{x\in\Lambda} p_x^+ \langle\cos\theta_x\rangle_{\Lambda,\beta}^+,
\qquad p_x^+ = \max(p_x,0).
\end{equation}
\end{lemma}

\noindent\emph{Proof strategy.}
In the directed-flow expansion with $p_x^+$ source half-edges and $p_x^-$ sink half-edges, bijective vertex matchings force at least $Q(p)$ source trajectories to terminate at the ghost $g$. Deleting a distinguished trajectory from $x$ to $g$ replaces each vertex factorial ratio $D'_v!/(D'_v+L_v)!$ by a Beta integral over rescaled radii $\rho_v=\sqrt{t_v}$; bounding the residual correlation by $1$ caps each source's contribution by $W(\delta_x)$, and summing over all sources yields~\eqref{sec4:charged-ineq}.

\begin{proof}
Adjoin a vertex $g$ with fixed angle zero and replace the boundary field at $x$ by an edge from $x$ to $g$ of strength
\[
K_{xg} = \beta\sum_{y\notin\Lambda} J_{y-x}.
\]
On interior edges put $K_{xy} = \beta J_{y-x}$. Retain only edges of positive strength, and include both orientations of every edge.

For an oriented edge $a=(u,v)$, let $n_a$ be a nonnegative integer. Write
\[
w(n) = \prod_a \frac{(K_a/2)^{n_a}}{n_a!},
\qquad
\Div n(x) = \sum_{a:\,x\to v} n_a - \sum_{a:\,u\to x} n_a.
\]
Expanding each exponential in the two oriented characters and integrating the physical spins gives
\begin{equation}\label{sec4:W-p}
W(p) := Z_\Lambda^+(\beta)\langle\chi_p\rangle_{\Lambda,\beta}^+
= \sum_{\substack{n\ge 0\\\Div n(x)=p_x,\ x\in\Lambda}} w(n).
\end{equation}
Here an arc from $u$ to $v$ carries the character $\ee^{\ii(\theta_v-\theta_u)}$. No constraint is imposed at $g$.

Label the $n_a$ copies of every oriented edge. At each physical vertex $x$, add $p_x^+$ labeled incoming source half-edges and $p_x^- = \max(-p_x,0)$ labeled outgoing sink half-edges. The divergence constraint says that the total numbers of incoming and outgoing half-edges agree; denote their common value by $D_x$. Choose a bijection from the incoming to the outgoing half-edges at every $x$, assigning to each choice the weight
\[
w(n)\prod_{x\in\Lambda}\frac{1}{D_x!}.
\]
Summing over all bijections restores \eqref{sec4:W-p}.

Following a source half-edge through these bijections produces a directed trajectory ending either at a sink half-edge or at $g$. The trajectory cannot enter a closed matched cycle, since every half-edge in such a cycle already has its unique predecessor. Distinct source trajectories are disjoint in their edge copies. As there are $Q(p)$ more sources than sinks, at least $Q(p)$ source trajectories end at $g$.

Fix a source label at $x$. We show that the total weight of configurations in which its trajectory ends at $g$ is at most $W(\delta_x)$.

Fix the vertex sequence of such a trajectory,
\[
\gamma = (x=x_1, x_2, \ldots, x_\ell, g),
\]
allowing repeated vertices and repeated oriented edges. Let $k_a$ be its arc multiplicities and $L_v$ the number of departures from $v$. Deleting the trajectory and its initial source half-edge leaves a configuration with charge $p' = p - \delta_x$. Write $n'$ for its arc multiplicities and $D'_v$ for its matching degrees.

For each oriented edge $a$, the ordered choices of the deleted labeled copies number $(n'_a + k_a)!/n'_a!$. These factors cancel the corresponding factorials in the original weight. The trajectory prescribes $L_v$ matching pairs at $v$, and the remaining pairs may be chosen in $D'_v!$ ways. Consequently the contribution of this trajectory is
\begin{equation}\label{sec4:traj-wt}
\left(\prod_{a\in\gamma}\frac{K_a}{2}\right)
\sum_{\Div n'=p'} w(n')
\prod_{v\in\Lambda}\frac{D'_v!}{(D'_v+L_v)!}.
\end{equation}
The product over the trajectory counts multiplicities. The deletion and insertion operations are inverse to one another, so \eqref{sec4:traj-wt} counts every configuration with the prescribed trajectory exactly once with its weight.

For $L \ge 1$, repeated integration by parts gives
\[
\frac{D!}{(D+L)!}
= \int_0^1 t^D \frac{(1-t)^{L-1}}{(L-1)!}\,\dd t.
\]
For $L = 0$ use the point mass at $t = 1$. Denote these measures by $\lambda_L(\dd t)$, and put $\rho_v = \sqrt{t_v}$, $\rho_g = 1$. Since
\[
2D'_v = \sum_{a\ni v} n'_a + |p'_v|,
\]
the trajectory contribution \eqref{sec4:traj-wt} equals
\begin{equation}\label{sec4:rho-int}
\left(\prod_{a\in\gamma}\frac{K_a}{2}\right)
\int
\left(\prod_{v\in\Lambda} \rho_v^{|p'_v|}\right)
Z(\rho)\langle\chi_{p'}\rangle_\rho
\prod_{v\in\Lambda} \lambda_{L_v}(\dd t_v).
\end{equation}
Here $Z(\rho)$ and $\langle\cdot\rangle_\rho$ denote the partition function and expectation with rescaled edge strengths $K_{uv}\rho_u\rho_v$. This identity follows directly from \eqref{sec4:W-p} with the rescaled edge strengths.

All summands are nonnegative, and
\[
0 \le \left(\prod_{v\in\Lambda} \rho_v^{|p'_v|}\right)\langle\chi_{p'}\rangle_\rho \le 1.
\]
Replacing this factor by $1$ gives exactly the contribution of the same trajectory to the single-source configuration with charge $\delta_x$. In that configuration the sole source must end at $g$. Summing over trajectories proves the asserted upper bound $W(\delta_x)$.

Finally, summing over all source labels counts each original configuration at least $Q(p)$ times. Hence
\[
Q(p) W(p) \le \sum_{x\in\Lambda} p_x^+ W(\delta_x).
\]
Division by $Z_\Lambda^+(\beta)$ proves \eqref{sec4:charged-ineq}.
\end{proof}

For $Q(p) < 0$ apply \Cref{sec4:lem-charged} to $-p$. Taking the infinite-volume limit at $\beta_c$, translation invariance of the plus state together with \eqref{eq:m-pin} and \eqref{sec4:crit-input} gives
\begin{equation}\label{sec4:vanish-glob}
\mu_{\beta_c}^+(\chi_p) = 0
\qquad\text{if } Q(p) \ne 0.
\end{equation}
When the interaction graph is disconnected, the finite-volume plus measure is a product over its intersections with the connected components. Applying \Cref{sec4:lem-charged} within a component and using this factorization gives the stronger assertion
\begin{equation}\label{sec4:vanish-comp}
\mu_{\beta_c}^+(\chi_p) = 0
\qquad\text{if } Q_D(p) \ne 0 \text{ for some } D \in \mathcal{D}.
\end{equation}

\begin{proof}[Proof of \Cref{thm:so2-decay}]
By \eqref{sec4:inf-psd} (or \eqref{eq:dlr-dom}), equations \eqref{sec4:vanish-glob} and \eqref{sec4:vanish-comp} hold for every $\mu \in \mathcal{G}_{\beta_c}$. Under a global rotation $R_\alpha$,
\[
\chi_p(R_\alpha\theta) = \ee^{\ii\alpha Q(p)}\chi_p(\theta).
\]
Thus every Fourier character has the same expectation under $\mu$ and its rotated image. Fourier uniqueness proves rotational invariance. The same argument with $Q_D$ proves invariance under separate rotations of the connected components.

Taking $p = \delta_x - \delta_y$ in \eqref{sec4:inf-psd} and using \eqref{sec4:crit-input} gives
\[
\left|\mu\bigl(\ee^{\ii(\theta_x-\theta_y)}\bigr)\right|
\le G_{\beta_c}^+(x,y)
= G_{\beta_c}^{\mathrm{free}}(x,y).
\]
The right-hand side is independent of $\mu$ and tends to zero as $|x-y| \to \infty$. This proves \eqref{sec4:unif-decay}.
\end{proof}

In particular, every one-site marginal of every critical Gibbs state is normalized Haar measure. Hence
\begin{equation}\label{sec4:one-site}
\mu(\cos\theta_x) = \mu(\sin\theta_x) = 0,
\qquad
\mu(\cos^2\theta_x) = \frac{1}{2}.
\end{equation}
Global rotational invariance alone leaves open the possibility of nonreal neutral Fourier coefficients.

\subsection{Equality in the Fourier comparison}\label{sec4:sub-eq}

For the remainder of the section, fix $\beta = \beta_c$ and write
\[
f_p = \mu_{\beta_c}^+(\chi_p),
\qquad
m_p = \mu(\chi_p),
\qquad
\mu \in \mathcal{G}_{\beta_c}.
\]
We first determine the charges for which the upper bound in \eqref{sec4:inf-psd} is strictly positive.

If $Q_D(p) = 0$ for every component $D \in \mathcal{D}$, then $p$ is an integer linear combination of edge charges. Indeed, within each component meeting its support, fix a root $o$ and write
\[
p|_D = \sum_{x\in D} p_x(\delta_x - \delta_o).
\]
Each difference is a sum of edge charges along a finite path. The free Fourier expansion on a finite set containing all these paths consequently has a strictly positive term with the prescribed divergence. Free volume monotonicity \eqref{eq:vol-mono} and comparison with the plus measure \eqref{eq:dlr-dom} give
\begin{equation}\label{sec4:fp-pos}
f_p \ge \mu_{\beta_c}^{\mathrm{free}}(\chi_p) > 0
\qquad\text{if } Q_D(p) = 0 \text{ for every } D \in \mathcal{D}.
\end{equation}
Together with \eqref{sec4:vanish-comp}, this characterizes precisely the charges for which $f_p > 0$.

Suppose that $f_p > 0$ and $m_p = \ee^{\ii s} f_p$. The $2\times 2$ principal submatrix of \eqref{sec4:inf-psd} indexed by $p,-p$ has diagonal entries $f_p$ and off-diagonal entries $m_p, \overline{m_p}$. It has rank one. In a Hermitian positive-semidefinite matrix, any vector of zero quadratic form belongs to the kernel, as follows by applying nonnegativity to its sum with an arbitrary complex multiple of another vector. Hence the row indexed by $p$ equals $\ee^{\ii s}$ times the row indexed by $-p$ in every matrix \eqref{sec4:inf-psd} containing these indices.

Taking the column indexed by $-p-2q$ (which has the same coordinatewise parity as $p$ and $-p$) and using $f_{-r} = f_r$ yields
\begin{equation}\label{sec4:kernel-id}
f_q m_{p+q} = \ee^{\ii s} f_{p+q} m_q
\qquad\text{for every integer charge } q.
\end{equation}
In particular, if $m_p = f_p > 0$ and $m_q = f_q > 0$, then $m_{p+q} = f_{p+q}$. Complex conjugation gives the corresponding assertion for subtraction.

\begin{lemma}\label{sec4:lem-edge-id}
If a critical Gibbs state $\mu \in \mathcal{G}_{\beta_c}$ satisfies
\begin{equation}\label{sec4:edge-eq}
\mu(C_e) = \mu_{\beta_c}^+(C_e)
\qquad\text{for every } e \in \mathcal{E},
\end{equation}
then $\mu = \mu_{\beta_c}^+$.
\end{lemma}

\begin{proof}
By \eqref{sec4:inf-psd}, equality of the real parts in \eqref{sec4:edge-eq} forces $m_{b_e} = f_{b_e}$. Repeated application of \eqref{sec4:kernel-id}, beginning with the zero charge, gives equality on the integer span of the edge charges. By the path representation preceding \eqref{sec4:fp-pos}, this span is exactly the group of charges satisfying $Q_D(p) = 0$ for every component $D \in \mathcal{D}$. All other Fourier coefficients vanish in both states by \eqref{sec4:vanish-comp} and \eqref{sec4:inf-psd}. Fourier uniqueness completes the proof.
\end{proof}

Notice that \Cref{sec4:lem-edge-id} uses only equality on the interacting edges. In particular, equality of the two-point functions at arbitrary distances is unnecessary for identifying the full plus and free measures.

\subsection{Identification and extremality of the critical state}\label{sec4:sub-ti}

\begin{proof}[Proof of \Cref{thm:ti-unique}]
The free state satisfies \eqref{sec4:edge-eq} by \eqref{sec4:crit-input}. \Cref{sec4:lem-edge-id} therefore gives
\[
\mu_{\beta_c}^+ = \mu_{\beta_c}^{\mathrm{free}} = \pi.
\]
In particular, $\pi$ is invariant under the simultaneous action of $O(2)$ by its free-boundary construction, and throughout the rest of the section we may write $f_p = \pi(\chi_p)$.

Let $\mu \in \mathcal{G}_{\beta_c}$. Averaging the finite-volume pressure derivative against the exterior configuration distributed according to $\mu$, the DLR conditional expectation identities give
\begin{equation}\label{sec4:avg-deriv}
\begin{aligned}
\int (p_\Lambda^\eta)'(\beta_c)\,\mu(\dd\eta)
&= \frac{1}{2|\Lambda|}
\sum_{\substack{x\in\Lambda,\, z\in\Z^d\\x+z\in\Lambda}}
J_z \mu(C_{x,x+z}) + \varepsilon_\Lambda(\mu),\\
|\varepsilon_\Lambda(\mu)|
&\le \frac{1}{|\Lambda|}
\sum_{\substack{x\in\Lambda\\y\notin\Lambda}} J_{y-x}.
\end{aligned}
\end{equation}
If $\mu \in \mathcal{G}_{\beta_c}^{\mathrm{ti}}$ is translation invariant, \eqref{sec4:unif-deriv}, \eqref{sec4:avg-deriv}, and \Cref{thm:no-latent-heat} imply
\begin{equation}\label{sec4:ti-energy}
\frac{1}{2}\sum_z J_z \mu(C_{0,z})
= P'(\beta_c)
= \frac{1}{2}\sum_z J_z \pi(C_{0,z}).
\end{equation}
Every summand in
\[
\sum_z J_z\bigl[\pi(C_{0,z}) - \mu(C_{0,z})\bigr]
\]
is nonnegative by \eqref{sec4:inf-psd}. Equation \eqref{sec4:ti-energy} forces equality for every $z$ with $J_z > 0$. Translation invariance gives equality on every interacting edge, and \Cref{sec4:lem-edge-id} yields $\mu = \pi$.

To prove extremality among all critical Gibbs states, suppose
\[
\pi = t\mu_1 + (1-t)\mu_2,
\qquad 0 < t < 1,
\qquad \mu_1,\mu_2 \in \mathcal{G}_{\beta_c}.
\]
For every interacting edge $e \in \mathcal{E}$, \eqref{sec4:inf-psd} gives $\mu_j(C_e) \le \pi(C_e)$. Since their convex combination equals the upper bound, both inequalities are equalities. Applying \Cref{sec4:lem-edge-id} separately to $\mu_1$ and $\mu_2$ gives $\mu_1 = \mu_2 = \pi$.
\end{proof}

Two consequences will be useful. First, the tail $\sigma$-field of $\pi$ is trivial. Indeed, conditioning on a tail event of probability strictly between zero and one, and on its complement, preserves every finite-volume DLR conditional expectation identity; such an event would give a nontrivial convex decomposition of $\pi$.

Second, a critical Gibbs state $\mu \in \mathcal{G}_{\beta_c}$ that is absolutely continuous with respect to $\pi$ necessarily equals $\pi$. A direct proof follows from the finite-volume comparison. For a character $\chi_p$ supported in $\Lambda$,
\begin{equation}\label{sec4:tail-l2}
\begin{aligned}
\int \bigl|\gamma_{\Lambda,\beta_c}\chi_p - f_p\bigr|^2\,\dd\pi
&= \int \bigl|\gamma_{\Lambda,\beta_c}\chi_p\bigr|^2\,\dd\pi - f_p^2\\
&\le \bigl(\langle C_p\rangle_{\Lambda,\beta_c}^+\bigr)^2 - f_p^2
\longrightarrow 0
\end{aligned}
\end{equation}
as $\Lambda \uparrow \Z^d$. Thus the conditional expectations converge in $\pi$-probability to $f_p$. Absolute continuity gives the same convergence in $\mu$-probability, and boundedness gives convergence of their $\mu$-expectations. The DLR identities imply $\mu(\chi_p) = f_p$ for every $p$, hence $\mu = \pi$.

\subsection{A local variation at an equality mode}\label{sec4:sub-var}

We next prove the rigidity assertion of \Cref{thm:rigidity-semi}.

\paragraph{Proof strategy for rigidity propagation (\Cref{sec4:sub-var,sec4:sub-cov,sec4:sub-prop}).}
Passing from equality at a single neutral mode $p$ to full identification on each component proceeds in three steps. First, reweighting by the coupling of a single interacting edge $e$ turns equality at $p$ into the product identity $(1 - \mu(C_b)/\pi(C_b))\Cov_\pi(C_p,C_b) = 0$. Second, retaining a single spanning-tree term in the two-replica covariance expansion proves $\Cov_\pi(C_p,C_b) > 0$ for at least one edge $b$ supporting $p$, and likewise $\Cov_\pi(C_e,C_b) > 0$ for distinct edges of any finite simple cycle. Third, iterating along $4$-cycles generated by pairs of non-collinear displacements propagates edge equality throughout every higher-dimensional component (while one-dimensional chains are handled directly by Doeblin contraction), identifying the marginal on each component meeting $\supp p$ and deducing independence from its complement via componentwise extremality.

Fix an oriented edge $e$ of positive strength, write $b = b_e$ and $K_e = \beta_c J_e$, and for $t > -K_e$ define
\[
\mu_t(F) = \frac{\mu(F\ee^{tC_b})}{\mu(\ee^{tC_b})},
\qquad
\pi_t(F) = \frac{\pi(F\ee^{tC_b})}{\pi(\ee^{tC_b})}.
\]
The reweighted measure $\mu_t$ satisfies the DLR conditional expectation identities with the strength of $e$ changed from $K_e$ to $K_e + t$. This follows by inserting the factor $\ee^{tC_b}$ into the conditional density on every finite set containing the endpoints of $e$. The similarly modified finite-volume plus measures converge to $\pi_t$, since the reweighting is by a bounded continuous local function with strictly positive expectation.

All modified strengths remain nonnegative. Applying \Cref{sec4:lem-psd} to the modified specifications and passing to the limit gives
\begin{equation}\label{sec4:reweight-bound}
|\mu_t(\chi_p)| \le \pi_t(C_p)
\qquad (t > -K_e).
\end{equation}

Suppose $f_p > 0$ and $m_p = \ee^{\ii s} f_p$. The function
\[
D(t) = \pi_t(C_p) - \RePart\bigl(\ee^{-\ii s}\mu_t(\chi_p)\bigr)
\]
is nonnegative by \eqref{sec4:reweight-bound} and vanishes at $t = 0$. Since the variation is permitted on both sides of zero, differentiating at $t = 0$ gives
\begin{equation}\label{sec4:var-cov}
\Cov_\pi(C_p, C_b)
= \RePart\bigl(\ee^{-\ii s}\Cov_\mu(\chi_p, C_b)\bigr).
\end{equation}
Here covariance with a complex first argument is extended by linearity.

Applying \eqref{sec4:kernel-id} with $q = b$ and $q = -b$, and recalling $f_b > 0$, gives
\[
\ee^{-\ii s} m_{p+b} = \frac{f_{p+b}}{f_b}\, m_b,
\qquad
\ee^{-\ii s} m_{p-b} = \frac{f_{p-b}}{f_b}\, \overline{m_b}.
\]
Consequently,
\[
\RePart\bigl(\ee^{-\ii s}\mu(\chi_p C_b)\bigr)
= \frac{\RePart m_b}{f_b}\,\pi(C_p C_b).
\]
The product of the corresponding first moments satisfies the same identity. Substitution into \eqref{sec4:var-cov} yields
\begin{equation}\label{sec4:var-eq}
\left(1 - \frac{\mu(C_b)}{\pi(C_b)}\right)\Cov_\pi(C_p, C_b) = 0.
\end{equation}
Thus every interacting edge having strictly positive covariance with an equality mode attains its maximal cosine expectation.

\subsection{Strict positivity of the relevant covariances}\label{sec4:sub-cov}

The nonnegative covariance inequality of \Cref{lem:ginibre} admits a strict form sufficient for \eqref{sec4:var-eq}.

\begin{lemma}\label{sec4:lem-strict-cov}
Let $D \in \mathcal{D}$ be a connected component of the interaction graph.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $p \ne 0$ is supported in $D$ and $Q_D(p) = 0$, then there exists an interacting edge $b$ in $D$ such that
\begin{equation}\label{sec4:strict-tree}
\Cov_\pi(C_p, C_b) > 0.
\end{equation}
\item If $e,b$ are distinct edges of a common finite simple cycle, then
\begin{equation}\label{sec4:strict-cycle}
\Cov_\pi(C_e, C_b) > 0.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
We use the free measure in a finite volume $\Lambda$. Orient its edges arbitrarily and put $K_e = \beta_c J_e$. The two-copy calculation proving \Cref{lem:ginibre} gives the exact expansion
\begin{equation}\label{sec4:cov-exp}
\begin{aligned}
&\Cov_{\Lambda}^{\mathrm{free}}(C_p, C_b)\\
&\quad = \frac{2}{(Z_\Lambda^{\mathrm{free}})^2}
\sum_{\boldsymbol n \ge 0}
\prod_{e\subset\Lambda} \frac{(2K_e)^{n_e}}{n_e!}\\
&\qquad\qquad {}\times
\left[
\int \sin(p\cdot\alpha)\sin(b\cdot\alpha)
\prod_{e\subset\Lambda} \cos(b_e\cdot\alpha)^{n_e}\,\dd\alpha
\right]^2.
\end{aligned}
\end{equation}
Only positive-strength edges are included in the products.

Choose a finite tree $T$ of positive-strength edges containing $\supp p$. Such a tree is obtained by connecting the finitely many supporting vertices by paths and deleting redundant cycle edges. On $T$ there is a unique integer representation
\begin{equation}\label{sec4:tree-rep}
p = \sum_{e\in T} k_e b_e.
\end{equation}
Existence follows by the root-path representation, and uniqueness follows by successively examining the charge at a leaf. Choose $b \in T$ with $k_b \ne 0$.

In \eqref{sec4:cov-exp} retain the terms satisfying
\[
n_b = |k_b| - 1,
\qquad
n_e = |k_e| \quad (e \in T \setminus \{b\}),
\]
and set $n_e = 0$ on every other edge incident to the vertex set $V(T)$. Leave all edge multiplicities outside $V(T)$ unrestricted.

The root angle and the tree differences $u_e = b_e \cdot \alpha$ are independent Haar coordinates. Indeed, after choosing the root angle, the remaining angles are recovered successively along the tree by translations and reflections of individual circle coordinates. By \eqref{sec4:tree-rep}, the tree part of the integral in \eqref{sec4:cov-exp} is
\[
\int
\sin\!\left(\sum_{e\in T} k_e u_e\right)
\sin u_b \cos^{|k_b|-1} u_b
\prod_{e\in T\setminus\{b\}} \cos^{|k_e|} u_e
\prod_{e\in T} \dd u_e.
\]
Parity in each coordinate except $u_b$ reduces its absolute value to
\[
\left|\int \sin(k_b u)\sin u \cos^{|k_b|-1} u\,\dd u\right|
\prod_{e\in T\setminus\{b\}}
\left|\int \cos(k_e u)\cos^{|k_e|} u\,\dd u\right|.
\]
For $k \ne 0$, the binomial expansion of $\cos^{|k|} u$ gives
\[
\int \cos(k u)\cos^{|k|} u\,\dd u = 2^{-|k|}.
\]
Integration by parts then gives
\[
\int \sin(k u)\sin u \cos^{|k|-1} u\,\dd u
= \frac{k}{|k|}\, 2^{-|k|}.
\]
For $k = 0$ the corresponding cosine integral equals $1$. The tree integral therefore has absolute value $2^{-\sum_{e\in T} |k_e|} > 0$.

The unrestricted sum outside $V(T)$ is exactly $(Z_{\Lambda\setminus V(T)}^{\mathrm{free}})^2$, by the same two-copy expansion with no insertions. Moreover,
\[
Z_\Lambda^{\mathrm{free}}
\le \exp\!\left\{\sum_{e:\,e\cap V(T)\ne\varnothing} K_e\right\}
Z_{\Lambda\setminus V(T)}^{\mathrm{free}}.
\]
The exponential factor is bounded independently of $\Lambda$. Retaining the specified nonnegative terms in \eqref{sec4:cov-exp} thus gives
\begin{equation}\label{sec4:cov-lb}
\Cov_\Lambda^{\mathrm{free}}(C_p, C_b)
\ge 2\,\ee^{-2\sum_{e:\,e\cap V(T)\ne\varnothing} K_e}\,
2^{-2\sum_{e\in T} |k_e|}
\prod_{e\in T} \frac{(2K_e)^{n_e}}{n_e!} > 0.
\end{equation}
The lower bound persists in the thermodynamic limit $\Lambda \uparrow \Z^d$, proving \textup{(i)}.

For \textup{(ii)}, delete $e$ from the given simple cycle and take the resulting path as $T$. The charge $p = b_e$ has coefficients $k_a = \pm 1$ on every edge of this path. In particular $k_b \ne 0$, and the preceding proof applies verbatim.
\end{proof}

\subsection{Propagation of equality through the interaction graph}\label{sec4:sub-prop}

Suppose first that the interaction graph is connected and that $p \ne 0$, $Q(p) = 0$, and $|m_p| = f_p$. By \eqref{sec4:fp-pos}, $f_p > 0$. Equations \eqref{sec4:var-eq} and \eqref{sec4:strict-tree} give an interacting edge $e$ satisfying
\[
\mu(C_e) = \pi(C_e).
\]
The modulus comparison \eqref{sec4:inf-psd} then gives $m_{b_e} = f_{b_e}$. Applying \eqref{sec4:var-eq} again, now with $p = b_e$, and using \eqref{sec4:strict-cycle}, propagates this equality to every edge of every finite simple cycle containing $e$.

We verify that this propagation reaches every edge of the component whenever $\supp J$ contains two distinct unoriented displacements. If $u,v \in \supp J$ and $u \ne \pm v$, the vertices
\[
x, \qquad x+u, \qquad x+u+v, \qquad x+v
\]
form a simple four-edge cycle. Hence equality on the $u$-edge at $x$ implies equality on the $v$-edges at $x$ and $x+u$, and on the $u$-edge at $x+v$. Using also $-v$ gives the corresponding translation by $-v$. Equality can be translated along $u$ itself by first passing to a $v$-edge at $x+u$ and then using the cycle based at $x+u$. The same reasoning applies to $-u$. These cycles permit passage between all displacement types and translation by every generator of the component. As every vertex is reached by a finite path of such generators, equality holds on all its edges.

If the only positive displacements are $u,-u$, each component is a doubly infinite chain. We give a direct uniqueness argument for this case. Let
\[
k(t) = \frac{\ee^{K\cos t}}{\int \ee^{K\cos s}\,\dd s},
\qquad K = \beta_c J_u,
\]
and $c = \min_t k(t) > 0$. For $K > 0$, write $k = c + (1-c)h$, with $h$ a probability density. Convolution with the constant density $1$ sends every probability density to $1$. It follows that
\begin{equation}\label{sec4:doeblin}
k^{*n} = 1 + (1-c)^n (h^{*n} - 1),
\qquad
\|k^{*n} - 1\|_\infty \le (1-c)^n \|h - 1\|_\infty.
\end{equation}
Here the last bound follows from the contraction of the supremum norm under convolution with a probability density. In a finite interval with fixed endpoint spins, the marginal density on any fixed interior interval is proportional to the product of the internal transition densities $k$, multiplied by the two convolution powers corresponding to the distances from the exterior endpoints. By \eqref{sec4:doeblin} these two factors converge uniformly to $1$ as the exterior endpoints recede, independently of their angles. The resulting marginal is the free marginal. The DLR conditional expectation identities therefore imply uniqueness on every chain. Isolated vertices, if present, have the unique Haar marginal.

In the connected case, equality on all interacting edges and \Cref{sec4:lem-edge-id} prove $\mu = \pi$.

For the disconnected case, finite-volume factorization and passage to the limit give
\begin{equation}\label{sec4:prod-pi}
\pi = \bigotimes_{D\in\mathcal{D}} \pi_D,
\end{equation}
where $\pi_D$ is the free state on $D$. Suppose $p \ne 0$ and $Q_D(p) = 0$ for every component $D \in \mathcal{D}$. Put $p_D = p|_D$, extended by zero off $D$. If $p_D \ne 0$, choose an edge $b$ in $D$ as in \eqref{sec4:strict-tree} for the charge $p_D$. By \eqref{sec4:prod-pi} and inversion symmetry,
\begin{equation}\label{sec4:cov-prod}
\Cov_\pi(C_p, C_b)
= \left(
\prod_{\substack{D'\ne D\\p_{D'}\ne 0}}
\pi_{D'}(\chi_{p_{D'}})
\right)
\Cov_{\pi_D}(C_{p_D}, C_b) > 0.
\end{equation}
Every factor is positive by \eqref{sec4:fp-pos}. Equation \eqref{sec4:var-eq} and the preceding propagation argument give equality on every edge in $D$, and \eqref{sec4:kernel-id} identifies the marginal of $\mu$ on $D$ with $\pi_D$.

It remains to verify independence from the complement. The component state $\pi_D$ is extremal among Gibbs states on $D$. Indeed, the edge comparison and the proof of extremality in \Cref{sec4:sub-ti} apply within $D$, using \eqref{sec4:vanish-comp} and the edge-span description there. For any event $A$ depending only on spins outside $D$, with $0 < \mu(A) < 1$, the conditional marginals on $D$ given $A$ and $A^c$ are Gibbs states on $D$. Their convex combination is $\pi_D$, and extremality forces both to equal $\pi_D$. This proves independence.

If $Q_D(p) \ne 0$ for some $D \in \mathcal{D}$, then \eqref{sec4:vanish-comp} and \eqref{sec4:inf-psd} imply $m_p = f_p = 0$ for every critical Gibbs state; equality for such a charge carries no rigidity information. This completes the proof of the first assertion of \Cref{thm:rigidity-semi} in all cases.

\subsection{Spatial averages in arbitrary critical Gibbs states}\label{sec4:sub-avg}

The energy argument gives a further restriction on possible non-translation-invariant states. For an interacting edge $e \in \mathcal{E}$, put
\[
d_e(\mu) = \pi(C_e) - \mu(C_e) \ge 0.
\]
Equations \eqref{sec4:unif-deriv} and \eqref{sec4:avg-deriv}, applied uniformly to translated cubes, give
\[
\lim_{n\to\infty}
\sup_{\mu\in\mathcal{G}_{\beta_c}}
\sup_{a\in\Z^d}
\frac{1}{2|Q_n|}
\sum_{\substack{x\in a+Q_n,\, z\in\supp J\\x+z\in a+Q_n}}
J_z d_{\{x,x+z\}}(\mu) = 0.
\]
All summands are nonnegative. Restoring the omitted boundary edges introduces a uniformly vanishing error. Thus, for every $z \in \supp J$,
\begin{equation}\label{sec4:avg-deficit}
\lim_{n\to\infty}
\sup_{\mu\in\mathcal{G}_{\beta_c}}
\sup_{a\in\Z^d}
\frac{1}{|Q_n|}
\sum_{x\in a+Q_n} d_{\{x,x+z\}}(\mu) = 0.
\end{equation}

In fact the same conclusion holds for absolute deviations of all continuous local observables. Let $(T_x\theta)_y = \theta_{x+y}$. Then
\begin{equation}\label{sec4:avg-local}
\lim_{n\to\infty}
\sup_{\mu\in\mathcal{G}_{\beta_c}}
\sup_{a\in\Z^d}
\frac{1}{|Q_n|}
\sum_{x\in a+Q_n} \bigl|\mu(F \circ T_x) - \pi(F)\bigr| = 0
\end{equation}
for every continuous local $F$.

To prove \eqref{sec4:avg-local}, consider the averaged states
\[
\overline{\mu}_{n,a}
= \frac{1}{|Q_n|} \sum_{x\in a+Q_n} \mu \circ T_x^{-1}.
\]
Every weak subsequential limit, allowing $\mu$ and $a$ to vary with $n$, is a critical Gibbs state by compactness of $\mathcal{G}_{\beta_c}$ and translation covariance of the specification. For each fixed $y \in \Z^d$, the difference between the averages over $a+Q_n$ and $a+y+Q_n$, evaluated on $F$, is bounded by
\[
\|F\|_\infty \frac{|Q_n \mathbin{\triangle} (y+Q_n)|}{|Q_n|},
\]
which tends to zero. Thus every subsequential limit is translation invariant and equals $\pi$ by \Cref{thm:ti-unique}. This proves convergence of the averaged states to $\pi$, uniformly in $\mu$ and $a$, on each continuous local observable.

For a character $\chi_p$, the modulus comparison \eqref{sec4:inf-psd} gives
\[
|\nu(\chi_p) - f_p|^2
\le 2 f_p \bigl(f_p - \RePart\nu(\chi_p)\bigr)
\qquad (\nu \in \mathcal{G}_{\beta_c}).
\]
Averaging over translates and using the preceding convergence proves \eqref{sec4:avg-local} for characters by the Cauchy--Schwarz inequality. Linear combinations and uniform trigonometric approximation prove the assertion for every continuous local $F$.

In particular, there is no nonconstant periodic critical Gibbs state. On a connected interaction graph, any state distinct from $\pi$ would have a strictly positive deficit on every interacting edge by \Cref{thm:rigidity-semi}, while the spatial averages of these deficits would vanish uniformly by \eqref{sec4:avg-deficit}.

\subsection{Amplitude comparison for semicircle boundary conditions}\label{sec4:sub-amp}

We turn to the second assertion of \Cref{thm:rigidity-semi}. Rotate all spins so that the prescribed exterior angles lie in the closed upper semicircle. Write the resulting exterior field in $\Lambda$ as
\[
\sum_{x\in\Lambda} \bigl(A_x \cos\theta_x + B_x \sin\theta_x\bigr).
\]
With $K_{xy} = \beta_c J_{y-x}$ and $h_x = \sum_{y\notin\Lambda} K_{xy}$, we have
\begin{equation}\label{sec4:semi-field}
B_x \ge 0, \qquad |A_x| \le h_x.
\end{equation}
Notice that \eqref{sec4:semi-field} includes the antipodal endpoint case in which $B_x = 0$ and $|A_x| \le h_x$.

Introduce the amplitudes and signs as in \Cref{sec:prelim}:
\[
u_x = \cos^2\theta_x, \qquad r_x = \sqrt{u_x}, \qquad t_x = \sqrt{1-u_x},
\qquad
\cos\theta_x = r_x\sigma_x, \quad \sin\theta_x = t_x\tau_x.
\]
Under Haar measure, the $u_x$ have the product arcsine density
\[
\prod_{x\in\Lambda}\frac{\dd u_x}{\pi\sqrt{u_x(1-u_x)}},
\]
and the signs $\sigma_x,\tau_x$ are independent symmetric signs, independent of the amplitudes. Conditional on the amplitudes $u$, the Gibbs measure is a product of two Ising measures with couplings and fields respectively
\begin{equation}\label{sec4:ising-params}
\begin{aligned}
M_{xy}^\sigma &= K_{xy} r_x r_y, & H_x^\sigma &= A_x r_x,\\
M_{xy}^\tau &= K_{xy} t_x t_y, & H_x^\tau &= B_x t_x.
\end{aligned}
\end{equation}
Let $\nu^\eta$ and $\nu^+$ denote the laws of $u$ on $[0,1]^\Lambda$ for the prescribed boundary condition and the plus boundary condition, respectively.

We shall prove that
\begin{equation}\label{sec4:amp-dom}
\int F\,\dd\nu^\eta \le \int F\,\dd\nu^+
\qquad
\text{for every bounded measurable coordinatewise increasing } F.
\end{equation}

We first establish the signed-field finite Ising inequalities needed in the proof. For nonnegative pair couplings $M_{xy}$, let $\langle\cdot\rangle_H$ denote the Ising expectation with external field $H$, and write $s_D = \prod_{x\in D} s_x$ for $D \subset \Lambda$. If $H_x^+ \ge |H_x|$ for every $x \in \Lambda$, then
\begin{equation}\label{sec4:ising-signed}
\bigl|\langle s_D\rangle_H\bigr| \le \langle s_D\rangle_{H^+}.
\end{equation}
If all fields are nonnegative, then
\begin{equation}\label{sec4:ising-gks}
\langle s_D\rangle_H \ge 0,
\qquad
\Cov_H(s_D, s_E) \ge 0.
\end{equation}

To prove \eqref{sec4:ising-signed} and \eqref{sec4:ising-gks}, take independent copies $s,s'$ and put
\[
X_x = \frac{s_x + s'_x}{2}, \qquad Y_x = \frac{s_x - s'_x}{2}.
\]
Under the original product of uniform sign measures, each pair $(X_x,Y_x)$ is uniform on
\[
(1,0), \quad (-1,0), \quad (0,1), \quad (0,-1).
\]
Every monomial in the variables $X_x, Y_x$ therefore has nonnegative expectation. For fields $H^+, H$, the two-copy exponent becomes
\[
2\sum_{\{x,y\}} M_{xy}(X_x X_y + Y_x Y_y)
+ \sum_x \bigl[(H_x^+ + H_x)X_x + (H_x^+ - H_x)Y_x\bigr].
\]
All coefficients are nonnegative because $H_x^+ \ge |H_x|$. The polynomials
\[
s_D \pm s'_D
= \prod_{x\in D}(X_x + Y_x) \pm \prod_{x\in D}(X_x - Y_x)
\]
also have nonnegative coefficients. Expanding the exponential proves \eqref{sec4:ising-signed}. Taking equal nonnegative fields gives the first assertion of \eqref{sec4:ising-gks}, and applying the same expansion to $(s_D - s'_D)(s_E - s'_E)$ gives the covariance assertion.

Write $Z(M,H)$ for the Ising partition function with uniform product sign measure. Relative to the product arcsine measure, the density of $\nu^+$ is proportional to $Z(M^\sigma, hr) Z(M^\tau, 0)$. By \Cref{lem:amp-fkg}, the plus amplitude law $\nu^+$ is positively associated on $[0,1]^\Lambda$:
\begin{equation}\label{sec4:nu-fkg}
\Cov_{\nu^+}(F, G) \ge 0
\qquad
\text{for all bounded measurable coordinatewise increasing } F,G.
\end{equation}

It remains to compare the two amplitude densities. Their ratio is
\begin{equation}\label{sec4:density-ratio}
\frac{\dd\nu^\eta}{\dd\nu^+}(u)
= c_\Lambda
\frac{Z(M^\sigma, Ar)}{Z(M^\sigma, hr)}
\frac{Z(M^\tau, Bt)}{Z(M^\tau, 0)},
\end{equation}
where $c_\Lambda > 0$ is independent of $u$.

The first quotient in \eqref{sec4:density-ratio} is coordinatewise nonincreasing on $(0,1)^\Lambda$. Indeed, differentiating its logarithm with respect to $u_x \in (0,1)$, the contribution of each pair coupling is
\[
(\partial_{u_x} M_{vw}^\sigma)
\bigl[\langle\sigma_v\sigma_w\rangle_{Ar} - \langle\sigma_v\sigma_w\rangle_{hr}\bigr] \le 0
\]
by \eqref{sec4:semi-field}, \eqref{sec4:ising-signed}, and $\partial_{u_x} M_{vw}^\sigma \ge 0$. The field contribution is
\[
(\partial_{u_x} r_x)
\bigl[A_x\langle\sigma_x\rangle_{Ar} - h_x\langle\sigma_x\rangle_{hr}\bigr] \le 0
\]
by the same comparison (since $|A_x| \le h_x$, $|\langle\sigma_x\rangle_{Ar}| \le \langle\sigma_x\rangle_{hr}$, and $\partial_{u_x} r_x > 0$).

For the second quotient in \eqref{sec4:density-ratio}, all fields $B_x t_x$ are nonnegative (including the antipodal endpoint case $B_x = 0$). Equations \eqref{sec4:ising-gks} and differentiation with respect to the fields imply
\[
\langle\tau_v\tau_w\rangle_{Bt} \ge \langle\tau_v\tau_w\rangle_0,
\qquad
\langle\tau_x\rangle_{Bt} \ge 0.
\]
Since $\partial_{u_x} M_{vw}^\tau \le 0$ and $\partial_{u_x} t_x \le 0$, differentiation of the logarithm of the second quotient with respect to $u_x \in (0,1)$ again gives a nonpositive result.

Both quotients extend continuously to the closed cube $[0,1]^\Lambda$. Thus $\dd\nu^\eta/\dd\nu^+$ is coordinatewise nonincreasing on $[0,1]^\Lambda$. Applying \eqref{sec4:nu-fkg} to an increasing function $F$ and the negative of this density ratio gives
\[
\int F\,\dd\nu^\eta
= \int F \frac{\dd\nu^\eta}{\dd\nu^+}\,\dd\nu^+
\le \int F\,\dd\nu^+ \int \frac{\dd\nu^\eta}{\dd\nu^+}\,\dd\nu^+
= \int F\,\dd\nu^+.
\]
This proves \eqref{sec4:amp-dom}.

\subsection{Convergence for closed semicircles}\label{sec4:sub-semi}

\begin{proof}[Completion of the proof of \Cref{thm:rigidity-semi}]
Consider an exhaustion $\Lambda_n \uparrow \Z^d$ and boundary conditions $\eta^{(n)}$ as in the theorem. Rotate each configuration so that the corresponding boundary spins lie in the closed upper semicircle. Every subsequential weak limit of these rotated measures is a critical Gibbs state, say $\mu \in \mathcal{G}_{\beta_c}$. By \Cref{thm:so2-decay} and \eqref{sec4:one-site},
\[
\mu(u_x) = \pi(u_x) = \frac{1}{2}
\qquad\text{for every } x \in \Z^d.
\]

The functions
\[
u_x u_y, \qquad u_x + u_y - u_x u_y
\]
are both coordinatewise increasing on $[0,1]^2$. Passing to the limit in \eqref{sec4:amp-dom} for the first function gives $\mu(u_x u_y) \le \pi(u_x u_y)$. Applying \eqref{sec4:amp-dom} to the second and using equality of the first moments gives the reverse inequality. Hence
\begin{equation}\label{sec4:u-prod-eq}
\mu(u_x u_y) = \pi(u_x u_y)
\qquad\text{for all } x,y \in \Z^d.
\end{equation}

For any globally rotation-invariant probability measure $\nu$, expanding $\cos^2\theta_x \cos^2\theta_y$ and integrating over a common rotation yields
\begin{equation}\label{sec4:u-rot-id}
\nu(u_x u_y)
= \frac{1}{4} + \frac{1}{8}\,\nu\bigl(\cos(2\theta_x - 2\theta_y)\bigr).
\end{equation}
From \eqref{sec4:u-prod-eq} and \eqref{sec4:u-rot-id} it follows that
\[
\mu(C_{2\delta_x - 2\delta_y}) = \pi(C_{2\delta_x - 2\delta_y})
\qquad\text{for all } x,y \in \Z^d.
\]
By \eqref{sec4:inf-psd}, equality of these real parts implies equality in modulus. If the interaction graph is connected, any pair of distinct vertices now gives $\mu = \pi$ by the rigidity assertion already proved in \Cref{sec4:sub-prop}. If the graph is disconnected, choose a pair of distinct vertices in each nontrivial component; the componentwise assertion gives the corresponding marginal $\pi_D$ and its independence from the complement, while isolated spins have the Haar conditional distribution. These identities determine the product measure \eqref{sec4:prod-pi}, so again $\mu = \pi$.

Every subsequential limit of the rotated measures is therefore $\pi$. To undo the rotations, take any subsequence along which the rotation angles converge, using compactness of $\T$. Continuity of rotation and rotational invariance of $\pi$ give the same limit for the original measures. This proves \eqref{sec4:semi-conv} and completes the proof of \Cref{thm:rigidity-semi}.
\end{proof}

In particular, arbitrary arrangements of two antipodal boundary directions give the same critical limit, as do all boundary configurations contained in any common closed semicircle.

\subsection{The remaining boundary-condition problem}\label{sec4:sub-open}

We conclude by specifying the distinction between the preceding uniqueness statements and uniqueness among all critical Gibbs states.

A finite-volume lower bound by the free correlation cannot hold for unrestricted boundary conditions. Consider two spins with interaction strength $K > 0$ and opposite fields of strength $h > 0$, with density proportional to
\[
\exp\bigl\{K\cos(\theta_1 - \theta_2) + h\cos\theta_1 - h\cos\theta_2\bigr\}.
\]
Writing $t = \theta_1 - \theta_2$ and integrating out the common angle gives a density for $t$ proportional to
\[
\ee^{K\cos t}\, I_0\bigl(2h|\sin(t/2)|\bigr),
\qquad
I_0(s) = \int \ee^{s\cos u}\,\dd u.
\]
The power series
\[
I_0(s) = \sum_{k\ge 0} \frac{(s/2)^{2k}}{(k!)^2}
\]
shows that $I_0$ is strictly increasing for $s > 0$. Relative to the free distribution, the additional weight
\[
w(v) = I_0\bigl(h\sqrt{2-2v}\bigr),
\qquad v = \cos t,
\]
is strictly decreasing in $v$. Since $v$ is nonconstant, the independent-copy covariance identity gives
\begin{equation}\label{sec4:antipodal-fail}
\frac{\E_{\mathrm{free}}[v\,w(v)]}{\E_{\mathrm{free}}[w(v)]}
< \E_{\mathrm{free}}[v].
\end{equation}
This example is realized in the nearest-neighbor model by taking a two-site region and assigning opposite directions to the exterior neighbors of the two sites. Thus an unrestricted finite-volume comparison from below by the free two-point function fails even for boundary spins taking only two antipodal values.

Nor does the vanishing spatial average in \eqref{sec4:avg-deficit} imply that a fixed edge has zero deficit. A strictly positive function on $\Z^d$ can have uniformly vanishing averages on large translated cubes, as the function $x \mapsto (1+|x|)^{-1}$ demonstrates. Indeed, its average over any translated cube is bounded by the proportion of sites in a fixed ball plus the supremum outside that ball; taking the cube size and then the ball radius to infinity gives the assertion. This observation concerns the logical content of the averaging estimate and makes no assertion about the existence of a Gibbs state with such a deficit.

For a connected interaction graph, the outstanding question admits an exact formulation in terms of a single interacting edge. Fix $e_0 \in \mathcal{E}$, and let $L_n$ be increasing centered cubes exhausting $\Z^d$ and containing both endpoints of $e_0$. Define
\[
a_n = \inf_\eta \langle C_{e_0}\rangle_{L_n,\beta_c}^\eta.
\]
Conditioning a measure in $L_{n+1}$ on the spins outside $L_n$ gives $a_{n+1} \ge a_n$. The DLR identities give
\[
a_n \le \mu(C_{e_0})
\qquad\text{for every } \mu \in \mathcal{G}_{\beta_c}.
\]
Conversely, choose exterior configurations $\eta^{(n)}$ for which the expectation is at most $a_n + 1/n$. A weak subsequential limit of the corresponding finite-volume measures is a critical Gibbs state, and its expectation of $C_{e_0}$ is $\lim_{n\to\infty} a_n$. Consequently,
\begin{equation}\label{sec4:min-edge}
\lim_{n\to\infty} a_n = \min_{\mu\in\mathcal{G}_{\beta_c}} \mu(C_{e_0}).
\end{equation}
Every critical Gibbs state satisfies $\mu(C_{e_0}) \le \pi(C_{e_0})$ by \eqref{sec4:inf-psd}, and equality on this one edge determines the state by \Cref{thm:rigidity-semi}. We have therefore proved the equivalence
\begin{equation}\label{eq:open-uniqueness}
\mathcal{G}_{\beta_c} = \{\pi\}
\quad\Longleftrightarrow\quad
\lim_{n\to\infty} \inf_\eta
\langle C_{e_0}\rangle_{L_n,\beta_c}^\eta
= \pi(C_{e_0}).
\end{equation}
The infimum in \eqref{eq:open-uniqueness} ranges over completely unrestricted exterior configurations. Establishing this lower bound, and hence uniqueness without translation invariance or a restriction on the boundary directions, remains open in the present argument.

%% file: sections/sec5_villain.tex
\section{Double-Layer Mirror-Chord Pairings and the Villain Model}\label{sec:villain}

\noindent\emph{Proof strategy.}
To establish \Cref{thm:C} (and simultaneously obtain a second, independent proof of \Cref{thm:A}(i) for the nearest-neighbor cosine $XY$ model), we couple two independent copies of the spin system---one in a positive external field $h>0$ and one at zero field---and pass to sum and difference angles to obtain a strictly nonnegative probability measure on paired two-layer multigraphs, using the Jacobi triple product to expand the Villain heat kernel.
Spontaneous magnetization is detected by mirror visits on a single loop, with alternating mirror visits controlled by a four-point switching inequality and the reflection-positivity infrared bound through $G_f^{(2)}\le G_f^2$, while distinct loops carrying mirror visits are merged into dense pairs of mirror chords with separated lower-layer endpoints via a finite-energy zero-net-loop local joining surgery (\Cref{fig:mirror-chords}(a)).
Contracting the empty upper-layer arcs on the disjoint parameter circles yields a deterministic planar-bipartite counting inequality, $W^2\le 2VW+4VX$ (\Cref{fig:mirror-chords}(b)), which together with the almost-sure zero asymptotic velocity of infinite pairing trajectories in the local weak limit forces a contradiction with $P_{\mathrm{mir}}(\beta_c)>0$ in every dimension $d\ge 3$, including the borderline case $d=3$.

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{figures/fig2_mirror_chords.pdf}
  \caption{Double-layer mirror-chord pairings and planar-bipartite counting. \textbf{(a)} Zero-net-loop local joining surgery along a path $\gamma$: inserting two edge copies per layer merges two distinct upper-layer loops while forming one auxiliary lower-layer loop ($\Delta L=0$), producing a mirror-chord pair with separated lower-layer endpoints. \textbf{(b)} Disjoint parameter circles partitioned into consecutive segments; contracting empty upper arcs when $X=0$ yields a simple planar bipartite graph ($3W\le 2(V+W)$), which lifts via the conflict graph to $W^2\le 2VW+4VX$.}
  \label{fig:mirror-chords}
\end{figure}

\subsection{The models and the double-layer representation}\label{sec5:models}

Write $\T=\R/2\pi\Z$, endowed with normalized Haar measure $\dd t$, and set $S(t)=(\cos t,\sin t)$. The two nearest-neighbor edge weights considered in this section are
\begin{equation}\label{sec5:weights}
U_\beta(t)=
\begin{cases}
\exp(\beta\cos t),&\text{cosine model},\\[2mm]
\displaystyle\sum_{n\in\Z}
\ee^{-n^2/(2\beta)}\ee^{\ii n t},&\text{Villain model},
\end{cases}
\end{equation}
for $\beta>0$. Multiplicative constants independent of $t$ are immaterial.

On a finite subgraph $\Lambda$ of $\Z^d$, with free boundary conditions, let
\begin{equation}\label{sec5:Z}
Z_\Lambda(\beta,h)
=
\int_{\T^\Lambda}
\prod_{xy\in E(\Lambda)}U_\beta(\theta_x-\theta_y)
\prod_{x\in\Lambda}\ee^{h\cos\theta_x}\,\dd\theta_x.
\end{equation}
We denote expectation with respect to this measure by $\langle\cdot\rangle_{\Lambda,h}$, suppressing $\beta$ and, when convenient, $\Lambda$. A subscript $f$ denotes the free system at zero field. In particular, set
\begin{equation}\label{sec5:obs}
\begin{aligned}
m_h(x)&=\langle\cos\theta_x\rangle_h,
&
T_h(x)&=\langle\cos 2\theta_x\rangle_h,\\
G_h(x,y)&=\langle\cos(\theta_x-\theta_y)\rangle_h,
&
G_f^{(2)}(x,y)&=\langle\cos 2(\theta_x-\theta_y)\rangle_f.
\end{aligned}
\end{equation}
We use $B_R=[-R,R]^d\cap\Z^d$ and the maximum norm on $\Z^d$.

We first record the correlation inequalities used below. For either model in \eqref{sec5:weights}, with nonnegative fields, and for integral linear forms $P,Q$ in the angles,
\begin{equation}\label{sec5:ginibre}
\langle\cos P\rangle\ge 0,\qquad
\langle\cos P\cos Q\rangle
\ge\langle\cos P\rangle\langle\cos Q\rangle.
\end{equation}
For the cosine model, both inequalities follow directly from \Cref{lem:ginibre}.

For the Villain model, replace each edge by a chain of $l$ cosine edges of coupling $\beta l$. After integration over the interior angles, the normalized Fourier coefficients of the chain satisfy
\begin{equation}\label{eq:villain-subdiv}
\left(\frac{I_n(\beta l)}{I_0(\beta l)}\right)^l
\longrightarrow \ee^{-n^2/(2\beta)},
\qquad
I_n(t)=\int_{\T}\ee^{t\cos u}\ee^{-\ii n u}\,\dd u.
\end{equation}
Indeed, the substitution $u=v/\sqrt{t}$ in the integral gives $t(1-I_n(t)/I_0(t))\to n^2/2$ for fixed $n$, by dominated convergence. The convergence of the kernels is uniform. To see this, passing to sum and difference angles $(a-b,a+b)$ in two independent copies yields the Bessel log-concavity identity
\begin{equation}\label{eq:bessel-lc}
I_n(t)^2-I_{n-1}(t)I_{n+1}(t)
=\int_{\T}(1-\cos 2b)I_{2n}(2t\cos b)\,\dd b\ge 0.
\end{equation}
Consequently the left-hand side of \eqref{eq:villain-subdiv} is bounded by $\bigl[(I_1(\beta l)/I_0(\beta l))^l\bigr]^{|n|}$, which is summable uniformly for all sufficiently large $l$. Passage to the limit proves \eqref{sec5:ginibre} for the Villain model. The same approximation proves monotonicity of the correlations in the edge parameters and under enlargement of the free graph.

In particular, the infinite-volume limits of $m_h(x)$ and $T_h(x)$ exist along increasing free boxes and are independent of $x$. Denote them by $m_h$ and $T_h$, and set
\begin{equation}\label{sec5:betac}
m_+(\beta)=\lim_{h\downarrow 0}m_h,\qquad
\beta_c=\inf\{\beta>0:m_+(\beta)>0\}.
\end{equation}
The thermodynamic pressure $p(\beta,h)$ exists and is the same for free and periodic boxes. Indeed, deletion of an edge changes the logarithm of the partition function by at most $\|\log U_\beta\|_\infty$, so the usual subdivision into cubes gives the limit and independence of these boundary conditions. The same estimate gives continuity in $\beta>0$, locally uniformly in $h$.

At each fixed $h\ge 0$, monotonicity and comparison with translates of a fixed interior box show that the spatial averages of $m_h(x)$ and $T_h(x)$ converge to $m_h$ and $T_h$, respectively. Integrating the finite-volume field derivative and using bounded convergence yields
\begin{equation}\label{sec5:pressure-int}
p(\beta,h)-p(\beta,0)=\int_0^h m_t\,\dd t,
\qquad
m_+(\beta)=\partial_h^+p(\beta,0)
=\inf_{h>0}\frac{p(\beta,h)-p(\beta,0)}{h}.
\end{equation}

\begin{lemma}[Double-layer pairing representation]\label{lem:double-layer}
For either interaction in \eqref{sec5:weights}, there is a nonnegative probability measure $\Prob_{\Lambda,h,f}$ on paired multigraphs with two layers, whose vertices are denoted by $x,\bar x$, $x\in\Lambda$. If $2k_v$ is the degree at $v$, and $n_C(v)$ is the number of visits of a pairing loop $C$ to $v$, put
\begin{equation}\label{sec5:DQ}
D_{uv}=\sum_C n_C(u)n_C(v),\qquad
Q_{uv}=\frac{D_{uv}}{(k_u+1)(k_v+1)}
\quad(u\ne v).
\end{equation}
Then
\begin{equation}\label{sec5:EQ}
\begin{aligned}
\E_{h,f}Q_{xy}&=\tfrac12 G_h(x,y)G_f(x,y)
&& (x\ne y),\\
\E_{h,f}Q_{x\bar x}&=\tfrac12 T_h(x).
\end{aligned}
\end{equation}
Moreover,
\begin{gather}
P_{\mathrm{mir}}(\beta)
=\lim_{h\downarrow 0}\lim_{\Lambda\uparrow\Z^d}
\E_{\Lambda,h,f}Q_{0\bar0},
\qquad
\frac12 m_+(\beta)^4
\le P_{\mathrm{mir}}(\beta)
\le\frac12 m_+(\beta)^2,
\label{sec5:Pmir}\\
G_f^{(2)}(x,y)\le G_f(x,y)^2.
\label{eq:G2-le-G1sq}
\end{gather}
Local edge multiplicities have exponential moments bounded uniformly in the volume and in $0\le h\le 1$. The multiplicity $\ell_x$ of the edge between $x$ and $\bar x$ satisfies $\E_{h,f}\ell_x=h m_h(x)$.
\end{lemma}

\medskip\noindent\emph{Proof strategy.}
Passing to sum and difference angles $\theta=a-b$, $\theta'=a+b$ expands the two-replica bond weight into a cosine-power series $\sum_{r,s\ge 0}w_{r,s}\cos^r A\cos^s B$ with nonnegative coefficients $w_{r,s}\ge 0$---directly for the cosine interaction and via the Jacobi triple product~\eqref{eq:jacobi-prod} for the Villain heat kernel---whose integrated orientation counts yield the nonnegative paired two-layer multigraph weights~\eqref{sec5:weight-formula}.
Cutting a paired loop at two marked visits and reversing one connecting arc identifies $\E_H Q_{uv}$ with $\frac12 N_H(2\delta_u-2\delta_v)/N_H(0)$, yielding~\eqref{sec5:EQ} and, via orientation-count monotonicity $N_H(b)\le N_H(0)$, both $G_f^{(2)}\le G_f^2$ and $T_h(x)\le m_h(x)^2$.
Combining the Ginibre inequalities with the finite-volume Ward identity~\eqref{sec5:ward} supplies the complementary lower bound $P_{\mathrm{mir}}(\beta)\ge\frac12 m_+(\beta)^4$.

\begin{proof}
Take independent copies $\theta,\theta'$ with fields $h,0$, respectively, and set
\begin{equation}\label{sec5:ab}
\theta_x=a_x-b_x,\qquad \theta'_x=a_x+b_x.
\end{equation}
For an edge $e=xy$, write $A=a_x-a_y$ and $B=b_x-b_y$. We shall use the expansion
\begin{equation}\label{sec5:wrs}
U_\beta(A-B)U_\beta(A+B)
=\sum_{r,s\ge 0}w_{r,s}\cos^r A\cos^s B.
\end{equation}
For the cosine interaction,
\begin{equation}\label{sec5:wrs-cos}
w_{r,s}=\1_{\{r=s\}}\frac{(2\beta)^r}{r!}.
\end{equation}

For the Villain interaction put $q=\ee^{-1/(2\beta)}$. The Jacobi product gives
\begin{equation}\label{eq:jacobi-prod}
U_\beta(t)=c_\beta\prod_{j\ge 1}(1+c_j\cos t),
\qquad
c_j=\frac{2q^{2j-1}}{1+q^{4j-2}}\in(0,1).
\end{equation}
For completeness, writing $F(z)=\prod_{j\ge 1}(1+q^{2j-1}z)(1+q^{2j-1}z^{-1})$, the product converges locally uniformly on $\C\setminus\{0\}$. Under $z\mapsto q^2 z$ it is multiplied by $q^{-1}z^{-1}$. Its Laurent coefficients are therefore proportional to $q^{n^2}$; evaluating at $z=1$ gives $F(1)>0$ and hence $c_\beta>0$, which proves \eqref{eq:jacobi-prod}.

Writing $X=\cos A$ and $Y=\cos B$, we have
\begin{equation}\label{sec5:factor-expand}
(1+c\cos(A-B))(1+c\cos(A+B))
=1-c^2+2cXY+c^2X^2+c^2Y^2.
\end{equation}
All coefficients on the right are nonnegative. Since $\sum_j c_j<\infty$ and $\prod_j(1-c_j^2)>0$, the product converges absolutely on every bounded set of values of $X,Y$. Every monomial with exponents of the same parity occurs with strictly positive coefficient, by selecting finitely many nonconstant terms and the constant terms in all remaining factors. Thus, in the Villain case,
\begin{equation}\label{sec5:wrs-parity}
w_{r,s}>0\quad\Longleftrightarrow\quad r\equiv s\pmod 2.
\end{equation}

The field contributes the factor $\sum_{\ell\ge 0}h^\ell\cos^\ell(a_x-b_x)/\ell!$. For each edge $e$ place $r_e$ copies in the upper layer and $s_e$ copies in the lower layer. Place $\ell_x$ vertical edges between $x$ and $\bar x$. Label the copies of each edge consecutively. Denote the resulting multigraph by $H$, and its total edge multiplicity by $|E(H)|$.

Let $N_H(b)$ be the number of orientations of its labeled edges with divergence $b$, where divergence is outdegree minus indegree. Expanding each cosine into two characters and integrating over all angles gives $2^{-|E(H)|}N_H(0)$. Consequently only even multigraphs contribute.

At each vertex of degree $2k_v$, pair the incident half-edges. The resulting configuration $\pi$ decomposes the labeled edges into loops. A visit is a particular paired pair of half-edges, so that $\sum_C n_C(v)=k_v$. Write $L(\pi)$ for the number of loops. Orienting each loop in either direction, or first choosing an Eulerian orientation and then matching incoming to outgoing half-edges at every vertex, gives
\begin{equation}\label{sec5:pair-count}
\sum_\pi 2^{L(\pi)}=N_H(0)\prod_v k_v!.
\end{equation}
The desired measure is obtained by normalizing the weights
\begin{equation}\label{sec5:weight-formula}
\mathcal{W}(H,\pi)=
\left(\prod_{e\in E(\Lambda)}w_{r_e,s_e}\right)
\left(\prod_{x\in\Lambda}\frac{h^{\ell_x}}{\ell_x!}\right)
2^{-|E(H)|}\frac{2^{L(\pi)}}{\prod_v k_v!}.
\end{equation}

The exponential moment assertion follows directly from \eqref{sec5:wrs}. To tilt the multiplicities on finitely many edges by exponential factors, replace $X,Y$ in their generating functions by the corresponding positive multiples of $X,Y$. The resulting functions are uniformly bounded in absolute value on the original angular domain. The original edge weights have strictly positive minima. Comparison of the integrals therefore bounds the tilted partition function divided by the original one, uniformly in the volume. The field factors admit the same comparison. Differentiation with respect to a site-dependent field gives
\begin{equation}\label{sec5:ell-exp}
\E_{h,f}\ell_x=h\langle\cos\theta_x\rangle_h\le h.
\end{equation}

We now prove the two-point counting identity. Conditional on $H$, let $\E_H$ denote expectation over pairings with weights $2^{L(\pi)}$. In an oriented pairing mark two visits to distinct vertices $u,v$ on the same loop. Cut the loop at these visits and reverse its arc from $v$ to $u$. The resulting orientation has divergence $2\delta_u-2\delta_v$.

Conversely, at the source choose the two outgoing half-edges to be left unpaired and match all remaining incoming and outgoing half-edges. The number of choices is $\binom{k_u+1}{2}(k_u-1)!=(k_u+1)!/2$. The analogous count holds at the sink. There are two choices of which of the resulting open directed arcs to reverse in restoring the marked loop. Division by \eqref{sec5:pair-count} gives
\begin{equation}\label{sec5:cond-Q}
\E_H Q_{uv}
=\frac12\,\frac{N_H(2\delta_u-2\delta_v)}{N_H(0)}.
\end{equation}
When either marked vertex has degree zero, both sides vanish.

Let $t_x=a_x$ and $t_{\bar x}=b_x$. For any integral charge $b$ with even entries, character integration in \eqref{sec5:wrs} gives
\begin{equation}\label{sec5:charge-char}
\E_{h,f}\frac{N_H(b)}{N_H(0)}
=\left\langle \exp\left(\ii\sum_v b_v t_v\right)\right\rangle_{h,f}.
\end{equation}
Indeed, the charge is even at every vertex, so every graph contributing to the numerator is even. The sign of the charge can be reversed by reversing all orientations. Now $2(a_x-a_y)=(\theta_x-\theta_y)+(\theta'_x-\theta'_y)$ and $2(a_x-b_x)=2\theta_x$. Independence and invariance under simultaneous sign reversal of the angles prove \eqref{sec5:EQ}.

We next establish \eqref{eq:G2-le-G1sq} and the upper bound in \eqref{sec5:Pmir}. For any finite even multigraph,
\begin{equation}\label{sec5:NH-mono}
N_H(b)\le N_H(0).
\end{equation}
To prove this, take orientations of divergences $b,-b$, and let $U$ be the set of edges on which they disagree. The common orientation on $H\setminus U$ is balanced, and the first orientation on $U$ has divergence $b$. Hence
\begin{equation}\label{sec5:NH-sq}
N_H(b)^2
=\sum_{U\subseteq E(H)}N_{H\setminus U}(0)N_U(b).
\end{equation}
The same identity holds for zero divergence. A nonzero summand requires $H\setminus U$, and therefore $U$, to be even. Removing the term $U=E(H)$ and applying induction on the number of edges gives $N_H(b)^2-N_H(b)\le N_H(0)^2-N_H(0)$. Since $N_H(0)\ge 1$, this proves \eqref{sec5:NH-mono}.

For two free copies there are no vertical edges. Conditional on the two sets of horizontal multiplicities, the orientation counts factor over the layers. Write $R_a,R_b$ for the ratios in \eqref{sec5:NH-mono} with a source of strength two at $x$ and a sink of strength two at $y$ in the respective layers. Then
\begin{equation}\label{sec5:RaRb}
G_f(x,y)^2=\E_{f,f}R_a,\qquad
G_f^{(2)}(x,y)=\E_{f,f}(R_a R_b).
\end{equation}
The first identity uses $2(a_x-a_y)$, and the second uses $2(a_x+b_x-a_y-b_y)$. Since both ratios lie in $[0,1]$, \eqref{eq:G2-le-G1sq} follows.

For two copies in the same field $h$, adjoin a common ghost vertex to the original graph and give each edge from $x$ to the ghost the cosine interaction of strength $h$. Integrating over the ghost angle is equivalent to fixing it at zero for observables expressed relative to that angle. Applying \eqref{sec5:RaRb} to $x$ and the ghost, using \eqref{sec5:wrs-cos} on the ghost edges, gives
\begin{equation}\label{sec5:Th-ub}
0\le T_h(x)\le m_h(x)^2.
\end{equation}

For the lower bound in \eqref{sec5:Pmir}, write $A_{xy}=\langle\cos\theta_x\cos\theta_y\rangle_h$ and $B_{xy}=\langle\sin\theta_x\sin\theta_y\rangle_h$. By \eqref{sec5:ginibre},
\begin{equation}\label{sec5:Th-lb-step}
\begin{aligned}
\frac{T_h(x)+T_h(y)}{2}
&\ge
\langle\cos(\theta_x+\theta_y)\rangle_h
\langle\cos(\theta_x-\theta_y)\rangle_h\\
&=A_{xy}^2-B_{xy}^2\\
&\ge m_h(x)^2 m_h(y)^2-B_{xy}^2.
\end{aligned}
\end{equation}
A global rotation of all spins, differentiated in the integral of $\sin\theta_x$, gives the finite-volume Ward identity
\begin{equation}\label{sec5:ward}
h\sum_{y\in\Lambda}B_{xy}=m_h(x).
\end{equation}
We have $0\le B_{xy}\le 1$. Indeed, conditional on the cosine coordinates, the signs of the sine coordinates form a zero-field ferromagnetic Ising system. The required monotonicity of $U_\beta$ as a function of the cosine follows from \eqref{sec5:weights} and \eqref{eq:jacobi-prod}. Nonnegativity of the conditional sign correlations follows by expansion of the Ising edge factors.

Averaging \eqref{sec5:Th-lb-step} and using $B_{xy}^2\le B_{xy}$ gives, for $h>0$,
\begin{equation}\label{sec5:Th-avg}
\frac{1}{|\Lambda|}\sum_x T_h(x)
\ge
\left(\frac{1}{|\Lambda|}\sum_x m_h(x)\right)^4
-\frac{1}{h|\Lambda|}.
\end{equation}
First let $\Lambda\uparrow\Z^d$ at fixed $h>0$, and then let $h\downarrow 0$. Equations \eqref{sec5:EQ}, \eqref{sec5:Th-ub}, and \eqref{sec5:Th-avg} prove \eqref{sec5:Pmir}.
\end{proof}

The quantity $Q_{x\bar x}$ has a direct probabilistic interpretation. At each of $x,\bar x$ adjoin one empty position to the set of visits, and choose a position independently and uniformly at each vertex. Conditional on the pairing, $Q_{x\bar x}$ is the probability that both positions are occupied and belong to the same loop. In particular,
\begin{equation}\label{sec5:Q-bound}
0\le Q_{x\bar x}\le 1.
\end{equation}

\subsection{Infrared estimates and the critical free state}\label{sec5:ir}

Let $\T_N^d=(\Z/N\Z)^d$, with $N\ge 4$ even (or $N\ge 2$ even when periodic bonds are counted with multiplicity $(x,j)$), and use the Fourier convention
\begin{equation}\label{sec5:fourier}
\widehat G_N(k)=\sum_{x\in\T_N^d}\ee^{\ii k\cdot x}G_N(0,x),
\qquad
\omega(k)=2\sum_{j=1}^d(1-\cos k_j).
\end{equation}
Thus $\omega$ is the symbol of the positive lattice Laplacian $-\Delta$.

\begin{lemma}[Infrared estimates]\label{lem:villain-ir}
At zero field and $\beta>0$, on the periodic cube $\T_N^d$ with $N\ge 4$ even (or $N\ge 2$ even with periodic bond multiplicity $(x,j)$),
\begin{equation}\label{sec5:ir-bound}
0\le\widehat G_N(k)\le\frac{C_\beta}{\omega(k)}
\quad(k\ne 0),
\qquad
C_\beta=
\begin{cases}
2/\beta,&\text{cosine model},\\
\ee^{1/\beta}-1,&\text{Villain model}.
\end{cases}
\end{equation}
For $d\ge 3$, both models have $0<\beta_c<\infty$. At $\beta_c$, the infinite-volume free two-point function tends to zero at infinity. Uniformly over integers $R\ge 1$, finite free lattice subgraphs $\Lambda$, and translates of $B_R$,
\begin{equation}\label{sec5:ir-sums}
\begin{aligned}
\sum_{x,y\in B_R\cap\Lambda}G_f(x,y)&\le C R^{d+2},\\
\sum_{x,y\in B_R\cap\Lambda}G_f(x,y)^2
&\le C\mathcal{I}_d(R),
\end{aligned}
\qquad
\mathcal{I}_d(R)=
\begin{cases}
R^4,&d=3,\\
R^4\log(2+R),&d=4,\\
R^d,&d\ge 5.
\end{cases}
\end{equation}
\end{lemma}

\medskip\noindent\emph{Proof strategy.}
Following the reflection-positivity chessboard framework \cite{FSS76}, we construct an explicit real Hilbert-space Gram perturbation $K_\sigma^{(J)}(t,u)=F(t)^{\mathsf{T}}\ee^{\sigma A}\overline{F(u)}$ for the truncated Villain heat kernel using a tridiagonal antisymmetric generator $A$, differentiate the resulting Gaussian domination $Z_N(s)\le Z_N(0)$ twice at $\sigma=0$, and compute the rotation average to obtain the constant $C_\beta=\ee^{1/\beta}-1$.
To pass to the critical free state without assuming zero-mode vanishing at $\beta_c$, we first show $0<\beta_c<\infty$ via path-peeling at small $\beta$ and Fourier inversion at large $\beta$, eliminate the periodic zero mode strictly below $\beta_c$ where $m_+(\beta)=0$, and dominate the finite-volume critical free two-point function by a subsequential limit $K\le Cg$ in quadratic-form order as $\beta_j\uparrow\beta_c$.
Comparing restricted matrices $K_R$ and $g_R$ by the min--max principle and summing the lattice Green decay $g(z)\le C_d(1+|z|)^{2-d}$ yields the uniform $L^1$ and $L^2$ bounds \eqref{sec5:ir-sums}.

\begin{proof}
We first describe the reflection argument. Suppose that the perturbed kernel on an edge $xy$ has a representation
\begin{equation}\label{sec5:gram}
K_{s_x-s_y}(t,u)
=\langle\Phi_{s_x}(t),\Phi_{s_y}(u)\rangle_{\mathcal{H}},
\end{equation}
in a real Hilbert space, with the unperturbed kernel recovered when the two parameters agree. Denote the corresponding zero-field partition function by $Z_N(s)$.

Reflect the torus in a plane bisecting bonds, together with its opposite plane. The product of kernels crossing the two planes is the inner product of tensor products of the boundary feature vectors. Integrating the internal edges of the two halves and applying Cauchy--Schwarz gives
\begin{equation}\label{sec5:rp-cs}
|Z_N(s)|^2\le Z_N(s^+)Z_N(s^-),
\end{equation}
where $s^+$ and $s^-$ are the extensions by reflection of the respective halves.

Restrict the vertex parameters to the finite set of values of $s$. Among configurations maximizing the absolute partition function choose one minimizing the number of edges with unequal endpoint parameters. If such an edge exists, reflect through a plane bisecting it. Both reflected configurations are maximizers by \eqref{sec5:rp-cs}. The sum of their numbers of unequal edges is strictly smaller than twice the original number, since all crossing edges now have equal endpoint parameters. This contradicts minimality. A maximizer is therefore constant, and
\begin{equation}\label{sec5:gdom}
Z_N(s)\le Z_N(0).
\end{equation}

For the cosine model take
\begin{equation}\label{sec5:K-cos}
K_\sigma(t,u)
=\exp\left\{
\beta\cos(t-u)+\sigma(\cos t-\cos u)
-\frac{\sigma^2}{2\beta}
\right\}.
\end{equation}
For $\sigma=s_x-s_y$ this is $\ee^\beta$ times the Gaussian kernel with exponent $-\frac{\beta}{2}|S(t)-s_x e_1/\beta-S(u)+s_y e_1/\beta|^2$. The Gaussian kernel has a real Gram representation, as follows by expanding the exponential of the scalar product. Differentiating \eqref{sec5:gdom} twice along $s\mapsto\varepsilon s$ at zero gives
\begin{equation}\label{sec5:ir-cos-quad}
\left\langle
\left(\sum_{xy}\nabla_{xy}s\,\nabla_{xy}\cos\theta\right)^2
\right\rangle
\le\frac{1}{\beta}\sum_{xy}(\nabla_{xy}s)^2,
\end{equation}
where the sum runs over the periodic bonds (each unoriented edge once for $N\ge 4$, or indexed by $(x,j)$ with multiplicity at $N=2$) and $\nabla_{xy}s=s_x-s_y$.

We give the perturbation for the Villain kernel explicitly. Put $w_n=\ee^{-n^2/(2\beta)}$, and first restrict the Fourier indices to $-J,\ldots,J$. Define
\begin{equation}\label{sec5:FA}
F(t)_n=\sqrt{w_n}\,\ee^{\ii n t},\qquad
A_{mn}=
\frac{w_n-w_m}{2\sqrt{w_m w_n}}\,
\1_{\{|m-n|=1\}}.
\end{equation}
The matrix $A$ is real and antisymmetric, and $A_{-m,-n}=A_{mn}$. It preserves the real Hilbert space of vectors satisfying $z_{-n}=\overline{z_n}$, endowed with the scalar product $z^{\mathsf{T}}\overline{w}$. Set
\begin{equation}\label{sec5:K-vil}
K_\sigma^{(J)}(t,u)
=F(t)^{\mathsf{T}}\ee^{\sigma A}\overline{F(u)},
\qquad
\Phi_s(t)=\ee^{-sA}F(t).
\end{equation}
Antisymmetry gives precisely \eqref{sec5:gram}, with parameter $s_x-s_y$. In particular the first derivative has, after passage to the limit, the form
\begin{equation}\label{sec5:K-vil-deriv}
K_0(t,u)=U_\beta(t-u),\qquad
K'_0(t,u)=(\cos t-\cos u)U_\beta(t-u).
\end{equation}
Indeed, the coefficient of $\ee^{\ii m t-\ii n u}$ in the derivative is $(w_n-w_m)/2$ when $|m-n|=1$, and zero otherwise.

The kernel and its first two derivatives at zero converge uniformly as $J\to\infty$. For the second derivative this follows from the bandwidth of $A$ (so $(A^2)_{mn}=0$ unless $|m-n|\le 2$) and the bound $D_\beta\exp(-n^2/(2\beta)+(2/\beta)|n|)$ on the absolute values of the Fourier coefficients $\sqrt{w_m w_n}(A^2)_{mn}$ in each row, for a constant $D_\beta<\infty$ depending only on $\beta$. The limiting unperturbed kernel has a strictly positive minimum by \eqref{eq:jacobi-prod}. Applying \eqref{sec5:gdom} at finite $J$, differentiating twice at zero and then letting $J\to\infty$, we obtain
\begin{equation}\label{sec5:ir-vil-raw}
\begin{aligned}
&\left\langle
\left(\sum_{xy}\nabla_{xy}s\,\nabla_{xy}\cos\theta\right)^2
\right\rangle\\
&\quad\le
\sum_{xy}(\nabla_{xy}s)^2
\left\langle
(\cos\theta_x-\cos\theta_y)^2
-\frac{K''_0(\theta_x,\theta_y)}
{U_\beta(\theta_x-\theta_y)}
\right\rangle.
\end{aligned}
\end{equation}

The expectation on the right can be computed by averaging over simultaneous rotations of the two arguments. Write $\varphi=t-u$. The rotation average of $(\cos t-\cos u)^2$ is $1-\cos\varphi$, and the diagonal entries of $A^2$ are
\begin{equation}\label{sec5:A2-diag}
(A^2)_{nn}
=-\sum_{m=n\pm 1}\frac{(w_m-w_n)^2}{4w_m w_n}.
\end{equation}
It follows that the $n$-th Fourier coefficient of the rotation average of $U_\beta(\varphi)(\cos t-\cos u)^2-K''_0(t,u)$ is
\begin{equation}\label{sec5:rot-avg-coeff}
\frac14\left(
\frac{w_n^2}{w_{n-1}}+\frac{w_n^2}{w_{n+1}}
-w_{n-1}-w_{n+1}\right).
\end{equation}
Since $w_n^2/w_{n\pm 1}=\ee^{1/\beta}w_{n\mp 1}$, this average equals $\frac12(\ee^{1/\beta}-1)\cos\varphi\,U_\beta(\varphi)$. By rotational invariance, \eqref{sec5:ir-vil-raw} becomes
\begin{equation}\label{sec5:ir-vil-quad}
\left\langle
\left(\sum_{xy}\nabla_{xy}s\,\nabla_{xy}\cos\theta\right)^2
\right\rangle
\le
\frac{\ee^{1/\beta}-1}{2}
\sum_{xy}(\nabla_{xy}s)^2 G_N(x,y).
\end{equation}

At zero field, $\langle\cos\theta_x\cos\theta_y\rangle=G_N(x,y)/2$. Discrete summation by parts and the use of the real and imaginary parts of a Fourier mode in \eqref{sec5:ir-cos-quad} and \eqref{sec5:ir-vil-quad} prove \eqref{sec5:ir-bound}. More precisely, for the Villain model on the isotropic torus $\T_N^d$ ($N\ge 4$ even, or $N\ge 2$ even with bond multiplicity $(x,j)$) and $\beta>0$,
\begin{equation}\label{sec5:ir-vil-refined}
\widehat G_N(k)
\le
\frac{(\ee^{1/\beta}-1)G_N(0,e_1)}{\omega(k)}
\le\frac{\ee^{1/\beta}-1}{\omega(k)}.
\end{equation}
The constant in this estimate depends on the form of the interaction.

We next consider the critical parameter. For sufficiently small $\beta$, the magnetization vanishes in the limit $h\downarrow 0$. Here is a direct verification. In the Fourier expansion on the graph with a ghost vertex, an integer flow of divergence $\delta_x-\delta_g$ contains a simple directed path from $x$ to $g$ on edges carrying positive flow in the direction of the path. Subtracting one unit along a deterministically chosen such path produces a balanced flow. For a specified path this operation is injective. The ratio of edge weights before and after subtraction is at most
\begin{equation}\label{sec5:abeta}
a_\beta=
\begin{cases}
I_1(\beta)/I_0(\beta),&\text{cosine model},\\
\ee^{-1/(2\beta)},&\text{Villain model},
\end{cases}
\end{equation}
by \eqref{eq:bessel-lc} and the Gaussian formula, respectively. The final ghost edge contributes at most $I_1(h)/I_0(h)$. Summing over the possible paths gives $m_h(x)\le[I_1(h)/I_0(h)]/(1-2da_\beta)$ when $2da_\beta<1$. Thus $\beta_c>0$.

Suppose now that $m_+(\beta)=0$. The pressure is even in the field and differentiable at zero by \eqref{sec5:pressure-int}. For the periodic zero-field system, set $\mathcal{M}_N=N^{-d}\sum_x S(\theta_x)$. For any $t>0$ the exponential Markov inequality gives
\begin{equation}\label{sec5:exp-markov}
\limsup_{N\to\infty}\frac{1}{N^d}
\log\Prob_N(\mathcal{M}_N\cdot e_1\ge\varepsilon)
\le p(\beta,t)-p(\beta,0)-t\varepsilon.
\end{equation}
The right-hand side is negative for some $t>0$. By symmetry the same conclusion applies to both signs of both components. Boundedness therefore gives
\begin{equation}\label{sec5:zero-mode}
\frac{\widehat G_N(0)}{N^d}
=\langle|\mathcal{M}_N|^2\rangle_N\longrightarrow 0.
\end{equation}
For $d\ge 3$, $\omega^{-1}$ is integrable. The corresponding Riemann sums, with the zero mode omitted, converge to its integral. This follows by separating a neighborhood of zero and using $\omega(k)\ge c|k|^2$ there. Applying \eqref{sec5:ir-bound} and \eqref{sec5:zero-mode} to Fourier inversion at the origin yields
\begin{equation}\label{sec5:green-inv}
1\le C_\beta g(0),\qquad
g(z)=\int_{[-\pi,\pi]^d}\frac{\ee^{\ii k\cdot z}}{\omega(k)}
\,\frac{\dd k}{(2\pi)^d}.
\end{equation}
Both constants in \eqref{sec5:ir-bound} tend to zero as $\beta\to\infty$. Hence $\beta_c<\infty$.

We turn to the critical free state. Fix first $\beta<\beta_c$. For every subsequential periodic limit $K_\beta(x,y)$ of the two-point function, \eqref{sec5:ir-bound} and \eqref{sec5:zero-mode} imply the quadratic-form inequality
\begin{equation}\label{sec5:Kbeta-qf}
0\le K_\beta\le C_\beta g
\quad\text{on finitely supported functions on }\Z^d.
\end{equation}
Indeed, the zero mode contributes $\widehat G_N(0)N^{-d}|\sum_x f(x)|^2$ to the form for a fixed finitely supported $f$, and the remaining modes are dominated by the Riemann sums for $C_\beta|\widehat f|^2/\omega$.

Choose $\beta_j\uparrow\beta_c$ and periodic limits $K_{\beta_j}$. By compactness, after a subsequence they converge entrywise to a translation-invariant kernel $K$. Since $C_\beta$ is bounded on a compact neighborhood of $\beta_c$, we have
\begin{equation}\label{sec5:K-dom}
0\le K\le Cg
\quad\text{in quadratic-form order},\qquad
0\le G_{\Lambda,f,\beta_c}(x,y)\le K(x,y).
\end{equation}
For the second assertion, compare the fixed finite free graph with a larger periodic graph using \eqref{sec5:ginibre}, take the periodic limit at $\beta_j$, and finally use continuity of the finite-volume correlation at $\beta_c$.

The translation-invariant positive kernel $K$ has spectral measure dominated by the density $C\omega(k)^{-1}$ with respect to $\dd k/(2\pi)^d$. To see this directly, apply \eqref{sec5:K-dom} to trigonometric polynomials and approximate the square root of a nonnegative continuous function uniformly by such polynomials. The measure is absolutely continuous with an integrable density. Its Fourier coefficients tend to zero. By \eqref{sec5:K-dom} the infinite-volume critical free correlation also tends to zero.

We include the estimates for the restricted Green matrix. The lattice Green function satisfies
\begin{equation}\label{sec5:green-decay}
0\le g(z)\le C_d(1+|z|)^{2-d}.
\end{equation}
Nonnegativity follows from the representation $\omega^{-1}=\int_0^\infty \ee^{-t\omega}\,\dd t$ and positivity of the continuous-time random-walk kernel. For the upper bound, decompose the Fourier integral near zero into smooth dyadic annuli of radii $2^{-j}$. On an annulus of radius $\rho$, derivatives of order $l$ of the localized multiplier are bounded by $C_l\rho^{-2-l}$. Integration by parts bounds its Fourier coefficient by $C_l\rho^{d-2}(1+\rho|z|)^{-l}$. Summing over the annuli with $l>d$, and treating the smooth part away from zero in the same way, gives \eqref{sec5:green-decay}.

Let $K_R$ and $g_R$ denote restrictions of $K$ and $g$ to $B_R$. Equation \eqref{sec5:K-dom} implies
\begin{equation}\label{sec5:KR-gR}
\begin{aligned}
\1^{\mathsf{T}}K_R\1
&\le C\1^{\mathsf{T}}g_R\1,\\
\Tr(K_R^2)
&\le C^2\Tr(g_R^2).
\end{aligned}
\end{equation}
The second inequality follows by the min--max principle applied to the individual eigenvalues of the two positive matrices. By \eqref{sec5:green-decay}, for every integer $R\ge 1$,
\begin{equation}\label{sec5:gR-sums}
\begin{aligned}
\sum_{x,y\in B_R}g(x-y)
&\le C R^d\sum_{n\le 2R}(1+n)
\le C R^{d+2},\\
\sum_{x,y\in B_R}g(x-y)^2
&\le C R^d\sum_{n\le 2R}(1+n)^{3-d}
\le C\mathcal{I}_d(R).
\end{aligned}
\end{equation}
Entrywise domination in \eqref{sec5:K-dom} proves \eqref{sec5:ir-sums}. All arguments removing the periodic zero mode were made at parameters where $m_+=0$, before passage to the critical free state.
\end{proof}

\subsection{A planar counting lemma on the parameter circles}\label{sec5:planar}

A finite pairing loop has a parameter circle whose successive positions are the visits of the loop. A physical vertex visited more than once determines a different position for each visit. We draw a chord between two specified positions on the same circle. Two chords cross if their four endpoints alternate in the cyclic order.

The following deterministic assertion is the geometric ingredient of the proof (illustrated in \Cref{fig:mirror-chords}(b)).

\begin{lemma}[Planar bipartite counting]\label{lem:planar-bipartite}
Consider finitely many disjoint parameter circles, each divided into consecutive segments. On these circles select $W$ pairs of chords
\begin{equation}\label{sec5:pairs}
P_i=\{(a_i,b_i),(a_i',c_i)\},
\qquad 1\le i\le W.
\end{equation}
The four endpoints of a pair lie on one circle, and all selected endpoints are distinct. Suppose that $a_i,a_i'$ belong to a common segment $A_i$, while $b_i,c_i$ belong to segments $B_i,C_i$, respectively, with $A_i,B_i,C_i$ pairwise distinct. Suppose further that the arc in $A_i$ joining $a_i$ to $a_i'$ contains no selected endpoint in its interior.

Let $V$ be the number of distinct segments used by the selected pairs. Let $X$ count unordered pairs of crossing chords belonging to different selected pairs. Then
\begin{equation}\label{sec5:W2}
W^2\le 2VW+4VX.
\end{equation}
In particular,
\begin{equation}\label{sec5:W-root}
W\le 2V+2\sqrt{VX}.
\end{equation}
\end{lemma}

\begin{proof}
Suppose first that $X=0$. Draw the chords in disjoint disks bounded by the parameter circles. If the two chords of one selected pair cross each other, exchange their attachments at $a_i,a_i'$. This removes their mutual crossing. For any chord belonging to another pair, the positions $a_i,a_i'$ lie in the same component of the circle with the two endpoints of that chord removed. The exchange therefore preserves the crossing relation with every other chord.

After these exchanges the chords have disjoint interiors. Contract the empty arc joining $a_i$ and $a_i'$ to a new vertex $p_i$. These contractions can be carried out simultaneously, since their interiors are disjoint and all endpoints are distinct. Join $p_i$ to the representative of $A_i$ on the exterior side of the circle. Likewise join the remaining endpoints to the representatives of their respective segments. The exterior connections for a given segment may be drawn as a star in a thin exterior neighborhood of the segment. Distinct segments admit disjoint such neighborhoods, with an arbitrarily small separation at the cuts.

The resulting graph is planar and bipartite. One vertex class consists of the $V$ segment representatives and the other of the $W$ vertices $p_i$. The neighbors of $p_i$ are exactly $A_i,B_i,C_i$.

The graph is simple. Its two vertex classes are disjoint, and the three neighbors of each $p_i$ are distinct. Repetition of a triple of segments by different pairs produces different vertices $p_i$. It produces no parallel edges. Self-loops and parallel edges in the original multigraph, including repeated traversals of a physical location, have no bearing on these assertions, since the construction uses the distinct positions of the parameter circles. Different circles are treated in disjoint disks.

The elementary edge bound for a simple planar bipartite graph gives
\begin{equation}\label{sec5:euler}
3W\le 2(V+W).
\end{equation}
Indeed, on a connected component containing a cycle the face-degree bound and Euler's formula yield $e\le 2v-4$, while a tree satisfies $e=v-1$. Summing the weaker bound $e\le 2v$ suffices. We conclude that $W\le 2V$ when $X=0$.

In general, form a graph with one vertex for each selected pair and an edge between two vertices whenever a chord of one pair crosses a chord of the other. This graph has at most $X$ edges. Every independent set satisfies the preceding noncrossing hypotheses, since deletion of pairs preserves the empty-arc condition. Its size is therefore at most $2V$.

For a graph with degrees $d_i$, order its vertices uniformly at random and retain those preceding all their neighbors. The retained vertices form an independent set, of expected cardinality $\sum_i(1+d_i)^{-1}$. By Cauchy--Schwarz, for $W>0$,
\begin{equation}\label{sec5:caro-wei}
2V\ge\sum_{i=1}^W\frac{1}{1+d_i}
\ge\frac{W^2}{W+\sum_i d_i}
\ge\frac{W^2}{W+2X}.
\end{equation}
This proves \eqref{sec5:W2}. Solving the quadratic inequality gives \eqref{sec5:W-root}. The assertion for $W=0$ is immediate.
\end{proof}

The planarity in \Cref{lem:planar-bipartite} concerns the cyclic orders of visits. No restriction is imposed on intersections of the physical trajectories in the lattice.

\subsection{Switching and the production of mirror-chord pairs}\label{sec5:switching}

For distinct lattice sites $x,y$, let $D^{\mathrm{alt}}_{x,\bar x;y,\bar y}$ count quadruples of visits, one at each of $x,\bar x,y,\bar y$, on a single loop, for which the two visits at $x,\bar x$ alternate with those at $y,\bar y$. Each choice of four visits is counted once. Thus this quantity counts the crossings of the mirror chords joining the chosen visits.

We shall use the original finite loops throughout the switching argument.

\begin{lemma}[Switching and local joining]\label{lem:switching}
The double-layer measure satisfies
\begin{equation}\label{sec5:switch-bounds}
\begin{aligned}
\E_{h,f}Q_{xy}
&=\tfrac12 G_h(x,y)G_f(x,y),\\
\E_{h,f}
\frac{D^{\mathrm{alt}}_{x,\bar x;y,\bar y}}
{(k_x+1)(k_{\bar x}+1)(k_y+1)(k_{\bar y}+1)}
&\le\tfrac18 G_f^{(2)}(x,y)
\le\tfrac18 G_f(x,y)^2.
\end{aligned}
\end{equation}

Fix $\beta=\beta_c$, and suppose that $P_{\mathrm{mir}}(\beta_c)>0$. In the successive limits of increasing free boxes and decreasing positive fields, with a uniformly chosen root translated to the origin, there are subsequences, a fixed nonzero displacement $r$, a simple lattice path $\gamma$ from $0$ to $r$ of length $D$, and constants $K'<\infty$, $\eta>0$, with the following property.

With limiting lower probability at least $\eta$, some finite loop has four visits at $0,r,\bar0,\bar r$ such that the two upper visits are joined along the loop by the upper copy of $\gamma$, and the two lower visits belong to different maximal consecutive lower-layer segments of the loop. At all four endpoints $k_v\le K'$. The local joining operation producing this event preserves the total number of loops and has at most one preimage.
\end{lemma}

\medskip\noindent\emph{Proof strategy.}
For the crossing bound~\eqref{sec5:switch-bounds}, cutting an alternating quadruple $(x,\bar x,y,\bar y)$ on a single loop and reversing two arcs maps into orientations of divergence $b=2(\delta_x+\delta_{\bar x}-\delta_y-\delta_{\bar y})$, with connectedness fraction $\rho_H(b)\le 1$ and counting factor $\frac18$; this couples exclusively to the zero-field replica and is bounded by $\frac18 G_f^{(2)}(x,y)\le \frac18 G_f(x,y)^2$.
In the $d\ge 3$ critical limit with $P_{\mathrm{mir}}(\beta_c)>0$, comparing the quadratic volume lower bound $\underline{\E}[(\sum_{x\in B_s} q_x)^2]\ge p^2|B_s|^2$ against the infrared bound $O(s^{d+2})$ on same-loop pairs produces a fixed displacement $r\ne 0$ at which two distinct loops carry mirror visits at $0,\bar 0$ and $r,\bar r$ with positive probability.
Performing the injective, loop-count-preserving local joining surgery along a path $\gamma$ from $0$ to $r$ (\Cref{fig:mirror-chords}(a)) merges these two loops with uniformly positive weight ratio, yielding the desired mirror-chord pair.

\begin{proof}
The first identity in \eqref{sec5:switch-bounds} is \eqref{sec5:EQ}. We prove the four-point assertion, including its counting constant.

Fix an even multigraph $H$ and put
\begin{equation}\label{sec5:b-alt}
b=2\delta_x+2\delta_{\bar x}-2\delta_y-2\delta_{\bar y}.
\end{equation}
In an oriented pairing with an alternating marked quadruple, cut the four marked visits and reverse the two arcs directed from the negative to the positive marks. This produces divergence $b$.

Conversely, in an orientation of divergence $b$, leave two outgoing half-edges unmatched at each source and two incoming half-edges unmatched at each sink, pairing all remaining half-edges consistently with their orientations. The number of local choices at a marked vertex $v$ is $(k_v+1)!/2$, as in \eqref{sec5:cond-Q}. At an unmarked vertex it is $k_v!$.

The four remaining directed open arcs, on contraction to edges, form a bipartite multigraph on the two sources and the two sinks, of degree two at each vertex. A single alternating marked loop can be restored precisely when this graph is connected. In that case it is a four-cycle and there are two possible alternating sets of arcs to reverse. If it consists of two double edges, no such loop can be restored.

Write $\rho_H(b)$ for the fraction of the partially paired orientations just counted for which the four-vertex graph is connected, with value zero when there are no such orientations. The exact conditional identity is
\begin{equation}\label{sec5:cond-alt}
\E_H
\frac{D^{\mathrm{alt}}_{x,\bar x;y,\bar y}}
{\prod_{v\in\{x,\bar x,y,\bar y\}}(k_v+1)}
=
\frac18\,\rho_H(b)\frac{N_H(b)}{N_H(0)}.
\end{equation}
The coefficient is $2\cdot 2^{-4}$. By \eqref{sec5:ab}, $\sum_v b_v t_v=2(\theta'_x-\theta'_y)$. Dropping $\rho_H(b)\le 1$, averaging by \eqref{sec5:charge-char}, and applying \eqref{sec5:RaRb} and \eqref{eq:G2-le-G1sq} prove \eqref{sec5:switch-bounds}. In particular, the field in the first copy does not enter the upper bound for crossings.

We next make the limiting conventions precise. Let $\Lambda_n=B_n$, choose $h_i\downarrow 0$, $0<h_i\le 1$, and sample a root uniformly in $\Lambda_n$, independently of the pairing. Translate the root to zero and extend the configuration by empty edges outside the translated box. Denote the resulting law by $\Prob_{i,n}$.

For each $i$, take a subsequence in $n$ along which the local laws converge. Next take a subsequence in $i$ along which these limiting local laws converge to a law $\mu$. The exponential moment estimate in \Cref{lem:double-layer} gives the required tightness, including the local pairing data. We may also arrange convergence, successively in $n$ and $i$, of the probabilities of the events of distinct mirror-marked loops at each fixed pair of lattice sites. There are only countably many such events. This last extraction concerns numerical probabilities of finite-graph events.

For a family $Y_{i,n}$ write
\begin{equation}\label{sec5:lim-not}
\underline{\E}Y
=\liminf_{i\to\infty}\liminf_{n\to\infty}\E_{i,n}Y_{i,n},
\qquad
\overline{\E}Y
=\limsup_{i\to\infty}\limsup_{n\to\infty}\E_{i,n}Y_{i,n},
\end{equation}
along these subsequences, and use the analogous probability notation. For a fixed translation $z$, the total variation difference between the rooted law and its translate is at most $|(\Lambda_n+z)\mathbin{\triangle}\Lambda_n|/|\Lambda_n|$. This tends to zero, even for events concerning entire finite loops. In particular, $\mu$ is translation invariant.

For each finite loop $C$ put
\begin{equation}\label{sec5:qxC}
q_x(C)=\frac{n_C(x)n_C(\bar x)}{(k_x+1)(k_{\bar x}+1)},
\qquad q_x=\sum_C q_x(C)=Q_{x\bar x}.
\end{equation}
The assumption and the convergence of spatial averages established in \Cref{lem:double-layer} give $\underline{\E}q_0\ge p$ for some $p>0$. Equivalently, if one begins with $m_+(\beta_c)>0$, \eqref{sec5:Th-avg} gives the same assertion, since $h_i|\Lambda_n|\to\infty$ in the inner limit at each fixed $i$.

For $x\ne y$,
\begin{equation}\label{sec5:same-loop}
\sum_C q_x(C)q_y(C)
\le
\sum_C\frac{n_C(x)n_C(y)}{(k_x+1)(k_y+1)}
=Q_{xy}.
\end{equation}
The inequality uses $n_C(\bar x)\le k_{\bar x}$ and the corresponding bound at $\bar y$.

For fixed $s$, Jensen's inequality and asymptotic translation invariance give
\begin{equation}\label{sec5:jensen}
\underline{\E}
\left(\sum_{x\in B_s}q_x\right)^2
\ge p^2|B_s|^2.
\end{equation}
By \eqref{sec5:switch-bounds}, $G_h\le 1$, and \eqref{sec5:ir-sums}, the contribution of equal loops at distinct sites is at most $C s^{d+2}$. The entire contribution with $x=y$ is at most $|B_s|$, by \eqref{sec5:Q-bound}. Consequently,
\begin{equation}\label{sec5:distinct-sum}
\underline{\E}
\sum_{\substack{x,y\in B_s\\x\ne y}}
\sum_{C\ne C'}q_x(C)q_y(C')
\ge p^2|B_s|^2-C s^{d+2}-|B_s|.
\end{equation}
Since $d>2$, the right-hand side is strictly positive for some fixed $s$.

Each summand for a specified $x,y$, after summing over loops, is bounded by one and vanishes unless there are distinct loops carrying the two respective mirror marks. There are finitely many choices of $x,y$ in \eqref{sec5:distinct-sum}. The extraction in \eqref{sec5:lim-not} and translation invariance thus give a fixed $r\ne 0$ and $\delta>0$ such that
\begin{equation}\label{sec5:two-loops}
\underline{\Prob}
\left(
\begin{array}{c}
\text{there exist distinct loops }C_1,C_2,\\
C_1\text{ visits }0,\bar0,\quad
C_2\text{ visits }r,\bar r
\end{array}
\right)\ge\delta.
\end{equation}

Choose a simple lattice path $\gamma=(z_0,\ldots,z_D)$ from $0$ to $r$. By the uniform local exponential moments, we can require $k_v\le K$ at each vertex of the two copies of this path, retaining limiting lower probability at least $\delta/2$. The path lies in the translated box with probability tending to one. Choose the two loops and their four visits deterministically from the available witnesses, using the edge labels to break ties.

We describe the modification on this event (see \Cref{fig:mirror-chords}(a)). On each edge of $\gamma$ add two labeled copies in each layer, assigning them the last two labels of that edge in the respective layer. Pair the new edges straight through at the interior vertices of each path, keeping the old pairings there. In the upper layer cut the chosen visits on $C_1,C_2$. Connect their four old half-edges by the two new upper paths, each path joining an old half-edge of one cut to an old half-edge of the other. In the lower layer preserve every old pairing and join the two new paths at their endpoints to form a separate loop.

The upper reconnection replaces two distinct loops by one loop. The lower paths create one additional loop. Hence
\begin{equation}\label{sec5:L-preserve}
L(\pi')=L(\pi).
\end{equation}
This conclusion also holds when either cut involves a vertical edge. All untouched half-edge pairings retain their original connections, regardless of spatial intersections with the new paths.

Let $t_v=1$ at the four endpoint vertices of the two copies of $\gamma$, $t_v=2$ at their interior vertices, and $t_v=0$ elsewhere. Then $k_v'=k_v+t_v$ and the total edge multiplicity increases by $4D$. Formula \eqref{sec5:weight-formula} gives the exact weight ratio
\begin{equation}\label{sec5:weight-ratio}
\frac{\mathcal{W}(H',\pi')}{\mathcal{W}(H,\pi)}
=
2^{-4D}2^{L(\pi')-L(\pi)}
\prod_{e\in\gamma}
\frac{w_{r_e+2,s_e+2}}{w_{r_e,s_e}}
\prod_{v:t_v>0}\frac{k_v!}{(k_v+t_v)!}.
\end{equation}
The vertical multiplicities are unchanged.

For the cosine model the edge ratio equals $(2\beta_c)^2/[(r_e+1)(r_e+2)]$. For the Villain model, \eqref{sec5:wrs-parity} gives
\begin{equation}\label{sec5:villain-ratio}
\min_{\substack{0\le r,s\le 2K\\r\equiv s\pmod 2}}
\frac{w_{r+2,s+2}}{w_{r,s}}>0.
\end{equation}
Let $\rho>0$ be a common lower bound for the appropriate edge ratios on the truncated event. Equations \eqref{sec5:L-preserve} and \eqref{sec5:weight-ratio} yield
\begin{equation}\label{sec5:weight-lb}
\mathcal{W}(H',\pi')
\ge
2^{-4D}\rho^D(K+2)^{-4D}\mathcal{W}(H,\pi).
\end{equation}

The modification is injective. Given the output and the specified path, delete the last two copies of each affected edge in each layer. At each upper endpoint precisely two old half-edges have lost their partners. Pair them together. All other old pairings are already determined. This recovers the input, including its edge labels. The deterministic selection of the witnesses defines a single-valued map even when the input admits many choices.

The resulting merged loop contains both old lower visits and the two endpoint visits of either one of the new upper paths. These upper visits are joined by the prescribed copy of $\gamma$. The old lower visits belong to distinct maximal consecutive lower-layer segments. Indeed, a connection between them entirely through the lower layer would use only old lower pairings, since the new lower paths form a separate loop. Such a connection would already have joined $C_1$ and $C_2$ before the modification.

Let $F_0$ denote the event that a loop with these four visits exists and the endpoint half-degrees are at most $K'=K+2$. By injectivity and \eqref{sec5:weight-lb},
\begin{equation}\label{sec5:F0}
\underline{\Prob}(F_0)\ge\eta>0.
\end{equation}
The constants $r,D,K',\eta$ have been fixed independently of any subsequent spatial or trajectory scale.
\end{proof}

We record the density consequence of \Cref{lem:switching}. For $R\ge 2D$ put
\begin{equation}\label{sec5:SR}
S_R=B_{R/2}\cap(2D+3)\Z^d,
\qquad |S_R|\ge c_D R^d
\end{equation}
for all sufficiently large $R$. For $x\in S_R$ let $F_x$ be the translate of $F_0$. Whenever it occurs, select one witnessing pair of mirror chords, again by a deterministic rule. Write $W_R^0$ for the number of selected pairs.

The translated paths $x+\gamma$ are disjoint and lie in $B_R$. Their separation ensures that every selected upper arc has no other selected endpoint in its interior. In particular, the four positions belonging to each selected pair are distinct from the positions of all other pairs. From \eqref{sec5:F0} and asymptotic translation invariance,
\begin{equation}\label{sec5:WR0}
\underline{\E}W_R^0
\ge\eta|S_R|
\ge c_D\eta R^d.
\end{equation}
The selection takes place in the given configuration. The local modifications used to establish \eqref{sec5:F0} need never be performed simultaneously.

\subsection{Zero velocity and the number of crossings}\label{sec5:zero-vel}

The local weak limit $\mu$ introduced in \eqref{sec5:lim-not} is used to estimate the lengths of the segments carrying the selected visits. Same-loop relations on the original finite graphs will continue to be counted before taking any limit.

\begin{lemma}[Long segments and crossings]\label{lem:zero-vel}
Under the hypothesis of \Cref{lem:switching}, every infinite pairing trajectory in either layer of $\mu$ has zero asymptotic velocity almost surely. For every fixed $M\ge 1$, one can retain a subcollection of the pairs counted by $W_R^0$, of cardinality $W_R$, with associated segment and crossing counts $V_R,X_R$ as in \Cref{lem:planar-bipartite}, such that
\begin{equation}\label{sec5:WVX-bounds}
\begin{aligned}
\liminf_{R\to\infty}R^{-d}\underline{\E}W_R
&\ge c_0>0,\\
\E_{i,n}V_R&\le C R^{d-1}/M,\\
\E_{i,n}X_R&\le C_{K'}\mathcal{I}_d(R)
\le C_{K'}R^{d+1}.
\end{aligned}
\end{equation}
The constants are independent of $M$. The last two inequalities hold uniformly in the finite volumes and fields under consideration.
\end{lemma}

\medskip\noindent\emph{Proof strategy.}
In the local weak limit $\mu$ there are no vertical edges, so each layer decomposes into finite loops and doubly infinite trajectories; the ergodic theorem under the measure-preserving shift on the finite Palm measure of directed visits at the origin ensures that every infinite trajectory has well-defined opposite forward and backward asymptotic velocities $\pm v$.
Absolute continuity of $\mu$ under the local reconnection maps of \Cref{lem:switching} allows any two distinct infinite trajectories to be cross-connected in both orientations, forcing both $v_1=v_2$ and $v_1=-v_2$ and hence $v_1=v_2=0$, while a unique infinite trajectory of nonzero velocity is excluded by its $O(R)$ visit density in $B_R$ for $d>1$.
Zero asymptotic velocity guarantees that, with high probability, all four marked visits of a typical pair remain inside $B_{2R}$ and in the same layer for $L=\lfloor MR\rfloor$ steps, forcing each used segment to consume at least $L$ distinct visit positions ($\E_{i,n}V_R\le CR^{d-1}/M$), while the degree cutoff $K'$ and \eqref{sec5:switch-bounds} bound the crossings $X_R$ by the critical free $L^2$ sum $C_{K'}\mathcal{I}_d(R)$.

\begin{proof}
By \eqref{sec5:ell-exp} and the order of the limits, the local law $\mu$ has no vertical edges almost surely. Its expected number of visits per vertex is finite. Its trajectories in each layer are finite loops or doubly infinite paths in the set of visits.

We first establish the absolute continuity under local modifications needed below. Fix a simple finite path in the lattice, a layer, two endpoint visits specified by their half-edge labels, a bound on the degrees of the vertices of both copies of the path, and one of the two ways of joining the four cut half-edges across the endpoints. Denote the local domain on which these specifications are satisfied by $\mathcal{D}$. Carry out the modification of \Cref{lem:switching}, making the cuts in the specified layer and forming the auxiliary loop in the other layer. Call the resulting map $F$.

Here the two visits may belong to the same loop. Cutting two visits on one loop gives two open arcs, which the new paths reconnect into either one or two loops. Cutting visits on different loops joins them into one. In all cases the change of the total number of loops is bounded by an absolute constant. The weight comparison \eqref{sec5:weight-ratio} and the same inverse operation therefore give, for the finite measures, a bound on the image measure by a constant times the original measure. For the uniformly rooted measures the error due to the path meeting the exterior of the box tends to zero at fixed path.

For every cylinder event $\mathcal{A}$, both $\mathcal{D}$ and $\mathcal{D}\cap F^{-1}\mathcal{A}$ are local events. Passing to the successive local limits gives
\begin{equation}\label{sec5:ac}
F_*(\1_{\mathcal{D}}\mu)\le C_{\mathcal{D}}\mu.
\end{equation}
The assertion first holds on the cylinder algebra and then on the generated $\sigma$-field by measure extension. In particular, it applies to properties of entire infinite trajectories. There are only countably many choices of paths, specified labels, degree cutoffs, and reconnections.

Fix one layer. At each visit distinguish its two possible directions of travel. On configurations rooted at a directed visit, define the finite Palm measure by
\begin{equation}\label{sec5:palm}
\int f\,\dd\nu
=
\int\sum_{\substack{\text{directed visits }\xi\\
\text{at the origin}}}f(H,\pi,\xi)\,\dd\mu(H,\pi).
\end{equation}
Following the outgoing edge to the next visit and translating that visit to the origin defines an invertible transformation $T$. It preserves $\nu$. Indeed, each directed visit has a unique successor and a unique predecessor, and translation invariance equates the expected mass sent from the origin to the expected mass received there.

Let $X_j$ be the position of the $j$-th visit of a trajectory, relative to its initial position. The increments are bounded. The pointwise ergodic theorem applied to the increment under $T$ and $T^{-1}$ gives
\begin{equation}\label{sec5:vel-exist}
\lim_{n\to\infty}\frac{X_n-X_0}{n}=v,\qquad
\lim_{n\to\infty}\frac{X_{-n}-X_0}{n}=-v
\end{equation}
for $\nu$-almost every directed visit. The forward and backward averages use the same invariant $\sigma$-field. By \eqref{sec5:palm}, translation invariance, and countability, these limits exist simultaneously at every visit for $\mu$-almost every configuration.

Suppose that one layer contains two distinct infinite trajectories. Choose a visit on each at two distinct lattice sites, and denote their respective pairs of outward velocities by $v_1,-v_1$ and $v_2,-v_2$. Such a choice is possible since each lattice site has finitely many visits. Using a simple path between the two sites, reconnect the four infinite rays by the two possible cross-connections described above. The finite inserted paths do not affect the velocities of the rays.

By \eqref{sec5:ac}, the conclusion \eqref{sec5:vel-exist} holds almost surely after either modification. We may make this assertion simultaneously for all the countably many specifications of the modifications. One reconnection requires $v_1=v_2$, and the other requires $v_1=-v_2$. Thus $v_1=v_2=0$. This proves the assertion whenever there are at least two infinite trajectories in the layer.

It remains to exclude a unique infinite trajectory of nonzero velocity. On this translation-invariant event, \eqref{sec5:vel-exist} implies that the number of visits of the trajectory in $B_R$ is $O(R)$, with a configuration-dependent constant. The proportion of sites in $B_R$ visited by it tends to zero, since $d>1$. Taking expectations of this bounded proportion, translation invariance shows that the probability that the origin lies on such a trajectory is zero. A countable union over lattice sites excludes the event itself. The argument applies separately to both layers. We have proved
\begin{equation}\label{sec5:zero-vel-eq}
\lim_{|n|\to\infty}\frac{|X_n-X_0|}{|n|}=0
\quad\text{on every infinite trajectory, }\mu\text{-almost surely}.
\end{equation}

For a fixed $M\ge 1$, let $L=\lfloor MR\rfloor$. Equation \eqref{sec5:zero-vel-eq} implies
\begin{equation}\label{sec5:max-disp}
\lim_{R\to\infty}
\max_{|n|\le L}\frac{|X_n-X_0|}{R}=0
\end{equation}
at every visit. Indeed, split the maximum into a fixed initial part and its complement, using the bound $|X_n-X_0|\le\varepsilon|n|/M$ on the complement for all sufficiently large $|n|$. A finite loop satisfies \eqref{sec5:max-disp} by its finite diameter. There are only finitely many visits at the origin almost surely.

For a lattice site $z$, call a visit at $z$ or $\bar z$ bad if, in one of its two directions, it changes layer or leaves $z+B_R$ within the first $L$ steps. Denote by $\mathcal{B}_{R,M}(z)$ the event that there is such a visit. For fixed $R,M$ this is a cylinder event. There are no vertical edges under $\mu$, and \eqref{sec5:max-disp} gives
\begin{equation}\label{sec5:bad-vanish}
\lim_{R\to\infty}\limsup_{i\to\infty}\limsup_{n\to\infty}
\Prob_{i,n}(\mathcal{B}_{R,M}(0))=0
\quad\text{for each fixed }M.
\end{equation}

Retain from the selection in \eqref{sec5:WR0} those pairs for which none of the four marked visits is bad. Denote their number by $W_R=W_{i,n,R,M}$. Every marked physical site belongs to $B_R$, and consequently the prescribed $L$ steps in both directions remain in the same layer inside $B_{2R}$.

Put $b_{R,M}=\overline{\Prob}(\mathcal{B}_{R,M}(0))$. By asymptotic translation invariance, \eqref{sec5:F0}, and a union bound at the four marked positions,
\begin{equation}\label{sec5:WR-lb-step}
\underline{\E}W_R
\ge |S_R|(\eta-4b_{R,M}).
\end{equation}
This estimate counts the expected loss separately for each selected pair. It requires no simultaneous control of all visits in the box. By \eqref{sec5:SR} and \eqref{sec5:bad-vanish},
\begin{equation}\label{sec5:WR-lb}
\liminf_{R\to\infty}R^{-d}\underline{\E}W_R
\ge c_D\eta=:c_0>0.
\end{equation}
In particular, this lower bound is independent of the fixed value of $M$.

We next partition each finite parameter circle into maximal consecutive segments in a single layer inside $B_{2R}$, making cuts whenever the layer changes or the trajectory leaves the box. Any remaining portions of the circles may be divided into consecutive segments arbitrarily. For each retained pair, the two upper positions lie in the same segment, since they are joined by the prescribed path inside $B_R$. The two lower positions lie in distinct segments by \Cref{lem:switching}. Further cuts at the boundary of $B_{2R}$ preserve this distinction.

Let $V_R$ count the distinct segments used by the retained pairs. Each such segment contains at least $L$ distinct visit positions. For this assertion it is important that a loop carrying a mirror chord visits both layers. A segment in a single layer on such a loop is a proper interval of its parameter circle. Following the loop while remaining in this segment cannot wind around the circle and repeat a visit. The imposed $L$-step condition thus counts distinct positions even when physical vertices are visited repeatedly.

Different segments use disjoint sets of positions. It follows deterministically that
\begin{equation}\label{sec5:VR-det}
V_R\le\frac{1}{L}\sum_{z\in B_{2R}}(k_z+k_{\bar z}).
\end{equation}
Using the uniform moment estimate of \Cref{lem:double-layer} gives
\begin{equation}\label{sec5:VR-exp}
\E_{i,n}V_R\le\frac{C R^d}{L}
\le\frac{C R^{d-1}}{M}.
\end{equation}

Finally, let $X_R$ count the crossings between chords of different retained pairs. Each crossing is an alternating quadruple of visits on a single loop. The chosen physical sites of different pairs are distinct, and every selected endpoint satisfies the degree cutoff $k_v\le K'$. Thus
\begin{equation}\label{sec5:XR-det}
X_R\le
\sum_{\substack{x,y\in B_R\\x\ne y}}
D^{\mathrm{alt}}_{x,\bar x;y,\bar y}
\1_{\{\max(k_x,k_{\bar x},k_y,k_{\bar y})\le K'\}}.
\end{equation}
The sum on the right may overcount crossings. Conditioning on each position $o$ of the uniformly chosen root and writing $\Lambda_o=\Lambda-o$ for the translated finite graph, equations \eqref{sec5:switch-bounds} and \eqref{sec5:ir-sums} give
\begin{equation}\label{sec5:XR-exp}
\begin{aligned}
\E_{i,n}[X_R\mid o]
&\le
\frac{(K'+1)^4}{8}
\sum_{\substack{x,y\in B_R\cap\Lambda_o\\x\ne y}}G_f^{(2)}(x,y)\\
&\le
\frac{(K'+1)^4}{8}
\sum_{x,y\in B_R\cap\Lambda_o}G_f(x,y)^2\\
&\le C_{K'}\mathcal{I}_d(R).
\end{aligned}
\end{equation}
Averaging this deterministic bound over the uniformly chosen root $o$ yields $\E_{i,n}X_R\le C_{K'}\mathcal{I}_d(R)$. The field $h_i$ in the first copy is arbitrary in $(0,1]$, since the charge in \eqref{sec5:b-alt} acts entirely on the free copy.

Equations \eqref{sec5:WR-lb}, \eqref{sec5:VR-exp}, and \eqref{sec5:XR-exp} prove \eqref{sec5:WVX-bounds}.
\end{proof}

\subsection{Completion of the proof}\label{sec5:completion}

\begin{proof}[Proof of \Cref{thm:C} and the nearest-neighbor cosine case of \Cref{thm:A}(i)]
Fix either of the two interactions in \eqref{sec5:weights} and its critical inverse temperature $\beta_c$. Suppose that $P_{\mathrm{mir}}(\beta_c)>0$. Then \Cref{lem:switching} and \Cref{lem:zero-vel} apply.

For every finite graph and every retained selection, the hypotheses of \Cref{lem:planar-bipartite} hold. The upper connecting arcs are empty of other selected endpoints by the separation in \eqref{sec5:SR}. Their two lower endpoints belong to distinct segments, and the upper segment is different from both. Consequently, by \eqref{sec5:W-root} and Cauchy--Schwarz,
\begin{equation}\label{sec5:WR-ub-gen}
\begin{aligned}
\E_{i,n}W_R
&\le 2\E_{i,n}V_R
+2\sqrt{\E_{i,n}V_R\,\E_{i,n}X_R}\\
&\le\frac{C R^{d-1}}{M}
+C_{K'}\left(\frac{R^{d-1}\mathcal{I}_d(R)}{M}\right)^{1/2}.
\end{aligned}
\end{equation}
In particular, since $\mathcal{I}_d(R)\le C R^{d+1}$ in every dimension $d\ge 3$,
\begin{equation}\label{sec5:WR-ub-unif}
\E_{i,n}W_R
\le\frac{C R^{d-1}}{M}+\frac{C_{K'}R^d}{\sqrt{M}}.
\end{equation}

We specify the order of the limits. The thermodynamic limit is taken at each fixed positive field. The fields are then sent to zero along the subsequences in \eqref{sec5:lim-not}. The displacement $r$, the path $\gamma$, the cutoff $K'$, and the lower bound $\eta$ are fixed at this stage. For each fixed $M$, the local event in \eqref{sec5:bad-vanish} is evaluated with $R$ fixed before the two inner limits. Only subsequently is $R$ sent to infinity. Thus the order, from the innermost limit to the outermost, is
\begin{equation}\label{sec5:limit-order}
\Lambda\uparrow\Z^d,\qquad
h\downarrow 0,\qquad
R\to\infty,\qquad
M\to\infty.
\end{equation}
Upper and lower limits are used as in \eqref{sec5:lim-not}. In particular, no same-loop relation of the finite graphs has been identified with a connectivity event in the local weak limit. The latter was used only to bound the probability of the finite-step event \eqref{sec5:bad-vanish}.

Dividing \eqref{sec5:WR-ub-gen} by $R^d$, the dimension-dependent estimates are
\begin{equation}\label{sec5:dim-bounds}
\frac{\E_{i,n}W_R}{R^d}
\le\frac{C}{MR}
+C_{K'}
\begin{cases}
M^{-1/2},&d=3,\\[1mm]
\displaystyle\left(\frac{\log(2+R)}{MR}\right)^{1/2},&d=4,\\[3mm]
(MR)^{-1/2},&d\ge 5.
\end{cases}
\end{equation}
For $d\ge 4$, the right-hand side tends to zero already at fixed $M$, contradicting \eqref{sec5:WR-lb}. In dimension three, the arbitrary factor $M^{-1/2}$ supplied by the long-segment estimate is essential. Uniformly for every $d\ge 3$, \eqref{sec5:WR-lb} and \eqref{sec5:WR-ub-unif} give
\begin{equation}\label{sec5:contradiction}
0<c_0
\le\liminf_{R\to\infty}R^{-d}\underline{\E}W_R
\le\limsup_{R\to\infty}R^{-d}\overline{\E}W_R
\le\frac{C_{K'}}{\sqrt{M}}.
\end{equation}
Both $c_0$ and $C_{K'}$ are independent of $M$. Letting $M\to\infty$ gives a contradiction.

We have therefore proved, for each interaction,
\begin{equation}\label{sec5:Pmir-zero}
\lim_{h\downarrow 0}\lim_{\Lambda\uparrow\Z^d}
\E_{\Lambda,h,f,\beta_c}
\frac{\sum_C n_C(0)n_C(\bar0)}
{(k_0+1)(k_{\bar0}+1)}=0.
\end{equation}
The lower bound in \eqref{sec5:Pmir} yields $m_+(\beta_c)=0$.

Finally, \eqref{sec5:pressure-int} expresses $m_+(\beta)$ as the infimum of continuous functions of $\beta$. It is therefore upper semicontinuous. Together with nonnegativity and monotonicity in $\beta$, this proves continuity at the critical inverse temperature. Applying the argument to the Villain interaction proves \Cref{thm:C}, and applying it to the cosine interaction furnishes a second independent proof of \Cref{thm:A}(i) for the nearest-neighbor model.
\end{proof}

%% file: sections/sec6_phi4.tex
\section{Continuous-Length Complex Scalar \texorpdfstring{$O(2)$ $\phi^4_d$}{O(2) phi4\_d} and Log-Concave Radial Models}\label{sec:phi4}

\noindent\emph{Proof strategy.}
To prove \Cref{thm:D} directly for unbounded complex scalar spins without passing through a bounded-spin approximation, we transfer the matched-flow trajectory-deletion mechanism to fluctuating squared radii $t_x = |\phi_x|^2$ by showing that removing matched visits with total mark $s_x$ replaces the single-site radial prior $\nu$ by the shifted conditional law $\nu_{s_x}$ (which for the quartic $\phi^4_d$ potential is an exact local mass shift $\mu \mapsto \mu + 2gs_x$).
Under log-concavity of the radial density and super-exponential tails \eqref{eq:phi4-exp-mom}, uniform exponential moment bounds and amplitude FKG inequalities produce a positive density of trajectory segments connecting separated vertices with positive second harmonic, while the uniform local positivity of the deletion cost follows from analytic compactness of the pinned-path cavity functions together with multivariate Laplace uniqueness in the quartic case and a strict likelihood-ratio shift comparison for general log-concave densities.
Summing the resulting linear lower bound $\Omega(n)$ along length-$n$ segments against the $O(\log n)$ free-walk upper bound establishes the free-boundary decay criterion, which combines with a reflection-positivity infrared bound for unbounded spins and subcritical zero-mode elimination to yield $m_+(\beta_c)=0$.

\medskip
Let $\Lambda$ be a finite box in $\Z^d$, and let $E_\Lambda$ be its set of unoriented nearest-neighbor edges. Write
\[
\phi_x = X_x + \ii Y_x = \sqrt{t_x}\,\ee^{\ii\theta_x},
\qquad
\dd\rho(\phi_x) = \nu(\dd t_x)\,\frac{\dd\theta_x}{2\pi},
\]
where $\nu$ is a probability measure on $[0,\infty)$. We consider the partition function
\begin{equation}\label{sec6:Z}
Z_\Lambda(\beta,h)
=
\int \exp\left\{
\beta \sum_{\{x,y\}\in E_\Lambda} \RePart(\phi_x\overline{\phi_y})
+ h \sum_{x\in\Lambda} X_x
\right\}
\prod_{x\in\Lambda} \dd\rho(\phi_x).
\end{equation}
The boundary condition is free unless otherwise specified. Define
\begin{equation}\label{sec6:thermo-defs}
\begin{aligned}
p(\beta,h) &= \lim_{\Lambda\uparrow\Z^d} \frac{1}{|\Lambda|} \log Z_\Lambda(\beta,h),\\
m_+(\beta) &= \partial_h^+ p(\beta,0),\\
\beta_c &= \inf\{\beta\ge 0 : m_+(\beta) > 0\},\\
G_\beta^{\mathrm{free}}(x,y) &= \lim_{\Lambda\uparrow\Z^d} \left\langle \RePart(\phi_x\overline{\phi_y}) \right\rangle_{\Lambda,\beta,0}.
\end{aligned}
\end{equation}
The existence of these limits under the hypotheses of \Cref{thm:D} will follow in the course of the proof.

Throughout this section we work under the standing assumptions of \Cref{thm:D}: either the single-site radial law is quartic,
\[
\nu(\dd t)
=
\frac{\ee^{-gt^2-\mu t}\,\dd t}{\displaystyle\int_0^\infty \ee^{-gu^2-\mu u}\,\dd u},
\qquad g>0,\quad \mu\in\R,
\]
or, more generally, $\nu(\dd t) = f(t)\,\dd t$, where $f$ is log-concave on $[0,\infty)$,
\[
M_1 = \int_0^\infty t\,\nu(\dd t) > 0,
\]
and
\begin{equation}\label{eq:phi4-exp-mom}
\int \ee^{a|\phi|^2}\,\dd\rho(\phi) < \infty
\qquad\text{for all } a>0.
\end{equation}
Condition \eqref{eq:phi4-exp-mom} reads $\int_0^\infty \ee^{at}\,\nu(\dd t) < \infty$ for every $a>0$. The quartic potential satisfies this condition for every $g>0$ and every real $\mu$; among log-concave densities satisfying~\eqref{eq:phi4-exp-mom}, the general hypothesis encompasses strictly log-concave densities with super-exponential tails (excluding sub-Gaussian strictly log-concave examples such as $f(t)=\frac12(1+t)\ee^{-t}$, which violates~\eqref{eq:phi4-exp-mom} at $a=1$), log-concave densities with bounded support, and log-concave densities satisfying~\eqref{eq:phi4-exp-mom} whose logarithms have affine subintervals. Our objective is to prove $0<\beta_c<\infty$, the free-boundary decay criterion
\begin{equation}\label{sec6:bridge-impl}
\lim_{|x|\to\infty} G_\beta^{\mathrm{free}}(0,x) = 0
\quad\Longrightarrow\quad
m_+(\beta) = 0
\end{equation}
for every finite $\beta\ge 0$, and, for $d\ge 3$,
\begin{equation}\label{sec6:crit-cont}
m_+(\beta_c) = 0,
\qquad
\lim_{\beta\downarrow\beta_c} m_+(\beta) = 0.
\end{equation}

\subsection{Correlation inequalities and uniform integrability}\label{sec6:subsec-ineq}

We shall use finite graphs of maximum degree $2d$, with couplings $0\le \beta_{xy}\le \beta$ and fields $0\le h_x\le 1$. An arbitrary fixed upper bound on the fields gives the same estimates with different constants.

Put
\begin{equation}\label{sec6:nu-s}
\overline{F}(s) = \int_s^\infty f(u)\,\dd u,
\qquad
\nu_s(\dd t) = \frac{f(t+s)}{\overline{F}(s)}\,\dd t
\quad\text{if }\overline{F}(s)>0.
\end{equation}
A vector $s=(s_x)_{x\in\Lambda}$ is called \emph{admissible} if $s_x\ge 0$ and $\overline{F}(s_x)>0$ at every vertex. We write $\langle\cdot\rangle_s^+$ and $\langle\cdot\rangle_s^0$ for the expectations with single-site measures $\nu_{s_x}(\dd t_x)\,\dd\theta_x/(2\pi)$, in the given nonnegative field and in zero field, respectively. The superscript $+$ will always refer to a field in the real direction.

\begin{lemma}\label{lem:phi4-ineq}
The following assertions hold uniformly over the finite graphs, couplings, fields, and admissible vectors just described.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every $a>0$,
\begin{equation}\label{sec6:exp-unif}
\sup_{\Lambda,s,x,b} \left\langle \ee^{a|\phi_x|^2} \right\rangle_s^b < \infty,
\qquad b\in\{+,0\}.
\end{equation}
\item If $P$ is a nonnegative measurable coordinatewise nondecreasing function of the squared radii and $q\in\Z^\Lambda$, then
\[
P(t)\cos(q\cdot\theta)
\]
has nonnegative expectation whenever it is integrable. Any two such observables have nonnegative covariance whenever their expectations and the expectation of their product are finite. Whenever integrable, their expectations are nondecreasing in the ferromagnetic couplings and fields, and nonincreasing in $s$.
\item One has
\begin{equation}\label{sec6:transverse}
0 \le \langle Y_x Y_y \rangle_s^+
\le \langle Y_x Y_y \rangle_s^0
= \frac{1}{2} \left\langle \RePart(\phi_x\overline{\phi_y}) \right\rangle_s^0.
\end{equation}
\item Define
\[
H_2(s,x) = \left\langle \RePart(\phi_x^2) \right\rangle_s^+,
\qquad
G_2^b(s;x,y) = \left\langle \RePart(\phi_x^2\overline{\phi_y}^{\,2}) \right\rangle_s^b.
\]
Then
\begin{equation}\label{sec6:G2-lower}
G_2^+(s;x,y) \ge H_2(s,x) H_2(s,y).
\end{equation}
Moreover, there is a function $\varepsilon(T)\downarrow 0$ such that
\begin{equation}\label{sec6:G2-upper}
G_2^0(s;x,y)
\le 4T \left\langle \RePart(\phi_x\overline{\phi_y}) \right\rangle_s^0
+ \varepsilon(T).
\end{equation}
\end{enumerate}
\end{lemma}

\noindent\emph{Proof strategy.}
Uniform exponential moments \eqref{sec6:exp-unif} follow from log-concavity, which orders all shifted priors $\nu_s$ stochastically below $\nu$, combined with conditional modified-Bessel bounds and a sublinear H\"older--Jensen closure for the maximum single-site exponential moment $U$.
The angular Ginibre inequalities imply nonnegativity of the mixed derivatives of $\log Z_{\mathrm{ang}}(t)$, yielding positive association of the squared radii and lifting via bounded truncations $P_M = P \wedge M$ and single-site likelihood-ratio comparisons to establish~(ii).
Writing each spin in signed coordinates $(X_x,Y_x)=(\sqrt{u_x}\,\sigma_x,\sqrt{-w_x}\,\tau_x)$ yields two conditionally independent ferromagnetic Ising systems whose joint amplitude density satisfies the FKG lattice inequality, immediately giving the transverse comparison~(iii) and the second-harmonic estimates~(iv).

\begin{proof}
We first record a consequence of log-concavity. For $s'\ge s$ and $t>u$,
\begin{equation}\label{sec6:lc-lr}
f(t+s)f(u+s') \ge f(u+s)f(t+s').
\end{equation}
This follows by applying concavity of $\log f$ to the two interior points of the interval with endpoints $u+s$ and $t+s'$. The inequality remains valid when some of the arguments lie outside the support. Thus $\nu_{s'}$ is dominated by $\nu_s$ in the likelihood ratio order, and hence in the stochastic order. In particular,
\[
\sup_{s:\,\overline{F}(s)>0} \int \ee^{at}\,\nu_s(\dd t)
\le \int \ee^{at}\,\nu(\dd t) < \infty.
\]

Given the other spins, put
\[
\mathcal{H}_x = h_x + \sum_{y\sim x} \beta_{xy}\phi_y.
\]
The conditional angular integral gives
\begin{equation}\label{sec6:cond-exp}
\begin{aligned}
\E_s^+\!\left[\ee^{a|\phi_x|^2} \mid (\phi_y)_{y\ne x}\right]
&=
\frac{\displaystyle\int \ee^{at} I_0(|\mathcal{H}_x|\sqrt{t})\,\nu_{s_x}(\dd t)}
{\displaystyle\int I_0(|\mathcal{H}_x|\sqrt{t})\,\nu_{s_x}(\dd t)}\\
&\le C_{a,\epsilon}\exp\{\epsilon|\mathcal{H}_x|^2\}
\end{aligned}
\end{equation}
for every $\epsilon>0$. Here $I_j$ denotes the modified Bessel function of the first kind. We used $1\le I_0(z)\le \ee^z$ for $z\ge 0$ and
\[
|\mathcal{H}_x|\sqrt{t} \le \epsilon|\mathcal{H}_x|^2 + \frac{t}{4\epsilon}.
\]
There are constants $C_0,C_1$, depending only on $d$ and $\beta$, such that
\[
|\mathcal{H}_x|^2 \le C_0 + C_1 \sum_{y\sim x} |\phi_y|^2.
\]
Let $U = \max_x \langle \ee^{a|\phi_x|^2} \rangle_s^+ \ge 1$. It is finite in each finite volume by \eqref{eq:phi4-exp-mom} and the elementary quadratic bound on the interaction. Applying H\"older's inequality and Jensen's inequality for $z\mapsto z^\alpha$ (using $U\ge 1$ whenever a vertex has fewer than $2d$ neighbors) and setting $\widetilde{C}_{a,\epsilon} = C_{a,\epsilon}\ee^{\epsilon C_0}$, we obtain
\[
U \le \widetilde{C}_{a,\epsilon} U^\alpha,
\qquad
\alpha = \frac{2dC_1\epsilon}{a} < 1
\]
upon choosing $\epsilon$ sufficiently small. This proves \eqref{sec6:exp-unif}, including the zero-field assertion.

We next prove the correlation inequalities. At fixed radii the angular Hamiltonian has the form
\[
-\sum_A K_A \cos(q_A\cdot\theta),
\qquad K_A\ge 0,
\]
where the terms are the edge interactions and the real fields. The Fourier expansion of the exponential has nonnegative coefficients. Consequently every cosine character has nonnegative expectation.

For completeness, the covariance inequality follows by introducing two independent angular configurations $\theta,\theta'$ and making the Haar-measure-preserving substitution
\[
\theta = \alpha + \gamma,
\qquad
\theta' = \alpha - \gamma
\]
on the product of the two tori. The resulting interaction is
\[
2\sum_A K_A \cos(q_A\cdot\alpha)\cos(q_A\cdot\gamma).
\]
For two cosine characters the product of their differences in the two replicas becomes
\[
4\sin(q\cdot\alpha)\sin(q'\cdot\alpha)\sin(q\cdot\gamma)\sin(q'\cdot\gamma).
\]
Expansion of the interaction exponential gives a sum of squares of real integrals with nonnegative coefficients. This proves the angular Ginibre inequality. In particular, angular cosine expectations are nondecreasing in all $K_A$.

The marginal density of $t$, relative to the product of its single-site priors, is proportional to the angular partition function $Z_{\mathrm{ang}}(t)$. Its couplings are
\[
K_{xy} = \beta_{xy}\sqrt{t_x t_y},
\qquad
K_x = h_x\sqrt{t_x}.
\]
Writing $C_A = \cos(q_A\cdot\theta)$, we obtain, for distinct $x,y$ and positive radii,
\begin{equation}\label{sec6:logZ-ang}
\begin{aligned}
\partial_{t_x}\partial_{t_y}\log Z_{\mathrm{ang}}
={}& \sum_A \langle C_A \rangle_{\mathrm{ang}}\,\partial_{t_x}\partial_{t_y} K_A\\
&+ \sum_{A,B} \Cov_{\mathrm{ang}}(C_A,C_B)\,\partial_{t_x} K_A\,\partial_{t_y} K_B
\ge 0.
\end{aligned}
\end{equation}
Continuity extends the associated lattice inequality to the boundary.

We recall the elementary form of the FKG argument used here. A nonnegative density $w$ on a product of ordered intervals satisfying
\[
w(z\vee z')w(z\wedge z') \ge w(z)w(z')
\]
retains this inequality upon integration in any coordinate. Indeed, for $t\ge u$, set
\[
\begin{aligned}
A &= w(z\vee z',t)w(z\wedge z',u), & B &= w(z\vee z',u)w(z\wedge z',t),\\
C &= w(z,t)w(z',u), & D &= w(z,u)w(z',t).
\end{aligned}
\]
The lattice inequality gives $C,D\le A$ and $CD\le AB$, whence $C+D\le A+B$. Integration proves the assertion.

Conditional distributions of the last coordinate are stochastically increasing in the remaining coordinates, by the same lattice inequality and the one-dimensional cross-product comparison. Induction on the number of coordinates, using the conditional covariance formula and the one-dimensional covariance inequality, proves positive association for bounded Borel functions that are coordinatewise nondecreasing on the support sublattice $\{w>0\}$. This argument permits vanishing densities and arbitrary finite product reference measures, including point masses corresponding to pinned radii. For a $\sigma$-finite product reference measure, multiplying the density by a suitable positive product weight and the reference measure by its reciprocal preserves the lattice condition while reducing to a finite product measure; specifically, for $\dd u_x\,\dd w_x/\sqrt{u_x(-w_x)}$ in \eqref{sec6:amp-density}, multiplying the density by $\prod_x \ee^{u_x-w_x}$ and the reference measure by $\prod_x \ee^{-u_x+w_x}$ yields a finite product measure of single-site mass $\pi$.

It follows from \eqref{sec6:logZ-ang} that the squared radii are positively associated. To treat unbounded $P$, consider first the bounded increasing truncations $P_M = P \wedge M$ ($M>0$). The conditional angular expectation $P_M(t)\langle\cos(q\cdot\theta)\rangle_{\mathrm{ang},t}$ is bounded, nonnegative, and nondecreasing in $t$, and the conditional covariance of two such observables is nonnegative by the angular inequality; the conditional covariance formula therefore gives nonnegativity of the covariance for truncated observables, and \eqref{sec6:exp-unif} justifies differentiation under the integral sign in the couplings and fields to obtain coupling and field monotonicity for $P_M$. Passing to $M\uparrow\infty$ by monotone convergence on the nonnegative conditional expectations $P_M(t)\langle\cos(q\cdot\theta)\rangle_{\mathrm{ang},t}$ (and by dominated convergence for the covariance under the assumed finiteness of the product expectation) yields positivity, covariance nonnegativity, and coupling and field monotonicity for $P$. The same proof holds verbatim for arbitrary nonnegative couplings and fields and arbitrary finite product radial reference measures satisfying \eqref{eq:phi4-exp-mom} (in particular, point masses, i.e., pinned radii) whenever the expectations involved are finite.

To compare single-site priors, fix all but one of them and condition on the remaining squared radius $t$. The conditional expectation of the observable is nondecreasing in $t$. This follows from the inequality just proved, applied to the model in which that radius is fixed and its incident couplings and field vary with $\sqrt{t}$. The marginal law of $t$ is obtained by multiplying its prior by a common nonnegative partition function. Inequality \eqref{sec6:lc-lr} is preserved by this multiplication. One-coordinate comparison and iteration prove monotonicity in $s$.

We turn to the transverse component. Introduce
\[
u_x = X_x^2, \qquad w_x = -Y_x^2,
\qquad
X_x = \sqrt{u_x}\,\sigma_x, \qquad Y_x = \sqrt{-w_x}\,\tau_x.
\]
Conditionally on $(u,w)$, the signs $\sigma,\tau$ form two independent ferromagnetic Ising systems. The real field acts on $\sigma$ alone. The amplitude density is proportional to
\begin{equation}\label{sec6:amp-density}
\prod_x \frac{f(u_x - w_x + s_x)}{\sqrt{u_x(-w_x)}}\,Z_\sigma(u)Z_\tau(w).
\end{equation}
The Ising correlation inequalities used below follow directly from the expansion of ferromagnetic interactions. For the covariance inequality, duplicate the signs and condition on $\xi_x = \sigma_x\sigma'_x$. The conditional interactions on the first copy have coefficients $J_A(1+\xi_A)\ge 0$, where $\xi_A = \prod_{x\in A}\xi_x$. The product of two replica differences is
\[
(1-\xi_A)(1-\xi_B)\sigma_{A\triangle B}.
\]
Its conditional expectation is nonnegative by the positive expansion for the remaining Ising system.

Consequently $\log Z_\sigma$ has nonnegative mixed derivatives in distinct $u$-coordinates, by the calculation in \eqref{sec6:logZ-ang}. The analogous assertion holds for $\log Z_\tau$ in distinct $w$-coordinates, since the two first derivatives of the corresponding couplings have the same negative sign. The single-site factor satisfies the lattice inequality in $(u_x,w_x)$ by log-concavity of $f$. For the quartic potential the relevant derivative is exactly
\begin{equation}\label{sec6:quartic-deriv}
\partial_{u_x}\partial_{w_x}\bigl\{-g(u_x - w_x + s_x)^2 - \mu(u_x - w_x + s_x)\bigr\} = 2g > 0.
\end{equation}
For a general log-concave density the cross-product inequality proves the same assertion without differentiability. In particular, the possible endpoints of the interval of support cause no difficulty.

Thus \eqref{sec6:amp-density} satisfies the FKG lattice inequality. The ratio of the Ising partition functions in the presence and absence of the real field is nondecreasing in $u$, by the Ising correlation inequalities. The real field therefore increases the amplitude vector in the stochastic order. On the other hand,
\[
\E[Y_x Y_y \mid u,w] = \sqrt{(-w_x)(-w_y)}\,\langle \tau_x\tau_y \rangle_w
\]
is nonnegative and nonincreasing in $w$, and is independent of $u$. This proves the first two inequalities of \eqref{sec6:transverse}. The equality follows from rotation invariance at zero field.

Finally,
\[
\RePart(\phi_x^2\overline{\phi_y}^{\,2})
= \RePart(\phi_x^2)\RePart(\phi_y^2) + 4 X_x Y_x X_y Y_y.
\]
The expectation of the second term is nonnegative by the conditional sign decomposition. Assertion~(ii) applied to the first term proves \eqref{sec6:G2-lower}. Rotation invariance at zero field gives
\[
G_2^0(s;x,y) = 8\langle X_x Y_x X_y Y_y \rangle_s^0.
\]
On $\{t_x,t_y\le T\}$, conditioning on the amplitudes bounds the expectation on the right by $8T\langle Y_x Y_y\rangle_s^0$. The complementary contribution tends to zero uniformly by \eqref{sec6:exp-unif}. This proves \eqref{sec6:G2-upper}.
\end{proof}

We record the thermodynamic consequences. The absolute value of the derivative of $\log Z$ with respect to a single edge coupling is bounded uniformly on compact parameter intervals by \Cref{lem:phi4-ineq}. Cutting a box into smaller boxes therefore changes its log partition function by at most a constant times the number of cut edges. The usual tiling argument proves existence of the pressure. Indeed, tiling a large cube by cubes of side $l$ and treating the remaining sites as singletons bounds the difference between the large-cube pressure and the pressure of a cube of side $l$ by $C/l + o(1)$. The same edge estimate proves equality of the free and periodic pressure limits and local Lipschitz continuity in $\beta$.

The finite-volume pressures are convex and even in $h$. Their limit has the same properties. The correlation inequalities show that the difference $p(\beta,h)-p(\beta,0)$ is nondecreasing in $\beta$ for $h\ge 0$. Hence $m_+(\beta)$ is nonnegative and nondecreasing. The free zero-field correlations increase under enlargement of the box, since the new edges can be added starting from disconnected vertices. They are bounded by \eqref{sec6:exp-unif}, which proves existence and translation invariance of their limits.

In particular, writing $G_{2,\beta}^{\mathrm{free}}$ for the free infinite-volume second-harmonic correlation, \eqref{sec6:G2-upper} yields
\begin{equation}\label{sec6:G2-decay}
G_\beta^{\mathrm{free}}(0,x) \longrightarrow 0
\quad\Longrightarrow\quad
G_{2,\beta}^{\mathrm{free}}(0,x) \longrightarrow 0.
\end{equation}

\subsection{Matched flows and exact deletion}\label{sec6:subsec-del}

Adjoin a ghost vertex $\mathfrak{g}$ with spin $1$. Replace every physical edge and every edge to the ghost by its two orientations. Assign the directed weights
\[
J_{xy} = \frac{\beta_{xy}}{2},
\qquad
J_{x\mathfrak{g}} = J_{\mathfrak{g}x} = \frac{h_x}{2}.
\]
The exponential expansion assigns to a directed edge $e=(x,y)$ of multiplicity $n_e$ the factor
\[
\frac{J_e^{n_e}}{n_e!}(\phi_x\overline{\phi_y})^{n_e}.
\]
Angular integration requires equality of the incoming and outgoing degrees at each physical vertex. Denote their common value by $k_x$. Put
\[
M_k = \int_0^\infty t^k\,\nu(\dd t),
\qquad
a_k = \frac{M_k}{k!}.
\]
Label the copies of each directed edge. At each physical vertex choose a uniform bijection from incoming to outgoing copies. No matching is made at the ghost. The weight of each specified matching at a vertex of degree $k$ is $a_k$. The resulting trajectories consist of directed cycles and directed trajectories from the ghost to the ghost.

For each vertex introduce a capacity $T_x$ and assign a mark $u\ge 0$ to each matched visit. The local unnormalized measure for a specified matching of degree $k$ is
\[
\nu(\dd T)\,\1_{\{u_1+\cdots+u_k\le T\}}\,\dd u_1\cdots\dd u_k.
\]
Its total mass is
\begin{equation}\label{sec6:ak}
a_k
= \int \nu(\dd T)\,\frac{T^k}{k!}
= \int_{\R_+^k} \overline{F}(u_1+\cdots+u_k)\,\dd u_1\cdots\dd u_k.
\end{equation}
Conditionally on $k$, the capacity has law $T^k\nu(\dd T)/M_k$. Conditionally on $k,T$, the marks are uniform on the indicated simplex.

We shall distinguish the normalized residual priors \eqref{sec6:nu-s} from the unnormalized measures
\[
\widetilde{\nu}_s(\dd t) = f(t+s)\,\dd t.
\]
Let $Z^b(s)$, $b\in\{+,0\}$, denote the partition function with the latter measures, and let $\mathcal{Z}^b(s)$ denote the partition function with the normalized priors. Thus
\begin{equation}\label{sec6:Z-rel}
Z^b(s) = \left(\prod_x \overline{F}(s_x)\right) \mathcal{Z}^b(s).
\end{equation}
All expansions below converge absolutely. This follows by taking absolute values before angular integration and applying \eqref{eq:phi4-exp-mom} and the bounded-degree quadratic estimate.

\begin{lemma}[Deletion and angular harmonics]\label{lem:phi4-del}
Let $\gamma=(\mathfrak{g},x_1,\dots,x_\ell,\mathfrak{g})$ be a prescribed complete ghost trajectory, with a mark $u_i$ at its $i$-th physical visit. Put
\[
s_\gamma(v) = \sum_{i:\,x_i=v} u_i.
\]
Under the matched-flow probability measure in positive field, the intensity of occurrences of this trajectory with the indicated marks is
\begin{equation}\label{sec6:del-int}
\left(\prod_{e\in\gamma} J_e\right) \frac{Z^+(s_\gamma)}{Z^+(0)} \prod_{i=1}^\ell \dd u_i.
\end{equation}
Conditionally on a distinguished occurrence and its marks, removal of the complete trajectory leaves the matched-flow law with residual priors $\nu_{s_\gamma(v)}$.

For the quartic potential the residual law is exactly
\begin{equation}\label{sec6:quartic-res}
\nu_s(\dd t)
= \frac{\ee^{-gt^2-(\mu+2gs)t}\,\dd t}{\displaystyle\int_0^\infty \ee^{-gu^2-(\mu+2gs)u}\,\dd u}.
\end{equation}

Let $L_v$ be the number of distinct ghost trajectories visiting $v$ in a residual model, and put
\[
\mathsf{H}_j(s,v) = \langle \cos(j\theta_v) \rangle_s^+.
\]
Then
\begin{equation}\label{sec6:ang-harm}
\begin{aligned}
\mathsf{H}_2(s,v) &= \E_s^+ \frac{L_v}{L_v+1},\\
\mathsf{H}_4(s,v) &= \E_s^+ \frac{L_v(L_v-1)}{(L_v+1)(L_v+2)}.
\end{aligned}
\end{equation}
Furthermore, uniformly in the residual environment,
\begin{equation}\label{sec6:H2-comp}
\mathsf{H}_2(s,v) \le C\epsilon + \epsilon^{-1} H_2(s,v),
\qquad \epsilon>0.
\end{equation}
\end{lemma}

\begin{proof}
Suppose that $m$ specified matched visits are removed at a vertex, and that the sum of their marks is $s$. If $r$ matched visits remain, integration of their marks gives the local weight
\begin{equation}\label{sec6:res-weight}
\begin{aligned}
\int_{\R_+^r} \overline{F}\!\left(s + \sum_{i=1}^r u_i\right) \prod_{i=1}^r \dd u_i
&= \frac{1}{r!} \int_s^\infty (T-s)^r\,\nu(\dd T)\\
&= \frac{1}{r!} \int_0^\infty t^r f(t+s)\,\dd t.
\end{aligned}
\end{equation}
The same computation before integration shows that the residual capacity is $T-s$ and the remaining marks have the corresponding simplex law.

We give the counting explicitly. At a vertex with $k=m+r$ visits the probability of the prescribed $m$ pairings is $r!/k!$. Given $k$, the joint density of the $m$ specified marks is
\[
\frac{k!}{r!M_k} \int_s^\infty (T-s)^r\,\nu(\dd T).
\]
Multiplying by the original vertex weight $M_k$ and the probability of the prescribed pairings, and then distributing the remaining weight uniformly over the $r!$ residual matchings, gives \eqref{sec6:res-weight}.

If $\gamma$ uses a directed edge $e$ precisely $b_e$ times, its successive traversals select ordered distinct copies. The resulting factor is the falling factorial
\begin{equation}\label{sec6:fall-fact}
\frac{J_e^{n_e}}{n_e!}(n_e)_{b_e}
= J_e^{b_e} \frac{J_e^{n_e-b_e}}{(n_e-b_e)!}.
\end{equation}
This identity includes repeated traversals in the same direction. There is no cyclic multiplicity factor, since the departure from the ghost specifies the initial edge. Summation over residual configurations proves \eqref{sec6:del-int} and the asserted conditional law.

For the quartic density, with
\[
I_g(\mu) = \int_0^\infty \ee^{-gt^2-\mu t}\,\dd t,
\]
one has
\[
f_\mu(t+s)
= \ee^{-gs^2-\mu s} \frac{I_g(\mu+2gs)}{I_g(\mu)}\,f_{\mu+2gs}(t)
= \overline{F}_\mu(s) f_{\mu+2gs}(t).
\]
This proves \eqref{sec6:quartic-res}. In particular the mass increment at $v$ is $2gs_\gamma(v)$. The factors $\overline{F}_\mu(s_\gamma(v))$ remain in the intensity through \eqref{sec6:Z-rel}.

We next prove \eqref{sec6:ang-harm}. Integrate out the marks and capacities. One may first use labeled unoriented edge copies, assigning to a family of $m_e$ copies of an unoriented edge the factor $J_e^{m_e}/m_e!$, and then sum over their orientations. The binomial count of orientations recovers the directed expansion.

Erase the matching at $v$ and retain the unoriented matchings at the other physical vertices. The resulting strings have endpoints at $v$ or at $\mathfrak{g}$, or are closed. A ghost trajectory visiting $v$ contributes exactly two strings from $v$ to $\mathfrak{g}$, independently of the number of its visits to $v$. Its intervening portions have both endpoints at $v$. Thus the number of strings from $v$ to the ghost is $2L_v$.

Each string with both endpoints at $v$ contributes one incoming and one outgoing half-edge there. The orientations of the other strings and cycles contribute common factors to the partition function and to the charged angular integrals. For the $2L_v$ strings joining $v$ to the ghost, the numbers of admissible orientations for the source-free integral and the integrals with charges $2$ and $4$ at $v$ are, respectively,
\[
\binom{2L_v}{L_v}, \qquad \binom{2L_v}{L_v+1}, \qquad \binom{2L_v}{L_v+2}.
\]
The total number of half-edges at $v$ is unchanged. Its radial integral is therefore the same in the three expressions. Summing the matching at $v$ in the source-free integral restores its full radial weight. Taking the two binomial ratios proves \eqref{sec6:ang-harm}.

In particular,
\begin{equation}\label{sec6:Lv-bounds}
\frac{1}{2}\Prob_s^+(L_v\ge 1) \le \mathsf{H}_2(s,v),
\qquad
\mathsf{H}_4(s,v) \le \Prob_s^+(L_v\ge 2).
\end{equation}
These are identities and inequalities for angular harmonics. To compare them with the physical harmonics, condition on $t_v$ and the neighboring spins. The conditional angular density gives
\[
\left|\E_s^+\!\left[\ee^{2\ii\theta_v} \mid t_v,(\phi_y)_{y\ne v}\right]\right|
= \frac{I_2(\sqrt{t_v}|\mathcal{H}_v|)}{I_0(\sqrt{t_v}|\mathcal{H}_v|)}
\le \frac{1}{8} t_v |\mathcal{H}_v|^2.
\]
The last inequality follows term by term from the power series for the Bessel functions. Hence the contribution from $t_v\le \epsilon$ is at most $C\epsilon$, by \eqref{sec6:exp-unif}. On $t_v>\epsilon$, condition on all radii and use nonnegativity of the conditional angular harmonic to bound its contribution by $\epsilon^{-1} H_2(s,v)$. This proves \eqref{sec6:H2-comp}.
\end{proof}

We shall also use the open-trajectory version of \eqref{sec6:del-int}. Insert $\overline{\phi_a}\phi_b$ in the zero-field expansion. The two distinguished half-edges are matched at their respective vertices, producing an open trajectory from $a$ to $b$. The same counting as in \eqref{sec6:res-weight} and \eqref{sec6:fall-fact} gives
\begin{equation}\label{sec6:open-traj}
G_\Lambda^0(a,b)
= \sum_{\gamma:a\to b} \left(\prod_{e\in\gamma} J_e\right)
\int_{\R_+^{|\gamma|+1}} \frac{Z^0(s_\gamma)}{Z^0(0)} \prod_{i=0}^{|\gamma|} \dd u_i.
\end{equation}
Here $|\gamma|$ is the number of edges of the walk, all visits including its endpoints carry marks, and
\[
G_\Lambda^0(a,b) = \left\langle \RePart(\phi_a\overline{\phi_b}) \right\rangle_0^0.
\]
When $a=b$ the two external half-edges are retained as distinct labels, and the walk of length zero is allowed. The left side is then $\langle t_a\rangle_0^0$.

\subsection{Positive magnetization and distinct ghost trajectories}\label{sec6:subsec-h4}

For the proof of \eqref{sec6:bridge-impl}, fix $\beta$ and suppose that
\begin{equation}\label{sec6:hyp-contra}
m = m_+(\beta) > 0,
\qquad
G_\beta^{\mathrm{free}}(0,x) \longrightarrow 0.
\end{equation}
Necessarily $\beta>0$, since at $\beta=0$ the spins are independent and the single-site pressure is differentiable at zero field.

We take a uniform field $h>0$ throughout this part of the proof. The finite-volume pressure $p_\Lambda(h) = |\Lambda|^{-1}\log Z_\Lambda(\beta,h)$ satisfies
\[
p_\Lambda'(h) \ge \frac{p_\Lambda(h)-p_\Lambda(0)}{h}.
\]
For each fixed $h>0$, passage to the thermodynamic limit gives
\[
\liminf_{\Lambda\uparrow\Z^d} \frac{1}{|\Lambda|} \sum_{x\in\Lambda} \langle X_x\rangle_h
\ge \frac{p(\beta,h)-p(\beta,0)}{h}
\ge m.
\]
In particular, for every $0<h\le 1$, every sufficiently large box, with the threshold allowed to depend on $h$, satisfies
\begin{equation}\label{sec6:avg-mag}
\frac{1}{|\Lambda|} \sum_{x\in\Lambda} \langle X_x\rangle_h \ge \frac{m}{2}.
\end{equation}

\begin{lemma}\label{lem:phi4-h4}
Under \eqref{sec6:hyp-contra} there exists $c_*>0$, independent of $0<h\le 1$, such that every sufficiently large free box satisfying \eqref{sec6:avg-mag} has
\begin{equation}\label{sec6:Lv2-density}
\frac{1}{|\Lambda|} \sum_{v\in\Lambda} \Prob^+(L_v\ge 2) \ge c_*.
\end{equation}
\end{lemma}

\noindent\emph{Proof strategy.}
On large cubes $B$ inside $\Lambda$, the transverse comparison~\eqref{sec6:transverse} and free-boundary decay suppress $\langle C^2\rangle_h$ and $\langle A^2C^2\rangle_h$, forcing a positive density of translates to satisfy $\langle\RePart M_{B+v}^4\rangle_h\ge c$ and hence to contain a quadruple with bounded-below angular correlation $\E C_q(t)\ge c_1$.
Conditioning on a uniformly bounded radial window $\mathcal{A}$ via radial positive association and transporting the four charges to the center $v$ by an injective flow shift yields $\mathsf{H}_4(0,v)\ge c_4$ and thus $\Prob^+(L_v\ge 2)\ge c_4$ on a positive density of vertices.

\begin{proof}
Let $B$ be a cube with a distinguished center, and write
\[
M_B = \frac{1}{|B|}\sum_{y\in B}\phi_y = A + \ii C.
\]
For every translate contained in $\Lambda$, \Cref{lem:phi4-ineq} and free-volume monotonicity give
\begin{equation}\label{sec6:C2-bound}
\langle C^2\rangle_h
\le \frac{1}{2|B|^2}\sum_{y,z\in B} G_\beta^{\mathrm{free}}(y,z) = o(1)
\end{equation}
as the side of $B$ tends to infinity. The estimate is uniform in the field, the enclosing box, and the translate. The last assertion follows by separating pairs at bounded distance and using the decay in \eqref{sec6:hyp-contra}.

The uniform sixth moment bound and Cauchy--Schwarz imply
\[
\langle A^2 C^2\rangle_h
\le \langle A^4 C^2\rangle_h^{1/2}\langle C^2\rangle_h^{1/2} = o(1).
\]
Consequently
\begin{equation}\label{sec6:ReMB4}
\langle \RePart M_B^4\rangle_h
= \langle A^4 - 6A^2 C^2 + C^4\rangle_h
\ge \langle A\rangle_h^4 - o(1).
\end{equation}

Average over the centers of all translates of $B$ contained in $\Lambda$. For fixed $B$, the difference between the average of $\langle A\rangle_h$ over these translates and the spatial average in \eqref{sec6:avg-mag} tends to zero as $\Lambda$ increases, by the uniform first moment bound. Choose $B$ sufficiently large and then keep it fixed. Jensen's inequality and \eqref{sec6:ReMB4} yield a strictly positive lower bound on the average fourth harmonic. Its absolute value on each translate is uniformly bounded by the fourth moment estimate. There are therefore constants $c,\alpha>0$ such that at least $\alpha|\Lambda|$ centers $v$ satisfy
\[
\langle \RePart M_{B+v}^4\rangle_h \ge c.
\]

Fix such a translate and suppress the translation in the notation. Expansion of the fourth power gives vertices $y_1,\dots,y_4\in B$, with repetitions allowed, for which
\[
\left\langle \RePart \prod_{i=1}^4 \phi_{y_i} \right\rangle_h \ge c.
\]
Let $q = \sum_{i=1}^4 \delta_{y_i}$ and
\[
C_q(t) = \langle \cos(q\cdot\theta) \rangle_{\mathrm{ang},t}.
\]
The angular inequalities give $0\le C_q(t)\le 1$. By the uniform eighth moment bound,
\[
c
\le \E\!\left[\prod_{i=1}^4 \sqrt{t_{y_i}}\,C_q(t)\right]
\le \left(\E\prod_{i=1}^4 t_{y_i}\right)^{1/2} \left(\E C_q(t)\right)^{1/2}.
\]
It follows that $\E C_q(t)\ge c_1 > 0$.

We transfer the four charges to $v$ using paths in $B$. Choose $r_->0$ with $\nu([r_-^2,\infty))>0$. The angular partition function is nondecreasing in every radius, so the radial marginal stochastically dominates the product prior on increasing events. Radial positive association and monotonicity of $C_q$ imply
\[
\E\!\left[C_q(t)\,\1_{\{\sqrt{t_z}\ge r_-\ \forall z\in B\}}\right]
\ge c_1\,\nu([r_-^2,\infty))^{|B|}.
\]
Choose $r_+<\infty$ sufficiently large, using \eqref{sec6:exp-unif}, to obtain
\begin{equation}\label{sec6:good-radii}
\E[C_q(t)\1_{\mathcal{A}}] \ge c_2 > 0,
\qquad
\mathcal{A} = \{r_- \le \sqrt{t_z} \le r_+\ \forall z\in B\}.
\end{equation}

For fixed radii in $\mathcal{A}$, choose directed paths from each $y_i$ to $v$. Write $b_e$ for the number of uses of the directed edge $e$ in this collection of paths. Both $\sum_e b_e$ and the number of involved edges are bounded in terms of $B$. The corresponding angular expansion weights
\[
j_e = \frac{\beta}{2}\sqrt{t_x t_y}
\]
lie between two strictly positive constants depending only on $B,\beta,r_-,r_+$.

In the charged expansion for $C_q(t)$, the directed occupation numbers have divergence $-q$ at the physical vertices. If $w(n) = \prod_e j_e^{n_e}/n_e!$ denotes the angular weight, removal of a single directed copy gives
\[
\frac{1}{Z_{\mathrm{ang}}(t)} \sum_{\Div n = -q} n_e w(n)
= j_e C_{q+\partial e}(t) \le j_e,
\]
where $\partial e$ is the divergence of one copy of $e$, restricted to physical vertices. Thus the total normalized charged weight on which any of the finitely many transport edges has occupation exceeding $K$ is at most $C_B/K$.

On the remaining configurations send $n$ to $n+b$. This map is injective, and its image has divergence $-4\delta_v$. Its weight ratio satisfies
\[
\frac{w(n+b)}{w(n)}
= \prod_{e:\,b_e>0} j_e^{b_e}\frac{n_e!}{(n_e+b_e)!}
\ge c_3(K,B,\beta,r_-,r_+) > 0.
\]
Choosing $K$ sufficiently large in \eqref{sec6:good-radii} and integrating over $\mathcal{A}$ proves
\[
\mathsf{H}_4(0,v) \ge c_4 > 0.
\]
The choices are uniform over the finitely many possible charge locations and transport paths. Inequality \eqref{sec6:Lv-bounds}, followed by averaging over the positive density of centers, proves \eqref{sec6:Lv2-density}.
\end{proof}

\subsection{The cost of a trajectory segment}\label{sec6:subsec-seg}

For the fixed finite-volume model define
\begin{equation}\label{sec6:FD-def}
F(s) = \log Z^+(s) - \log Z^0(s),
\qquad
D(s) = F(0) - F(s).
\end{equation}
The factors in \eqref{sec6:Z-rel} cancel in $F$. For the quartic potential, \eqref{sec6:quartic-res} gives
\begin{equation}\label{sec6:quartic-Fderiv}
\partial_{s_v} F(s)
= -2g\bigl(\langle t_v\rangle_s^+ - \langle t_v\rangle_s^0\bigr) \le 0.
\end{equation}
For general log-concave $f$, consider
\[
F(s) = \int_0^1 \sum_x h_x \langle X_x\rangle_{s,\lambda h}\,\dd\lambda.
\]
\Cref{lem:phi4-ineq} proves the same monotonicity. Hence, for admissible vectors,
\begin{equation}\label{sec6:D-mono}
0 \le D(s) \le D(s')
\qquad\text{whenever } 0\le s\le s'.
\end{equation}

We now choose, for every sufficiently large integer $n$,
\begin{equation}\label{sec6:hn-choice}
h = h_n = n^{-2},
\end{equation}
and subsequently choose a free box sufficiently large for \eqref{sec6:avg-mag} and \Cref{lem:phi4-h4}. All estimates below are uniform over these choices. More generally, any sequence $h_n>0$ with $nh_n\to 0$ would suffice.

For a complete ghost trajectory
\[
\gamma = (\mathfrak{g},z_1,\dots,z_\ell,\mathfrak{g})
\]
consider its segments of $n$ consecutive physical visits with a physical predecessor and a physical successor. Define the finite measure
\begin{equation}\label{sec6:Mn-def}
\mathcal{M}_n[Q]
= \frac{1}{|\Lambda|}\E^+ \sum_{\gamma\in\mathcal{T}} \sum_{j=2}^{\ell(\gamma)-n} Q(\omega,\gamma,j),
\end{equation}
where $\mathcal{T}$ is the collection of complete ghost trajectories and an empty sum is zero. For a distinguished segment write
\[
x_i = z_{j+i-1},
\qquad
u_i = u_{j+i-1}(\gamma),
\qquad 1\le i\le n.
\]
Put
\[
s_r(v) = \sum_{i=1}^r u_i \1_{\{x_i=v\}},
\qquad
D_r = D(s_r),
\qquad 0\le r\le n,
\]
and let $\widehat{s} = s_\gamma$ be the deletion vector of the entire distinguished ghost trajectory. Almost surely these vectors are admissible and
\[
0 = s_0 \le s_1 \le \cdots \le s_n \le \widehat{s}.
\]
Admissibility follows from the simplex representation, since equality with a finite upper support endpoint has zero measure.

\begin{lemma}\label{lem:phi4-seg}
There are constants $C<\infty$ and $c>0$, independent of $n,h_n,\Lambda$, such that
\begin{equation}\label{sec6:Mn-log}
\mathcal{M}_n[1] \le C,
\qquad
\mathcal{M}_n[D_n] \le C\bigl(1+\log(n+1)\bigr),
\end{equation}
and, for every $1\le i\le n$,
\begin{equation}\label{sec6:Mn-H2}
\mathcal{M}_n[H_2(\widehat{s},x_i)] \ge c.
\end{equation}
If $k_v$ and $T_v$ denote the original occupation number and capacity, respectively, then
\begin{equation}\label{sec6:Mn-tails}
\begin{aligned}
\mathcal{M}_n[\1_{\{k_{x_i}>K\}}] &\le C/K,\\
\mathcal{M}_n[\1_{\{u_i<\eta\}}] &\le C\eta,\\
\lim_{T_0\to\infty} \sup_{n,i} \mathcal{M}_n[\1_{\{T_{x_i}>T_0\}}] &= 0.
\end{aligned}
\end{equation}
\end{lemma}

\noindent\emph{Proof strategy.}
The uniform degree, mark, and capacity tail estimates~\eqref{sec6:Mn-tails} follow from single-edge factorial moment deletion, the conditional simplex-mark bound, and log-convexity of the radial moments $M_k$.
Deleting the $n$ matched visits of a segment together with its $n+1$ connecting directed edges---while retaining the two exterior half-edge labels at its physical predecessor $y$ and successor $w$ (including the coincident case $y=w$, which produces the insertion $t_y$)---leaves a residual two-point insertion whose $\ee^{D_n}$-reweighted intensity is controlled by the free open-trajectory expansion~\eqref{sec6:open-traj} over the $(n+1)^d$ reachable endpoints, yielding~\eqref{sec6:Mn-log} via Jensen's inequality.
Finally, choosing $h_n=n^{-2}$ ensures that boundary losses $O(nh_n)$ vanish against the positive density of doubly visited sites from \Cref{lem:phi4-h4}, and complete-trajectory deletion together with~\eqref{sec6:H2-comp} establishes~\eqref{sec6:Mn-H2}.

\begin{proof}
For a directed edge $e=(x,y)$, removal of $r$ ordered copies gives the factorial moment identity
\[
\E^+(n_e)_r = J_e^r \left\langle (\phi_x\overline{\phi_y})^r \right\rangle_0^+,
\]
with the ghost spin interpreted as $1$. The right side is real and nonnegative by the expansion. Applying \eqref{sec6:exp-unif} for $r=1,2$, and summing over the at most $2d+1$ directed edges leaving a physical vertex, gives
\begin{equation}\label{sec6:kv2}
\sup_{\Lambda,v} \E^+ k_v^2 \le C.
\end{equation}

For fixed $i$, the map from a distinguished segment to its $i$-th visit is injective within a given configuration. The trajectory and the position of that visit determine the segment. Each vertex $v$ can therefore contribute at most $k_v$ terms. This proves $\mathcal{M}_n[1]\le C$, as well as
\[
\mathcal{M}_n[\1_{\{k_{x_i}>K\}}]
\le \frac{1}{|\Lambda|} \sum_v \E^+[k_v\1_{\{k_v>K\}}]
\le C/K.
\]

Given $k,T$, a specified mark satisfies
\[
\Prob(u<\eta \mid k,T) = 1 - (1-\eta/T)_+^k \le k\eta/T
\]
for $k\ge 1$. Integration against the conditional capacity law gives
\[
\Prob(u<\eta \mid k)
\le k\eta\,\frac{M_{k-1}}{M_k}
\le \frac{k\eta}{M_1}.
\]
The last inequality follows from log-convexity of the moment sequence and $M_0=1$. The visit count and \eqref{sec6:kv2} now give
\[
\mathcal{M}_n[\1_{\{u_i<\eta\}}]
\le \frac{\eta}{M_1|\Lambda|} \sum_v \E^+ k_v^2
\le C\eta.
\]
Likewise,
\begin{equation}\label{sec6:T-tail}
\mathcal{M}_n[\1_{\{T_{x_i}>T_0\}}]
\le \frac{C}{K}
+ C \max_{1\le k\le K} \frac{\displaystyle\int_{T_0}^\infty t^k\,\nu(\dd t)}{M_k}.
\end{equation}
First increasing $K$ and then $T_0$ proves \eqref{sec6:Mn-tails}. In these estimates the choice of the segment depends only on the underlying trajectory and its position, so the conditional mark and capacity laws are unaffected.

We next prove the logarithmic bound. Fix the successive vertices $x_1,\dots,x_n$ of the segment, its physical predecessor $y$, and its physical successor $w$. Remove the selected visits and the edges
\[
(y,x_1), (x_1,x_2), \dots, (x_{n-1},x_n), (x_n,w),
\]
retaining the exterior matched half-edges at $y,w$ as distinguished labels. At the visited vertices \eqref{sec6:res-weight} gives precisely the priors $\widetilde{\nu}_{s_n(v)}$. Formula \eqref{sec6:fall-fact} supplies the product of the removed directed weights.

The exterior labels constitute an insertion of $\phi_y\overline{\phi_w}$. The original segment belonged to a ghost trajectory, which imposes a connectivity restriction on these labels in the residual configuration. Dropping this restriction increases the sum of the nonnegative weights. The total residual weight is consequently bounded above by
\[
Z^+(s_n)\left\langle \phi_y\overline{\phi_w} \right\rangle_{s_n}^+.
\]
The two labels remain distinct even when $y=w$, in which case the insertion is $t_y$. The same counting applies when either exterior vertex occurs among the segment visits. \Cref{lem:phi4-ineq} bounds the absolute value of the normalized insertion uniformly.

By definition of $D$,
\begin{equation}\label{sec6:eD-ratio}
\ee^{D(s_n)} \frac{Z^+(s_n)}{Z^+(0)} = \frac{Z^0(s_n)}{Z^0(0)}.
\end{equation}
The sums over $y\sim x_1$ and $w\sim x_n$, including their directed weights, are uniformly bounded. For $a=x_1$ and $b=x_n$, the remaining sum over the segment walks and their marks is a subseries of \eqref{sec6:open-traj}. We thus obtain
\begin{equation}\label{sec6:Mn-eD}
\begin{aligned}
\mathcal{M}_n[\ee^{D_n}]
&\le \frac{C}{|\Lambda|} \sum_{a\in\Lambda} \sum_{\substack{b\in\Lambda\\|a-b|_1\le n}} G_\Lambda^0(a,b)\\
&\le C'(n+1)^d.
\end{aligned}
\end{equation}
The last inequality uses only the uniform second moment bound.

Writing $b_n = \mathcal{M}_n[1]$, Jensen's inequality for $\mathcal{M}_n/b_n$ gives, when $b_n>0$,
\[
\mathcal{M}_n[D_n] \le b_n \log\frac{C'(n+1)^d}{b_n}.
\]
Since $b_n\le C$ and $-b\log b$ is bounded above on bounded intervals, this proves \eqref{sec6:Mn-log}. The assertion is immediate when $b_n=0$.

It remains to prove \eqref{sec6:Mn-H2}. Let $B_i$ denote the event that a ghost trajectory distinct from the distinguished one visits $x_i$. Every vertex visited by at least two distinct ghost trajectories contributes at least two visits having this property.

Each ghost trajectory has exactly one departure from the ghost. Hence
\begin{equation}\label{sec6:ET-bound}
\E^+|\mathcal{T}|
= \sum_x \E^+ n_{\mathfrak{g}x}
= \frac{h}{2}\sum_x \langle X_x\rangle_h
\le C h |\Lambda|.
\end{equation}
For a fixed position $i$ in an admissible segment, a trajectory with $\ell$ physical visits loses at most $n+1$ of its visits when one requires a physical predecessor and successor. Indeed, the possible starting indices are $2,\dots,\ell-n$, giving $(\ell-n-1)_+$ admissible visits at position $i$. \Cref{lem:phi4-h4} and \eqref{sec6:ET-bound} therefore yield
\begin{equation}\label{sec6:Mn-Bi}
\mathcal{M}_n[\1_{B_i}] \ge 2c_* - C(n+1)h.
\end{equation}

Apply the complete-trajectory deletion formula to the distinguished trajectory, retaining its marks and the position of the segment. In the residual model, $B_i$ is the event that at least one ghost trajectory visits $x_i$. By \eqref{sec6:Lv-bounds},
\begin{equation}\label{sec6:Mn-H2-ang}
\begin{aligned}
\mathcal{M}_n[\1_{B_i}]
&= \mathcal{M}_n\!\left[\Prob_{\widehat{s}}^+(L_{x_i}\ge 1)\right]\\
&\le 2\mathcal{M}_n[\mathsf{H}_2(\widehat{s},x_i)].
\end{aligned}
\end{equation}
Our choice \eqref{sec6:hn-choice} makes the loss in \eqref{sec6:Mn-Bi} tend to zero. Combining \eqref{sec6:Mn-Bi}, \eqref{sec6:Mn-H2-ang}, and \eqref{sec6:H2-comp} gives a constant $c_5>0$ such that
\[
c_5 \le C\epsilon\,\mathcal{M}_n[1] + \epsilon^{-1}\mathcal{M}_n[H_2(\widehat{s},x_i)].
\]
Choose $\epsilon>0$ sufficiently small, independently of $n$ and $i$. This proves \eqref{sec6:Mn-H2}.
\end{proof}

\subsection{A uniform local positive cost}\label{sec6:subsec-cost}

The next lemma converts a positive second harmonic at two separated vertices into a strictly positive cost for simultaneous deletion along a connecting path. Its uniformity with respect to the residual environment is essential.

\begin{lemma}[Local positive cost]\label{lem:phi4-cost}
Fix $\beta>0$ and suppose that $G_\beta^{\mathrm{free}}(0,x)\to 0$. For every $a>0$ there exists $R\ge 1$ with the following property. For every $L<\infty$, $T<\infty$, and $\eta>0$, there exists $\delta>0$ such that the assertion below holds in every finite free box with physical coupling $\beta$ and fields $0\le h_x\le 1$.

Let $P=(v_0,\dots,v_\ell)$ be a simple nearest-neighbor path with $1\le\ell\le L$ and $|v_0-v_\ell|\ge R$. Let $s,s'$ be admissible vectors satisfying $s'\ge s$ on the entire box and
\begin{equation}\label{sec6:loc-hyp}
\begin{gathered}
s(v)\le T,
\qquad
s'(v)-s(v)\ge \eta \quad (v\in P),\\
H_2(s,v_0)\ge a,
\qquad
H_2(s,v_\ell)\ge a.
\end{gathered}
\end{equation}
Then
\begin{equation}\label{sec6:loc-concl}
D(s') - D(s) \ge \delta.
\end{equation}
\end{lemma}

\noindent\emph{Proof strategy.}
Assuming for contradiction that a sequence of bounded-length paths has vanishing deletion cost $\Delta_j \to 0$, we isolate the pinned-path cavity functions $A_j^b(t)$ ($b\in\{+,0\}$) and establish uniform two-sided exponential estimates that yield locally uniform entire limits $A^b$ on $\C^P$.
Vanishing cost forces the integrals of $A^+$ and $A^0$ to coincide under independent radial perturbations along $P$; multivariate Laplace uniqueness (in the quartic case) and a strict one-coordinate likelihood-ratio comparison for analytic monotone ratios (in the general log-concave case) then force $A^+\equiv A^0$ on $[0,\infty)^P$.
Perturbing individual edge couplings along $P$ at fixed radii transfers this equality to the endpoint angular second-harmonic difference $C_j^+(t)-C_j^0(t)\to 0$, contradicting the uniform separation of $G_2^+$ and $G_2^0$ at distance $R$.

\begin{proof}
By \eqref{sec6:G2-lower}, monotonicity in the residual priors, and free-volume monotonicity,
\[
G_2^+(s;v_0,v_\ell) \ge a^2,
\qquad
G_2^0(s;v_0,v_\ell) \le G_{2,\beta}^{\mathrm{free}}(v_0,v_\ell).
\]
In view of \eqref{sec6:G2-decay}, we can choose $R\ge 1$ depending only on $a,\beta,\nu,d$ so that
\begin{equation}\label{sec6:G2-sep}
G_2^+(s;v_0,v_\ell) - G_2^0(s;v_0,v_\ell) \ge a^2/2.
\end{equation}
In particular, this choice precedes the choices of $L,T,\eta$.

Fix $L,T,\eta$, and suppose that the conclusion fails. There is a sequence of boxes, fields, paths, and admissible pairs $s_j,s'_j$ satisfying the hypotheses for which
\begin{equation}\label{sec6:Delta-zero}
\Delta_j = D(s'_j) - D(s_j) \longrightarrow 0.
\end{equation}
Passing to a subsequence and identifying the paths by translation, we may fix the path, including the adjacency relations among all its vertices. We may also suppose that
\[
s_j(v) \longrightarrow \sigma_v \in [0,T],
\qquad v\in P.
\]
We use $P$ for its vertex set as well as for the ordered path, and write $O_j = \Lambda_j\setminus P$.

\medskip
\noindent\emph{Cavity functions.}
Use normalized residual priors throughout this part of the proof. For $t=(t_v)_{v\in P}\in[0,\infty)^P$, let $Z_{j,\mathrm{pin}}^b(t)$ be the partition function obtained by fixing the squared radii on $P$ at $t$, integrating their angles, and omitting their single-site radial priors. The exterior priors remain $\nu_{s_j(x)}$. Let $Z_{j,O}^b$ be the partition function after removing the path vertices and all edges incident to them. Define
\begin{equation}\label{sec6:cavity-def}
\begin{aligned}
\pi_j &= \bigotimes_{v\in P} \nu_{s_j(v)},\\
W_j^b(t) &= \frac{Z_{j,\mathrm{pin}}^b(t)}{Z_{j,O}^b},\\
A_j^b(t) &= \frac{W_j^b(t)}{\displaystyle\int W_j^b(u)\,\pi_j(\dd u)},
\qquad b\in\{+,0\}.
\end{aligned}
\end{equation}
The marginal law of the squared radii on $P$ is $A_j^b(t)\pi_j(\dd t)$.

Each $W_j^b$ is an entire power series in the variables $t_v$ with nonnegative coefficients and constant term $1$. Indeed, after angular integration at a pinned vertex the total number of incident half-edges is even, and the radial factor is $t_v^{k_v}$. All coefficients are nonnegative by the flow expansion. For every finite positive vector of radii the series converges absolutely by \eqref{eq:phi4-exp-mom}. Nonnegativity of the coefficients then gives absolute convergence on every complex polydisc.

We establish bounds uniform in the entire exterior environment. Let $B_j\subset O_j$ consist of the exterior neighbors of $P$. Then $|B_j|\le 2d(L+1)$. The absolute value of the interaction added to the exterior Hamiltonian upon adjoining the pinned path is at most
\[
C_L\left(1 + \sum_{v\in P} t_v\right) + C_L\sum_{u\in B_j}|\phi_u|^2.
\]
This follows by bounding each mixed edge term by a constant times the sum of the two squared radii, and each pinned field term by a constant times $1+t_v$. Consequently
\[
W_j^b(t)
\le \ee^{C_L(1+\sum_{v\in P}t_v)}
\left\langle \ee^{C_L\sum_{u\in B_j}|\phi_u|^2} \right\rangle_{j,O}^b.
\]
For nonempty $B_j$, H\"older's inequality and \eqref{sec6:exp-unif} give
\[
\left\langle \ee^{C_L\sum_{u\in B_j}|\phi_u|^2} \right\rangle_{j,O}^b
\le \prod_{u\in B_j} \left\langle \ee^{C_L|B_j|\,|\phi_u|^2} \right\rangle_{j,O}^{b\,1/|B_j|}
\le C'_L.
\]
The same bound holds when $B_j$ is empty. The constant term of the power series gives $W_j^b(t)\ge 1$ on the positive orthant. Integrating the upper bound against $\pi_j$, and using the stochastic domination of all residual priors by $\nu$, yields
\[
1 \le \int W_j^b\,\dd\pi_j \le C''_L.
\]
We have proved the two-sided estimate
\begin{equation}\label{sec6:Aj-bounds}
c_L \le A_j^b(t) \le C_L \exp\left\{C_L\sum_{v\in P} t_v\right\},
\qquad t\in[0,\infty)^P.
\end{equation}
Here and below $c_L>0$ and $C_L<\infty$ may depend on the fixed model parameters. They are independent of the box, the position of the path, its distance from the boundary, the exterior residual priors, and the fields in the prescribed range.

The nonnegative coefficients further imply
\[
|A_j^b(z)| \le A_j^b(|z|) \le C_L \exp\left\{C_L\sum_{v\in P} |z_v|\right\},
\qquad z\in\C^P.
\]
The compactness theorem for locally bounded families of holomorphic functions therefore permits a common subsequence along which
\begin{equation}\label{sec6:Aj-conv}
A_j^b \longrightarrow A^b
\quad\text{locally uniformly on }\C^P,
\qquad b\in\{+,0\}.
\end{equation}
The limiting functions are entire and satisfy \eqref{sec6:Aj-bounds} on the positive orthant. In particular their values at the origin are strictly positive.

We shall prove
\begin{equation}\label{sec6:A-eq}
A^+(t) = A^0(t)
\qquad\text{for every } t\in[0,\infty)^P.
\end{equation}
We first give the proof for the quartic potential, for which independent mass perturbations yield a multivariate Laplace transform.

\medskip
\noindent\emph{Independent mass increments for the quartic potential.}
For
\[
q\in[0,2g\eta]^P
\]
increase $s_j(v)$ by $q_v/(2g)$ at the path vertices, leaving all other coordinates unchanged. The resulting vector lies between $s_j$ and $s'_j$. Formula \eqref{sec6:quartic-res} shows that the perturbation multiplies the radial weight by $\ee^{-q\cdot t}$ up to constants independent of the field. By \eqref{sec6:D-mono},
\begin{equation}\label{sec6:laplace-ineq}
0 \le \log \frac{\displaystyle\int \ee^{-q\cdot t} A_j^0(t)\,\pi_j(\dd t)}
{\displaystyle\int \ee^{-q\cdot t} A_j^+(t)\,\pi_j(\dd t)}
\le \Delta_j.
\end{equation}
The measures $\pi_j$ converge to
\[
\pi_\infty = \bigotimes_{v\in P} \nu_{\sigma_v}.
\]
For both fields their densities multiplied by $A_j^b$ are bounded by
\[
C\exp\left\{-g\sum_{v\in P} t_v^2 + C\sum_{v\in P} t_v\right\}.
\]
This is an integrable majorant after multiplication by any fixed polynomial or exponential of a linear function. Passage to the limit in \eqref{sec6:laplace-ineq} gives
\begin{equation}\label{sec6:laplace-zero}
\int \ee^{-q\cdot t}\,[A^+(t)-A^0(t)]\,\pi_\infty(\dd t) = 0
\qquad (q\in[0,2g\eta]^P).
\end{equation}

The signed measure
\[
\dd\zeta(t) = [A^+(t)-A^0(t)]\,\pi_\infty(\dd t)
\]
has a Laplace transform extending to an entire function of $|P|$ complex variables. Equation \eqref{sec6:laplace-zero} gives its vanishing on a real cube with nonempty interior. Successive applications of the one-variable identity theorem show that the transform vanishes identically. Its restriction to purely imaginary arguments is the Fourier transform of $\zeta$, so $\zeta=0$. Every factor of $\pi_\infty$ has strictly positive density on the positive half-line. Continuity now proves \eqref{sec6:A-eq}, including all boundary points of the orthant.

\medskip
\noindent\emph{Independent translations for general log-concave densities.}
Let
\[
b_\nu = \sup\supp\nu \in (0,\infty].
\]
If $b_\nu<\infty$, admissibility of $s'_j$ and \eqref{sec6:loc-hyp} imply $\sigma_v\le b_\nu-\eta$. Put $r=\eta/2$. For each $\epsilon\in\{0,1\}^P$ define
\[
\pi_j^\epsilon = \bigotimes_{v\in P} \nu_{s_j(v)+r\epsilon_v},
\qquad
\pi_\infty^\epsilon = \bigotimes_{v\in P} \nu_{\sigma_v+r\epsilon_v}.
\]
All limiting priors are well defined and have nondegenerate interval supports.

We describe the required convergence of the priors. If $s_j\to s$ and $\overline{F}(s)>0$, translation continuity in $L^1(\R)$, applied to $f$ extended by zero, gives
\[
\int_0^\infty \left|\frac{f(t+s_j)}{\overline{F}(s_j)} - \frac{f(t+s)}{\overline{F}(s)}\right|\dd t \longrightarrow 0.
\]
For each $A>0$ the same assertion holds after multiplication by $\ee^{At}$. Indeed, on a bounded interval it follows from the preceding convergence, and the tails are uniformly controlled by the exponential moment of order $2A$ and stochastic domination by $\nu$. Finite products consequently converge in total variation with any fixed exponential weight $\ee^{A\sum t_v}$.

Each vector of the indicated independent translations lies between $s_j$ and $s'_j$. By \eqref{sec6:D-mono}, \eqref{sec6:Delta-zero}, and the normalization in \eqref{sec6:cavity-def},
\[
0 \le \log\frac{\displaystyle\int A_j^0\,\dd\pi_j^\epsilon}{\displaystyle\int A_j^+\,\dd\pi_j^\epsilon} \le \Delta_j.
\]
The weighted convergence of the priors and \eqref{sec6:Aj-bounds}--\eqref{sec6:Aj-conv} yield
\begin{equation}\label{sec6:trans-eq}
\int A^+\,\dd\pi_\infty^\epsilon = \int A^0\,\dd\pi_\infty^\epsilon
\qquad (\epsilon\in\{0,1\}^P).
\end{equation}

We prove a strict one-coordinate comparison. Fix a vertex $v$, and put $p_0,p_1$ equal to the densities of $\nu_{\sigma_v}$ and $\nu_{\sigma_v+r}$. By \eqref{sec6:lc-lr},
\begin{equation}\label{sec6:lr-p0p1}
p_0(t)p_1(u) - p_0(u)p_1(t) \ge 0
\qquad (t>u).
\end{equation}
The two probability densities are distinct. For finite $b_\nu$ their upper support endpoints differ. For unbounded support, equality would give
\[
f(t+\sigma_v+r) = c f(t+\sigma_v)
\quad\text{for almost every } t\ge 0
\]
with a constant $c = \overline{F}(\sigma_v+r)/\overline{F}(\sigma_v)>0$. Choosing $\tau\ge\sigma_v$ such that the interval $[\tau,\tau+r]\subset[\sigma_v,\infty)$ has positive $\nu$-mass $\int_\tau^{\tau+r} f(u)\,\dd u>0$, iterating this identity on the successive intervals $[\tau+kr,\tau+(k+1)r]$ ($k\ge 0$) yields $\int_{\tau+kr}^{\tau+(k+1)r} f(u)\,\dd u = c^k \int_\tau^{\tau+r} f(u)\,\dd u$, giving a divergent exponential moment $\int_0^\infty \ee^{au}f(u)\,\dd u = \infty$ whenever $\ee^{ar}c\ge 1$. Equivalently, log-concavity would force an affine logarithm on the remaining tail. Either conclusion contradicts \eqref{eq:phi4-exp-mom}.

Let $B^+(t),B^0(t)$ be obtained from $A^+,A^0$ by fixing some of the other coordinates and integrating the remaining ones against any of their indicated priors. These functions are entire, by \eqref{sec6:Aj-bounds} and the exponential moments, and strictly positive on $[0,\infty)$. The ratio
\[
R(t) = \frac{B^+(t)}{B^0(t)}
\]
is nondecreasing on this interval. To see this first for the approximating functions, pin the chosen coordinates, use the designated translated priors at the other vertices, and vary the radius at $v$. The positive-field to zero-field partition function ratio is nondecreasing in that radius by \Cref{lem:phi4-ineq}. The normalization factors in \eqref{sec6:cavity-def} are independent of $t$. Passing to the limit by \eqref{sec6:Aj-bounds}--\eqref{sec6:Aj-conv} and the weighted convergence of the priors proves the claim.

Suppose that
\[
\int B^+(t)p_i(t)\,\dd t = \int B^0(t)p_i(t)\,\dd t
\qquad (i=0,1).
\]
Cross-multiplication of the two corresponding ratios and symmetrization give
\begin{equation}\label{sec6:sym-int}
0 = \int_{t>u} [R(t)-R(u)]\,B^0(t)B^0(u)\,[p_0(t)p_1(u)-p_0(u)p_1(t)]\,\dd t\,\dd u.
\end{equation}
This formula also applies when translation moves a lower support endpoint and the two priors fail to be mutually absolutely continuous.

A nonconstant real analytic nondecreasing function on $(0,\infty)$ is strictly increasing. Indeed, equality at two distinct points would make it constant on the intervening interval and hence everywhere by analyticity. Since the two priors are distinct, the nonnegative bracket in \eqref{sec6:lr-p0p1} is strictly positive on a set of positive two-dimensional measure. Otherwise the two densities would be proportional almost everywhere, and normalization would make them equal. Thus \eqref{sec6:sym-int} forces $R$ to be constant. The integral identities force that constant to be $1$. We conclude that $B^+(t)=B^0(t)$ for all $t\ge 0$.

Apply this argument to the first coordinate in \eqref{sec6:trans-eq}, separately for every choice of the remaining binary translations. Equality persists when the first coordinate is fixed at any nonnegative value. Apply the same argument to the second coordinate, with the first fixed, and continue through the path. This proves \eqref{sec6:A-eq} for general log-concave $f$.

\medskip
\noindent\emph{Perturbation of individual edges at fixed radii.}
We now use \eqref{sec6:A-eq} in both cases. Define
\[
F_{j,\mathrm{pin}}(t) = \log \frac{Z_{j,\mathrm{pin}}^+(t)}{Z_{j,\mathrm{pin}}^0(t)}.
\]
The definitions give the exact identity
\[
F_{j,\mathrm{pin}}(t) - F_{j,\mathrm{pin}}(0)
= \log\frac{A_j^+(t)}{A_j^0(t)} - \log\frac{A_j^+(0)}{A_j^0(0)}.
\]
The uniform lower bound in \eqref{sec6:Aj-bounds} justifies both logarithms. By \eqref{sec6:Aj-conv}--\eqref{sec6:A-eq},
\begin{equation}\label{sec6:Fpin-zero}
F_{j,\mathrm{pin}}(t) - F_{j,\mathrm{pin}}(0) \longrightarrow 0
\qquad (t\in[0,\infty)^P).
\end{equation}

Fix a strictly positive vector $t$. For each of the $\ell$ successive path edges $e=\{v_{i-1},v_i\}$, its angular coupling is now the fixed positive number
\[
K_e = \beta\sqrt{t_{v_{i-1}} t_{v_i}}.
\]
Write $F_{j,t}(K-\alpha)$ for the positive-field to zero-field log partition function ratio after decreasing these couplings independently by amounts $0\le\alpha_e\le K_e$, keeping all other interactions unchanged.

The derivative of this log ratio with respect to any ferromagnetic edge coupling is the difference between the corresponding positive-field and zero-field correlations. It is nonnegative by \Cref{lem:phi4-ineq}. The log ratio is also nondecreasing in the nonnegative field. Setting all path radii to zero deletes their incident edges and their fields, leaving the exterior model. It follows that
\begin{equation}\label{sec6:Ft-sand}
F_{j,\mathrm{pin}}(0)
\le F_{j,t}(K-\alpha)
\le F_{j,t}(K) = F_{j,\mathrm{pin}}(t).
\end{equation}
This comparison includes the possible chords of the path and the edges joining it to the exterior, which can all be deleted in making the first comparison.

For $e=\{v_{i-1},v_i\}$, put
\[
c_e = \cos(\theta_{v_{i-1}} - \theta_{v_i}).
\]
Choose $0 < 2\lambda < \min_{e\in P} K_e$. For every $m\in\{0,1,2\}^\ell$ and either field,
\[
\left\langle \ee^{-\lambda\sum_e m_e c_e} \right\rangle_{j,t}^b
= \frac{Z_{j,t}^b(K-\lambda m)}{Z_{j,t}^b(K)}.
\]
By \eqref{sec6:Fpin-zero}--\eqref{sec6:Ft-sand} the logarithm of the ratio of the two expectations tends to zero. Both expectations lie between $\ee^{-2\lambda\ell}$ and $\ee^{2\lambda\ell}$, so their difference tends to zero.

Consider the finite difference
\[
Q_\lambda = \prod_{e\in P} \left(\frac{1-\ee^{-\lambda c_e}}{\lambda}\right)^2.
\]
Its expansion is a finite linear combination of the preceding exponentials. Hence
\[
\langle Q_\lambda \rangle_{j,t}^+ - \langle Q_\lambda \rangle_{j,t}^0 \longrightarrow 0.
\]
Since $|c_e|\le 1$, Taylor's formula gives
\[
\sup_\theta \left|Q_\lambda - \prod_{e\in P} c_e^2\right| \le C_L\lambda
\]
for sufficiently small $\lambda$. Taking first $j\to\infty$ and then $\lambda\downarrow 0$, we obtain
\begin{equation}\label{sec6:prod-ce2}
\left\langle \prod_{e\in P} c_e^2 \right\rangle_{j,t}^+
- \left\langle \prod_{e\in P} c_e^2 \right\rangle_{j,t}^0
\longrightarrow 0.
\end{equation}

The Fourier expansion
\[
\cos^2\alpha = \frac{1}{2} + \frac{1}{4}\ee^{2\ii\alpha} + \frac{1}{4}\ee^{-2\ii\alpha}
\]
has nonnegative coefficients. Choosing the same direction along all successive path edges gives the term
\[
2\cdot 4^{-\ell}\cos\bigl(2(\theta_{v_0}-\theta_{v_\ell})\bigr)
\]
in the expansion of $\prod_{e\in P} c_e^2$. Pairing conjugate Fourier terms expresses the whole product as a nonnegative linear combination of cosine characters. Each such character has nonnegative expectation difference between the two fields by \Cref{lem:phi4-ineq}. If
\[
C_j^b(t) = \left\langle \cos\bigl(2(\theta_{v_0}-\theta_{v_\ell})\bigr) \right\rangle_{j,t}^b,
\]
then
\begin{equation}\label{sec6:Cj-zero}
0 \le C_j^+(t) - C_j^0(t)
\le \frac{4^\ell}{2}
\left(
\left\langle \prod_{e\in P} c_e^2 \right\rangle_{j,t}^+
- \left\langle \prod_{e\in P} c_e^2 \right\rangle_{j,t}^0
\right)
\longrightarrow 0.
\end{equation}

Finally we restore the path radii. Their two marginal distributions have different densities relative to $\pi_j$, and both must be retained. With $G_{2,j}^b = G_2^b(s_j;v_0,v_\ell)$, we have
\begin{equation}\label{sec6:G2-diff}
\begin{aligned}
G_{2,j}^+ - G_{2,j}^0
={}& \int t_{v_0} t_{v_\ell} A_j^+(t)\,[C_j^+(t)-C_j^0(t)]\,\pi_j(\dd t)\\
&+ \int t_{v_0} t_{v_\ell}\,[A_j^+(t)-A_j^0(t)]\,C_j^0(t)\,\pi_j(\dd t).
\end{aligned}
\end{equation}
The integrands are bounded in absolute value by
\[
C_L t_{v_0} t_{v_\ell} \exp\left\{C_L\sum_{v\in P} t_v\right\}.
\]
The weighted total variation convergence proved above allows replacement of $\pi_j$ by $\pi_\infty$ with error tending to zero. The limiting priors are absolutely continuous, so the strictly positive orthant has full measure. Dominated convergence, \eqref{sec6:Cj-zero}, and \eqref{sec6:Aj-conv}--\eqref{sec6:A-eq} show that both terms in \eqref{sec6:G2-diff} tend to zero. This contradicts \eqref{sec6:G2-sep} and proves \eqref{sec6:loc-concl}.
\end{proof}

\subsection{Positive density of blocks of positive cost}\label{sec6:subsec-bridge}

\begin{proposition}\label{prop:phi4-bridge}
Under the hypotheses of \Cref{thm:D}, the implication \eqref{sec6:bridge-impl} holds. The proof of the implication is independent of the restriction $d\ge 3$.
\end{proposition}

\begin{proof}
Continue under assumption \eqref{sec6:hyp-contra}. By \Cref{lem:phi4-ineq}, $H_2(s,x)$ is nonnegative and uniformly bounded, say by $C_H$. \Cref{lem:phi4-seg} gives constants $a>0$, $K_0<\infty$, and $b_0>0$ such that for every segment position $i$,
\begin{equation}\label{sec6:good-pos}
\mathcal{M}_n\!\left[\1_{\{H_2(\widehat{s},x_i)\ge a,\ k_{x_i}\le K_0\}}\right] \ge b_0.
\end{equation}
Indeed, first choose $a$ so small that $a\mathcal{M}_n[1]$ is less than half the lower bound in \eqref{sec6:Mn-H2}. Then choose $K_0$ so large that the contribution from $k_{x_i}>K_0$, bounded by $C_H C/K_0$, is less than half the remaining lower bound. We call a position satisfying the event in \eqref{sec6:good-pos} \emph{good}.

Choose $R$ from \Cref{lem:phi4-cost} for this value of $a$. Let $I$ be any interval of $L$ consecutive segment positions and let $N_I$ be the number of good positions in $I$. Then
\[
\mathcal{M}_n[N_I] \ge b_0 L.
\]
If no two good positions in $I$ have vertices at distance at least $R$, all their vertices lie in a ball of radius $R$ about one of them. Each such vertex occurs at most $K_0$ times among the good positions. Thus
\[
N_I \le K_0 |B_R|
\]
on that event, where $B_R$ is a lattice ball of radius $R$. Since $N_I\le L$ everywhere, we obtain
\begin{equation}\label{sec6:sep-good}
\mathcal{M}_n\!\left[\1_{\{\text{two good positions in }I\text{ have distance at least }R\}}\right]
\ge b_0 - \frac{CK_0|B_R|}{L}.
\end{equation}
Choose $L$ sufficiently large that the right side is at least $b_0/2$, and keep $L$ fixed.

By \eqref{sec6:Mn-tails} and a union bound over these $L$ positions, we can choose $\eta>0$ sufficiently small and $T_0<\infty$ sufficiently large that
\[
\mathcal{M}_n\!\left[\1_{\{\exists i\in I:\ u_i<\eta\ \text{or}\ T_{x_i}>T_0\}}\right] \le b_0/4.
\]
It follows that each such interval has $\mathcal{M}_n$-measure at least $p_0 = b_0/4$ on which it contains two separated good positions, every mark in it is at least $\eta$, and every visited capacity in it is at most $T_0$.

Write $I=\{r+1,\dots,r+L\}$. On this event choose two separated good positions in chronological order and erase loops from the intervening walk. The resulting simple path $P=(v_0,\dots,v_\ell)$ has length at most $L$, and $|v_0-v_\ell|\ge R$. For every $v\in P$,
\[
s_r(v) \le T_v \le T_0,
\qquad
s_{r+L}(v) - s_r(v) \ge \eta.
\]
Moreover $s_r\le\widehat{s}$, so the monotonicity of the physical second harmonic gives
\[
H_2(s_r,v_0) \ge H_2(\widehat{s},v_0) \ge a,
\qquad
H_2(s_r,v_\ell) \ge H_2(\widehat{s},v_\ell) \ge a.
\]
\Cref{lem:phi4-cost} with $T=T_0$ now gives
\[
D_{r+L} - D_r \ge \delta
\]
on the event under consideration. The increment is nonnegative everywhere by \eqref{sec6:D-mono}. Consequently
\begin{equation}\label{sec6:block-cost}
\mathcal{M}_n[D_{r+L} - D_r] \ge p_0\delta.
\end{equation}

All constants have been chosen independently of $n,h_n,\Lambda$. In particular, $R$ was fixed before $L$, and the mark and capacity cutoffs were chosen only after $L$ was fixed. No cutoff on the maximum capacity along the entire trajectory is required.

Sum \eqref{sec6:block-cost} over the disjoint complete intervals of length $L$ in the segment. Nonnegativity of the remaining increment yields
\begin{equation}\label{sec6:contra-final}
p_0\delta\left\lfloor\frac{n}{L}\right\rfloor
\le \mathcal{M}_n[D_n]
\le C\bigl(1+\log(n+1)\bigr).
\end{equation}
The upper bound is \Cref{lem:phi4-seg}. The two bounds are incompatible as $n\to\infty$. For each $n$ they hold for the same field $h_n$ and the same sufficiently large free box. This contradiction proves \eqref{sec6:bridge-impl}.
\end{proof}

\subsection{Reflection positivity and the infrared bound}\label{sec6:subsec-ir}

We now establish decay of the free two-point function at the thermodynamic critical point. We give the details concerning unbounded spins and the zero Fourier mode.

Let $\T_N = (\Z/N\Z)^d$, with $N\ge 4$ even, and write $V=N^d$. At zero field let
\[
G_{\beta,N}^{\mathrm{per}}(x,y) = \left\langle \RePart(\phi_x\overline{\phi_y}) \right\rangle_{\beta,N}^{\mathrm{per}}.
\]
For $k\in(2\pi/N)\Z^d$ modulo $2\pi\Z^d$, define
\[
\widehat{G}_{\beta,N}^{\mathrm{per}}(k) = \sum_{x\in\T_N} \ee^{\ii k\cdot x} G_{\beta,N}^{\mathrm{per}}(0,x),
\qquad
\lambda(k) = 2\sum_{j=1}^d (1-\cos k_j).
\]

\begin{lemma}\label{lem:phi4-ir}
For every $\beta>0$ and $k\ne 0$,
\begin{equation}\label{sec6:ir-bound}
0 \le \widehat{G}_{\beta,N}^{\mathrm{per}}(k) \le \frac{2}{\beta\lambda(k)}.
\end{equation}
If $m_+(\beta)=0$, then
\begin{equation}\label{sec6:zero-mode}
\lim_{N\to\infty} \frac{1}{V}\widehat{G}_{\beta,N}^{\mathrm{per}}(0)
= \lim_{N\to\infty} \left\langle \left|\frac{1}{V}\sum_{x\in\T_N} \phi_x\right|^2 \right\rangle_{\beta,N}^{\mathrm{per}}
= 0.
\end{equation}
\end{lemma}

\noindent\emph{Proof strategy.}
Rewriting the torus interaction as a gradient square plus a site weight absorbed into the finite super-Gaussian measure $\dd\rho_\beta$, bond reflection positivity yields Gaussian domination $\mathcal{Z}_N(a)\le \mathcal{Z}_N(0)$, whose second variation along Fourier modes gives the infrared bound~\eqref{sec6:ir-bound}.
When $m_+(\beta)=0$, differentiability of the pressure at $h=0$ and the exponential Markov inequality force $\overline{\phi}_N\to 0$ in probability, which lifts to $L^2$ convergence~\eqref{sec6:zero-mode} via the uniform fourth-moment bound of \Cref{lem:phi4-ineq}.

\begin{proof}
Identify $\C$ with $\R^2$. On the torus,
\begin{equation}\label{sec6:torus-grad}
\beta \sum_{\{x,y\}} \RePart(\phi_x\overline{\phi_y})
= -\frac{\beta}{2} \sum_{\{x,y\}} |\phi_x-\phi_y|^2 + d\beta \sum_x |\phi_x|^2.
\end{equation}
Absorb the last term into the single-site measure
\[
\dd\rho_\beta(\phi) = \ee^{d\beta|\phi|^2}\,\dd\rho(\phi).
\]
This is a finite measure with all the required moments by \eqref{eq:phi4-exp-mom}. For the quartic potential the mass becomes $\mu-d\beta$, and explicitly
\[
-gt^2 - (\mu-d\beta)t \le -\frac{g}{2}t^2 + \frac{(d\beta-\mu)_+^2}{2g}.
\]

For an arbitrary vector field $a=(a_x)_{x\in\T_N}$ with values in $\R^2$, set
\[
\mathcal{Z}_N(a)
= \int \exp\left\{ -\frac{\beta}{2}\sum_{\{x,y\}} |(\phi_x-a_x)-(\phi_y-a_y)|^2 \right\}
\prod_x \dd\rho_\beta(\phi_x).
\]
We prove Gaussian domination,
\begin{equation}\label{sec6:gauss-dom}
\mathcal{Z}_N(a) \le \mathcal{Z}_N(0).
\end{equation}

Consider a reflection through a pair of parallel planes bisecting bonds of the torus and dividing it into equal halves. The interaction across each reflected pair has kernel
\[
K(u,v) = \ee^{-\beta|u-v|^2/2}.
\]
This kernel is positive definite, as follows from
\[
\ee^{-\beta|u-v|^2/2}
= \frac{1}{2\pi\beta} \int_{\R^2} \ee^{-|p|^2/(2\beta)}\ee^{\ii p\cdot u}\ee^{-\ii p\cdot v}\,\dd p.
\]
The product of the crossing kernels is likewise positive definite. Inserting these representations with $u=\phi_x-a_x$ and $v=\phi_y-a_y$, and applying Cauchy--Schwarz to the two half-torus integrals, gives
\begin{equation}\label{sec6:rp-cs}
\mathcal{Z}_N(a)^2 \le \mathcal{Z}_N(a^{(1)})\mathcal{Z}_N(a^{(2)}),
\end{equation}
where $a^{(i)}$ is obtained by reflecting the field on the $i$-th half onto the other half. All integrals are finite because $\rho_\beta$ is finite and the unexpanded kernels are bounded by $1$.

The function $\mathcal{Z}_N$ depends only on differences of $a$. Fix $a$ at one vertex to be zero. If the norm of such a field tends to infinity, some edge difference tends to infinity along a subsequence, and dominated convergence gives $\mathcal{Z}_N(a)\to 0$ along that subsequence. Hence a maximizer exists. Among all maximizers choose one with the greatest number of edges whose endpoints have equal field values.

If some edge has unequal values, choose a bond reflection crossing that edge. Inequality \eqref{sec6:rp-cs} shows that both reflected fields are also maximizers. The equal-value edges internal to the two halves are each counted twice in the combined reflected configurations. All crossing edges have equal endpoint values in both reflected configurations, including the selected unequal edge. Thus the sum of the two reflected equal-edge counts is strictly greater than twice the original count. One reflected maximizer contradicts the choice of the original one. Every maximizing field so chosen is therefore constant, proving \eqref{sec6:gauss-dom}.

Let $e_i$, $i=1,2$, be a coordinate unit vector in spin space, and take $a_x=\epsilon v_x e_i$ for a real function $v$ on the torus. Differentiation twice at $\epsilon=0$ is justified by \eqref{eq:phi4-exp-mom}, or directly by the Gaussian gradient factor and the finite measure $\rho_\beta$. By \eqref{sec6:gauss-dom} the second derivative is nonpositive. Writing $\phi_x^{(i)}$ for the $i$-th real component gives
\begin{equation}\label{sec6:grad-var}
\left\langle \left(\sum_{\{x,y\}} (\phi_x^{(i)}-\phi_y^{(i)})(v_x-v_y)\right)^2 \right\rangle_{\beta,N}^{\mathrm{per}}
\le \frac{1}{\beta} \sum_{\{x,y\}} (v_x-v_y)^2.
\end{equation}
The sum inside the square equals $\sum_x \phi_x^{(i)}(-\Delta v)_x$ for the graph Laplacian. Apply \eqref{sec6:grad-var} to the real and imaginary parts of $V^{-1/2}\ee^{\ii k\cdot x}$ and add. Since the Laplacian eigenvalue is $\lambda(k)$, this gives
\[
\frac{1}{V} \left\langle \left|\sum_x \ee^{\ii k\cdot x}\phi_x^{(i)}\right|^2 \right\rangle_{\beta,N}^{\mathrm{per}}
\le \frac{1}{\beta\lambda(k)}
\qquad (k\ne 0).
\]
Summing over the two real components and using translation invariance proves \eqref{sec6:ir-bound}, including nonnegativity.

Suppose next that $m_+(\beta)=0$. Write
\[
\overline{X}_N = V^{-1}\sum_x X_x,
\qquad
\overline{\phi}_N = V^{-1}\sum_x \phi_x.
\]
Let $p_N^{\mathrm{per}}(\beta,h)$ denote the periodic pressure per site. For any $\epsilon>0$ choose $h>0$ so small that
\[
p(\beta,h) - p(\beta,0) < \frac{1}{2} h\epsilon.
\]
The exponential Markov inequality gives
\begin{equation}\label{sec6:exp-markov}
\Prob_{\beta,N}^{\mathrm{per}}(\overline{X}_N\ge\epsilon)
\le \exp\left\{ V\left[p_N^{\mathrm{per}}(\beta,h) - p_N^{\mathrm{per}}(\beta,0) - h\epsilon\right] \right\}
\longrightarrow 0.
\end{equation}
We used equality of the free and periodic thermodynamic pressures. By symmetry and rotation invariance, $\overline{\phi}_N\to 0$ in probability.

The uniform moment estimate in \Cref{lem:phi4-ineq} applies on the torus and gives
\[
\sup_N \langle |\overline{\phi}_N|^4 \rangle_{\beta,N}^{\mathrm{per}}
\le \sup_{N,x} \langle |\phi_x|^4 \rangle_{\beta,N}^{\mathrm{per}}
< \infty.
\]
Thus the squared averages are uniformly integrable. Their expectations tend to zero, proving \eqref{sec6:zero-mode}.
\end{proof}

\subsection{The critical point and decay of the critical free state}\label{sec6:subsec-crit}

\begin{proposition}\label{prop:phi4-crit}
For $d\ge 3$ and the single-site measures of \Cref{thm:D}, one has
\begin{equation}\label{sec6:crit-decay}
0 < \beta_c < \infty,
\qquad
\lim_{|x|\to\infty} G_{\beta_c}^{\mathrm{free}}(0,x) = 0.
\end{equation}
\end{proposition}

\noindent\emph{Proof strategy.}
Submultiplicativity of $\overline{F}$ bounds the open-trajectory walk expansion at small $\beta$ to give $\beta_c>0$, while combining the infrared bound~\eqref{sec6:ir-bound} with zero-mode vanishing~\eqref{sec6:zero-mode} and $M_1>0$ yields $\beta_c<\infty$.
Passing to periodic spectral limits strictly below $\beta_c$ where $m_+(\beta)=0$, transferring the integrable majorant $2/(\beta\lambda(k))$ to $G_\beta^{\mathrm{free}}$, and sending $\beta\uparrow\beta_c$ monotonically establishes critical free-boundary decay via the Riemann--Lebesgue lemma.

\begin{proof}
We first establish a high-temperature interval of zero magnetization. The likelihood ratio comparison \eqref{sec6:lc-lr} implies
\[
\frac{\overline{F}(s+u)}{\overline{F}(s)} = \nu_s([u,\infty)) \le \overline{F}(u)
\]
whenever $\overline{F}(s)>0$. Thus $\overline{F}$ is submultiplicative under addition. By \eqref{sec6:ak},
\begin{equation}\label{sec6:ak-bound}
a_k
\le \int_{\R_+^k} \prod_{i=1}^k \overline{F}(u_i)\,\dd u_1\cdots\dd u_k
= M_1^k.
\end{equation}
In the same way, integrating one additional mark gives $a_{k+1}\le M_1 a_k$.

For an admissible vector $s$, the angular partition function is increasing in the radii. The product of the normalized residual priors is stochastically dominated by the original product prior. Consequently
\begin{equation}\label{sec6:Z-dom}
\frac{Z^+(s)}{Z^+(0)} \le \prod_v \overline{F}(s_v).
\end{equation}
The open-trajectory expansion with one distinguished half-edge at $x$ represents $\langle\overline{\phi_x}\rangle_h = \langle X_x\rangle_h$ as a sum over trajectories starting at $x$ and terminating at the ghost. For a walk having $\ell$ physical edges before its final ghost edge, the deletion calculation gives $\ell+1$ physical marks, the edge factor $(\beta/2)^\ell h/2$, and the residual partition function ratio in \eqref{sec6:Z-dom}. Integrating the marks using \eqref{sec6:ak-bound}, including repeated visits, bounds their total factor by $M_1^{\ell+1}$. There are at most $(2d)^\ell$ such physical walks. We obtain
\begin{equation}\label{sec6:high-T}
\langle X_x\rangle_h \le \frac{hM_1}{2}\sum_{\ell\ge 0} (d\beta M_1)^\ell.
\end{equation}
When $d\beta M_1 < 1$, integration in $h$ and passage to the pressure limit give $p(\beta,h)-p(\beta,0)\le C_\beta h^2$. Hence $m_+(\beta)=0$, proving $\beta_c>0$.

For the remaining assertions write
\[
\mathbb{B} = [-\pi,\pi]^d,
\qquad
I_d = \int_{\mathbb{B}} \frac{1}{\lambda(k)}\,\frac{\dd k}{(2\pi)^d}.
\]
Since $\lambda(k)\ge c_d|k|^2$ on $\mathbb{B}$, $I_d<\infty$ for $d\ge 3$. We shall need the corresponding uniform estimate for discrete nonzero modes. For $0<\epsilon\le 1$,
\begin{equation}\label{sec6:riemann-shell}
\begin{aligned}
\frac{1}{N^d} \sum_{\substack{k\in(2\pi/N)\Z^d\cap\mathbb{B}\\0<|k|\le\epsilon}} \frac{1}{\lambda(k)}
&\le C_d N^{2-d} \sum_{0<|m|\le C_d\epsilon N} |m|^{-2}\\
&\le C'_d \epsilon^{d-2}.
\end{aligned}
\end{equation}
Here each Fourier mode is counted once. The second inequality follows by grouping the integer points into shells of unit width. It also holds when the sum is empty. In particular, the nonzero-mode Riemann sums converge to $I_d$.

If $\beta>0$ and $m_+(\beta)=0$, \Cref{lem:phi4-ir} and Fourier inversion imply
\begin{equation}\label{sec6:beta-upper}
\begin{aligned}
M_1
&\le \liminf_{N\to\infty} \left\langle |\phi_0|^2 \right\rangle_{\beta,N}^{\mathrm{per}}\\
&\le \limsup_{N\to\infty} \left\{ \frac{1}{V}\widehat{G}_{\beta,N}^{\mathrm{per}}(0) + \frac{2}{\beta V}\sum_{k\ne 0}\frac{1}{\lambda(k)} \right\}
= \frac{2I_d}{\beta}.
\end{aligned}
\end{equation}
The first inequality follows by increasing the edge couplings from zero. Since $M_1>0$, \eqref{sec6:beta-upper} excludes zero magnetization for all sufficiently large $\beta$. This proves $\beta_c<\infty$.

We next establish decay at $\beta_c$ by approaching it through the zero-magnetization regime. For $0<\beta<\beta_c$, consider the positive spectral measures on the Fourier torus
\[
\kappa_{\beta,N} = \frac{1}{V}\sum_k \widehat{G}_{\beta,N}^{\mathrm{per}}(k)\,\delta_k.
\]
Their total masses are $\langle|\phi_0|^2\rangle_{\beta,N}^{\mathrm{per}}$, uniformly bounded by \eqref{sec6:exp-unif}. Let $\kappa_\beta$ be any subsequential weak limit.

For continuous nonnegative test functions supported away from the origin, \eqref{sec6:ir-bound} and ordinary Riemann sum convergence give domination by the measure with density $2/(\beta\lambda(k))$ relative to $\dd k/(2\pi)^d$. The exact zero-mode mass tends to zero by \eqref{sec6:zero-mode}. Moreover, \eqref{sec6:ir-bound} and \eqref{sec6:riemann-shell} give
\[
\limsup_{N\to\infty} \kappa_{\beta,N}\bigl(\{k:0<|k|\le\epsilon\}\bigr)
\le \frac{C_d}{\beta}\epsilon^{d-2}.
\]
Approximation by continuous cutoffs shows that no mass from nonzero modes can accumulate at the origin in the weak limit. We conclude that
\begin{equation}\label{sec6:spec-dens}
\kappa_\beta(\dd k) = f_\beta(k)\,\frac{\dd k}{(2\pi)^d},
\qquad
0 \le f_\beta(k) \le \frac{2}{\beta\lambda(k)}
\quad\text{almost everywhere}.
\end{equation}

Every fixed free box embeds as a subgraph of all sufficiently large tori. Adding the remaining edges and vertices increases its zero-field two-point functions. Passing first to the chosen periodic subsequence and then increasing the free box gives
\begin{equation}\label{sec6:free-spec}
0 \le G_\beta^{\mathrm{free}}(0,x)
\le \int_{\mathbb{B}} \ee^{\ii k\cdot x} f_\beta(k)\,\frac{\dd k}{(2\pi)^d}
\qquad (x\in\Z^d).
\end{equation}
The integral is real by the symmetry of the spectral measures.

For fixed $x$, the finite-volume free correlation is continuous in $\beta$ by \eqref{eq:phi4-exp-mom} and monotone in both $\beta$ and the volume. It follows that
\begin{equation}\label{sec6:left-cont}
\begin{aligned}
G_{\beta_c}^{\mathrm{free}}(0,x)
&= \sup_{\Lambda\ni 0,x} G_{\beta_c,\Lambda}^{\mathrm{free}}(0,x)\\
&= \sup_{\Lambda\ni 0,x} \sup_{\beta<\beta_c} G_{\beta,\Lambda}^{\mathrm{free}}(0,x)\\
&= \sup_{\beta<\beta_c} G_\beta^{\mathrm{free}}(0,x)
= \lim_{\beta\uparrow\beta_c} G_\beta^{\mathrm{free}}(0,x).
\end{aligned}
\end{equation}

Choose $\beta_j\uparrow\beta_c$ with $\beta_j\ge\beta_c/2$, and for each $j$ choose a spectral limit as in \eqref{sec6:spec-dens}. Their densities are bounded by the common integrable function $4/(\beta_c\lambda(k))$. A weakly convergent subsequence of these measures has an absolutely continuous limit with density $f_c$ satisfying
\[
0 \le f_c(k) \le \frac{2}{\beta_c\lambda(k)}
\quad\text{almost everywhere}.
\]
Indeed, testing against nonnegative continuous functions and using the bound in \eqref{sec6:spec-dens} proves the asserted domination in the limit. Equations \eqref{sec6:free-spec}--\eqref{sec6:left-cont} now give
\begin{equation}\label{sec6:crit-spec}
0 \le G_{\beta_c}^{\mathrm{free}}(0,x)
\le \int_{\mathbb{B}} \ee^{\ii k\cdot x} f_c(k)\,\frac{\dd k}{(2\pi)^d}.
\end{equation}
The right side tends to zero as $|x|\to\infty$ by the Riemann--Lebesgue lemma. This proves \eqref{sec6:crit-decay}. The argument used the vanishing of the periodic zero mode only at strictly subcritical parameters.
\end{proof}

\begin{proof}[Proof of \Cref{thm:D}]
\Cref{prop:phi4-bridge} establishes \eqref{sec6:bridge-impl}, and \Cref{prop:phi4-crit} gives the nontriviality of the critical point and decay of the critical free two-point function. Applying \eqref{sec6:bridge-impl} at $\beta_c$ proves $m_+(\beta_c)=0$.

Finally, convexity in the field gives
\begin{equation}\label{sec6:m-inf}
m_+(\beta) = \inf_{h>0} \frac{p(\beta,h)-p(\beta,0)}{h}.
\end{equation}
For each fixed $h>0$ the quotient is continuous in $\beta$, by the uniform edge derivative estimate. Its infimum is upper semicontinuous. Since $m_+\ge 0$ and $m_+(\beta_c)=0$, the right-hand limit at $\beta_c$ is zero. This proves \eqref{sec6:crit-cont} and completes the proof of \Cref{thm:D}.
\end{proof}

\subsection{The Gaussian boundary and non-tempered critical states}\label{sec6:subsec-gauss}

The exact deletion formula identifies a boundary case for the strict local comparison. Let $g=0$ and $\mu>0$, so that
\[
f(t) = \mu\ee^{-\mu t},
\qquad t\ge 0.
\]
For every $s\ge 0$,
\[
f(t+s) = \ee^{-\mu s} f(t),
\qquad
\overline{F}(s) = \ee^{-\mu s},
\qquad
\nu_s = \nu.
\]
Thus, whenever the partition functions are finite, the complete effect of deletion on the unnormalized partition functions is
\[
Z^b(s) = \ee^{-\mu\sum_x s_x} Z^b(0),
\qquad b\in\{+,0\}.
\]
In particular,
\begin{equation}\label{sec6:gauss-D0}
F(s) = F(0),
\qquad
D(s) \equiv 0.
\end{equation}

The failure of a strictly positive deletion cost already occurs in the stable Gaussian regime $0<\beta<\mu/d$. Indeed, if $A_\Lambda$ denotes the nearest-neighbor adjacency matrix, the quadratic form of the finite-volume Gaussian model is
\[
Q_\Lambda = \mu I - \frac{\beta}{2} A_\Lambda.
\]
Its inverse has the convergent nonnegative expansion
\[
Q_\Lambda^{-1} = \frac{1}{\mu} \sum_{j\ge 0} \left(\frac{\beta}{2\mu} A_\Lambda\right)^j.
\]
The zero-field two-point function is $Q_\Lambda^{-1}(x,y)$, and the expansion bounds it by a constant times $(d\beta/\mu)^{|x-y|_1}$. In a uniform positive field the complex mean is real and equals $(h/2)Q_\Lambda^{-1}\1$. The centered Gaussian is rotation invariant, so
\[
H_2(s,x) = \left(\frac{h}{2}(Q_\Lambda^{-1}\1)_x\right)^2 \ge \frac{h^2}{4\mu^2}
\]
for every deletion vector $s$. The endpoint harmonic can therefore remain uniformly positive while all deletion costs vanish.

On the periodic lattice the constant mode has quadratic coefficient $\mu-d\beta$. The partition function diverges at $\beta=\mu/d$ and for larger $\beta$. The Gaussian prior has finite $\int \ee^{at}\,\nu(\dd t)$ precisely for $a<\mu$, and consequently lies outside \eqref{eq:phi4-exp-mom}. Its translation invariance after normalization explains the degeneracy in \eqref{sec6:gauss-D0} and the collapse of the independent mass perturbations in the limit $g=0$.

\begin{remark}[Non-tempered critical DLR states]\label{rem:nontempered-dlr}
For the quartic $O(2)$ $\phi^4_d$ model ($g>0$, $\mu\in\R$, $d\ge 3$) at $\beta=\beta_c>0$, the vanishing thermodynamic magnetization $m_+(\beta_c)=0$ does not preclude the existence of non-tempered, non-translation-invariant critical DLR Gibbs states with strictly positive local spin expectations $\E\RePart\phi_x>0$. To construct one explicitly, choose $a_0=A>0$ sufficiently large and define an even one-dimensional stationary profile $a_x = a_{|x_1|}$ ($a_{-n}=a_n$) via the Euler--Lagrange recurrence
\[
4g a_n^3 + 2\mu a_n = \beta_c\bigl(a_{n+1} + a_{n-1} + 2(d-1)a_n\bigr)
\qquad (n\in\Z),
\]
so that $a_1 = (2g/\beta_c)A^3 + (\mu/\beta_c - (d-1))A \ge 2A$ and inductively $a_{n+1} \ge (2g/\beta_c)a_n^3 \ge 2a_n$ for all $n\ge 1$. On each finite box $\Lambda_L = [-L,L]^d\cap\Z^d$ with fixed boundary condition $\phi_y = a_{|y_1|}$ ($y\notin\Lambda_L$), shift variables by $\phi_x = a_x + \psi_x$ ($\psi_y=0$ for $y\notin\Lambda_L$). By the stationarity equation, all linear terms in $\psi_x$ cancel identically, and the identity $|a+\psi|^4 - a^4 - 4a^3\RePart\psi = (|\psi|^2 + 2a\RePart\psi)^2 + 2a^2|\psi|^2$ gives the single-site shifted potential
\[
V_x(\psi) = g\bigl(|\psi|^2 + 2a_x\RePart\psi\bigr)^2 + (2g a_x^2 + \mu)|\psi|^2 \ge g a_x^2|\psi|^2
\]
for all $a_x\ge A$ (taking $gA^2\ge|\mu|$).

Setting $\widetilde{\mathcal{H}}_x = \beta_c\sum_{y\sim x}\psi_y$ and $\kappa = g/4$, integrating over the half-disc $\{|\psi|\le a_x^{-1},\ \RePart(\psi\overline{\widetilde{\mathcal{H}}_x})\ge 0\}$ bounds the single-site conditional denominator below by $c_1 a_x^{-2}$ (uniformly in $a_x\ge A$), while the quadratic upper bound $\RePart(\psi\overline{\widetilde{\mathcal{H}}_x})\le \frac{g}{4}a_x^2|\psi|^2 + |\widetilde{\mathcal{H}}_x|^2/(ga_x^2)$ bounds the numerator of $\E_L[\ee^{\kappa a_x^2|\psi_x|^2} \mid (\psi_y)_{y\ne x}]$ above by $c_2 a_x^{-2}\exp(|\widetilde{\mathcal{H}}_x|^2/(ga_x^2))$. Cancelling $a_x^{-2}$ and using $|\widetilde{\mathcal{H}}_x|^2/(ga_x^2)\le (2d\beta_c^2/(g\kappa A^4))\sum_{y\sim x}\kappa a_y^2|\psi_y|^2$, H\"older's inequality (as in \eqref{sec6:cond-exp}) for $A$ large enough that $4d^2\beta_c^2/(g\kappa A^4)\le \frac{1}{2}$ yields the uniform exponential fluctuation bound $\sup_L \max_{x\in\Lambda_L} \E_L[\ee^{\kappa a_x^2|\psi_x|^2}]\le C<\infty$, with $C$ independent of $A$ above this threshold.

Tightness gives a weak subsequential limit $\mu_\infty$ on $\C^{\Z^d}$ satisfying $\E_{\mu_\infty}[\ee^{\kappa a_x^2|\phi_x-a_x|^2}]\le C$ for every $x$; since the finite-range quartic DLR kernel $\gamma_{\Delta,\beta_c}(F)$ is bounded and continuous in $\phi_{\partial\Delta}$ for every bounded continuous local $F$, $\mu_\infty$ is a zero-field critical DLR Gibbs state. Uniform integrability gives $\E_{\mu_\infty}[\RePart\phi_x]\ge a_x - \sqrt{C/\kappa}\,a_x^{-1}\ge a_x/2>0$ for all $x\in\Z^d$ (for $A$ large), and Markov's inequality $\mu_\infty(|\phi_x-a_x|\ge a_x/2)\le C\ee^{-\kappa a_x^4/4}$ combined with Borel--Cantelli along $x=(n,0,\dots,0)$ shows that $|\phi_{(n,0,\dots,0)}|\ge a_n/2$ eventually almost surely, proving super-polynomial growth (non-temperedness) and failure of translation invariance.
\end{remark}

%% file: sections/appA_sharpness.tex
\section{Sharpness Boundaries: Non-Amenable Trees and First-Order Nonlinear \texorpdfstring{$XY$}{XY} Models}\label{app:sharpness}

The geometric and interaction hypotheses in \Cref{thm:A,thm:B,thm:C} play distinct structural roles. On a regular tree, the local identities for the cosine interaction remain valid, but exponential volume growth and the absence of F\o lner sets prevent the passage from local estimates to the extensive lower bound needed in \Cref{sec:bridge}. On the Euclidean lattice $\Z^d$ ($d\ge 3$), sufficiently nonlinear ferromagnetic interactions exhibit a complementary obstruction: they retain $O(2)$ symmetry, reflection positivity, and the Ginibre inequalities while breaking the conditional sign independence, amplitude-FKG lattice condition, unit-charge deletion rule, and nonnegative double-layer pairing representation used in \Cref{sec:prelim,sec:bridge,sec:villain}.

\subsection{Failure on non-amenable Cayley trees}\label{app:tree}

\begin{proposition}[Failure on non-amenable Cayley trees]\label{prop:tree}
Let $T_3$ be the infinite $3$-regular tree, equipped with the nearest-neighbor cosine interaction of strength $\beta>0$. Define the wired magnetization $m_+(\beta)$ by fixing all exterior spins in direction $e_1$, and let $\beta_c^{\mathrm{wired}}(T_3)$ be its critical inverse temperature. Then $\beta_c^{\mathrm{wired}}(T_3)\in(0,\infty)$ is uniquely determined by $2I_1(\beta_c^{\mathrm{wired}}(T_3))=I_0(\beta_c^{\mathrm{wired}}(T_3))$, where $I_j$ denotes the modified Bessel function of order $j$, and for every finite $\beta>\beta_c^{\mathrm{wired}}(T_3)$,
\begin{equation}\label{appA:tree-main}
m_+(\beta)>0,
\qquad
G_\beta^{\mathrm{free}}(o,x)
=
\left(\frac{I_1(\beta)}{I_0(\beta)}\right)^{d_T(o,x)}
\xrightarrow[d_T(o,x)\to\infty]{}0.
\end{equation}
The local conclusions of \Cref{lem:fourth-harmonic,lem:ghost-deletion,lem:harmonic-id,lem:local-moments} (and the local segment-deletion step of \Cref{lem:segment-comp}) remain valid. However, the logarithm of the endpoint-counting factor in the segment comparison grows linearly in the segment length, and the proportion of vertices at distance greater than $n$ from the exterior is at most $2^{-n}$ in every finite volume. In particular, the positive-density conclusion required in the matched-flow argument of \Cref{sec:bridge} fails.
\end{proposition}

\noindent\emph{Proof strategy.}
Exact factorization of oriented edge increments on finite trees yields $G_\beta^{\mathrm{free}}(o,x)=(I_1(\beta)/I_0(\beta))^{d_T(o,x)}$, while log-concavity of the modified Bessel ratios in the binary-branch recursion~\eqref{appA:wired-rec} pins down the exact wired threshold $2I_1(\beta_c^{\mathrm{wired}})=I_0(\beta_c^{\mathrm{wired}})$.
Although the local matched-flow, harmonic, and moment identities carry over verbatim to $T_3$, exponential boundary growth forces both $\Theta(n)$ logarithmic endpoint counts and exponentially small deep-interior ratios $|\Lambda^{(t)}|/|\Lambda|\le 2^{-t}$, collapsing the extensive lower bound of \Cref{sec:bridge}.

\begin{proof}
Put
\[
q_j=\frac{I_j(\beta)}{I_0(\beta)},
\qquad
r=q_1.
\]
For $0<\beta<\infty$, one has $0<r<1$.

In a finite free tree, orient all edges away from a chosen root. The transformation from the spin angles to the root angle and the oriented edge increments preserves product Haar measure. The increments are independent, each with density $\ee^{\beta\cos t}/I_0(\beta)$ relative to normalized Haar measure on $\T$. Its first Fourier coefficient is $r$. Multiplication along the unique path between two vertices proves the correlation formula in \eqref{appA:tree-main}, already in finite volume.

\paragraph{The wired recursion.}
We record the wired recursion to establish explicitly that the two conclusions in \eqref{appA:tree-main} occur at the same inverse temperature.

Consider a rooted binary branch with its terminal vertices fixed at angle zero. Let $c_j$ be the Fourier coefficients of the probability distribution at its root; initially $c_j=1$ for every $j\in\Z$. Writing $b_j=q_j c_j$, the recursion obtained by adjoining two identical branches is
\begin{equation}\label{appA:wired-rec}
c'_k
=
\frac{\displaystyle\sum_{j\in\Z} b_j b_{k-j}}
     {\displaystyle\sum_{j\in\Z} b_j^2}.
\end{equation}
All these sequences are symmetric and nonnegative.

The sequence $(q_j)_{j\in\Z}$ is log-concave. Indeed, up to a constant factor, it is the convolution of a Poisson mass function of parameter $\beta/2$ with its reflection. Log-concavity of sequences without internal zeros is preserved by convolution, as follows from the Cauchy--Binet formula for the corresponding Toeplitz matrices, and is also preserved by pointwise multiplication. Thus every sequence occurring in \eqref{appA:wired-rec} is log-concave.

Set $a=c_1$ and $A=\sum_{j\ge 1}b_j^2$. Symmetry and log-concavity give $c_j\le a$ for $j\ge 1$ and $b_{j+1}\le b_1 b_j$ for $j\ge 0$. Consequently,
\begin{equation}\label{appA:wired-bounds}
\frac{2ra}{1+2a^2\sum_{j\ge 1}q_j^2}
\le
a'
=
\frac{2\sum_{j\ge 0} b_j b_{j+1}}{1+2A}
\le
2ra\,\frac{1+A}{1+2A}.
\end{equation}
If $2r\le 1$, the sequence of first coefficients decreases to zero; when $2r=1$, a positive limit is excluded by $A\ge r^2 a^2$ and the strict improvement in the last fraction.

If $2r>1$, choose $\varepsilon>0$ such that the left-hand side of \eqref{appA:wired-bounds} is at least $a$ whenever $0<a\le\varepsilon$. For $a\ge\varepsilon$, the same lower bound is bounded away from zero uniformly. Starting from $a=1$, the first coefficient therefore remains bounded away from zero.

At the center of a wired ball in $T_3$, the three incoming branches give the normalized Fourier coefficients $(b*b*b)_k/(b*b*b)_0$. The denominator is bounded above by $(\sum_j q_j)^3$ and below by $1$. The preceding estimates show that the first coefficient tends to zero when $2r\le 1$ and stays uniformly positive when $2r>1$. Existence of the wired limit also follows from the Ginibre inequalities (\Cref{lem:ginibre}) by increasing the volume.

Since $r'(\beta)=\Var_\beta(\cos\theta)>0$, we obtain the unique characterization
\begin{equation}\label{appA:wired-threshold}
2I_1\bigl(\beta_c^{\mathrm{wired}}(T_3)\bigr)
=
I_0\bigl(\beta_c^{\mathrm{wired}}(T_3)\bigr),
\end{equation}
determining $\beta_c^{\mathrm{wired}}(T_3)\in(0,\infty)$ uniquely and proving \eqref{appA:tree-main}.

\paragraph{The local estimates of the matched-flow argument.}
We next verify the local ingredients of \Cref{sec:bridge}. Fix $\beta>\beta_c^{\mathrm{wired}}(T_3)$ and write $m=m_+(\beta)>0$ and $S_x=(X_x,Y_x)=(\cos\theta_x,\sin\theta_x)$.

First, the transverse comparison follows from the same conditional Ising decomposition and amplitude FKG inequality (\Cref{lem:amp-fkg,cor:transverse}) as on $\Z^d$, since both arguments apply to arbitrary finite ferromagnetic graphs. For a finite tree ball $B$ and every integer $R\ge 1$, we obtain
\begin{equation}\label{appA:transverse-tree}
\left\langle
\left(\frac{1}{|B|}\sum_{x\in B} Y_x\right)^2
\right\rangle^+
\le
\frac{1}{2|B|^2}\sum_{x,y\in B} r^{d_T(x,y)}
\le
\frac{1}{2}\left(\frac{|B_R|}{|B|}+r^R\right).
\end{equation}
Taking first $|B|\to\infty$ and then $R\to\infty$ gives the vanishing transverse average used in \Cref{lem:fourth-harmonic}.

The wired recursion provides a direct verification of the resulting fourth-harmonic lower bound. In the ordered regime, $b_1$ is uniformly positive, and \eqref{appA:wired-rec} gives
\[
c'_2\ge\frac{b_1^2}{1+2\sum_{j\ge 1}q_j^2},
\]
so $b_2$ is uniformly positive after one iteration. The term $b_2 b_1^2$ in $(b*b*b)_4$ yields a strictly positive lower bound for the fourth harmonic at the center of every sufficiently large wired ball. Pinning additional vertices can only increase this harmonic by \Cref{lem:ginibre}. It follows that there exist $R_0\in\Z_{\ge 0}$ and $c_4>0$, independent of the finite volume $\Lambda$, such that
\begin{equation}\label{appA:H4-tree}
H_4(0,v)=\langle\cos(4\theta_v)\rangle^+\ge c_4
\quad\text{whenever}\quad
d_T(v,\Lambda^c)>R_0.
\end{equation}

The matched-flow construction and the simplex marks are likewise independent of the underlying geometry. To see explicitly why the deletion formula survives, let a prescribed ghost trajectory $\gamma$ use $p_e$ copies of the oriented edge $e$ (with directed activity $J_e$), and write the original multiplicity as $n_e=m_e+p_e$. Summation over the ordered copy labels gives
\[
\frac{J_e^{n_e}}{n_e!}(n_e)_{p_e}
=
J_e^{p_e}\frac{J_e^{m_e}}{m_e!}.
\]
At a vertex $v$ with $d_v$ remaining matched pairs, integration over the remaining simplex has volume $(1-s_\gamma(v))^{d_v}/d_v!$, and the $d_v!$ possible residual matchings cancel the denominator. With $\rho_v^2=1-s_\gamma(v)$, the factor left at $v$ is $\rho_v^{2d_v}$. After canonical relabeling of the remaining copies, the trajectory weight is therefore
\begin{equation}\label{appA:tree-deletion}
\left(\prod_{e\in\gamma}J_e\right)
\frac{Z^+(s_\gamma)}{Z^+(0)}
\prod_{j\in\gamma}\dd t_j,
\end{equation}
which is precisely the complete-trajectory deletion identity of \Cref{lem:ghost-deletion}.

For the harmonic identities (\Cref{lem:harmonic-id}), undo the matching at $v$ and retain the undirected pairings elsewhere. If $2\ell$ strands connect $v$ to the ghost, the orientation multiplicities contributing to the zeroth, second, and fourth harmonics are respectively $\binom{2\ell}{\ell}$, $\binom{2\ell}{\ell+1}$, and $\binom{2\ell}{\ell+2}$. Restoring the matching gives exactly $\ell$ distinct ghost trajectories visiting $v$, hence
\begin{equation}\label{appA:tree-harmonics}
H_2(s,v)=\E_s^+\frac{L_v}{L_v+1},
\qquad
H_4(s,v)=\E_s^+\frac{L_v(L_v-1)}{(L_v+1)(L_v+2)}.
\end{equation}
In particular, \eqref{appA:H4-tree} implies $\Prob^+(L_v\ge 2)\ge c_4$ at every sufficiently deep vertex.

Finally, factorial-moment deletion (\Cref{lem:local-moments}) uses only the sum of the outgoing edge activities. On $T_3$, this sum is at most $\mu=3\beta/2$, including the wired edges represented through the ghost. Thus
\begin{equation}\label{appA:tree-moments}
\sup_{\Lambda,v}\E^+ k_v\le\mu,
\qquad
\sup_{\Lambda,v}\E^+ k_v^2\le\mu+\mu^2.
\end{equation}
This verifies the local conclusions of \Cref{lem:fourth-harmonic,lem:ghost-deletion,lem:harmonic-id,lem:local-moments}.

\paragraph{Exponential endpoint growth.}
The first geometric obstruction appears in the segment upper bound. The local segment-deletion step of \Cref{lem:segment-comp}, including the treatment of coincident endpoints and repeated visits, remains valid. For a fixed initial vertex, however, the number of possible endpoints of a walk of length $n-1$ is at least $|\partial B_{n-1}(o)|=3\cdot 2^{n-2}$ ($n\ge 2$).

Even retaining the free two-point function in the endpoint sum gives the factor
\begin{equation}\label{appA:Sn-def}
S_n
=
\sum_{d_T(o,y)\le n-1} G_\beta^{\mathrm{free}}(o,y)
=
1+3r\sum_{j=0}^{n-2}(2r)^j.
\end{equation}
In the wired ordered regime, $2r>1$, and consequently
\begin{equation}\label{appA:Sn-log}
\log S_n=(n-1)\log(2r)+O_\beta(1).
\end{equation}
The contribution of the endpoint count to the logarithmic comparison is therefore $\Theta(n)$, whereas polynomial ball growth on $\Z^d$ contributes only $O(\log n)$.

This distinction concerns the endpoint-counting step. The volume-normalized segment measure of \Cref{sec:bridge} contains an additional factor arising from the density of admissible starting vertices.

\paragraph{Failure of the deep-volume estimate.}
For a finite set $\Lambda\subset T_3$ and an integer $t\in\Z_{\ge 0}$, put
\[
\Lambda^{(t)}=\{v\in\Lambda:d_T(v,\Lambda^c)>t\}.
\]
If $\Lambda=B_M(o)$ with $M,t\in\Z_{\ge 0}$ and $0\le t\le M$, then
\begin{equation}\label{appA:ball-deep}
\frac{|\Lambda^{(t)}|}{|\Lambda|}
=
\frac{3\cdot 2^{M-t}-2}{3\cdot 2^M-2}
\le 2^{-t}.
\end{equation}

The same estimate holds for arbitrary finite subsets. Indeed, the induced graph on any finite $S\subset T_3$ is a forest. Let $n_i$ be its number of vertices of degree $i$, and let $c$ be the number of its nontrivial connected components. The degree-sum identity gives $n_1=n_3+2c$. The vertices having all three neighbors in $S$ are precisely the $n_3$ vertices of degree three, so $|S^{(1)}|=n_3\le |S|/2$. Iteration proves
\begin{equation}\label{appA:general-deep}
|\Lambda^{(t)}|\le 2^{-t}|\Lambda|
\qquad (t\in\Z_{\ge 0}).
\end{equation}

In particular, for $n\ge 2$ and $R_0\in\Z_{\ge 0}$, the sets $U_n$ and $V_n$ of \eqref{eq:U-V-sets} in \Cref{sec:bridge} satisfy
\begin{equation}\label{appA:UV-tree}
\frac{|U_n|}{|\Lambda|}\le 2^{-n-2},
\qquad
\frac{|V_n|}{|\Lambda|}\le 2^{-(2n+R_0+5)}.
\end{equation}
No choice of the finite volume can make the second ratio at least $1/2$.

The failure of the positive-density conclusion can now be established directly. Since the segment measure $\mathcal{M}_n$ counts admissible visits and each such visit uses a matched pair, \eqref{appA:tree-moments} yields
\begin{equation}\label{appA:Mn-mass}
\mathcal{M}_n[1]
\le
\frac{1}{|\Lambda|}\sum_{v\in U_n}\E^+ k_v
\le
\frac{3\beta}{2}\,2^{-n-2}.
\end{equation}
As $0\le H_2\le 1$, every admissible index $i$ satisfies
\begin{equation}\label{appA:Mn-H2}
\mathcal{M}_n[H_2(\widehat{s},x_i)]
\le
\frac{3\beta}{2}\,2^{-n-2}
\longrightarrow 0.
\end{equation}
This contradicts the uniform positive lower bound required in \Cref{sec:bridge}, despite the pointwise estimate \eqref{appA:H4-tree}.

For completeness, each successive depletion changes incident coupling parameters by a total of at most $3\beta$, so the derivative bounds for the logarithmic partition-function comparison give $0\le D_n\le 3\beta n$. Consequently,
\begin{equation}\label{appA:Mn-Dn}
\mathcal{M}_n[D_n]
\le
\frac{9\beta^2}{2}\,n\,2^{-n-2}
\longrightarrow 0.
\end{equation}
Thus the volume-normalized upper bound actually becomes stronger on the tree, while its matching extensive lower bound disappears. Renormalizing by the number of deep starting vertices would remove this particular loss, but the linear endpoint contribution \eqref{appA:Sn-log} would remain. These two obstructions establish the proposition.
\end{proof}

\subsection{Separation from first-order nonlinear \texorpdfstring{$XY$}{XY} models}\label{app:nonlinear}

Consider the nearest-neighbor interaction on $\Z^d$ ($d\ge 3$) with the bond potential $\Psi_p$ from \eqref{eq:Psip} and Boltzmann weight
\begin{equation}\label{appA:Psip-weight}
\Psi_p(t)=\left(\frac{1+\cos t}{2}\right)^p,
\qquad
W_{\beta,p}(t)=\ee^{\beta\Psi_p(t)},
\qquad p\in\N.
\end{equation}
This family was introduced in the rigorous proof of first-order transitions for nonlinear continuous-spin systems by van Enter and Shlosman \cite{vES02,vES05}.

\begin{proposition}[Separation from first-order nonlinear $XY$ models]\label{prop:nonlinear}
For every integer $p\ge 2$, the interaction \eqref{appA:Psip-weight} is $O(2)$-invariant, reflection positive, and satisfies the ferromagnetic Ginibre inequalities. Nevertheless, the following assertions hold:
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every $\beta>0$, the two coordinate-sign systems are conditionally dependent given their amplitudes. Moreover, the amplitude FKG lattice condition fails for suitable finite-volume parameters $\beta>0$.
\item For every $\beta>0$, the independent unit-charge expansion underlying the matched-flow deletion formula is unavailable, and the nonnegative double-layer expansion in ordinary cosine powers fails. Moreover, on a single free edge, $G^{(2)}>(G^{(1)})^2$ for all sufficiently small positive $\beta$, violating the universal bound \eqref{eq:G2-le-G1sq}.
\item For every fixed dimension $d\ge 3$, there exists $p_0(d)\in\N$ such that for all integers $p\ge p_0(d)$, the zero-field transition on $\Z^d$ is first order, with a strict jump in the inverse-temperature derivative of the pressure and strictly positive critical magnetization $m_+(\beta_c)>0$.
\end{enumerate}
\end{proposition}

\noindent\emph{Proof strategy.}
Expanding $\Psi_p(t)$ in cosines confirms $O(2)$ symmetry, reflection positivity, and the Ginibre inequalities, whereas explicit single-edge evaluations expose the four-spin sign coupling, the reversed amplitude-FKG cross-ratios, the higher-harmonic obstruction to unit-charge deletion, the negative $[X^2Y^0]$ double-layer coefficient, and $G^{(2)}>(G^{(1)})^2$ at small $\beta>0$.
For large $p\ge p_0(d)$ in dimensions $d\ge 3$, a three-label chessboard estimate combined with dual-plaquette boundary connectivity, the nonzero-momentum infrared bound on the first harmonic, and tail-measurable DLR conditioning proves phase coexistence with $m_+(\beta_c)>0$ and positive latent heat.

\begin{proof}
We establish the surviving positivity properties, each representation breakdown, and finally the quantitative coexistence and energy-jump proof in dimensions $d\ge 3$.

\paragraph{Symmetry and the positivity properties that survive.}
The exact Fourier expansion of \eqref{appA:Psip-weight} is
\begin{equation}\label{appA:Psip-fourier}
\Psi_p(t)
=
4^{-p}\sum_{j=-p}^{p}\binom{2p}{p+j}\ee^{\ii jt}.
\end{equation}
In particular, writing $\Psi_p(t)=a_0+\sum_{j=1}^p a_j\cos(jt)$, we have
\[
a_j=2\cdot 4^{-p}\binom{2p}{p+j}>0,
\qquad 1\le j\le p.
\]
Each harmonic is a ferromagnetic bilinear interaction of the spin $S_x^{(j)}=(\cos(j\theta_x),\sin(j\theta_x))$, so the standard reflection-positive decomposition applies harmonic by harmonic. The nonnegative cosine coefficients of the interaction also place it within the scope of the Ginibre inequalities \cite{Gin70} (cf.\ \Cref{lem:ginibre}).

The ordinary Fourier coefficients of $W_{\beta,p}$ are themselves nonnegative; the sign obstruction in \textup{(ii)} arises in a different expansion, in which the two replicas are expressed through ordinary unit-charge cosine powers.

\paragraph{Conditional sign dependence.}
Fix $\beta>0$. Write $X_x=\sqrt{u_x}\,\sigma_x$ and $Y_x=\sqrt{1-u_x}\,\tau_x$ with $\sigma_x,\tau_x\in\{-1,1\}$. For an edge $\{x,y\}$, set
\[
A=\sqrt{u_x u_y},
\qquad
B=\sqrt{(1-u_x)(1-u_y)},
\qquad
\sigma=\sigma_x\sigma_y,
\qquad
\tau=\tau_x\tau_y.
\]
The conditional logarithmic edge weight is $\beta f_p(A\sigma+B\tau)$, where $f_p(z)=2^{-p}(1+z)^p$. Its unique expansion in the four functions $1,\sigma,\tau,\sigma\tau$ has mixed coefficient
\begin{equation}\label{appA:mixed-coeff}
K_{\sigma\tau}
=
\frac{\beta}{4}
\bigl[f_p(A+B)-f_p(A-B)-f_p(-A+B)+f_p(-A-B)\bigr].
\end{equation}
At $u_x=u_y=1/2$, for $\beta>0$ and $p\ge 2$, this evaluates to
\begin{equation}\label{appA:mixed-pos}
K_{\sigma\tau}=\frac{\beta}{4}(1-2^{1-p})>0.
\end{equation}
Thus, for every $\beta>0$, the two sign systems have a genuine four-spin coupling even after all amplitudes are fixed; the conditional factorization into two independent Ising measures fails already on a single edge.

\paragraph{Failure of the amplitude FKG lattice condition.}
On a single free edge, the amplitude density relative to the product of the two arcsine measures is proportional to
\begin{equation}\label{appA:Kp-def}
K_p(u,v)
=
\frac{1}{4}
\sum_{\sigma,\tau=\pm 1}
\exp\!\left\{
\beta f_p\!\left(
\sigma\sqrt{uv}+\tau\sqrt{(1-u)(1-v)}
\right)
\right\}.
\end{equation}
Log-supermodularity (\Cref{lem:amp-fkg}) would require
\begin{equation}\label{appA:Kp-lsm}
K_p(u,v)K_p(u',v')\ge K_p(u,v')K_p(u',v)
\qquad (u<u',\ v<v').
\end{equation}

First consider sufficiently large $p$ and any $\beta>0$. Put
\[
a=0,\qquad b=\frac{1}{2},\qquad c=1,
\qquad
q=\frac{1+1/\sqrt{2}}{2}<1.
\]
Direct evaluation and Jensen's inequality give
\[
K_p(a,b),K_p(b,c)\le\ee^{\beta q^p},
\qquad
K_p(a,c)\ge 1,
\qquad
K_p(b,b)\ge\ee^{\beta/4}.
\]
Whenever $2q^p<1/4$, it follows that
\begin{equation}\label{appA:Kp-largep}
K_p(a,b)K_p(b,c)<K_p(a,c)K_p(b,b),
\end{equation}
which reverses \eqref{appA:Kp-lsm}. By continuity, the two endpoint amplitudes may be moved strictly into $(0,1)$.

There is also a counterexample for every fixed $p\ge 2$ at sufficiently large $\beta$. Set $u=\sin^2\alpha$ and $v=\cos^2\gamma$, where $\alpha,\gamma>0$ are small. The largest exponent in \eqref{appA:Kp-def} is attained for $\sigma=\tau=1$. Hence, uniformly on compact rectangles in this region,
\begin{equation}\label{appA:Kp-largebeta}
\lim_{\beta\to\infty}\frac{1}{\beta}\log K_p(\sin^2\alpha,\cos^2\gamma)
=
f_p(\sin(\alpha+\gamma)).
\end{equation}
For $F(t)=f_p(\sin t)$, one has $F''(0)=2^{-p}p(p-1)>0$. Choosing a sufficiently small rectangle on which $F''(\alpha+\gamma)>0$, its mixed rectangular difference in $(\alpha,\gamma)$ is strictly positive. Since $u$ increases with $\alpha$ and $v$ decreases with $\gamma$, the corresponding mixed rectangular difference in $(u,v)$ is strictly negative, and \eqref{appA:Kp-largebeta} transfers this strict inequality to all sufficiently large finite $\beta$. This proves failure of the amplitude FKG lattice condition used in \Cref{sec:prelim,sec:bridge}.

\paragraph{Failure of unit-charge deletion.}
For the cosine model,
\begin{equation}\label{appA:cosine-unit}
\ee^{\beta\cos t}
=
\sum_{n_+,n_-\ge 0}\frac{(\beta/2)^{n_++n_-}}{n_+!\,n_-!}\,\ee^{\ii(n_+-n_-)t},
\end{equation}
and the independent unit-charge copies in this expansion are responsible for the falling-factorial cancellation in \eqref{appA:tree-deletion} and \Cref{lem:ghost-deletion}.

More generally, suppose an oriented-copy representation has edge weights $w(n_+,n_-)$ satisfying the same deletion rule with activities $J_+$ and $J_-$. Deleting one specified copy in either direction requires
\[
n_+ w(n_+,n_-)=J_+ w(n_+-1,n_-),
\qquad
n_- w(n_+,n_-)=J_- w(n_+,n_--1).
\]
Iteration forces $w(n_+,n_-)=w(0,0)J_+^{n_+}J_-^{n_-}/(n_+!\,n_-!)$, so the resulting edge weight is proportional to $\exp(J_+\ee^{\ii t}+J_-\ee^{-\ii t})$. Reflection symmetry forces $J_+=J_-$, and its logarithm has only the first nonconstant harmonic.

By \eqref{appA:Psip-fourier}, for every $\beta>0$ and every $p\ge 2$, $\log W_{\beta,p}$ has a strictly positive second harmonic. The preceding deletion rule is therefore impossible. An expansion with harmonic labels remains available, but a single event of charge two then contributes at first order in $\beta$. The same obstruction occurs at a pinned boundary: if $b_x$ exterior neighbors of $x$ are fixed at angle zero, their contribution is $\beta b_x\Psi_p(\theta_x)$, which contains higher harmonics and can no longer be represented by the linear ghost field of \Cref{sec:bridge}.

\paragraph{Failure of the nonnegative double-layer expansion.}
Let $X=\cos A$ and $Y=\cos B$, and define
\[
\mathcal{W}_{\beta,p}(X,Y)=W_{\beta,p}(A+B)W_{\beta,p}(A-B).
\]
The pairing construction in \Cref{sec:villain} (\Cref{lem:double-layer}) requires a nonnegative expansion
\begin{equation}\label{appA:dl-expansion}
\mathcal{W}_{\beta,p}(X,Y)=\sum_{r,s\ge 0} c_{rs} X^r Y^s,
\qquad c_{rs}\ge 0.
\end{equation}
For the cosine interaction this is the Taylor expansion of $\ee^{2\beta XY}$.

For the nonlinear interaction, take $B=\pi/2$, so that $Y=0$. Then
\begin{equation}\label{appA:dl-slice}
\log\mathcal{W}_{\beta,p}(X,0)
=
\frac{\beta}{2^p}\left[(1+\sqrt{1-X^2})^p+(1-\sqrt{1-X^2})^p\right].
\end{equation}
For every integer $p\ge 2$, expanding at $X=0$ gives
\[
\mathcal{W}_{\beta,p}(X,0)
=
\ee^\beta\left(1-\frac{\beta p}{4}X^2+O(X^4)\right),
\]
so in particular
\begin{equation}\label{appA:dl-neg}
[X^2 Y^0]\mathcal{W}_{\beta,p}=-\frac{\beta p}{4}\ee^\beta<0
\end{equation}
for every $\beta>0$, excluding \eqref{appA:dl-expansion}.

There is an equivalent Fourier obstruction on this slice. Differentiating \eqref{appA:dl-slice} shows that $x\mapsto\mathcal{W}_{\beta,p}(x,0)$ is strictly decreasing on $(0,1)$. If $A$ is uniform on $\T$, then
\begin{equation}\label{appA:dl-fourier-neg}
\int_{-\pi}^{\pi}\mathcal{W}_{\beta,p}(\cos A,0)\cos(2A)\,\frac{\dd A}{2\pi}
=
2\Cov\bigl(\mathcal{W}_{\beta,p}(\cos A,0),\cos^2 A\bigr)
<0,
\end{equation}
where the strict inequality follows from the opposite monotonicities of the two functions of $\cos^2 A$. This negative Fourier coefficient of the restricted double-layer weight is compatible with the nonnegativity of the original single-layer Fourier coefficients.

\paragraph{Failure of the second-harmonic square bound.}
On a single free edge, define
\[
w_k(\beta,p)=\int_{-\pi}^{\pi} W_{\beta,p}(t)\ee^{-\ii kt}\,\frac{\dd t}{2\pi},
\qquad
G^{(k)}=\frac{w_k}{w_0}.
\]
The exponential series and \eqref{appA:Psip-fourier} give the exact nonnegative expansion
\begin{equation}\label{appA:wk-series}
w_k(\beta,p)
=
\sum_{\ell\ge 0}\frac{\beta^\ell}{\ell!}\,4^{-p\ell}\binom{2p\ell}{p\ell+k},
\end{equation}
with binomial coefficients outside their natural range interpreted as zero. Consequently,
\begin{equation}\label{appA:G1-G2}
G^{(1)}=\beta\,4^{-p}\binom{2p}{p+1}+O_p(\beta^2),
\qquad
G^{(2)}=\beta\,4^{-p}\binom{2p}{p+2}+O_p(\beta^2).
\end{equation}
For every $p\ge 2$, the linear coefficient of $G^{(2)}$ is strictly positive, so
\begin{equation}\label{appA:G2-fail}
G^{(2)}-(G^{(1)})^2
=
\beta\,4^{-p}\binom{2p}{p+2}+O_p(\beta^2)>0
\end{equation}
for all sufficiently small positive $\beta$. This directly contradicts the universal bound \eqref{eq:G2-le-G1sq} and identifies the probabilistic consequence of the negative coefficient in \eqref{appA:dl-neg}.

\paragraph{Coexistence and the nonzero-momentum infrared bound.}
We now give a quantitative form of the coexistence argument establishing \textup{(iii)}, following the chessboard method of \cite{vES02,vES05} and showing explicitly how the nonzero-momentum infrared bound coexists with a first-order transition and $m_+(\beta_c)>0$.

We first carry out the proof in dimension $d=3$ and then record the exact $d$-dimensional parameter scaling for every fixed $d\ge 3$. Let $\T_L^3$ be the cubic torus of volume $V=L^3$, with $L$ a power of two. Introduce a uniform field $h$ in direction $e_1$, and write
\[
M^X=\frac{1}{V}\sum_x X_x,
\qquad
M^Y=\frac{1}{V}\sum_x Y_x,
\qquad
M=(M^X,M^Y).
\]
Throughout this argument, $0\le h\le 1$ and $0\le\beta\le\log p$.

Put $\tau_p=\sqrt{(80\log p)/p}$. For sufficiently large $p$, decompose every edge weight into three nonnegative summands,
\begin{equation}\label{appA:label-decomp}
W_{\beta,p}(t)
=
1
+(W_{\beta,p}(t)-1)\1_{\{|t|\le\tau_p\}}
+(W_{\beta,p}(t)-1)\1_{\{|t|>\tau_p\}},
\end{equation}
where the angle difference is represented in $[-\pi,\pi]$. Denote the corresponding edge labels by $0,1,2$.

A unit cube is called \emph{ordered} if all twelve of its edges have label $1$, and \emph{disordered} if all have label $0$; all remaining cubes are called \emph{bad}. Write $O_x,D_x,B_x$ for these events at the cube based at $x$. Adjacent good cubes necessarily have the same type.

We first establish the uniform chessboard estimate
\begin{equation}\label{appA:chessboard}
\Prob_L\!\left(\bigcap_{x\in F} B_x\right)\le\eta_p^{|F|},
\qquad
\eta_p\le p^{-c_0},
\end{equation}
uniformly over $(\beta,h)\in[0,\log p]\times[0,1]$, for some absolute $c_0>0$, all sufficiently large $p$, and all sufficiently large $L$ depending on $p$.

The partition function satisfies
\begin{equation}\label{appA:ZL-lower}
Z_L^{1/V}
\ge
\max\!\left\{1,\frac{c\,\ee^{3\beta}}{\sqrt{p\log p}}\right\}.
\end{equation}
The first bound follows by retaining only label zero; the second follows by restricting all spins to a common interval of length $c'/\sqrt{p\log p}$ centered at angle zero, on which the total loss in the interaction exponent is $O(V)$.

Consider a prescribed mixed cube pattern containing only labels zero and one. Let $k$ be its number of label-one edges and $s$ the number of vertices incident to these edges. Reflect the pattern throughout the torus. The resulting label-one graph has $kV/4$ edges and $sV/8$ incident vertices. Every nontrivial component contains a coordinate line winding around the torus, by successive reflections of any one of its edges, so the graph contains a spanning forest of rank at least $sV/8-O(L^2)$. Integrating successively along the forest gives
\[
Z_{\mathrm{pattern}}
\le
\ee^{hV+\beta kV/4}\left(\frac{\tau_p}{\pi}\right)^{sV/8-O(L^2)}.
\]
Using \eqref{appA:ZL-lower} and maximizing the resulting piecewise-linear estimate in $\beta$, we obtain, uniformly over $(\beta,h)\in[0,\log p]\times[0,1]$,
\begin{equation}\label{appA:mixed-pattern}
\limsup_{L\to\infty}\frac{1}{V}\log\frac{Z_{\mathrm{pattern}}}{Z_L}
\le
-\frac{3s-2k}{48}\log p+O(\log\log p).
\end{equation}
For every nonempty proper subset of the edges of the cube, $3s-2k>0$, since equality would require every incident vertex to have all three cube edges present, forcing the entire connected cube graph to be present.

For $|t|>\tau_p$, the bound $\Psi_p(t)\le\ee^{-pt^2/4}$ gives $W_{\beta,p}(t)-1\le 2(\log p)p^{-20}$. A disseminated pattern containing label two contains at least $V/4$ such edges, whose contribution dominates the upper bound $\ee^{3\beta V+hV}$ for the remaining factors.

Reflections through lattice planes preserve the marked measure, and conditional on the spins and labels in the reflecting plane the two reflected half-volumes factorize. The chessboard inequality therefore applies to the marked cube events; summing its bound over the finitely many bad patterns proves \eqref{appA:chessboard}.

The same calculation for the two homogeneous patterns yields
\begin{equation}\label{appA:homog-patterns}
\begin{aligned}
\Prob_L(O_0)&=o_p(1), && 0\le\beta\le\tfrac{1}{12}\log p,\\
\Prob_L(D_0)&=o_p(1), && \beta=\log p,
\end{aligned}
\end{equation}
uniformly for sufficiently large $L$. Here and below, $o_p(1)$ denotes a quantity tending to zero as $p\to\infty$.

We record two consequences of \eqref{appA:chessboard}. In every infinite-volume limit of these periodic measures, there is almost surely a unique infinite nearest-neighbor component of good cubes, and
\begin{equation}\label{appA:unique-good}
\Prob(0\text{ does not belong to this component})\le C\eta_p.
\end{equation}
Indeed, the number of $*$-connected sets of $n$ cubes containing a prescribed cube is at most $C_1^n$. For $C_1\eta_p<1$, \eqref{appA:chessboard} implies that almost surely there is no infinite $*$-connected component of bad cubes, and the probability that the origin is enclosed by a finite $*$-connected bad contour is bounded by $\sum_{n\ge 1} C_2 n^3 (C_1\eta_p)^n=O(\eta_p)$.

We also record the elementary boundary-connectivity property underlying existence, uniqueness, and finiteness of complementary components: for any nearest-neighbor connected set $A\subset\Z^3$ and any nearest-neighbor connected component $C$ of $A^c$, the $C$-side vertex boundary $\partial_C A$ of the edge cut $\mathcal{E}(A,C)$ between $A$ and $C$ is $*$-connected. Indeed, representing $\mathcal{E}(A,C)$ by the dual unit-square plaquettes separating $A$ from $C$, every elementary lattice square in $\Z^3$ intersects $\mathcal{E}(A,C)$ in an even number of edges (since $C$ is a component of $A^c$, every edge leaving $C$ enters $A$), and all cut plaquettes incident to the dual edge piercing that square belong to the same dual-edge-connected component of the cutset. If the dual cutset decomposed into two nonempty dual-edge-disjoint parts $\mathcal{P}_1,\mathcal{P}_2$ (corresponding to edge sets $\mathcal{E}_1,\mathcal{E}_2$), connecting the $A$-endpoints of $e_1\in\mathcal{E}_1$ and $e_2\in\mathcal{E}_2$ inside $A$ and their $C$-endpoints inside $C$ would form a finite closed loop $\gamma$ with $|\gamma\cap\mathcal{E}_1|=1$; expressing $\gamma$ modulo $2$ as a finite sum of boundaries of elementary lattice squares gives a contradiction, since each square boundary intersects $\mathcal{E}_1$ an even number of times. Because the primal edges dual to dual-edge-adjacent plaquettes lie in a common elementary lattice square and therefore correspond to equal or $*$-adjacent cubes in $C$, $\partial_C A$ is $*$-connected.

Applying this property now yields \eqref{appA:unique-good}. First, if every good component were finite, then for any $R\ge 1$ the set $A_R$ obtained by taking the union of $B_R=[-R,R]^3\cap\Z^3$ with all good components meeting or adjacent to $B_R$ would be finite and connected; letting $C_R$ be the unique infinite component of $A_R^c$, every cube in $\partial_{C_R}A_R$ is bad (adjacent good cubes share the same type), so $\partial_{C_R}A_R$ is a finite $*$-connected bad contour outside $B_R$ separating $B_R$ from infinity. Such a contour intersects both $\{(m,0,0):m>R\}$ and $\{(-m',0,0):m'>R\}$, hence contains some $(m,0,0)$ with $m>R$ and has size $n\ge m>R$; summing \eqref{appA:chessboard} over $m>R$ and $n\ge m$ gives probability $O((C_1\eta_p)^R)\to 0$ as $R\to\infty$. Thus an infinite good component $A$ exists almost surely. Second, if $A^c$ had any infinite nearest-neighbor component $C$, then $\partial_C A$ would be a $*$-connected set of bad cubes and could not be finite (otherwise $A$ would lie in, and the infinite set $C\setminus\partial_C A$ would intersect, the unique infinite component of $\Z^3\setminus\partial_C A$, giving a path from $A$ to $C$ avoiding $\partial_C A$), producing an infinite $*$-connected bad component of probability zero. Hence every component of $A^c$ is finite almost surely, which gives both uniqueness of the infinite good component and the finite-complement property; every cube outside it is either bad or enclosed by a finite $*$-connected bad contour, proving \eqref{appA:unique-good}.

The infinite good component has a single type. In particular, uniformly in $x$, every such limit satisfies
\begin{equation}\label{appA:O0-Dx}
\Prob(O_0\cap D_x)\le C\eta_p.
\end{equation}
If the infinite component is disordered, every connected component of nonzero-label edges is finite: indeed, an infinite nearest-neighbor path of nonzero-label edges would induce an infinite nearest-neighbor connected set of non-disordered cubes disjoint from the infinite disordered good component, contradicting the absence of infinite components in its complement. Conditional on the labels, distinct such components have independent spin distributions. At zero field their common rotations are uniform; at positive field an isolated vertex has mean $B(h)e_1$, where $B(t)=I_1(t)/I_0(t)$.

We next estimate the magnetization on the ordered event. The first harmonic in \eqref{appA:Psip-fourier} has coefficient $a_1(p)=2\cdot 4^{-p}\binom{2p}{p+1}\asymp p^{-1/2}$. For $\beta>0$, Gaussian domination applied to this harmonic, with all the remaining reflection-positive interactions retained, gives the nonzero-momentum infrared bound \cite{FSS76}
\begin{equation}\label{appA:ir-bound}
\E_L|\overline{S}_R-M|^2
\le
\frac{C}{\beta a_1(p)R}
\le
\frac{C\sqrt{p}}{\beta R},
\end{equation}
where $\overline{S}_R$ is the average over a cube of side $R$, and $L\ge 2R$. The estimate follows by applying the infrared bound to the difference between the local and global averaging kernels, whose Fourier transform vanishes at zero.

For $\beta\ge(\log p)/12$, choose $R=R_p=\lfloor\sqrt{p}/(\log p)^{3/4}\rfloor$. Then
\begin{equation}\label{appA:Rp-scales}
R_p\tau_p=O\bigl((\log p)^{-1/4}\bigr),
\qquad
\frac{\sqrt{p}}{\beta R_p}=O\bigl((\log p)^{-1/4}\bigr).
\end{equation}
To justify the local alignment estimate at this scale, choose an integer $K$ independent of $p$ so large that $R_p(C_1\eta_p)^K=o_p(1)$ (which is possible since $\eta_p\le p^{-c_0}$). Join the origin to any $x\in[0,R_p)^3$ by at most three coordinate segments, and surround each segment by a planar strip of width $4K$. A failure of a nearest-neighbor good crossing in the longitudinal direction produces a transversal $*$-connected bad crossing of at least $K$ cubes, which has probability at most $C_K R_p(C_1\eta_p)^K$. The probability of a bad cube within distance $4K$ of an endpoint or a corner of the coordinate path is $O_K(\eta_p)$. Outside these exceptional events, the strips provide a good path from the origin to $x$ of length at most $C_K R_p$. On $O_0$, every cube on this path is ordered, and each step between its base vertices changes the spin angle by at most $\tau_p$. Therefore
\[
\sup_{x\in[0,R_p)^3}\E_L\!\left[\1_{O_0}|S_x-S_0|^2\right]=o_p(1).
\]
Averaging and using \eqref{appA:ir-bound}--\eqref{appA:Rp-scales} gives
\begin{equation}\label{appA:ordered-M}
\limsup_{L\to\infty}\E_L\!\left[\1_{O_0}(1-|M|)\right]=o_p(1).
\end{equation}

For any sequence of fields satisfying $Vh\to\infty$, global rotation of the spins gives
\begin{equation}\label{appA:rot-align}
\E_L(|M|-M^X)
=
\E_L\!\left[|M|\bigl(1-B(Vh|M|)\bigr)\right]
\longrightarrow 0,
\end{equation}
as follows by splitting according to whether $|M|\le(Vh)^{-1/2}$ and using $B(t)\to 1$.

On the disordered event, \eqref{appA:unique-good}--\eqref{appA:O0-Dx} imply that any prescribed vertex is isolated in the nonzero-label graph except on an event of probability $O(\eta_p)$, jointly with $D_0$. Applying this observation to the averaging cube and using \eqref{appA:ir-bound} proves the second estimate below, while the first follows from \eqref{appA:ordered-M}--\eqref{appA:rot-align}: along every sequence $L\to\infty$, $\beta_L\to\beta\ge(\log p)/12$, $h_L\to h\in[0,1]$, and $Vh_L\to\infty$, one has
\begin{equation}\label{appA:cond-means}
\begin{aligned}
\limsup_{L\to\infty}\E_L\!\left[\1_{O_0}(1-M^X)\right]&=o_p(1),\\
\limsup_{L\to\infty}\left|\E_L\!\left[\1_{D_0}\bigl(M^X-B(h)\bigr)\right]\right|&=o_p(1).
\end{aligned}
\end{equation}
For the second estimate, one may first extract an arbitrary local weak limit with $p$ fixed; the averaging cube is finite at this stage, \eqref{appA:unique-good}--\eqref{appA:O0-Dx} apply to each of its vertices, and the bound is uniform over all such limits.

\paragraph{The zero-field transition and extension to general $d\ge 3$.}
Let $P(\beta,h)$ denote the infinite-volume pressure of the interaction \eqref{appA:Psip-weight} (written in uppercase here to distinguish it from the exponent $p$). By the variational principle and ferromagnetic comparison with pinned boundary conditions, $m_+(\beta)=\partial_h^+ P(\beta,0)$. For fixed $\beta$, choose a sequence of positive fields tending to zero through differentiability points of $P$, followed by sufficiently large periodic volumes, so that the mean magnetization converges to $m_+(\beta)$ and $Vh\to\infty$.

Every local weak limit of this sequence is a translation-invariant joint law whose spin marginal $\mu$ is a zero-field Gibbs measure maximizing the first-coordinate magnetization. If $m_+(\beta)>0$, the event $A=\{\text{all nonzero-label components are finite}\}$ has probability zero in such a maximizing measure. Indeed, because $\mu$ is a zero-field DLR Gibbs state whose finite-dimensional marginals are absolutely continuous with respect to Haar measure, $\mu(|\theta_x-\theta_y|=\tau_p)=0$ for every edge $\{x,y\}$; hence the finite-cylinder conditional probabilities of the edge labels given $\theta$ are $\mu$-almost everywhere continuous, so the conditional product label law in \eqref{appA:label-decomp} persists in the weak limit. Since $A$ is invariant under modifying finitely many edge labels, $g(\theta)=\Prob(A\mid\theta)$ admits a $\theta_{\Delta^c}$-measurable version for every finite $\Delta\subset\Z^3$ (and is shift-invariant). Conditioning on $A$ or $A^c$ therefore multiplies $\mu$ by a translation-invariant tail-measurable density, preserving both translation invariance and the zero-field DLR specification. On $A$, every finite nonzero-label component has uniform common rotation and hence zero mean spin; a positive probability on $A$ would decompose $\mu$ into one translation-invariant zero-field Gibbs state of zero magnetization and another of magnetization strictly exceeding $m_+(\beta)$, contradicting maximality.

It follows from \eqref{appA:unique-good} that $m_+(\beta)>0$ implies $\Prob(O_0)\ge 1-C\eta_p$. In view of \eqref{appA:homog-patterns}, this is impossible for $\beta\le(\log p)/12$. For larger $\beta$, \eqref{appA:cond-means} gives the dichotomy
\begin{equation}\label{appA:dichotomy}
m_+(\beta)=0
\qquad\text{or}\qquad
m_+(\beta)\ge 1-o_p(1)
\qquad (0\le\beta\le\log p).
\end{equation}

For every fixed dimension $d\ge 3$, there exists $p_0(d)$ such that for all $p\ge p_0(d)$ the same Peierls and infrared argument carries over on $\T_L^d$ ($V=L^d$) with the $d$-dimensional cube counts and constants: the disordered threshold $(\log p)/12$ is replaced by $\beta_0(d)=(\log p)/(4d)$ (giving $\limsup_L\Prob_L(O_0)=O_d(p^{-1/4}\sqrt{\log p})=o_p(1)$ for $0\le\beta\le\beta_0(d)$ and infrared error $C_d\sqrt{p}/(\beta R_p^{d-2})=o_p(1)$ for $\beta\ge\beta_0(d)$ with the same $R_p=\lfloor\sqrt{p}/(\log p)^{3/4}\rfloor$), a mixed-cube pattern with $k$ ordered edges and $s$ incident vertices contributes $kV/2^{d-1}$ edges and $sV/2^d$ vertices with exponent $-(ds-2k)/(d\,2^{d+1})\log p+O_d(\log\log p)$ (where $ds-2k>0$ for every nonempty proper edge subset of the $d$-cube), and the label-two cutoff is scaled to $\tau_p=\sqrt{c_d(\log p)/p}$ with $c_d=4(d+2)2^{d-1}$ (giving $R_p\tau_p=O_d((\log p)^{-1/4})\to 0$ and label-two edge weight $W_{\beta,p}(t)-1\le 2(\log p)p^{-(d+2)2^{d-1}}$, so disseminated label-two patterns with at least $V/2^{d-1}$ label-two edges still have exponentially decaying weight against $\ee^{d\beta V+hV}$ for every fixed $d\ge 3$).

At $\beta=\log p$, \eqref{appA:chessboard}, \eqref{appA:homog-patterns}, and \eqref{appA:cond-means} give the second alternative of \eqref{appA:dichotomy}. The magnetization is nondecreasing in $\beta$ by the Ginibre inequalities and right-continuous, since it is the maximal first-coordinate magnetization over the compact set of translation-invariant Gibbs states and the Gibbs specification is continuous in $\beta$. Thus
\begin{equation}\label{appA:mc-pos}
m_+(\beta_c)\ge 1-o_p(1)>0
\end{equation}
for all $p\ge p_0(d)$.

We also verify the discontinuity of the inverse-temperature derivative. Conditional on the spins, the probability that an edge has label zero is $\ee^{-\beta\Psi_p}$. In the ordered maximizing state, \eqref{appA:unique-good} and Jensen's inequality give
\[
\ee^{-\beta\langle\Psi_p\rangle}
\le
\langle\ee^{-\beta\Psi_p}\rangle
\le C\eta_p.
\]
Since $\beta\le\log p$ and $\eta_p\le p^{-c_0}$, the mean bond energy $\langle\Psi_p\rangle$ is bounded below by a positive constant independent of large $p$. In the regime $m_+(\beta)=0$, the first estimate in \eqref{appA:cond-means}, together with the nonnegativity of the conditional mean of $M^X$ on every rotation-invariant label event, implies $\Prob(O_0)=o_p(1)$. Hence the probability of a nonzero edge label is $o_p(1)$, and the elementary inequality $1-\ee^{-\beta u}\ge(1-\ee^{-\beta})u$ ($0\le u\le 1$) gives $\langle\Psi_p\rangle=o_p(1)$ as $\beta\uparrow\beta_c$. Taking a limit from below and comparing the two resulting Gibbs states at $\beta_c$ proves
\begin{equation}\label{appA:energy-jump}
\partial_\beta^- P(\beta_c,0)<\partial_\beta^+ P(\beta_c,0),
\end{equation}
establishing the first-order transition and completing the proof of \Cref{prop:nonlinear}.
\end{proof}

\subsection{Structural comparison of the four models}\label{app:comparison}

We conclude by recording the structural comparison between the cosine, Villain, tree, and nonlinear interactions. In the normalization
\[
W_\beta^{\mathrm{V}}(t)
=
\sum_{k\in\Z}\ee^{-k^2/(2\beta)}\ee^{\ii kt},
\]
the Villain weight is the circle heat kernel, up to normalization; its relation to the cosine model via subdivision is also useful in probabilistic representations \cite{DF22}.

Setting $q=\ee^{-1/(2\beta)}$, the Jacobi triple product \eqref{eq:jacobi-prod} gives
\[
W_\beta^{\mathrm{V}}(t)
=
C_\beta\prod_{j\ge 1}(1+c_j\cos t),
\qquad
c_j=\frac{2q^{2j-1}}{1+q^{4j-2}}\in(0,1).
\]
For $X=\cos A$ and $Y=\cos B$, each factor satisfies
\begin{equation}\label{appA:villain-factor}
\bigl(1+c_j\cos(A+B)\bigr)\bigl(1+c_j\cos(A-B)\bigr)
=
1-c_j^2+2c_j XY+c_j^2 X^2+c_j^2 Y^2.
\end{equation}
All coefficients on the right-hand side are nonnegative. Since $\sum_j c_j<\infty$, multiplication produces an absolutely convergent nonnegative double-layer expansion of the form \eqref{appA:dl-expansion}, underlying \Cref{lem:double-layer}.

The Villain interaction need not possess the direct conditional sign factorization of a single cosine bond. Instead, as in \eqref{eq:villain-subdiv}, one replaces each edge by a chain of $N$ cosine bonds of strength $N\beta$ and lets $N\to\infty$, so that the normalized $k$-th Fourier coefficient of the effective edge kernel satisfies
\[
\left(\frac{I_k(N\beta)}{I_0(N\beta)}\right)^N
\longrightarrow
\ee^{-k^2/(2\beta)}.
\]
Because the effective edge kernel converges uniformly to the normalized Villain weight as $N\to\infty$, subdivision transfers two finite-volume positivity properties directly to the Villain model:
\begin{enumerate}[label=\textup{(\roman*)}]
\item the Ginibre inequalities (\Cref{lem:ginibre}) pass to the limit immediately;
\item the amplitude FKG lattice condition (\Cref{lem:amp-fkg}, log-supermodularity of the squared-cosine marginal density) is preserved under integrating out one internal subdivision coordinate $u_{\mathrm{int}}$ at a time---since
\[
\partial_{u_i}\partial_{u_j}\log g
=
\E_{u_{\mathrm{int}}}[\partial_{u_i}\partial_{u_j}\log f]
+\Cov_{u_{\mathrm{int}}}(\partial_{u_i}\log f,\partial_{u_j}\log f)
\ge 0
\]
for $g=\int f\,\dd\mu(u_{\mathrm{int}})$, as both first derivatives are nondecreasing in $u_{\mathrm{int}}$---and passes to the $N\to\infty$ limit.
\end{enumerate}

\Cref{appA:table-comparison} summarizes the resulting structural distinctions. The tree column refers to the nearest-neighbor cosine interaction on $T_3$, and the nonlinear column refers to \eqref{appA:Psip-weight} for integers $p\ge 2$ on $\Z^d$ ($d\ge 3$), with the coexistence assertion holding for all $p\ge p_0(d)$.

\begin{table}[htbp]
\centering
\caption{Structural comparison of the classical cosine $XY$, Villain $XY$, Cayley-tree cosine $XY$, and nonlinear $\Psi_p$ models.}\label{appA:table-comparison}
\medskip
\small
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}p{4.3cm}p{2.2cm}p{2.7cm}p{2.7cm}p{2.7cm}@{}}
\toprule
\raggedright Property & \raggedright Cosine $XY$ on $\Z^d$ & \raggedright Villain $XY$ on $\Z^d$ & \raggedright Cosine $XY$ on $T_3$ & \raggedright Nonlinear $\Psi_p$ on $\Z^d$ ($d\ge 3$) \tabularnewline
\midrule
\raggedright $O(2)$ symmetry and Ginibre inequalities & \raggedright Yes & \raggedright Yes, by subdivision & \raggedright Yes & \raggedright Yes \tabularnewline
\addlinespace[3pt]
\raggedright Conditional independence of coordinate-sign systems & \raggedright Yes & \raggedright Available on subdivided graphs & \raggedright Yes & \raggedright Fails for every $\beta>0$ \tabularnewline
\addlinespace[3pt]
\raggedright Amplitude FKG lattice condition & \raggedright Yes & \raggedright Inherited by marginalization and limits & \raggedright Yes & \raggedright Fails for suitable $\beta>0$ \tabularnewline
\addlinespace[3pt]
\raggedright Independent unit-charge factorial deletion & \raggedright Yes & \raggedright Available on subdivided graphs & \raggedright Yes & \raggedright Fails for every $\beta>0$ \tabularnewline
\addlinespace[3pt]
\raggedright Nonnegative double-layer cosine-power expansion & \raggedright Yes & \raggedright Yes, by \eqref{appA:villain-factor} & \raggedright Yes & \raggedright Fails for every $\beta>0$ \tabularnewline
\addlinespace[3pt]
\raggedright Universal bound $G^{(2)}\le (G^{(1)})^2$ & \raggedright Yes & \raggedright Yes & \raggedright Yes & \raggedright Fails at small $\beta>0$ \tabularnewline
\addlinespace[3pt]
\raggedright Polynomial ball growth & \raggedright Yes & \raggedright Yes & \raggedright No & \raggedright Yes \tabularnewline
\addlinespace[3pt]
\raggedright F\o lner volumes with asymptotically full deep interior & \raggedright Yes & \raggedright Yes & \raggedright No & \raggedright Yes \tabularnewline
\addlinespace[3pt]
\raggedright Nonzero-momentum lattice infrared bound & \raggedright Yes & \raggedright Yes (\Cref{lem:villain-ir}) & \raggedright Euclidean form inapplicable & \raggedright Yes, with $p$-dependent constant \tabularnewline
\addlinespace[3pt]
\raggedright Critical magnetization in the indicated regime & \raggedright Zero for $d\ge 3$ (\Cref{thm:A,thm:B}) & \raggedright Zero for $d\ge 3$ (\Cref{thm:C}) & \raggedright Zero at $\beta_c^{\mathrm{wired}}$; positive above $\beta_c^{\mathrm{wired}}$ despite free decay (\Cref{prop:tree}) & \raggedright Positive at coexistence for $p\ge p_0(d)$ (\Cref{prop:nonlinear}) \tabularnewline
\bottomrule
\end{tabular}
\end{table}

The tree separates pointwise magnetic order from the volume estimates needed to exploit it. The nonlinear model separates reflection positivity and ferromagnetic correlation inequalities from the stronger conditional-independence, deletion, and double-layer pairing structures used in the continuity proofs. In particular, the nonzero-momentum infrared bound \eqref{appA:ir-bound} is fully compatible with a first-order transition and a strictly positive critical spontaneous magnetization.